\documentclass[11pt]{article}
\usepackage[a4paper,margin=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,hyperref}
\hypersetup{hypertexnames=false,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdftitle={Type I blow-up for nonnegative solutions of the energy-critical heat equation in dimensions three to six},pdfauthor={}}
\allowdisplaybreaks[2]
\newtheorem{mainTheorem}{Theorem}[section]
\newtheorem{mainLemma}[mainTheorem]{Lemma}
\newtheorem{mainProposition}[mainTheorem]{Proposition}
\newtheorem{theorem}[mainTheorem]{Theorem}
\newtheorem{lemma}[mainTheorem]{Lemma}
\newtheorem{proposition}[mainTheorem]{Proposition}
\newtheorem{corollary}[mainTheorem]{Corollary}

\newcommand{\hbg}{\mathfrak h}
\newcommand{\R}{\mathbb R}\newcommand{\dd}{\,\mathrm d}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\D}{\dot H^1}\newcommand{\Hs}{\dot H^1(\R^4)}
\newcommand{\N}{(-\Delta)^{-1}}\newcommand{\one}{\mathbf1}
\newcommand{\HH}{\mathsf H}\newcommand{\eps}{\varepsilon}
\newcommand{\cE}{\mathcal E}\newcommand{\Ls}{L_s}
\newcommand{\ee}{\mathrm e}\newcommand{\e}{\mathrm e}
\newcommand{\W}{\mathcal W}
\newcommand{\PiR}{\Pi_{\rm rad}}
\title{Type I blow-up for nonnegative solutions of the\\energy-critical heat equation in dimensions three to six}
\author{}
\date{Working manuscript, 24 October 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that every first finite-time blow-up of a nonnegative solution
of the energy-critical heat equation on $\mathbb R^n$, $3\leq n\leq6$,
arising from bounded initial data is of Type~I. The datum need not be radial,
decaying, or of finite energy. Gaussian entropy reduces a failure of the
bound to concentration at a fixed point of one translated solution.
We obtain a finite-bubble decomposition on full terminal time intervals,
with compatible physical scale and center parameters. Positivity then
provides terminal inequalities that are incompatible with finite-time
concentration. The low-dimensional tails are controlled by a finite
heat history in dimension three, corrected scalar observables in
dimensions four and five, and a corrected logarithm of the product of
scales in dimension six.
\end{abstract}
\tableofcontents

\section{Introduction}\label{sec:introduction}
The energy-critical heat equation admits stationary states at every
spatial scale. Their concentration provides a mechanism for blow-up
faster than the rate of the spatially homogeneous equation. In dimensions
three through six this mechanism occurs for sign-changing solutions.
The corresponding exclusion problem for nonnegative solutions requires
control of the entire concentrating configuration, including interactions
between cores of very different scales.

We consider
\begin{equation}\label{eq:main-pde}
 u_t=\Delta u+u^p\quad\text{in }\mathbb R^n\times(0,T),
 \qquad u(0)=u_0\geq0,\qquad
 p=\frac{n+2}{n-2},\quad u_0\in L^\infty(\mathbb R^n).
\end{equation}
Here $T$ is the first maximal existence time in the bounded mild solution
class. The datum is an almost-everywhere equivalence class; the solution
is classical for positive times. We write
\[
 a=\frac{n-2}{2},\qquad q=p+1=\frac{2n}{n-2}.
\]
The scaling $u(x,t)\mapsto r^a u(rx,r^2t)$ preserves the equation and,
when it is finite, the energy
\[
 E(u)=\int_{\mathbb R^n}
       \left(\frac12|\nabla u|^2-\frac1q|u|^q\right)dx.
\]
If $T<\infty$, blow-up is of Type~I when
$(T-t)^{1/(p-1)}\|u(t)\|_\infty$ remains bounded as $t\uparrow T$,
and of Type~II otherwise. Since $1/(p-1)=(n-2)/4$, the Type~I rate
is the rate of the scalar equation $z'=z^p$.

\subsection{Main result and scope}
\begin{mainTheorem}\label{thm:main}
Let $n\in\{3,4,5,6\}$ and let $u$ be the maximal bounded mild solution
of \eqref{eq:main-pde}. If its first maximal time satisfies $T<\infty$,
then
\begin{equation}\label{eq:main-typeI}
 \sup_{0<t<T}(T-t)^{(n-2)/4}
             \|u(t)\|_{L^\infty(\mathbb R^n)}<\infty.
\end{equation}
The bound may depend on the initial datum.
\end{mainTheorem}

The data class in this statement has no symmetry, spatial decay, or
finite total energy requirement. In particular, it is not a perturbative
neighborhood of a stationary solution. The conclusion concerns the first
finite singular time in the whole space. It does not assert a uniform
constant over all data, a classification of blow-up profiles, a result
for sign-changing solutions, or a restriction on infinite-time growth.
The local construction and continuation criterion for bounded measurable
data are recorded in Appendix~\ref{app:mild}.

\subsection{Relation to earlier work}\label{sec:literature-comparison}
Gaussian monotonicity and similarity variables form a basic framework
for the analysis of semilinear heat blow-up
\cite{lit:GigaKohn}. For the critical equation, the positive radial
case was treated by Filippas--Herrero--Vel\'azquez and by
Matano--Merle \cite{lit:FHV,lit:MatanoMerle}; the latter removes
the radial monotonicity restriction. Wang--Wei
\cite[Theorem~1.1]{pE-WW} proved Type~I blow-up for arbitrary bounded
nonnegative data in the whole space when $n\geq7$.
The remaining positive problem in $3\leq n\leq6$ is stated as
Conjecture~1 in the July 2023 lecture notes of Wei--Zhang--Zhou
\cite[p.~3]{lit:WZZlecture}. Theorem~\ref{thm:main} addresses that
whole-space problem in the bounded-data class. For nonzero
nonnegative data, positivity of the heat kernel gives $u(x,t)>0$
at every positive time.
Together with the result of Wang--Wei, the theorem gives the Type~I
conclusion for nonnegative bounded data in every dimension $n\geq3$.

The sign and time endpoint are essential to this comparison.
Finite-time Type~II solutions have been constructed in the signed
equation in each of these dimensions
\cite{lit:finite3,lit:Schweyer,lit:finite4,lit:LiSunWang,
lit:finite5,lit:Harada5,lit:Harada6}.
Positive infinite-time bubbling is also possible
\cite{lit:infinite3,lit:infinite4}.
These results show why the sign of the complete solution and the
finite time endpoint both matter in Theorem~\ref{thm:main}.

A complementary line of work studies dynamics near one ground state.
Collot--Merle--Rapha\"el \cite{lit:CMR} obtained a classification in
dimensions $n\geq7$. Harada \cite{lit:HaradaNear} classifies the
six-dimensional dynamics for $H^1$ data sufficiently close to one ground
state in $\dot H^1$; its finite-time alternative is Type~I. Aryan
\cite[Theorem~1.10 and Corollary~1.3]{lit:Aryan}
proves continuous bubbling under a uniform global
$\dot H^1$ bound. The present argument must obtain its local energy
control from bounded-data existence and must exclude concentration
without assuming proximity to a ground state or a global energy bound.

\subsection{The concentration and terminal mechanisms}
The proof has two principal tasks. The first is to obtain, from the
original data class, a finite-dimensional description valid throughout
terminal time intervals. The second is to show that the resulting
positive configuration cannot reach a finite singular time.
Sequential bubbling alone does not provide the time-dependent parameters
or the comparison between consecutive terminal scales required by the
second task.

The common reduction proceeds as follows. Gaussian entropy and local
Morrey estimates give a compactness theory uniformly in the spatial
center. At a fixed center, the limiting background is either zero or the
positive spatially constant backward solution, and the concentration
defect is an integer multiple of the energy of one positive stationary
state. A translation-hull argument transfers failure of the global
Type~I bound, including failure at centers tending to infinity, to one
actual solution at one fixed center. Density quantization then fixes
the number of cores for all terminal radii.

Capture on full time intervals is obtained by combining good-time
elliptic decomposition with an action estimate. A constrained coercive
form controls the normal error after the unstable amplitudes are
separated. An estimate for the largest compact unstable amplitude uses
the same active scale in its two factors; this controls excursions using
the time-derivative action. A stationary classification argument rules
out a first loss of separation. Compact orthogonality conditions then
give parameters which agree exactly in physical coordinates on
overlapping terminal charts.

The remaining analysis uses positivity both in the nonlinear interaction
and in the heat representation of the exterior field. Low-dimensional
tails require different observables in the four dimensions. In
$n=3,4,5$ the common observable has physical degree
\[
 \beta=2-a=\frac{6-n}{2}.
\]
In dimension three, a finite positive heat history gives a strict gap
between a lower logarithmic increment and the upper increment forced by
this degree. In dimensions four and five, scalar and translation
corrections reduce the loss to a relative error tending to zero.
In dimension six, where $\beta=0$, the argument instead controls a
corrected logarithm of the product of the physical scales.

The local concentration theorems from Wang--Wei are identified with their
hypotheses in Section~\ref{sec:p1E}. Gaussian monotonicity, positive
elliptic classification, and standard spectral facts are background
tools. The additional claims of this manuscript are the bounded-data
reduction, capture with compatible physical parameters, and the
low-dimensional exclusion estimates. The high-dimensional exclusion
theorem of Wang--Wei is not a premise of the proof.

\subsection{Organization and notation}
Section~\ref{sec:proof-route} describes the complete proof structure.
Sections~\ref{sec:p1E} and~\ref{sec:positive-capture} establish entropy,
the interior concentration threshold, and capture. The exclusion of a
positive background is proved in Section~\ref{sec:b-background} for
$n=3,4$, in Section~\ref{sec:five-background} for $n=5$, and in
Section~\ref{sec:six} for $n=6$. Section~\ref{sec:baseline} constructs
the common positive observable and controls its Gaussian tails.
Sections~\ref{sec:three-graph}--\ref{sec:three},
\ref{sec:four-analytic}--\ref{sec:four}, and
\ref{sec:five} contain the respective terminal arguments in dimensions
three, four, and five. Section~\ref{sec:six} treats dimension six.
Section~\ref{sec:completion} assembles the argument and returns to the
original solution. The first three appendices provide the
four-dimensional resolvent and source-kernel estimates.

The positive stationary state is normalized by
\[
 Q(x)=[n(n-2)]^{(n-2)/4}(1+|x|^2)^{-a},\qquad
 Q_{\lambda,\xi}(x)=\lambda^{-a}Q((x-\xi)/\lambda),
 \qquad \Lambda=\int|\nabla Q|^2=\int Q^q.
\]
The backward homogeneous solution is
$\hbg(t)=[(p-1)(-t)]^{-1/(p-1)}$, $t<0$.
The heat kernel is denoted by $H_s$ or $\mathsf H_s$; a Newton
potential is distinguished from its heat regularization by writing the
latter as $e^{s\Delta}N$. For a terminal chart of radius $\rho$,
normalized and physical parameters are related by
\[
 U_\rho(y,s)=\rho^a u(b+\rho y,T+\rho^2s),\qquad
 \ell_i=\rho\lambda_i,\qquad x_i=b+\rho\xi_i.
\]
The dimensionless separation parameter throughout is
\[
 \zeta_{ij}=
 \frac{\lambda_i\lambda_j}
      {\lambda_i^2+\lambda_j^2+|\xi_i-\xi_j|^2};
 \qquad \zeta_{ij}\longrightarrow0\quad(i\ne j).
\]
This includes nested scales and comparable scales with separated centers.
We reserve $D_{ij}=\zeta_{ij}^{-1}$ for dimensionless separation;
the dimensional distance used in the weighted estimates is
$R_{ij}=(\lambda_i^2+\lambda_j^2+|\xi_i-\xi_j|^2)^{1/2}$ for $i\ne j$.
When a diagonal distance is needed, $R_{ii}=\lambda_i$.
Primes in normalized calculations denote derivatives in normalized time.
Constants may depend on the fixed finite number $N$ of cores and on
fixed cutoffs and time buffers. They are uniform over configurations
satisfying the stated separation. Pair sums and their maximum are zero
for $N=1$. Little-oh terms refer to the terminal-radius limit with the
number of cores, cutoffs and time buffers held fixed, unless another
order of choices is specified.

\section{Structure of the proof}\label{sec:proof-route}

This section describes the reductions and the estimates that close them.
Capture is proved for a prescribed concentration limit before any
terminal exclusion argument is invoked.

\subsection{From a global bound to a fixed concentration point}

A failure of \eqref{eq:main-typeI} is a statement about a supremum over
space. The points witnessing that failure need not remain in a compact
set. The first step is therefore an estimate uniform in the spatial
center.

The Gaussian functional \(\Theta_s^u(b,T)\) defined in
\eqref{eq:pE-entropy} is monotone in \(s\). Its finite upper bound follows
from boundedness and smoothing at an earlier positive time. Local
Morrey estimates and Gaussian tail control then allow passage to
terminal limits. Theorem~\ref{thm:pE-package} gives, at a fixed center,
\begin{equation}\label{route:density}
 \Theta^u(b,T)=\delta C_n+NB_n,\qquad
 \delta\in\{0,1\},\quad N\in\mathbb Z_{\geq0},
 \qquad
 C_n=\frac1n\left(\frac{n-2}{4}\right)^{n/2},
 \quad B_n=\frac{\Lambda}{n(4\pi)^{n/2}},
\end{equation}
where \(0<C_n<B_n\). The background is
\(\delta\hbg\), and the defect carries \(N\) positive stationary
states. The limiting density selects the same pair \((\delta,N)\)
at every terminal radius.

A second assertion, Lemma~\ref{lem:pE-subbubble}, is uniform in the
center: a common entropy bound strictly below \(B_n\) implies the
Type~I estimate. Its contrapositive supplies centers and terminal scales
at which the finite-scale entropy exceeds a fixed \(B\in(C_n,B_n)\).
The translation-hull construction of
Lemma~\ref{lem:pE-hull} realizes this lower bound at the origin of
one solution \(v\), obtained by limits of spatial translates.
The limiting solution exists up to \(T\); its positive terminal
density prevents bounded continuation through \(T\).
It consequently has a fixed concentration point and \(N\geq1\).
Monotonicity and density locking now apply at all subsequent
scales to this same solution.

The number \(N\) is finite for this solution and center. No estimate
uniform over all initial data, or over all possible values of \(N\),
is needed in the later finite-dimensional arguments.

\subsection{Capture throughout a terminal interval}

Let \(I\Subset(-\infty,0)\) be a fixed interval, enlarged when a
time buffer is required. For the terminal family at the fixed center,
Theorem~\ref{cap:theorem} and its positive-background extension give
\begin{equation}\label{route:capture}
 g_\rho=\chi(U_\rho-\delta\hbg)
       =\sum_{i=1}^{N}Q_{\lambda_i,\xi_i}+e_\rho
\end{equation}
with
\begin{gather}\label{route:capture-bounds}
 \sup_I\|e_\rho\|_{\dot H^1}\to0,\qquad
 \sup_I\max_i(\lambda_i+|\xi_i|)\to0,\qquad
 \sup_I\max_{i\ne j}\zeta_{ij}\to0,\\
 |\lambda_i'|+|\xi_i'|\leq C_N\|\partial_tg_\rho\|_2,\qquad
 \int_I\|\partial_tg_\rho\|_2^2\,dt\to0.\notag
\end{gather}
These conclusions hold throughout \(I\), rather than just at the
times at which the elliptic error happens to be small.

Two continuation issues must be treated. The normal component may
leave a neighborhood of the stationary manifold, or the bubble
parameters may cease to be separated. The first is controlled by
the constrained quadratic form and the unstable-amplitude action
estimate. The second is reduced, at a first exit, to a nonnegative
stationary configuration and ruled out by elliptic classification.
The compact tests determine both the parameters and the estimates
for their derivatives. Their local uniqueness gives equality,
up to permutation, of the physical parameters on overlapping
terminal charts.

This exact compatibility concerns the parameters. Cutoff-dependent
observables may change between charts; their changes are estimated
separately in the terminal argument.

\subsection{Positive backgrounds and the exterior field}

For \(N\geq1\), a positive homogeneous background contributes a
strictly signed term to the collective scaling equation.
Sections~\ref{sec:b-background} and \ref{sec:five-background}
use this term to exclude \(\delta=1\) in dimensions three through
five. The logarithmic argument in Section~\ref{sec:six} excludes
both values of \(\delta\) in dimension six. These exclusions apply
to the captured family \eqref{route:capture}; they are not inputs
to its construction.

For the remaining zero-background arguments in dimensions three
through five, the localized field \(\chi U_\rho\) has a small
normal error, but \(U_\rho\) outside its support need not have finite
energy or an integrable Newton potential. Positivity permits use
of the heat representation without either assumption.
Lemma~\ref{term:gaussian} controls every prescribed finite list of
polynomial Gaussian moments by the mass on one fixed annulus at a
later, still negative, time. This mass tends to zero by convergence
away from the concentration point.

The positive observable in Section~\ref{sec:baseline} uses the
difference between a Newton kernel and its heat regularization.
The difference retains the sign of the Newton kernel and has a
Gaussian tail. It couples the core to the exterior field while
remaining within the estimates just described.

\subsection{Dimension-dependent observables and the endpoint}

For \(n=3,4,5\), the common observable has physical homogeneity
\(\beta=(6-n)/2\): a bounded normalized value at radius \(\rho\)
gives a physical value of order at most \(\rho^\beta\).
Its derivative contains a favorable interaction term and terms
due to the motion of the centers. The weights, corrections and
heat histories used to control those terms depend on dimension.

In dimension three, the construction preserves a finite positive
heat history and produces observables \(F_m>0\) at dyadic terminal
times whose logarithms satisfy
\[
 \log F_{m+1}-\log F_m\geq-\alpha_3-o(1),\qquad
 \limsup_{m\to\infty}\frac{\log F_m}{m}
       \leq-\frac32\log2,\qquad
 \alpha_3<\frac32\log2.
\]
The strict inequality is the quantitative role of the retained
history. The source estimates in Section~\ref{sec:three} must
preserve it when signed local sources and moving targets are
summed.

In dimensions four and five, the corrected scalar observable
satisfies, on each fixed normalized interval,
\[
 \widetilde W_n=W_n(1+o(1))>0,\qquad
 (\log\widetilde W_n)'\geq-r_\rho,\qquad
 \int_I r_\rho\to0 .
\]
The center corrections are obtained by differentiating quadratic
forms in the translation moments. This cancels the unsummed
velocity term; the remaining force and matrix terms are controlled
by the normal estimates, interaction sign and positive heat terms.
The observable changes by relative \(o(1)\) on overlap.

When \(n=6\), \(\beta=0\), and a positive-homogeneity argument is
unavailable. The observable is a corrected sum of
\(\log\ell_i\), with \(\ell_i\) the physical scales.
A normal correction is allowed to grow like a sublinear power of
\(|\log\lambda_i|\). Its precise bound is retained in proving
the upper endpoint estimate.

To see the final contradiction, set
\(\rho_m=2^{-m}\rho_0\) and \(t_m=T-\rho_m^2\).
After transfer to physical coordinates, each dimensional argument
gives a real sequence \(X_m\) such that
\[
 X_{m+1}-X_m\geq-\alpha-o(1),\qquad
 \limsup_{m\to\infty}\frac{X_m}{m}\leq-\beta_*,
 \qquad \beta_*>\alpha .
\]
Summation and Ces\`aro convergence give
\(\liminf X_m/m\geq-\alpha\), a contradiction.
Section~\ref{sec:completion} records the four choices and verifies
the return to the original solution. Only convergence of the
interval errors to zero is used; their summability is unnecessary.

All preceding arguments include a single bubble, for which the pair
interaction vanishes. For multiple bubbles, constants are uniform
over separated configurations with arbitrary relative scales.
Each use of a small action, a cutoff radius or a heat buffer is
made after those choices have been fixed, and before taking the
terminal-radius limit.

\section{Entropy and concentration reduction for bounded data}
\label{sec:p1E}
\newtheorem{pEtheorem}[mainTheorem]{Theorem}
\newtheorem{pElemma}[mainTheorem]{Lemma}
\newtheorem{pEproposition}[mainTheorem]{Proposition}
\newcommand{\pEH}{\mathsf H}
\newcommand{\pEM}{\mathcal M}
\newcommand{\pET}{\mathcal T}

The initial datum gives no unweighted energy bound, and a sequence of
large values may occur at centers escaping to infinity. This section
addresses these two difficulties separately. Gaussian monotonicity
first supplies local compactness uniformly in the center. At a fixed
center, it then classifies the background and quantizes the defect.
A uniform sub-bubble criterion and a translation-hull argument finally
convert failure of Type~I into concentration at one fixed point of one
bounded-data solution. The possible positive background is retained
throughout this reduction and is excluded only after capture has been
proved.

Throughout this section
\[
 n\in\{3,4,5,6\},\qquad a=\frac{n-2}{2},\qquad
 p=\frac{n+2}{n-2},\qquad q=p+1=\frac{2n}{n-2}.
\]
Let $u$ be the maximal bounded mild solution of
\begin{equation}
 u_t=\Delta u+u^p\quad\hbox{on }\mathbb R^n\times(0,T),
 \qquad 0\leq u(0)=u_0\in L^\infty(\mathbb R^n),
 \label{eq:pE-pde}
\end{equation}
where $T<\infty$ is its first maximal time. Unless $u\equiv0$, the
positive-time solution is strictly positive. All integrations below
start after a fixed $t_*>0$, where bounded-solution smoothing is
available. The argument requires neither spatial decay nor a global
$\dot H^1$ bound, and uses approximate large-value points rather than
attained maxima. The assertions at a chosen terminal base also apply
when the solution continues boundedly past that base time.

Put
\[
 Q(x)=[n(n-2)]^{(n-2)/4}(1+|x|^2)^{-a},\qquad
 \Lambda=\int_{\mathbb R^n}|\nabla Q|^2
         =\int_{\mathbb R^n}Q^q,
\]
and write $\pEH_s(x)=(4\pi s)^{-n/2}\exp(-|x|^2/(4s))$.
The theorem separates fixed-center classification from the
uniform-in-center criterion. Its proof uses the local concentration
results specified below and does not use a later exclusion theorem.

\begin{pEtheorem}[Terminal entropy and a uniform concentration criterion]
\label{thm:pE-package}
For every solution \eqref{eq:pE-pde}, the Gaussian functional
\begin{align}
 \Theta_s^u(b,T)
 &=s^{n/2}\int_{\mathbb R^n}
  \left(\frac{|\nabla u(x,T-s)|^2}{2}
                   -\frac{u(x,T-s)^q}{q}\right)\pEH_s(x-b)\,dx
 \notag\\
 &\quad+\frac{s^a}{2(p-1)}\int_{\mathbb R^n}
                   u(x,T-s)^2\pEH_s(x-b)\,dx
 \label{eq:pE-entropy}
\end{align}
is finite for $0<s<T-t_*$, is nondecreasing in $s$, and satisfies
$0\leq\Theta_s^u(b,T)\leq M$ uniformly in $b$ at all sufficiently small
scales.  Hence $\Theta^u(b,T)=\lim_{s\downarrow0}\Theta_s^u(b,T)$ exists
and is finite.

For each \emph{fixed} $b$ and every sequence $r_j\downarrow0$, the
terminal rescalings
\[
 U_j(x,t)=r_j^a u(b+r_jx,T+r_j^2t),\qquad t<0,
\]
have a subsequence with
\begin{align}
 U_j&\longrightarrow\delta \hbg{}
             &&\text{strongly in }L^\ell_{\rm loc},\quad 1\leq\ell<q,
 \notag\\
 |\nabla U_j|^2\,dx\,dt&\rightharpoonup
             N\Lambda\delta_0\otimes dt,
 \notag\\
 U_j^q\,dx\,dt&\rightharpoonup
             (\delta \hbg{})^q\,dx\,dt+N\Lambda\delta_0\otimes dt,
 \notag\\
 (U_j)_t&\longrightarrow\delta \hbg{}'
             &&\text{strongly in }L^2_{\rm loc},
 \label{eq:pE-tangent}
\end{align}
where
\[
 \hbg{}(t)=[(p-1)(-t)]^{-1/(p-1)},\qquad
 \delta\in\{0,1\},\qquad N\in\mathbb Z_{\geq0},\quad N<\infty.
\]
Moreover
\begin{equation}
 \Theta^u(b,T)=\delta C_n+NB_n,\qquad
 C_n=\frac1n\left(\frac{n-2}{4}\right)^{n/2},\qquad
 B_n=\frac{\Lambda}{n(4\pi)^{n/2}},\qquad 0<C_n<B_n.
 \label{eq:pE-density}
\end{equation}
For this fixed solution and fixed anchor, $(\delta,N)$ is
unique.  Consequently \eqref{eq:pE-tangent} holds as $r\downarrow0$
for the full family, in the stated local topologies.  On buffered compact
negative-time slabs, cutoff convergence to $\delta \hbg{}$ is also strong in
$C_tL_x^2$, and convergence is locally classical off $\{0\}\times(-\infty,0)$.

The following criterion is uniform in the spatial center. If
\begin{equation}
 \Theta_s^u(b,T)\leq B<B_n
       \quad\text{for every }b\in\mathbb R^n,\quad 0<s<s_0,
 \label{eq:pE-uniform-small}
\end{equation}
then $u$ has a Type I bound near $T$.  The proof covers approximate
maxima with centers escaping to spatial infinity.  It does not classify
an arbitrary moving-center limit by \eqref{eq:pE-tangent}.
\end{pEtheorem}

\paragraph{Local concentration results used in the proof.}
We use the following established local concentration results for smooth
solutions at the critical exponent, from Wang--Wei
\cite[Sections 3--9]{pE-WW}.  They are analytic inputs from that primary
paper. Their local integral hypotheses will be verified from bounded
preterminal existence; they are not extra assumptions on $u_0$.

First, suitable weak solutions obey the localized energy and stationary
identities, Gaussian monotonicity, and the two epsilon-regularity
criteria of their Theorems 3.7 and 3.9.  A sequence with locally bounded
integrals of $|\nabla v_j|^2+v_j^q+|(v_j)_t|^2$ has a weak limit $V$,
strong $L^\ell_{\rm loc}$ convergence for $\ell<q$, and Radon defects
\begin{equation}
 \begin{split}
 |\nabla v_j|^2\,dx\,dt&\rightharpoonup|\nabla V|^2\,dx\,dt+\mu,\\
 v_j^q\,dx\,dt&\rightharpoonup V^q\,dx\,dt+\mu,\\
 |(v_j)_t|^2\,dx\,dt&\rightharpoonup |V_t|^2\,dx\,dt+\nu.
 \end{split}
 \label{eq:pE-defects}
\end{equation}
Here the equality of the first two defects is Lemma 4.1, and
$\mu=\mu_t\,dt$ is Lemma 4.6.  The concentration locus $\Sigma^*$ is
closed; convergence is locally classical outside it.  At its points the
limiting critical spacetime energy has a strictly positive lower
Morrey density, as in Theorem 4.2.  The limiting stationary identity
has stress tensor $\pET=I/n$ on $\mu$, by Lemma 9.9.  The limiting mixed
flux has the form
\begin{equation}
 (v_j)_t\nabla v_j\,dx\,dt
   \rightharpoonup V_t\nabla V\,dx\,dt+\frac1n H\,d\mu.
 \label{eq:pE-current}
\end{equation}
We prove $H\mu=0$ below, including the low-dimensional elliptic step.

Second, the local positive quantization theorem we need is precisely
\cite[Lemma 9.2 and Remark 9.5]{pE-WW}: if smooth positive solutions
$z_j$ on a cylinder satisfy
\[
 |\nabla z_j|^2\,dx\,dt\rightharpoonup M\delta_0\otimes dt,
 \quad z_j^q\,dx\,dt\rightharpoonup M\delta_0\otimes dt,
 \quad \int|(z_j)_t|^2\longrightarrow0,
\]
with $M>0$, then $M=N\Lambda$ for a finite positive integer $N$.
This is a local theorem; it requires no total energy bound on $\mathbb R^n$.
Its proof uses the good-time elliptic bubble decomposition and positive
entire critical classification; we do not replace that theorem by an
all-time decomposition.  Theorem 9.1 is its density formulation.

Third, the uniform-in-center whole-space Morrey estimates needed below
are proved directly from Gaussian monotonicity and bounded preterminal
existence. Proposition 3.4 supplies a consistent local reference;
Section 32.3 is not imported as a separately stated low-dimensional theorem.
For limits, Gaussian functionals and their monotonicity are understood
through scale averages as in Remark 3.1 and Section 4.3.  Tangents obtained
by rescaling such a pair inherit its density, as in Section 5, equation
(5.4); at a terminal base this is obtained by the same argument with
negative times only, as in Sections 27--28.  We give the necessary global
tail and terminal calculations explicitly.

All these imported statements are in the critical $n\geq3$ scope.
Section 27 expressly assumes only $p>1$ and permits signed solutions;
the critical specialization of Section 28 does not impose $n\geq7$.
The positive $n\geq7$ no-coexistence theory starts in Section 29 and is
not used here.  None of the low-dimensional nonlinear exclusion,
all-time capture, or terminal modulation assertions is a literature
import in this section.

\subsection{Critical elliptic regularity and the vanishing defect current}

To pass the stationary identity to a weak limit, one needs enough
elliptic regularity to test its time slices against spatial derivatives.
The following local argument gives this regularity in all four
dimensions, including the low-dimensional Sobolev endpoints.

\begin{pElemma}[Critical local elliptic bootstrap in every required dimension]
\label{lem:pE-elliptic}
Suppose $w\in H^1_{\rm loc}(\Omega)\cap L^q_{\rm loc}(\Omega)$ satisfies
\[
 -\Delta w=|w|^{p-1}w+f,\qquad f\in L^2_{\rm loc}(\Omega)
\]
in distributions.  Then $w\in L^{2p}_{\rm loc}(\Omega)\cap
W^{2,2}_{\rm loc}(\Omega)$.
\end{pElemma}
\begin{proof}
Choose a ball $B\Subset\Omega$ so small that
$V=\boldsymbol1_B|w|^{p-1}$ has arbitrarily small $L^{n/2}$ norm.
This is possible because $(p-1)n/2=q$ and $|w|^q$ is locally integrable.
For $\eta\in C_c^\infty(B)$, put $z=\eta w$.  Then
\[
 -\Delta z=Vz+F,\qquad
 F=\eta f-2\nabla\eta\cdot\nabla w-(\Delta\eta)w,
\]
where $F$ is compactly supported and belongs to $L^2$.  Explicitly,
\[
 \|F\|_2\leq\|\eta\|_\infty\|f\|_{L^2(B)}
 +2\|\nabla\eta\|_\infty\|\nabla w\|_{L^2(B)}
 +\|\Delta\eta\|_\infty\|w\|_{L^2(B)}.
\]
For every $1<r\leq2$ the same compact support gives
$\|F\|_r\leq |B|^{1/r-1/2}\|F\|_2$.
Let $\mathcal N=(-\Delta)^{-1}$ be the Newton potential.  The usual
Riesz-potential inequality and Holder's inequality imply
\[
 \|\mathcal N(Vz)\|_{L^s}\leq C_s\|V\|_{L^{n/2}}\|z\|_{L^s}
          \quad\text{for }s=q\text{ and }s=2p.
\]
Indeed the corresponding input exponent is $r$ with
$1/r=1/s+2/n$.  It is $2n/(n+2)$ for $s=q$, and
\[
 r_*:=\frac{2np}{n+4p}
       \in\left(\frac{2n}{n+2},\min\{2,n/2\}\right)
\]
for $s=2p$.  Thus $\mathcal NF$ lies in both $L^q$ and $L^{2p}$.
Take $B$ small enough to make both displayed operator norms less than
$1/2$, and set $Kz=\mathcal N(Vz)$.  The equation
$z=Kz+\mathcal NF$ holds in $L^q$:
the difference is a harmonic $L^q(\mathbb R^n)$ function and hence zero.
The \emph{same} partial sums
$\sum_{k=0}^{m}K^k\mathcal NF$ converge in both $L^q$ and $L^{2p}$,
with bounds $2\|\mathcal NF\|_q$ and $2\|\mathcal NF\|_{2p}$,
respectively.  Their limits coincide as distributions, so the unique
$L^q$ inverse and the $L^{2p}$ inverse agree on this datum.  Consequently
$z\in L^{2p}$.  On a smaller ball, $|w|^{p-1}w\in L^2$, so interior
elliptic regularity gives $w\in W^{2,2}$.  A local covering finishes the proof.
\end{proof}

In particular, the proof in $n=3,4$ does not require an endpoint
embedding with exponent $2n/(n-4)$. It supplies the elliptic conclusion
needed in \cite[Lemma 9.10]{pE-WW}.

\begin{pElemma}[Zero critical defect current]
\label{lem:pE-current}
For every local limit \eqref{eq:pE-defects} of smooth positive critical
solutions, the mixed defect in \eqref{eq:pE-current} vanishes:
$H\mu=0$.
\end{pElemma}
\begin{proof}
For almost every time $t$, $V(t)\in H^1_{\rm loc}\cap L^q_{\rm loc}$,
$V_t(t)\in L^2_{\rm loc}$, and
$-\Delta V(t)=V(t)^p-V_t(t)$ weakly.  Lemma~\ref{lem:pE-elliptic} yields
$V(t)\in W^{2,2}_{\rm loc}\cap L^{2p}_{\rm loc}$.  Testing this elliptic
equation against $X\cdot\nabla V(t)$, justified by approximation, gives
\[
 \int\left[
 \left(\frac{|\nabla V|^2}{2}-\frac{V^q}{q}\right)\operatorname{div}X
       -DX(\nabla V,\nabla V)-V_t\nabla V\cdot X\right]dx=0.
\]
All terms in this identity are integrable in time on compact cylinders,
using the local bounds on $V,\nabla V,V_t$. It therefore holds
for time-dependent compactly supported vector tests as well. With the
mixed-current convention of \eqref{eq:pE-current}, the limiting
stationary identity is
\[
 \begin{split}
 0={}&\iint\left[
 \left(\frac{|\nabla V|^2}{2}-\frac{V^q}{q}\right)\operatorname{div}X
       -DX(\nabla V,\nabla V)-V_t\nabla V\cdot X\right]dx\,dt\\
 &+\int\left[\left(\frac In-\pET\right):DX
                    -\frac1n H\cdot X\right]d\mu.
 \end{split}
\]
Indeed $1/2-1/q=1/n$, and the sign of the mixed term follows directly
from testing $V_t=\Delta V+V^p$ as above. The stress defect vanishes
because $\pET=I/n$. Subtracting the time-integrated weak identity gives
$-(1/n)\int H\cdot X\,d\mu=0$ for every such test, which proves the assertion.
We do not infer a decoupled energy identity for a possibly singular $V$
from this stationary identity.
\end{proof}

\subsection{Whole-space monotonicity, Morrey bounds, and Gaussian tails}

The precise signed monotonicity identity, with terminal base $(b,T)$,
is
\begin{equation}
 \frac{d}{ds}\Theta_s^u(b,T)
  =s^{a-1}\int\left|
   -s u_t+\frac{u}{p-1}+\frac{x-b}{2}\cdot\nabla u
             \right|^2(x,T-s)\pEH_s(x-b)\,dx\geq0.
 \label{eq:pE-signed-monotonicity}
\end{equation}
To check both its sign and all powers, set $s=e^{-\tau}$ and
$W(y,\tau)=s^{a/2}u(b+\sqrt{s}\,y,T-s)$.  Then
\[
 W_\tau=\Delta W-\tfrac12y\cdot\nabla W-\tfrac a2W+W^p,
\]
and \eqref{eq:pE-entropy} is exactly
\[
 E_\gamma(W)=\int\left(\tfrac12|\nabla W|^2
                 +\tfrac a4 W^2-\tfrac1q W^q\right)\pEH_1(y)\,dy.
\]
Integration by parts gives $(E_\gamma)_\tau=-\int|W_\tau|^2\pEH_1$,
which proves \eqref{eq:pE-signed-monotonicity}.  At each finite $\tau$,
bounded-solution smoothing controls the Gaussian integrations, or one
can first insert spatial cutoffs and then remove them.

There is also a direct proof of nonnegativity that needs no global
unweighted energy.  If $E_\gamma(\tau_0)<0$, monotonicity makes it
negative for every later $\tau$.  With $J=\frac12\int W^2\pEH_1$,
\[
 J_\tau=-2E_\gamma+(1-2/q)\int W^q\pEH_1
                  \geq c_n J^{q/2}.
\]
The last inequality is Jensen's inequality for the probability measure
$\pEH_1dy$.  It forces $J$ to become infinite at a finite $\tau$,
contrary to bounded existence at the corresponding time strictly before
$T$.  Thus $E_\gamma\geq0$.  At any one fixed positive physical time,
$u$ and $\nabla u$ are uniformly bounded in space, so the positive terms
of \eqref{eq:pE-entropy} bound it above uniformly in $b$.  Monotonicity
now gives the asserted uniform upper bound $M$ at smaller scales.

\paragraph{Uniform local integral bounds.}
The compactness theorem requires bounds for both critical energy and
time-derivative action on buffered cylinders. We derive them from the
preceding monotonicity and bounded existence at every time below $T$.
This also specifies the terminal time buffers and proves uniformity
in the spatial center in each of the four dimensions.

Fix $0<t_*<T$ and choose $s_0<T-t_*$. The preceding argument gives,
uniformly in every spatial base $b\in\mathbb R^n$,
\[
 0\leq E_\gamma(W_b(\tau))\leq M<\infty,
 \qquad s=e^{-\tau}\leq s_0,
 \qquad W_b(y,\tau)=s^{a/2}u(b+\sqrt s\,y,T-s).
\]
Here $\gamma(y)=\mathsf H_1(y)$ has total mass one. Set
\[
 A=\int|\nabla W_b|^2\gamma,\quad
 C=\int W_b^q\gamma,\quad J=\frac12\int W_b^2\gamma.
\]
At each finite $\tau$ these integrals are finite by bounded-solution
smoothing and Gaussian decay. Their exact identities are
\begin{equation}\label{up:morrey-ODE}
 J_\tau=-2E_\gamma+\frac2n C,
 \qquad (E_\gamma)_\tau=-\int|(W_b)_\tau|^2\gamma,
 \qquad C\geq(2J)^{q/2}.
\end{equation}
Let
\[
 K=\frac{(2nM)^{2/q}}2.
\]
Then $J\leq K$ for every $b$ and every such $\tau$. Indeed, if
$J(\tau_1)>K$, \eqref{up:morrey-ODE} implies, as long as $J>K$,
\[
 J_\tau\geq-2M+\frac2n(2J)^{q/2}
                \geq\frac{2^{q/2}}n J^{q/2}>0.
\]
The scalar differential inequality forces $J$ to diverge within
\[
 \frac{n}{2^{q/2}(q/2-1)}J(\tau_1)^{1-q/2}
\]
units of similarity time. This contradicts bounded existence of the
actual solution at the corresponding physical time strictly before
$T$. If $M=0$, the same argument excludes every $J>0$. This proves
the bound without a global unweighted $L^2$ hypothesis.

Integrate \eqref{up:morrey-ODE} over any interval of similarity length
$L>0$ lying after $-\log s_0$. With $E=E_\gamma$,
\begin{align}\label{up:morrey-similarity}
 \int C\,d\tau&\leq\frac n2(K+2ML),\notag\\
 \int A\,d\tau
 &=\int(2E-aJ+2C/q)\,d\tau\leq aK+nML,\\
 \int\!\int|(W_b)_\tau|^2\gamma\,dy\,d\tau&\leq M,
 \qquad \int\!\int W_b^2\gamma\,dy\,d\tau\leq2KL.\notag
\end{align}
All constants are independent of the center.

Here are explicit physical constants. Fix $0<c<d<\infty$, let
$L=\log(d/c)$ and
$g_c=(4\pi)^{-n/2}\exp[-1/(4c)]$. For $dR^2\leq s_0$,
the cylinder $B_R(b)\times[T-dR^2,T-cR^2]$ is entirely preterminal.
Its similarity coordinates satisfy $|y|\leq c^{-1/2}$ and
$\gamma\geq g_c$. Changes of variables give
\begin{align}\label{up:morrey-physical}
 \int_{T-dR^2}^{T-cR^2}\!\int_{B_R(b)}
          (|\nabla u|^2+u^q)
 &\leq\frac{d}{g_c}\big[(n-1)K+2nML\big]R^2,\notag\\
 \int_{T-dR^2}^{T-cR^2}\!\int_{B_R(b)}|u_t|^2
 &\leq\frac3{g_c}\left[M+\frac{a^2}2KL
                              +\frac{aK+nML}{4c}\right],\\
 \int_{T-dR^2}^{T-cR^2}\!\int_{B_R(b)}u^2
 &\leq\frac{2d^2KL}{g_c}R^4.\notag
\end{align}
For the action bound the exact identity is
\[
 u_t=s^{-a/2-1}
      \left[(W_b)_\tau+\frac a2W_b+\frac y2\cdot\nabla W_b\right].
\]
Its spatial measure contributes $s^{-1}$ and its time measure
contributes $s$, because $a=(n-2)/2$. For the critical energy the
spatial scaling cancels and $dt=s\,d\tau\leq dR^2d\tau$.
For the last line the two measures contribute $s^2\leq d^2R^4$.
These calculations prove every power and buffer in
\eqref{up:morrey-physical}.

Applying \eqref{up:morrey-physical} at the physical center
$b+\rho y$ and radius $\rho R$ proves, for the actual terminal
rescalings and all admissible $R$,
\begin{align}\label{eq:pE-morrey}
 \int_{-dR^2}^{-cR^2}\!\int_{B_R(y)}
            (|\nabla U_\rho|^2+U_\rho^q)&\leq M_{c,d}R^2,\notag\\
 \int_{-dR^2}^{-cR^2}\!\int_{B_R(y)}|(U_\rho)_t|^2
                                                    &\leq M_{c,d},
\end{align}
and
\begin{equation}\label{eq:pE-l2-morrey}
 \int_{-dR^2}^{-cR^2}\!\int_{B_R(y)}U_\rho^2\leq M_{c,d}R^4.
\end{equation}
The constant is uniform in $y$, in $\rho$, and in any prior spatial
translation of the actual solution. For any fixed $R$ admissibility
holds at all sufficiently small $\rho$. The positive estimates pass
to weak limits with their nonnegative defects. They give the unit-cube
bounds needed for Gaussian tail removal; there is no hidden
uniform-in-time global $\dot H^1$ bound. Thus all subsequent uses of
the local concentration theorems in Sections 3--9 of \cite{pE-WW}
have their local integral hypotheses in every $n=3,4,5,6$.
Here and below the bounds remain uniform for all centers of a fixed
cube covering of space.  In particular, on a compact negative-time
slab, the integrals of $|\nabla U_j|^2+U_j^q+U_j^2$ on each unit cube
are bounded by the same constant.  If $c\leq s\leq d$, each coefficient
of the Gaussian functional is bounded on the cube $m+[0,1]^n$ by
$C\exp(-c_0|m|^2)$.  Consequently its omitted scale-averaged tail
outside $|x|>L$ is at most
\begin{equation}
 C\sum_{|m|>L-\sqrt n}\exp(-c_0|m|^2)\longrightarrow0
                 \quad(L\longrightarrow\infty),
 \label{eq:pE-tail}
\end{equation}
uniformly in $j$.  The same argument applies to limiting energy
measures.  Signed energy causes no difficulty because it is bounded
in absolute value by the two positive critical energies.  This is why
spacetime measure convergence suffices and an uncontrolled convergence
assertion on individual time slices is unnecessary.

\subsection{Critical self-similar profiles and the terminal atom}

\begin{pElemma}[Critical Gaussian Liouville calculation]
\label{lem:pE-liouville}
A nonnegative backward self-similar weak solution $V$ of the critical
equation on $\mathbb R^n\times(-\infty,0)$, with the uniform local
spacetime bounds inherited from \eqref{eq:pE-morrey}, is either $0$ or $\hbg{}$.
\end{pElemma}
\begin{proof}
Write $V(x,t)=(-t)^{-a/2}f(x/\sqrt{-t})$.  Its profile satisfies
\[
 \Delta f-\tfrac12x\cdot\nabla f-\tfrac a2 f+f^p=0.
\]
For almost every representative slice $f\in H^1_{\rm loc}\cap L^q_{\rm loc}$;
the equation and Lemma~\ref{lem:pE-elliptic}, with the drift and the
linear term treated as a local $L^2$ source, give
$f\in W^{2,2}_{\rm loc}\cap L^{2p}_{\rm loc}$.  Covering
$B_{\sqrt2R}\times[-2,-1]$ by unit cubes and using self-similarity gives
\[
 \int_{B_R}(|\nabla f|^2+f^q)\leq C(1+R)^n.
\]
Thus all Gaussian moments of these energies and of $f^2$ are finite.
Cutoff integration by parts in the following identities is justified;
the errors tend to zero by this polynomial bound and Gaussian decay.

Use the unnormalized weight $\rho=e^{-|x|^2/4}$ and abbreviate
\[
 A=\int|\nabla f|^2\rho,\quad B=\int f^2\rho,\quad C=\int f^q\rho,
 \qquad A_2=\int|x|^2|\nabla f|^2\rho,
\]
\[
 B_2=\int|x|^2f^2\rho,\qquad C_2=\int|x|^2f^q\rho.
\]
Testing against $f$, $|x|^2f$, and $x\cdot\nabla f$ respectively yields
\begin{align*}
 C&=A+\tfrac a2B,\\
 C_2&=A_2-nB+\tfrac n4 B_2,\\
 0&=aA-\tfrac14A_2+\tfrac{an}{4}B-\tfrac a8B_2
                         -\tfrac nq C+\tfrac1{2q}C_2.
\end{align*}
In the last identity the two contributions
$\frac12\int(x\cdot\nabla f)^2\rho$ from the Laplacian and the drift
cancel.  Since $n/q=a$, substitution of the first two identities in
the third cancels $A,B,B_2$ and leaves
\[
 0=\left(-\frac14+\frac1{2q}\right)A_2=-\frac1{2n}A_2.
\]
Hence $f$ is constant.  Nonnegativity and its equation give
$f=0$ or $f=(p-1)^{-1/(p-1)}$, proving the lemma.
\end{proof}

Fix $b$ and a terminal sequence $r_j$.  The preceding Morrey bounds and
local compactness produce $(V,\mu,\nu)$ satisfying
\eqref{eq:pE-defects}.  Write $\theta=\Theta^u(b,T)$.  For any
$0<c<d<\infty$,
\begin{equation}
 \frac1{d-c}\int_c^d\Theta_{r_j^2s}^u(b,T)\,ds
     \longrightarrow\theta.
 \label{eq:pE-average-actual}
\end{equation}
Indeed convergence to the monotone limit is uniform on this compact
scale interval.  Measure convergence, strong local $L^2$ convergence,
and \eqref{eq:pE-tail} identify its limit with the average of
\begin{align}
 \mathcal E_s(V,\mu)
 &=s^{n/2}\int\left(\tfrac12|\nabla V(x,-s)|^2
                  -\tfrac1q V(x,-s)^q\right)\pEH_s(x)\,dx
 \notag\\
 &\quad+\frac{s^{n/2}}n\int\pEH_s(x)\,d\mu_{-s}(x)
       +\frac{s^a}{2(p-1)}\int V(x,-s)^2\pEH_s(x)\,dx.
 \label{eq:pE-pair-entropy}
\end{align}
The coefficient $1/n$ is exactly $1/2-1/q$.  Since $[c,d]$ is arbitrary,
$\mathcal E_s=\theta$ for almost every $s>0$.  This statement and all
subsequent identities involving slices can equivalently be written
after integration over such scale intervals.

The vanishing entropy production in
\eqref{eq:pE-signed-monotonicity}, using weak lower semicontinuity on
compact cylinders, gives
\[
 tV_t+\tfrac12x\cdot\nabla V+\tfrac a2V=0.
\]
Thus $V$ is backward self-similar, and
Lemma~\ref{lem:pE-liouville} gives $V=\delta \hbg{}$.

We now justify the entire defect conclusion without a hidden
no-coexistence premise.  The smooth approximants satisfy the local
energy identity.  Passing to the limit using
\eqref{eq:pE-current} and Lemma~\ref{lem:pE-current}, and subtracting
the classical energy identity for $\delta \hbg{}$, gives
\begin{equation}
 \partial_t\mu=-n\nu
          \quad\text{on }\mathbb R^n\times(-\infty,0).
 \label{eq:pE-measure-energy}
\end{equation}
Accordingly $\mu_t$ has a representative nonincreasing in $t$ in the
ordering of Radon measures.  For this background
\eqref{eq:pE-pair-entropy} becomes
\begin{equation}
 \theta=\delta C_n+
 \frac1{n(4\pi)^{n/2}}\int e^{-|x|^2/(4s)}\,d\mu_{-s}(x)
       \quad\text{for almost every }s>0.
 \label{eq:pE-gauss-mass}
\end{equation}
For any two good scales $0<s_1<s_2$, positivity and
$\mu_{-s_2}\geq\mu_{-s_1}$ imply that the difference between the two
Gaussian integrals in \eqref{eq:pE-gauss-mass} is at least
\[
 \int\left(e^{-|x|^2/(4s_2)}-e^{-|x|^2/(4s_1)}\right)d\mu_{-s_1}(x).
\]
The difference is zero, while the integrand is strictly positive for
$x\ne0$.  Hence $\mu_{-s_1}$ is supported at zero.  Since good scales
have full measure, $\mu=M\delta_0\otimes dt$; the same identity makes
$M$ independent of time.  It also makes $M$ finite.  Equation
\eqref{eq:pE-measure-energy} now gives $\nu=0$.
This argument permits $M=0$.  In particular, the printed $M>0$ in
\cite[Proposition 28.1(2)]{pE-WW} must be read with this zero-defect case
included whenever no concentration is assumed.

If $M>0$, apply positive critical quantization at the interior point
$(0,-1)$ of this actual rescaling sequence.  One can use Theorem 9.1
directly; alternatively, rescale again at $(0,-1)$ by $\varepsilon_k\to0$
and choose a diagonal subsequence of the original smooth $U_j$.
The smooth background $\delta \hbg{}$ vanishes under the second critical
scaling.  The stationary atom retains mass $M$, and the time-derivative
action tends to zero there because $\nu=0$ and the background derivative
is locally square integrable.  This diagonal sequence satisfies exactly
the hypotheses of the quoted Lemma 9.2, so $M=N\Lambda$ with $N$ finite.
For $M=0$ put $N=0$.  Weak convergence and $\nu=0$ give strong local
$L^2$ convergence of time derivatives.  This proves
\eqref{eq:pE-tangent} and \eqref{eq:pE-density}.

\subsection{Density constants and uniqueness of the terminal pair}

Let $\kappa=(p-1)^{-1/(p-1)}$.  The homogeneous background contributes
\[
 -\frac{\kappa^q}{q}+\frac{\kappa^2}{2(p-1)}
       =\frac{\kappa^q}{n}=C_n,
\]
whereas the atom contributes
$(1/2-1/q)N\Lambda s^{n/2}\pEH_s(0)=NB_n$.
The time-averaged derivation above proves this for every terminal tangent;
no assertion about convergence at an arbitrarily selected time slice
has entered.
Radial integration of the explicit $Q$ gives
\[
 \Lambda=[n(n-2)]^{n/2}\pi^{n/2}
                     \frac{\Gamma(n/2)}{\Gamma(n)},\qquad
 \frac{B_n}{C_n}=n^{n/2}\frac{\Gamma(n/2)}{\Gamma(n)}.
\]
Thus
\[
\begin{array}{c|cccc}
 n&3&4&5&6\\ \hline
 C_n&1/24&1/16&9\sqrt3/160&1/6\\
 B_n&\sqrt{3\pi}/32&1/6&45\sqrt{15\pi}/1024&3/5
\end{array}
\]
and $0<C_n<B_n$ in every required dimension.

\begin{pEproposition}[One fixed anchor, one finite integer, all radii]
\label{prop:pE-locking}
At a fixed anchor of a fixed solution, any one terminal tangent
determines the same $(\delta,N)$ for every terminal tangent.  The full
family then converges in all the local topologies asserted in
\eqref{eq:pE-tangent}.  This conclusion does not by itself provide an
all-time finite-bubble decomposition or identify modulation parameters.
\end{pEproposition}
\begin{proof}
If two pairs have the same density, then
$(\delta-\delta')C_n=(N'-N)B_n$.  The left side has magnitude at most
$C_n<B_n$, whereas the right side is an integer multiple of $B_n$.
Consequently both differences vanish.  If full-family convergence in
one of the stated topologies failed, a contrary sequence of radii would
have a compactness subsequence.  Its unique pair and its zero derivative
defect give exactly the asserted limit, a contradiction.

For a compact spatial cutoff $\chi$ and a buffered compact negative-time
interval, the difference $\chi(U_r-\delta \hbg{})$ and its time derivative
both tend to zero in $L^2$.  The elementary one-dimensional Sobolev
estimate with values in $L_x^2$ therefore gives convergence in
$C_tL_x^2$ on the smaller interval.  Off the origin the limiting critical
energy is that of the smooth function $\delta \hbg{}$.  On sufficiently small
cylinders its energy is below the epsilon-regularity threshold, uniformly
after passing to the limit.  The epsilon-regularity theorem and local
parabolic estimates give locally classical convergence there.
\end{proof}

For $N\geq1$, the locked terminal pair supplies the input to capture
at every terminal radius. When $\delta=0$, these are precisely the
limits in \eqref{cap:limits}; when $\delta=1$, they are the limits in
Proposition~\ref{cap:positivebackground}. Both include strong local
time-derivative convergence, annular classical convergence, and cutoff
$C_tL_x^2$ convergence. Neither alternative is excluded at this stage.
The passage from these limits to a decomposition on a whole time
interval is proved in Section~\ref{sec:positive-capture}, together with
uniform parameter inverses and exact physical matching. Once its
sequential theorem is available, any failure of its errors to tend to
zero along the full family would give a contrary sequence of radii.
Thus full-family capture uses both the locked pair and the
full-interval capture argument, rather than quantization alone.

\subsection{A threshold at every interior concentration point}

The preceding classification concerns terminal rescalings at a fixed
anchor. A moving-center argument instead produces a general weak
ancient limit. To control that limit, the density threshold must hold
on its entire concentration locus, including a singularity of the
weak background not yet known to lie in the support of the defect.

\begin{pEproposition}[Interior threshold on the entire blowup locus]
\label{prop:pE-interior}
Let $(V,\mu,\nu)$ be a local limit of smooth positive critical solutions
with the above local Morrey bounds.  At every interior point of its
blowup locus $\Sigma^*$, the pair density is at least $B_n$.  Consequently
if every interior density is strictly less than $B_n$, then $\Sigma^*$
is empty, $\mu=\nu=0$, $V$ is classical, and the approximating solutions
converge locally classically.
\end{pEproposition}
\begin{proof}
Fix an interior point $z=(y,b)\in\Sigma^*$ and blow up the pair there.
Use two-sided cylinders about $z$, which are available since $z$ is an
interior point.
Local tangent compactness and density inheritance are exactly the
Section 5 construction, with a diagonal choice of the original smooth
positive sequence.  The tangent pair has constant Gaussian density at
$(0,0)$ and a self-similar weak background $V^0$.

First the tangent background vanishes. Critical scaling gives
\[
 \int_K |\partial_t V^r|^2
       =\int_{z+rK}|V_t|^2\longrightarrow0
\]
for every fixed compact cylinder $K$, by absolute continuity of the
integral.  Thus $V^0_t=0$.  Self-similarity now makes $V^0$ spatially
homogeneous of degree $-a$.  A nonzero function with that homogeneity
cannot belong to $L^q_{\rm loc}$ at zero, since $aq=n$ and every dyadic
annulus would have the same positive $L^q$ mass.  Hence $V^0=0$.

The derivative-defect measure of the pair rescales without a prefactor.
Its tangent is therefore $\nu(\{z\})\delta_{(0,0)}$; any additional
background derivative contribution just shown is zero.  In particular
the tangent derivative defect vanishes on negative times.  More
generally the exact limiting energy identity for the smooth diagonal
sequence, its zero background, and Lemma~\ref{lem:pE-current} give
$\partial_t\mu^0=-n\nu^0$.  The constant-density Gaussian-mass argument
used in \eqref{eq:pE-gauss-mass}, now on negative times with background
zero, proves
\[
 \mu^0=M_-\delta_0\otimes dt\quad(t<0),\qquad
 \Theta_{(V,\mu)}(z)=\frac{M_-}{n(4\pi)^{n/2}}.
\]
We justify $M_->0$ on the entire locus $\Sigma^*$. The lower combined
critical-energy bound at $z$ in \cite[equation~(4.4)]{pE-WW},
which applies to every point of $\Sigma^*$, retains
positive critical-energy mass in a closed unit cylinder contained in a
larger open cylinder. The closed-set inequality for weak convergence of
positive measures preserves a positive lower bound there. The tangent
background is zero on both sides of time zero: the absolute-continuity
argument for $V_t$ applies on two-sided cylinders, so $V^0_t=0$ there,
and its value on negative times has already been shown to be zero.
Thus the retained energy belongs to the tangent defect $\mu^0$.

Apply the local defect compactness theorem, including
\cite[Lemma~4.6]{pE-WW}, to the smooth diagonal sequence defining this
tangent. It gives $\mu^0=\mu^0_t\,dt$ for the tangent itself, not merely
for the approximating measures. Consequently $\mu^0$ charges no time
slice, in particular not $t=0$ or the two time faces of the closed
cylinder. With zero background the limiting energy identity holds on
the two-sided cylinder and gives $\partial_t\mu^0=-n\nu^0\leq0$.
If the negative-time defect vanished, this ordering would also force
the positive-time defect to vanish. That would contradict the retained
mass. Hence there is positive negative-time mass, and the formula
$\mu^0=M_-\delta_0\otimes dt$ on $t<0$ implies $M_->0$.
Rescaling
the original smooth positive sequence diagonally into a cylinder about
$(0,-1)$ gives the hypotheses of Lemma 9.2.  Thus $M_-=N_-\Lambda$ for
a finite $N_-\geq1$, and the displayed density is at least $B_n$.

This proof applies to $\Sigma^*$ itself.  It therefore includes a
singularity of $V$ that is not initially known to belong to
$\operatorname{spt}\mu$, as well as a concentration point.  If no such
point exists, the local classical convergence conclusion follows from
Theorem 4.2 and epsilon regularity.
\end{proof}

The normalization of the derivative defect will be useful when
comparing interior tangents. If such a tangent is written as
$M_-\delta_0\otimes dt$ for $t<0$ and
$M_+\delta_0\otimes dt$ for $t>0$, its energy identity reads
\[
 \nu^0=\frac{M_--M_+}{n}\delta_{(0,0)}.
\]
Thus the atom carries the factor $1/n$. The threshold just proved
requires only positive quantization on a negative-time cylinder,
and does not use the additional atom-mass assertion in
\cite[Lemma 9.12]{pE-WW}.

\subsection{Moving centers and the change of temporal base}

Uniform control at terminal base time zero must be transferred to
every earlier temporal base before the interior threshold can be
applied. The comparison below uses the same time slice in both
functionals and sends the comparison radius to infinity only after
the ancient limit has been constructed.

\begin{pElemma}[Uniform sub-bubble entropy gives Type I]
\label{lem:pE-subbubble}
Condition \eqref{eq:pE-uniform-small} implies
\[
 \sup_{t\text{ sufficiently close to }T}
             (T-t)^{a/2}\|u(t)\|_\infty<\infty.
\]
\end{pElemma}
\begin{proof}
If the conclusion fails, choose $t_j\uparrow T$ and approximate
large-value points $b_j$ such that, with $\tau_j=T-t_j$,
\[
 \tau_j^{a/2}u(b_j,t_j)\longrightarrow\infty.
\]
There is no need for a maximum to be attained.  Set
\[
 V_j(x,t)=\tau_j^{a/2}u(b_j+\sqrt{\tau_j}\,x,T+\tau_jt).
\]
Uniform-in-center Morrey bounds produce an ancient limiting pair
$(V,\mu,\nu)$ on $\mathbb R^n\times(-\infty,0)$.  This pair is not
asserted to be a fixed-anchor terminal tangent.  For a temporal base
$b\leq0$ and almost every $s>0$, define
\begin{align}
 \mathcal E_s(y,b)
 &=s^{n/2}\int\left(\tfrac12|\nabla V(x,b-s)|^2
                         -\tfrac1qV(x,b-s)^q\right)\pEH_s(x-y)\,dx
 \notag\\
 &\quad+\frac{s^{n/2}}n\int\pEH_s(x-y)\,d\mu_{b-s}(x)
       +\frac{s^a}{2(p-1)}\int V(x,b-s)^2\pEH_s(x-y)\,dx.
 \label{eq:pE-interior-functional}
\end{align}
All slice statements are interpreted by scale integration.
Passing \eqref{eq:pE-uniform-small} to the limit at base time zero
uses \eqref{eq:pE-tail} and gives
\begin{equation}
 \mathcal E_s(y,0)\leq B
            \quad\text{for every }y,\text{ for almost every }s>0.
 \label{eq:pE-terminal-small-limit}
\end{equation}

It is essential to transfer this information to every interior base
$b<0$.  Take $R^2>2|b|$ and $R^2\leq s\leq2R^2$.  The functionals
$\mathcal E_s(y,b)$ and $\mathcal E_{s-b}(y,0)$ use the same physical
slice $b-s$.  With $z=x-y$, differentiation of their Gaussian
coefficients gives
\begin{align}
 |s^{n/2}\pEH_s(z)-(s-b)^{n/2}\pEH_{s-b}(z)|
 &\leq C|b|R^{-2}(1+|z|^2/R^2)e^{-|z|^2/(CR^2)},
 \notag\\
 |s^a\pEH_s(z)-(s-b)^a\pEH_{s-b}(z)|
 &\leq C|b|R^{-4}(1+|z|^2/R^2)e^{-|z|^2/(CR^2)}.
 \label{eq:pE-kernel-base-change}
\end{align}
The first coefficient is a constant times $e^{-|z|^2/(4s)}$;
the second is the same exponential times $s^{-1}$.  This proves
the indicated $R^{-2}$ and $R^{-4}$ bounds directly.

Cover space by cubes of side $R$.  On each cube and the slab
$b-s$, $s\in[R^2,2R^2]$, the limiting Morrey bounds give
\[
 \int (|\nabla V|^2+V^q)\,dx\,ds+\int d\mu_{b-s}\,ds\leq CR^2,
 \qquad \int V^2\,dx\,ds\leq CR^4.
\]
The constants are independent of the cube center and of $R$; a fixed
finite time covering suffices since $R^2>2|b|$.  Multiply by the
exponentially decaying cube weights in
\eqref{eq:pE-kernel-base-change} and sum.  The result is the quantitative
averaged temporal-base estimate
\begin{equation}
 \frac1{R^2}\int_{R^2}^{2R^2}
 |\mathcal E_s(y,b)-\mathcal E_{s-b}(y,0)|\,ds
                       \leq C\frac{|b|}{R^2}.
 \label{eq:pE-temporal-base}
\end{equation}
Interior pair monotonicity, \eqref{eq:pE-terminal-small-limit}, and
\eqref{eq:pE-temporal-base} imply
\[
 \Theta_{(V,\mu)}(y,b)\leq B+C|b|/R^2.
\]
Letting $R\to\infty$ yields $\Theta_{(V,\mu)}(y,b)\leq B<B_n$ at
every interior point.  Proposition~\ref{prop:pE-interior} removes
the entire blowup locus and gives locally classical convergence of
$V_j$ to $V$.  In particular $V_j(0,-1)$ is bounded, contradicting
its construction.
\end{proof}

\subsection{Translation hulls and concentration of a single solution}

The uniform criterion concerns all centers of the given solution.
To obtain one fixed anchor, we take a limit of spatial translations
on positive preterminal time intervals, without rescaling time or
amplitude. Bounded mild uniqueness makes the limit a solution in the
same data class. The order of limits in the entropy argument is
essential: first fix a positive Gaussian scale, pass to the hull
solution, and then let that scale tend to zero.

\begin{pElemma}[Bounded-data translation hulls and entropy]
\label{lem:pE-hull}
Fix $0<t_*<T$.  Every sequence $b_j\in\mathbb R^n$ has a subsequence
such that $u(b_j+x,t)$ converges locally classically for $t_*<t<T$ to
an actual nonnegative solution $v$ with bounded data at any chosen
$t_1\in(t_*,T)$.  Its first maximal time satisfies $T_v\geq T$ and,
for every fixed $0<s<T-t_1$,
\begin{equation}
 \Theta_s^u(b_j,T)\longrightarrow\Theta_s^v(0,T).
 \label{eq:pE-hull-continuity}
\end{equation}
If every such hull solution has $\Theta^v(0,T)\leq C_0$, then for
each $\varepsilon>0$ there is $s_\varepsilon>0$ such that
\begin{equation}
 \sup_b\Theta_s^u(b,T)\leq C_0+\varepsilon
                 \qquad(0<s<s_\varepsilon).
 \label{eq:pE-hull-uniform}
\end{equation}
\end{pElemma}
\begin{proof}
On every compact preterminal time interval, the translated functions
and the derivatives needed for local parabolic compactness have bounds
independent of $j$.  A diagonal argument gives $v$ and
$\|v(t)\|_\infty\leq\|u(t)\|_\infty$ for every $t<T$.
To identify it with an actual bounded-data mild solution starting at
$t_1$, pass to the translated Duhamel formula on $[t_1,t]$.
The integrands are uniformly bounded and the heat kernel is integrable;
local convergence and Gaussian tails justify the passage.  Bounded mild
uniqueness identifies $v$ with the maximal solution of $v(t_1)$.
Its bound on every interval $[t_1,t]$, $t<T$, gives $T_v\geq T$.
At fixed $s>0$ the same global bounds on $u,\nabla u$ at $T-s$ control
the tails of \eqref{eq:pE-entropy}; local convergence proves
\eqref{eq:pE-hull-continuity}.

If \eqref{eq:pE-hull-uniform} fails, choose $s_j\downarrow0$ and $b_j$
with $\Theta_{s_j}^u(b_j,T)>C_0+\varepsilon$, and take a hull limit $v$.
For each fixed small $s>0$, eventually $s_j<s$, so monotonicity and
\eqref{eq:pE-hull-continuity} give
$\Theta_s^v(0,T)\geq C_0+\varepsilon$.  Let $s\downarrow0$ to obtain
a contradiction.  This proof includes arbitrary $|b_j|\to\infty$.
\end{proof}

This completes the proof of Theorem~\ref{thm:pE-package}. To see its
reduction consequence, choose $C_n<B<B_n$. Failure of Type~I gives
$s_j\downarrow0$ and $b_j$ with $\Theta_{s_j}^u(b_j,T)>B$.
The hull construction then yields a single solution $v$ with
$\Theta^v(0,T)\geq B$. Bounded continuation beyond $T$ would give
zero density, so its first maximal time in this clock is $T$.
The fixed-anchor classification and density locking yield a fixed
finite $N\geq1$ and a fixed $\delta\in\{0,1\}$ for its full terminal
family. Positive-time restart gives bounded measurable data for $v$.
Both backgrounds remain admissible at this point; their subsequent
analysis starts from the capture theorem below.

\section{Finite-bubble capture on complete time intervals}
\label{sec:positive-capture}
\newtheorem{capTheorem}[mainTheorem]{Theorem}
\newtheorem{capLemma}[mainTheorem]{Lemma}
\newtheorem{capProposition}[mainTheorem]{Proposition}
\newcommand{\capH}{\dot H^1(\mathbb R^n)}

The terminal limits provide quantized energy and good-time elliptic
profiles, but do not yet provide differentiable parameters on a whole
slab. This section constructs such parameters and proves that their
physical values agree on overlapping terminal charts. The proof first
locks the localized energy, then enters a bubble neighborhood at good
times. Uniform compact orthogonality conditions and a coercive form
control the error; an action estimate prevents a normal exit, and
positive stationary classification prevents loss of separation.
The argument retains the positive background in
Proposition~\ref{cap:positivebackground} and uses no terminal exclusion.

The equation and data class are
\begin{equation}\label{cap:original}
 u_t=\Delta u+u^p,\qquad p=\frac{n+2}{n-2},\quad
 n\in\{3,4,5,6\},\qquad 0\leq u(0)\in L^\infty(\mathbb R^n),
\end{equation}
with $T<\infty$ its first maximal bounded-solution time. No global energy
assumption or symmetry is imposed on $u$. Put
\[
 a=\frac{n-2}{2},\quad q=p+1=\frac{2n}{n-2},\quad
 Q(z)=[n(n-2)]^{(n-2)/4}(1+|z|^2)^{-a},
\]
\[
 Q_{\lambda,\xi}(x)=\lambda^{-a}Q((x-\xi)/\lambda),\quad
 \Lambda=\int|\nabla Q|^2=\int Q^q,\quad E_Q=\Lambda/n.
\]
The compact cutoffs and masks below are fixed once, independently of all
terminal radii and bubble scales. Constants may depend on a fixed finite
$N$, on these tests, and on the slab buffers. Uniformity in $N$ is not
claimed or needed.

\begin{capTheorem}[Zero-background capture on a compact slab]\label{cap:theorem}
Fix an anchor $b\in\mathbb R^n$ and a sequence $\rho_j\downarrow0$.
Suppose the actual rescalings
\[
 U_j(x,t)=\rho_j^a u(b+\rho_jx,T+\rho_j^2t),\qquad t<0,
\]
satisfy, on every compact negative-time cylinder,
\begin{align}\label{cap:limits}
 U_j&\longrightarrow0&&\text{strongly locally in every }L^r,
                                      \quad 1\leq r<q,\notag\\
 |\nabla U_j|^2\,dx\,dt&\rightharpoonup N\Lambda\delta_0\otimes dt,
 &U_j^q\,dx\,dt&\rightharpoonup N\Lambda\delta_0\otimes dt,\notag\\
 \partial_tU_j&\longrightarrow0&&\text{strongly in }L^2_{\rm loc},
\end{align}
for one integer $1\leq N<\infty$. Then the local
$\varepsilon$-regularity theorem gives smooth convergence away from
$x=0$. For every compact slab $I\Subset(-\infty,0)$ and every fixed
smooth compact $0\leq\chi\leq1$ equal to one near zero, there are, for all
large $j$, $C^1$ parameters on $I$ such that
\begin{gather}\label{cap:conclusions}
 g_j=\chi U_j=S_j+e_j,\qquad S_j=\sum_{i=1}^NQ_{\lambda_i,\xi_i},\notag\\
 \sup_I\|e_j\|_{\capH}\to0,\qquad
 \sup_I\max_i(\lambda_i+|\xi_i|)\to0,\notag\\
 \inf_I\min_{i\ne k}D_{ik}\to\infty,\qquad
 D_{ik}=\frac{\lambda_i^2+\lambda_k^2+|\xi_i-\xi_k|^2}
                    {\lambda_i\lambda_k},\\
 |\lambda_i'|+|\xi_i'|\leq C v_j,\qquad
 v_j=\|\partial_tg_j\|_2,\qquad\int_Iv_j^2\,dt\to0.\notag
\end{gather}
The separation condition is omitted when $N=1$. The parameters solve
the punctured-Laplacian compact equations \eqref{cap:gauges}, with
exactly the masks \eqref{cap:masks}. In dimension four they may instead
be put in the fixed engineered compact tests of
Proposition~\ref{cap:n4}, with the same conclusions.

If \eqref{cap:limits} holds for the full terminal family with the same
$N$, all conclusions hold as $\rho\downarrow0$, and adjacent physical
charts using the same fixed gauge family have exactly equal unordered
parameters on their overlaps.
\end{capTheorem}

The input is the zero-background alternative of
Theorem~\ref{thm:pE-package}, together with the heat equation. The
conclusion is a dynamical statement on the entire slab, conditional
on that alternative. The functional compactness and stationary
classification used in its proof are given below; they are the
finite-energy concentration and classification mechanisms associated
with G\'erard \cite{cap-Gerard} and
Caffarelli--Gidas--Spruck \cite{cap-CGS}.

\subsection{Localized energy and entry into the bubble set}

The first step is independent of the modulation coordinates. Small
time-derivative action makes the localized energy nearly constant;
the defect fixes its value. The Nehari identity then separates the
gradient and nonlinear energies on a set of times of asymptotically
full measure.

Choose a larger compact negative-time interval $J$ with buffers on both
sides of $I$. The Hilbert-valued one-dimensional Sobolev inequality,
applied to $U_j$ on a fixed spatial domain, gives
\begin{equation}\label{cap:action}
 \sup_J\|g_j\|_2\to0,\qquad\int_Jv_j^2\,dt\to0.
\end{equation}
The time buffers are enlarged once so that the displayed
supremum includes the endpoints of $J$. The equation is exactly
\begin{equation}\label{cap:cutoff}
 (g_j)_t=\Delta g_j+g_j^p+A_j,\qquad
 A_j=(\chi-\chi^p)U_j^p-2\nabla\chi\cdot\nabla U_j-(\Delta\chi)U_j.
\end{equation}
All terms in $A_j$ are supported on a fixed annulus. In particular
\begin{equation}\label{cap:forcing}
 \mu_j:=\sup_J(\|A_j\|_2+\|A_j\|_{\dot H^{-1}})\to0.
\end{equation}
The annular source is retained in this equation and in the energy and
elliptic estimates that follow.

Set
\[
 H_j(t)=\int\chi^2\left(\frac{|\nabla U_j|^2}{2}-\frac{U_j^q}{q}\right).
\]
Differentiation using the heat equation yields
\begin{equation}\label{cap:localenergy}
 H_j'=-\int\chi^2|(U_j)_t|^2
       -2\int\chi(U_j)_t\nabla\chi\cdot\nabla U_j.
\end{equation}
Its oscillation on $J$ tends to zero by \eqref{cap:limits} and smooth
annular convergence. The two measure limits in \eqref{cap:limits} fix
its time average at $NE_Q$. Moreover $E(g_j)-H_j$ is supported entirely
on the cutoff annulus, where every term tends uniformly to zero. Hence
\begin{equation}\label{cap:uniformenergy}
 \delta_j:=\sup_J|E(g_j)-NE_Q|+\mu_j\to0,\qquad
 E(f)=\frac12\|\nabla f\|_2^2-\frac1q\|f\|_q^q.
\end{equation}
In particular, \eqref{cap:uniformenergy} holds at every time before
any bubble-neighborhood assumption is made. The positive-background
case will require a different comparison of energies.

Multiplication of \eqref{cap:cutoff} by $g_j$ gives the exact relation
\begin{equation}\label{cap:nehari}
 \|\nabla g_j\|_2^2-\|g_j\|_q^q
                  =-(g_j,(g_j)_t)+(g_j,A_j).
\end{equation}
The right side tends to zero in $L^1(J)$ by \eqref{cap:action} and
\eqref{cap:forcing}. Solving the two linear equations
\eqref{cap:uniformenergy}--\eqref{cap:nehari} shows that the two norms
on the left converge in $L^1(J)$ to $N\Lambda$ separately. Consequently
there are good sets $G_j\subset J$, $|J\setminus G_j|\to0$, on which
both norms converge uniformly to $N\Lambda$ and $v_j\to0$ uniformly.
At these times $g_j\geq0$, and, since $g_j$ and its time derivative
have fixed compact support,
\begin{equation}\label{cap:ps}
 \|-\Delta g_j-g_j^p\|_{\dot H^{-1}}
 \leq C_\chi v_j+\|A_j\|_{\dot H^{-1}}\to0
 \quad\hbox{uniformly on }G_j.
\end{equation}
The estimate for a compactly supported $L^2$ function in
$\dot H^{-1}$ follows from H\"older and the homogeneous Sobolev
inequality. Thus the good slices form an elliptic Palais--Smale
sequence, with the residual supplied by the heat equation itself.

\subsection{Concentration and classification on good time slices}

We record the three ingredients for the elliptic step. Inverse
concentration produces a nonzero profile from a nonvanishing critical
norm. Positive stationary classification identifies every such
profile. Finite energy quantization then makes the extraction stop
after exactly $N$ profiles and leaves a small homogeneous remainder.

\begin{capLemma}[Inverse concentration from the heat kernel]\label{cap:inverse}
Let $f_m$ be bounded in $\capH$, with $\liminf\|f_m\|_q>0$.
There are scales $\ell_m>0$ and centers $c_m$ such that, after passage
to a subsequence, $\ell_m^a f_m(c_m+\ell_m\cdot)$ has a nonzero weak
limit in $\capH$.
\end{capLemma}
\begin{proof}
Let $\mathcal M$ denote the ordinary Hardy--Littlewood maximal operator
and put
\[
 B(f)=\sup_{t>0}t^{a/2}\|e^{t\Delta}f\|_\infty.
\]
Young's inequality gives $B(f)\leq C\|f\|_q$. For smooth $f$, the
heat-kernel derivative estimate, obtained by summing concentric annuli,
gives
\[
 |f-e^{t\Delta}f|
 \leq\int_0^t|\nabla e^{s\Delta}\cdot\nabla f|\,ds
 \leq C\sqrt t\,\mathcal M(|\nabla f|).
\]
The same statement holds almost everywhere for $f\in\capH$ by density.
Combining it with $|e^{t\Delta}f|\leq B(f)t^{-a/2}$ and optimizing $t$
shows
\[
 |f|\leq C B(f)^{1/(a+1)}
                  \mathcal M(|\nabla f|)^{a/(a+1)}.
\]
Since $q a/(a+1)=2$, the $L^2$ maximal inequality yields
\begin{equation}\label{cap:refinedsobolev}
 \|f\|_q^q\leq C B(f)^{q-2}\|\nabla f\|_2^2.
\end{equation}
For completeness, the needed maximal inequality follows from the
disjoint-ball covering proof of weak $(1,1)$: apply it to
$F\mathbf1_{|F|>t/2}$, bound the maximal function of the complementary
part by $t/2$, and integrate $2t$ times the resulting distribution
bound. Fubini gives $\|\mathcal MF\|_2^2\leq C\|F\|_2^2$.

Thus $B(f_m)$ is bounded below. Choose $t_m,c_m$ making its defining
quantity at least a fixed positive constant, and put $\ell_m=\sqrt{t_m}$.
The rescaled functions have bounded $\capH$ norm, while their pairing
with the fixed time-one heat kernel has absolute value bounded below.
This pairing is weakly continuous because that kernel belongs to
$L^{q'}$, $q'=2n/(n+2)$. Their weak limit is therefore nonzero.
\end{proof}

\begin{capLemma}[Positive stationary classification at finite energy]
\label{cap:classification}
If $0\leq P\in\capH$, $P\not\equiv0$, and
$-\Delta P=P^p$ distributionally on $\mathbb R^n$, then
$P=Q_{\lambda,\xi}$ for some $\lambda>0$, $\xi\in\mathbb R^n$.
\end{capLemma}
\begin{proof}
We first justify regularity at the critical exponent. Write
$-\Delta P=VP$, $V=P^{p-1}\in L^{n/2}_{\rm loc}$. The usual truncated
energy calculation can be made explicit: test with
$\eta^2P\min(P,L)^{2\beta-2}$ and use Sobolev on
$\eta P\min(P,L)^{\beta-1}$. The resulting estimate is
\begin{align*}
 \|\eta P\min(P,L)^{\beta-1}\|_q^2
 &\leq C_\beta\int (|\nabla\eta|^2+M\eta^2)
                         P^2\min(P,L)^{2\beta-2}\\
 &\quad+C_\beta\|V\mathbf1_{V>M}\|_{n/2}
                 \|\eta P\min(P,L)^{\beta-1}\|_q^2.
\end{align*}
Choose $M$ large for each fixed $\beta$ and absorb the last term.
Starting from $P\in L^q$, take $2\beta=q$ and iterate on nested balls,
then let $L\to\infty$. This gives every finite local Lebesgue exponent.
Interior elliptic estimates and then Schauder estimates imply that $P$
is classical and smooth; positivity follows from the strong maximum
principle. Smoothness here means the regularity needed for the equation;
because $P>0$, the fractional power causes no local difficulty.

We give the finite-energy moving-plane argument so that no assumption
on decay, radiality, or isolated singularities is imported. In a fixed
direction write $\Sigma_s=\{x_1<s\}$, let $P_s$ be reflection across
$x_1=s$, and extend $w_s=(P-P_s)_+$ by zero from $\Sigma_s$.
Cutoff approximation makes $w_s$ a legal $\capH$ test. Subtraction of
the two weak equations gives
\begin{equation}\label{cap:movingplane}
 \|\nabla w_s\|_2^2
 \leq p\int_{\Sigma_s\cap\{P>P_s\}}P^{p-1}w_s^2
 \leq C\left(\int_{\Sigma_s\cap\{P>P_s\}}P^q\right)^{2/n}
                                      \|\nabla w_s\|_2^2.
\end{equation}
When $s$ is sufficiently negative, $P\in L^q$ makes the coefficient
less than one, so $P\leq P_s$ on $\Sigma_s$.

Let $s_*$ be the supremum of positions up to which this comparison holds
for every preceding plane. It is finite: otherwise $P$ would be
nondecreasing on every line in this direction, incompatible with a
nonzero nonnegative $L^q$ function by Fubini. At $s_*$ the comparison
holds by continuity. If it is strict in the interior, the strong
maximum principle makes it strict on each compact subset. Choose a
large compact set inside $\Sigma_{s_*}$ whose complement, together
with a sufficiently narrow strip at the plane, has arbitrarily small
$P^q$ integral. On this compact set strict comparison persists for
nearby $s>s_*$. The possible positive set for $w_s$ is therefore
confined to the complement of small $P^q$ integral. Applying
\eqref{cap:movingplane} again continues the comparison, a contradiction.
Thus $P=P_{s_*}$. This works in every direction.

The symmetry planes have a common center. The $n$ coordinate reflections
compose to a central inversion about their intersection $c$. Conjugating
any other reflection by that inversion gives a parallel reflection.
If its plane did not pass through $c$, composition of the two parallel
reflections would make $P$ periodic under a nonzero translation, which
is impossible for nonzero $P\in L^q$. All symmetry planes therefore
pass through $c$, so $P$ is radial about $c$. Its radial equation and
initial values $P(c)>0$, $P_r(c)=0$ determine it uniquely. The explicit
$Q_{\lambda,c}$ has the same initial values for exactly one $\lambda$.
Uniqueness also follows directly from the integrated equation
$(r^{n-1}P_r)'=-r^{n-1}P^p$ near $r=0$ and ordinary ODE uniqueness
thereafter. Hence $P=Q_{\lambda,c}$.
\end{proof}

\begin{capLemma}[Exactly $N$ positive profiles on Palais--Smale slices]
\label{cap:positiveps}
If $f_m$ is bounded in $\capH$, $\|(f_m)_-\|_q\to0$,
$\|\nabla f_m\|_2^2\to N\Lambda$, and
$-\Delta f_m-|f_m|^{p-1}f_m\to0$ in $\dot H^{-1}$, then, after a subsequence,
\[
 f_m=\sum_{i=1}^NQ_{\lambda_{m,i},\xi_{m,i}}+r_m,
 \qquad\|r_m\|_{\capH}\to0,\qquad D_{ik}\to\infty.
\]
\end{capLemma}
\begin{proof}
If the $L^q$ norm has not vanished, Lemma~\ref{cap:inverse} produces
a nonzero weak profile. Local Rellich compactness gives strong local
$L^p$ convergence, since $p<q$; the invariant $\dot H^{-1}$ residual
therefore passes to $-\Delta P=P^p$. The profile is nonnegative, and
Lemma~\ref{cap:classification} makes it one Talenti bubble. Subtract
this bubble. Weak convergence gives Hilbert norm decoupling and a
remainder weakly zero in its frame.

Repeat whenever the remainder's $L^q$ norm fails to vanish. A new
nonzero frame must be critically orthogonal to all earlier frames:
otherwise a subsequence of its relative translation and dilation
converges, and the remainder weakly zero in that earlier frame would
also be weakly zero in the new one. For critically orthogonal frames,
fixed $\capH$ functions tend weakly to zero in each other's coordinates;
this follows first for compact smooth functions by change of variables,
and then by density. Thus each new profile is also a weak limit of the
\emph{original} $f_m$, is nonnegative because its negative part vanishes,
and solves the elliptic limit of the original sequence.
Each extracted profile spends exactly $\Lambda$ of the Hilbert norm.
There can be at most $N$ profiles. If the $L^q$ remainder still failed
to vanish, inverse concentration would produce one more profile, a
contradiction. Therefore the process stops with an $L^q$-small remainder.

Pair the original Palais--Smale residual with this remainder. Its
inner products with the finitely many extracted bubbles tend to zero,
and $|\int |f_m|^{p-1}f_m r_m|\leq\|f_m\|_q^p\|r_m\|_q\to0$. It follows
that $\|\nabla r_m\|_2\to0$. Norm decoupling now makes the number
of profiles exactly $N$. This finite extraction proves the needed
compactness directly; a general infinite profile-decomposition theorem
is not an additional input.
\end{proof}

Applying this lemma to every sequence of times in $G_j$ proves uniform
distance to the separated positive $N$-bubble set on $G_j$. All scales
and centers tend uniformly to zero there. Indeed compact support forbids
an escaping center or an infinite scale of a surviving profile; in an
infinite-scale frame the support collapses to a point and any weak
$\capH$ limit is zero. The uniform local $L^2$ limit in
\eqref{cap:action} forbids a positive finite scale, and annular smooth
convergence forbids a vanishing scale with center bounded away from zero.
These assertions can each be applied to a contrary sequence of good
times. Choose one good time $s_j$ in the left buffer of $J$.

\subsection{Compact orthogonality conditions and uniform parameter inverses}

A relative-coordinate inverse is sufficient to choose parameters at
one time, but the action estimate also needs a physical-coordinate
inverse uniform over nested scales. The tests below remove small
neighboring poles at the level of a Laplacian preimage. Transferring
that Laplacian to a tangent gives the additional power which controls
the physical cross coefficients.

Put $Z_0=aQ+z\cdot\nabla Q$ and $Z_\ell=\partial_\ell Q$,
$1\leq\ell\leq n$. Fix a smooth cutoff $\kappa_K$ equal to one on
$B_K$ and supported on $B_{2K}$, a smooth $b_\eta$ equal to one on
$B_\eta$ and zero outside $B_{2\eta}$, and a smooth $\beta$ equal to
one on $[0,\tau]$ and zero on $[2\tau,\infty)$, with fixed small $\tau$.
For each configuration define exactly
\begin{equation}\label{cap:masks}
 s_{ik}=\lambda_k/\lambda_i,\quad d_{ik}=(\xi_k-\xi_i)/\lambda_i,
 \quad M_i(z)=\prod_{k\ne i}[1-\beta(s_{ik})b_\eta(z-d_{ik})],
\end{equation}
\[
 \zeta_{i,\ell}=\kappa_K Z_\ell M_i,\qquad
 \psi_{i,\ell}=-\Delta\zeta_{i,\ell},\qquad
 \epsilon_i(z)=\lambda_i^a e(\xi_i+\lambda_i z).
\]
The gauges are
\begin{equation}\label{cap:gauges}
 \int\epsilon_i\psi_{i,\ell}=0,\qquad
                   i=1,\ldots,N,\quad\ell=0,\ldots,n.
\end{equation}
It is the Laplacian \emph{preimage} that vanishes near smaller poles.
Masking only the final test would not give the next calculation.

The diagonal tangent Gram matrix is, up to signs of tangent coordinates,
\begin{equation}\label{cap:diagonal}
 G_{i,\ell m}=\int Z_\ell\psi_{i,m}
   =\int pQ^{p-1}\kappa_K M_iZ_\ell Z_m.
\end{equation}
It is uniformly positive definite: take $K$ large, then $\eta$ small.
Removing at most $N-1$ balls of radius $2\eta$ changes this finite
matrix by $o_\eta(1)$ uniformly over their locations.

Multiplying a differentiated constraint in row $i$ by $\lambda_i$,
the coefficient of the physical scale velocity $\lambda_k'$ is
\begin{equation}\label{cap:physicalcross}
 C_{ik}=-s_{ik}^{-a-1}\int Z_0((z-d_{ik})/s_{ik})\psi_i(z)\,dz.
\end{equation}
When $s=s_{ik}\to0$, $\zeta_i$ vanishes on $|z-d_{ik}|\leq\eta$.
Transfer its Laplacian to $Z_0$, using
$-\Delta Z_0=pQ^{p-1}Z_0=O((1+|z|)^{-n-2})$. This gives
\begin{equation}\label{cap:smallcross}
 |C_{ik}|\leq C s^{-a-3}
 \int_{|z-d_{ik}|>\eta}(1+|z-d_{ik}|/s)^{-n-2}|\zeta_i(z)|\,dz
 \leq C_{K,\eta,N}s^{a+1}.
\end{equation}
Translation columns are at least as small, because
$-\Delta\partial_\ell Q$ has one additional tail power. For $s\to\infty$
the direct compact-test bound is $O(s^{-a-1})$. For bounded nonzero $s$,
critical separation forces $|d_{ik}|\to\infty$, and the direct tail
bound tends to zero. Thus every physical off-diagonal entry tends to
zero uniformly as $\min D_{ik}\to\infty$. The relative-coordinate
Jacobian has entries $s_{ik}C_{ik}$, which also tend to zero in all
three cases. Both matrices therefore have uniform inverses.

The same bounds hold in a fixed small relative-coordinate neighborhood.
The tests and their relative derivatives are uniformly bounded in the
required compact smooth norms. Terms containing $\beta'$ have
$s_{ik}\in[\tau,2\tau]$; terms containing a hole derivative can affect
the fixed support only when $d_{ik}$ is bounded. The local implicit
function theorem consequently has a uniform relative radius and a
uniform small-error threshold. It gives local existence and uniqueness
of \eqref{cap:gauges} near each separated approximate decomposition.

There is also a uniform estimate for the error terms in the physical
derivative. After multiplying row $i$ by $\lambda_i$, all terms in
which a derivative falls on $e$'s coordinates or on a mask are bounded by
\begin{equation}\label{cap:errorderivative}
 C\|e\|_{\capH}\sum_k(|\lambda_k'|+|\xi_k'|).
\end{equation}
To verify that no small-scale denominator is hidden, note that
\[
 \lambda_i d_{ik}'=\xi_k'-\xi_i'-d_{ik}\lambda_i',\qquad
 \lambda_i s_{ik}'=\lambda_k'-s_{ik}\lambda_i'.
\]
The potentially large $d_{ik}$ and $s_{ik}$ occur only where their
corresponding mask derivatives vanish. Pair the remaining compact
derivatives in $\dot H^{-1}$ against the scale-invariant $\epsilon_i$.
For the relative Jacobian, smaller-mask derivatives acquire the bounded
factor $s_{ik}\leq2\tau$; larger masks have zero derivative.
Finally the $g_t$ contribution, in the multiplied physical row, has
$L^2$ dual norm independent of scale, since $a+1=n/2$. Absorbing
\eqref{cap:errorderivative} gives
\begin{equation}\label{cap:velocity}
 \max_i(|\lambda_i'|+|\xi_i'|)\leq C\|g_t\|_2=Cv_j
\end{equation}
throughout a fixed narrow, sufficiently separated tube.

\subsection{Uniform coercivity and compact unstable amplitudes}

The error can have one unstable amplitude per core after the kernel
directions have been fixed. We first establish the one-core spectral
gap and then transfer it to all separated finite configurations.
Under stereographic
projection set $f=\Omega^a\varphi$, $\Omega=2/(1+|x|^2)$. Conformal
change of the Dirichlet form gives
\begin{equation}\label{cap:sphere}
 \int(|\nabla f|^2-pQ^{p-1}f^2)
           =\int_{S^n}(|\nabla_{S^n}\varphi|^2-n\varphi^2).
\end{equation}
The map extends by density to $\capH$ and $H^1(S^n)$; a point has zero
$H^1$ capacity for $n\geq3$. The spherical eigenvalues are
$\ell(\ell+n-1)$. Thus the form has index one and kernel
$\operatorname{span}\{Z_0,\ldots,Z_n\}$. The decaying bounded potential
also gives a unique negative $L^2$ eigenvalue of $-\Delta-pQ^{p-1}$:
existence follows by cutting off a negative form direction and minimizing
the Rayleigh quotient below its essential spectrum $[0,\infty)$.
Compactness of the potential on bounded sets and its vanishing tail
give a minimizer; the index excludes a second eigenvalue. Write its
positive normalized eigenfunction as $Y$, so
$(\Delta+pQ^{p-1})Y=\nu Y$, $\nu>0$. Elliptic comparison outside a
large ball gives exponential decay. Integration by parts against each
$Z_\ell$ gives $\int YZ_\ell=0$.

On the hyperplane $\int fY=0$ the form is nonnegative, since otherwise
$f$ and $Y$ would span two negative directions. If equality holds,
variation on that hyperplane gives $(-\Delta-pQ^{p-1})f=cY$; pairing
with $Y$ gives $c=0$. Thus equality is possible only in the kernel.
The kernel Gram matrix in \eqref{cap:diagonal}
eliminates it. Compactness of multiplication by $Q^{p-1}$ relative to
$\capH$ then gives a positive gap on the constrained space. This last
compactness follows by Rellich on a ball and the small $L^{n/2}$ norm
of the potential tail outside a large ball.

The gap is uniform for all masks under consideration. Indeed
\begin{equation}\label{cap:preimageapprox}
 \|\kappa_K Z_\ell M_i-Z_\ell\|_{\capH}
          \leq o_K(1)+C_N\eta^a.
\end{equation}
The cutoff tail tends to zero; cutting out a ball of radius $2\eta$
costs $O(\eta^a)$ in $\capH$, uniformly over its center. Choose $K,\eta$
once so that this perturbation of the ideal tests $-\Delta Z_\ell$ is
small. For $S=\sum_iQ_i$, write $k=\|e\|_{\capH}$ and
$a_i=\int\epsilon_iY$. Then, for all sufficiently large separation,
\begin{equation}\label{cap:coercivity}
 \int(|\nabla e|^2-pS^{p-1}e^2)
                         \geq c k^2-C\sum_i a_i^2.
\end{equation}
Here is the uniform many-bubble proof. Critical orthogonality implies
\[
 \|S^{p-1}-\sum_iQ_i^{p-1}\|_{n/2}\to0.
\]
For a contrary normalized sequence, extract the weak error profile in
each of the $N$ frames. Its potential integral converges, by the compact
potential property. Each frame's masks have a convergent subsequence
in the same uniformly coercive family: hole centers either converge in
a bounded set or leave the fixed support. The gauges and $Y$ moments
therefore pass to the limit. Hilbert norm decoupling leaves nonnegative
remainder energy. If its value is $R$, summing the one-core inequalities
gives $R+c\sum_i\|e_{*,i}\|_{\capH}^2-C\sum_i a_{*,i}^2$.
Since $R+\sum_i\|e_{*,i}\|_{\capH}^2=1$, this proves
\eqref{cap:coercivity}, with fixed positive constants. This is a uniform
form proof for all finite separated configurations, including towers.

To differentiate an unstable amplitude without picking up a
small-core harmonic tail, we use a compact approximation of its Newton
preimage. Let $\Phi=(-\Delta)^{-1}Y\in\capH$, and set
\begin{equation}\label{cap:unstable}
 \Phi_i^c=\kappa_K\Phi M_i,\quad
 \phi_i=-\Delta\Phi_i^c,\quad
 b_i=\int\epsilon_i\phi_i,\quad B=\max_i|b_i|.
\end{equation}
For any fixed sufficiently small $\theta>0$, taking $K$ large and
$\eta$ small once gives
\begin{equation}\label{cap:unstableapprox}
 \|\phi_i-Y\|_{\dot H^{-1}}\leq\theta,\qquad
 |a_i-b_i|\leq\theta k.
\end{equation}
The Newton tail of $\Phi$ costs $O(K^{-a})$, and the finitely many
holes cost $O(\eta^a)$. Taking $\theta$ small preserves the positive
$k^2$ term in \eqref{cap:coercivity} with $a_i$ replaced by $b_i$.
The same Laplacian-transfer and mask-derivative calculations as above,
now for $\phi_i$, show that
\begin{equation}\label{cap:amplitudederivative}
                         |b_i'|\leq C v_j/\lambda_i.
\end{equation}
Own tangent terms need not vanish; their coefficients are bounded and
are controlled by \eqref{cap:velocity}. This keeps the compact tests when
differentiating, and uses the true $Y$ test only for the elliptic equation.

\subsection{An action estimate for the normal error}

\begin{capLemma}[Control of an excursion by the action]
\label{cap:actiontrap}
Under the hypotheses of Theorem~\ref{cap:theorem}, fix the compact
tests above. For a sufficiently small fixed normal
threshold $k_*$ and sufficiently large fixed separation threshold
$D_*$, consider a compact parameter chart satisfying $k\leq k_*$
and $\min D_{ik}\geq D_*$. If $\delta_j$ is the energy and forcing
error in \eqref{cap:uniformenergy}, then the error at any two times
of that chart satisfies \eqref{cap:trap}. The separation condition is
omitted for $N=1$. The constants are uniform in the scales and centers.
In that formula $\int_{[s,t]}$ denotes
integration over the interval with endpoints $s$ and $t$ in either
order.
\end{capLemma}
\begin{proof}
The principal estimate uses the largest compact unstable amplitude.
Its elliptic bound and its derivative bound contain reciprocal factors
of the same core scale; their product is bounded by the action.

For every fixed $N$ there is a modulus $\omega(D)\downarrow0$ controlling,
when $\min D_{ik}\geq D$, all of
\begin{equation}\label{cap:interaction}
 |E(S)-NE_Q|,\quad\|\Delta S+S^p\|_{\dot H^{-1}},\quad
 \|S^{p-1}-\sum_iQ_i^{p-1}\|_{n/2},
\end{equation}
and the $Y$-tested cross-potential terms. One proof is to approximate
$Q$ by compact functions and split each pair into scale ratio tending
to zero, scale ratio tending to infinity, or bounded ratio with center
distance tending to infinity. H\"older gives each norm limit. There
are finitely many pairs. For the $Y$-tested terms use its exponential
localization: in the $i$ frame
$Y(S_i^{p-1}-Q^{p-1})\to0$ in $L^{q'}$, including at smaller poles;
their scaling exponent there is $n/q'-2=a>0$. For $p\geq2$, the mixed
power inequalities give the displayed nonlinear residual in $L^{q'}$.
Sequential contradiction makes these limits a uniform modulus.

Fix a separation threshold $D_*$ before the continuation argument and
work in the tube $\min D_{ik}>D_*$. All the interactions above are
then bounded by the fixed number $\omega(D_*)$. Inside a fixed narrow tube $k\leq k_*$, Taylor expansion of the actual
energy, \eqref{cap:uniformenergy}, and \eqref{cap:coercivity} give
\begin{equation}\label{cap:energytrap}
 k^2\leq C(\rho_j+B^2),\qquad \rho_j=\delta_j+\omega(D_*).
\end{equation}
The first variation at $S$ is $O(\omega(D_*)k)$, and the Taylor error is
$O(k^3+k^q)$; these are included or absorbed by choosing $k_*$ small.
Testing the actual elliptic equation \eqref{cap:cutoff} by the true
$Y$ in the $i$th frame gives
\begin{equation}\label{cap:ellipticunstable}
 |a_i|\leq C\lambda_i v_j+C(\rho_j+k^2+k^p).
\end{equation}
Indeed the normalized $g_t$ has $L^2$ norm $\lambda_i v_j$, the
annular forcing is paired in the global $\dot H^{-1}$ norm, and
\eqref{cap:interaction} controls the static and cross terms. The remaining
nonlinear term is bounded by critical H\"older by $C(k^2+k^p)$.
The endpoint $n=6$, $p=2$ is included.

At almost every time choose an active index $i$ for which $|b_i|=B$
and its derivative is the derivative of the maximum. Equations
\eqref{cap:unstableapprox}, \eqref{cap:energytrap}, and
\eqref{cap:ellipticunstable}, first choosing $\theta$ and then $k_*$
small, imply
\[
 B\leq C\lambda_i v_j+C\sqrt{\rho_j}.
\]
Here $D_*$ is the fixed separation threshold of the continuation tube,
chosen before this estimate, and $\rho_j=\delta_j+\omega(D_*)$ is
constant in time on that tube. The instantaneous separation is only
bounded below by $D_*$; it is not differentiated inside $\rho_j$. With a fixed
large $A$ set $m=(B-A\sqrt{\rho_j})_+$. Then
\begin{equation}\label{cap:maximumaction}
 m\leq C\lambda_i v_j,\qquad |B'|\leq Cv_j/\lambda_i,
 \qquad |(m^2)'|\leq Cv_j^2.
\end{equation}
The maximum of finitely many $C^1$ absolute values is locally absolutely
continuous; the active-index statement is valid almost everywhere,
including ties. The \emph{same} active scale cancels in the product.
Summing independently differentiated squares before selecting an index
would not justify this estimate. Integration in either time direction
and \eqref{cap:energytrap} yield
\begin{equation}\label{cap:trap}
 k(t)^2\leq C\left(\delta_j+\omega(D_*)+k(s)^2
                          +\int_{[s,t]}v_j^2\right).
\end{equation}
All interactions at the fixed separation threshold remain in
$\omega(D_*)$; their individual signs and rates are not needed.
\end{proof}

\subsection{Excluding exits and continuing across the whole slab}

The order of choices is as follows. Fix the approximation tolerance
$\theta$ in \eqref{cap:unstableapprox}, and then fix $K,\eta,\tau$
so that the gauges, the coercive gap, and that approximation hold.
Choose a normal threshold small enough for the preceding estimates
and for
\begin{equation}\label{cap:threshold}
 k_*< (\sqrt2-1)\sqrt\Lambda/4.
\end{equation}
Next choose the fixed $D_*$ large enough for the Jacobians and
$C\omega(D_*)<k_*^2/64$, increasing it if necessary for the constants
in \eqref{cap:trap}. Only after these choices do we take $j$ large
and start the compact chart at the good time $s_j$.
Initially $k(s_j)\to0$ and every $D_{ik}(s_j)\to\infty$. Continue
while $k<k_*$ and $\min D_{ik}>D_*$. The action bound and
\eqref{cap:trap} give $k<k_*/2$ throughout this continuation for all
large $j$, so a first normal exit is impossible. Moreover
\begin{equation}\label{cap:localization}
 \sup\max_i(\lambda_i+|\xi_i|)
 \leq\max_i(\lambda_i(s_j)+|\xi_i(s_j)|)
                             +C|J|^{1/2}\|v_j\|_{L^2(J)}\to0.
\end{equation}

Suppose a first separation exit occurs at $t_j$, with $D_{ik}(t_j)=D_*$
for one fixed pair after a subsequence. Put
$\ell_j=\max(\lambda_i(t_j),\lambda_k(t_j))$ and $c_j=\xi_i(t_j)$.
The two selected scales divided by $\ell_j$ are bounded away from zero,
their normalized distance is bounded, and \eqref{cap:localization}
gives $\ell_j,c_j\to0$.

The interval $[t_j-\ell_j^2,t_j]$ lies after $s_j$ for large $j$.
Otherwise \eqref{cap:velocity} would make all changes of the selected
parameters between $s_j$ and $t_j$ at most
$C\ell_j\|v_j\|_{L^2(J)}=o(\ell_j)$, contradicting
$D_{ik}(s_j)\to\infty$. The same estimate makes the two selected
bubbles change by $o(\ell_j)$ on that backward interval. Rescale the
\emph{actual} solution there:
\[
 V_j(y,s)=\ell_j^a U_j(c_j+\ell_j y,t_j+\ell_j^2s),
                                      \qquad -1\leq s\leq0.
\]
On every fixed $y$ ball $\chi=1$ for large $j$. The rescaled compact
$g_j$ is uniformly bounded in $\capH$ and $L^q$, and the actual
time-derivative action is invariant under this critical parabolic
scaling. Hence
\[
 \int_{-1}^0\int_{B_M}|\partial_sV_j|^2\to0
                                             \quad(M<\infty).
\]
At $s=0$ take a weak $\capH$ limit $W$ of the rescaled $g_j$. Rellich
gives strong local $L^2$ convergence. The last temporal estimate
identifies this same limit at all times; interpolation gives strong
local spacetime $L^p$ convergence. Passing to the actual PDE proves
\[
              W\geq0,\qquad W\in\capH,\qquad-\Delta W=W^p.
\]
In this frame each of the finitely many bubbles either survives with
finite nonzero scale and finite center, or tends weakly to zero.
At least the selected two survive. Thus $W=S_*+e_*$ with
$\|e_*\|_{\capH}\leq k_*/2$ and $S_*$ a sum of at least two positive
Talenti bubbles. For any two such bubbles,
\[
 \int\nabla Q_1\cdot\nabla Q_2=\int Q_1^pQ_2>0.
\]
Consequently $\|W\|_{\capH}\geq\sqrt{2\Lambda}-k_*/2>\sqrt\Lambda$.
Lemma~\ref{cap:classification} instead gives
$\|W\|_{\capH}=\sqrt\Lambda$. This contradiction rules out the first
separation exit for arbitrary colliding or moving configurations.

It remains to show that a chart cannot stop at an interior time for fixed
$j$. The velocity estimate makes its parameters have finite limits.
If any scale tends to zero, pair $\nabla g_j$ against that bubble's
gradient. Since $g_j(t)$ is continuous in $\capH$ and smooth on this
fixed preterminal compact interval, the pairing tends to zero in a
degenerating frame. On the other hand positivity of every cross pairing
and the small remainder give
\[
 \int\nabla g_j\cdot\nabla Q_i
                         \geq\Lambda-(k_*/2)\sqrt\Lambda>0.
\]
This is impossible. Infinite scales or center escape are already
excluded by the finite parameter limits (and would be excluded by the
same weak-frame pairing). The limiting configuration is therefore in
the interior of the uniform implicit chart. It continues through the
endpoint. The chart thus covers the whole slab $I$.

Finally repeat the argument with an arbitrarily smaller normal threshold
and an arbitrarily larger separation threshold, increasing the fixed shell
$D_*$ so that $\omega(D_*)$ fits the new threshold. This is done
only after the trap on each fixed tube has been established. The fixed tests
and velocity constant are unchanged. Local uniqueness and the matching
lemma below identify these charts with the first chart, up to permutation,
at their common good starting slice, and therefore throughout $I$.
Alternatively a slow diagonal selection gives the same conclusion.
This proves both the vanishing error and the diverging separation in
\eqref{cap:conclusions} for the same compact coordinate family.

\subsection{Bubble matching and exact physical compatibility}

\begin{capLemma}[Matching separated decompositions]\label{cap:matching}
Suppose two sums of $N$ positive Talenti bubbles have
$\capH$ distance tending to zero and each sum has $\min D_{ik}\to\infty$.
After a permutation, their matched relative scale differences and
center differences tend to zero:
\[
 \widetilde\lambda_i/\lambda_i\to1,\qquad
 (\widetilde\xi_i-\xi_i)/\lambda_i\to0.
\]
The assertion is uniform over configurations in the sequential sense.
\end{capLemma}
\begin{proof}
Normalize by one bubble of the first sum. This sum converges weakly to
$Q$. In the second sum, at most one bubble can have a finite nonzero
relative scale and finite relative center: two would contradict its
critical separation. If there were none, its weak limit would be zero,
contradicting the small norm difference. The unique surviving bubble
must equal $Q$ in the limit. The explicit Talenti formula determines its
scale and center uniquely. Distinct first bubbles cannot match the same
second bubble, again by critical separation. The finite matching is
therefore a permutation. A contrary sequence proves uniformity.
\end{proof}

\begin{capProposition}[Exact agreement of physical parameters]
\label{cap:physicalmatching}
For a full terminal family in Theorem~\ref{cap:theorem}, take compact
charts at adjacent radii using the same fixed gauge family. On each
compact time overlap, their unordered physical scales and centers
agree exactly for all sufficiently small radii.
\end{capProposition}
\begin{proof}
Consider adjacent radii $\rho$ and $\rho/2$ and a compact time
overlap. In physical
variables set
\[
 \ell_{\rho,i}(\tau)=\rho\lambda_{\rho,i}(s),\quad
 x_{\rho,i}(\tau)=b+\rho\xi_{\rho,i}(s),\quad
 \tau=T+\rho^2s.
\]
Multiply both physical cutoff fields by a smaller common cutoff $\eta$
equal to one near $b$. Its transition radius is a fixed multiple of
$\rho$. Multiplication by such a cutoff is uniformly bounded on
$\capH$, since $\|\nabla\eta\|_n$ is scale invariant. Each bubble has
vanishing $\capH$ tail outside this common region, uniformly on the
overlap: its scale and center are $o(\rho)$. The two physical fields
are both exactly $u$ in that region. Their two bubble sums thus have
$\capH$ distance $o(1)$, uniformly on the overlap.

Lemma~\ref{cap:matching} first matches the two parameter sets. Every
compact test support is inside the common region for late radii.
The masks depend only on relative centers and scale ratios, so in
physical coordinates both matched parameter sets solve exactly
\[
 \int \ell_i^a\left[u-\sum_kQ_{\ell_k,x_k}\right]
                       (x_i+\ell_i z,\tau)\psi_{i,\ell}(z)\,dz=0.
\]
These are the same equations, with the same masks, for the same field.
The common-cutoff error is small in $\capH$ for either decomposition.
The uniform local implicit uniqueness therefore makes the matched
physical parameters exactly equal. Permutation equivariance makes the
assertion independent of
labels. Uniqueness persists along the overlap, so labels may be chosen
consistently there; no derivative of a changing permutation is used.
\end{proof}

If the terminal hypotheses hold for the full family, failure of any
asserted smallness at arbitrarily small radii would produce a contrary
sequence to the proved sequential theorem. This proves the all-radius
conclusion of Theorem~\ref{cap:theorem}.

\subsection{A compact chart adapted to the four-dimensional resolvent}

The four-dimensional resolvent argument uses a fixed radial scale test
with nonzero mean. We show that this choice can be made after capture
while retaining the physical velocity and matching estimates. Its
physical inverse requires a separate argument because its small-scale
cross entries need not tend to zero.

\begin{capProposition}[A fixed four-dimensional compact test family]
\label{cap:n4}
In $n=4$, one may regauge the preceding all-time chart into the fixed
tests used in Section~\ref{sec:four-analytic}, preserving all conclusions,
uniform physical velocities, constrained form coercivity, and exact
physical compatibility.
\end{capProposition}
\begin{proof}
Write $L=\Delta+3Q^2$,
$LY=\nu Y$, and $Z=Q+z\cdot\nabla Q$. Choose a fixed compact smooth
radial $\chi_{\rm test}$ with
\[
 \langle\chi_{\rm test},Y\rangle=0,\qquad
 \langle\chi_{\rm test},Z\rangle\ne0,\qquad
 \langle\chi_{\rm test},3Q^2+\nu\rangle\ne0.
\]
These choices exist: the three radial functions are linearly independent
(their tails are respectively exponential, $r^{-2}$, and a nonzero
constant), so three compact radial bump combinations separate the
functionals; in the first kernel avoid the other two hyperplanes. Set
\begin{equation}\label{cap:n4tests}
 \psi_0=(L+\nu)\chi_{\rm test},\qquad
 \langle\psi_0,Y\rangle=0,\quad
 J=\langle\psi_0,Z\rangle=\nu\langle\chi_{\rm test},Z\rangle\ne0,
 \quad m=\int\psi_0\ne0.
\end{equation}
Keep the fixed compact odd translation tests with invertible kernel
Gram matrix. The nonzero mean $m$ and the compact-preimage identity are
preserved; no heat-momentum or long-range test is substituted.

The relative Jacobian is diagonal plus $o(1)$, so the uniform implicit
theorem changes the already captured parameters by $o(1)$ in relative
coordinates. This gives the fixed-test gauges at every time, with $C^1$
dependence and the same small remainder and separation.

The physical Jacobian is not diagonal plus $o(1)$. For a scale column
with $s=\lambda_k/\lambda_i$ and $d=(\xi_k-\xi_i)/\lambda_i$, it is
\[
 C_{ik}=-s^{-2}\int Z((z-d)/s)\psi_\ell(z)\,dz.
\]
For $s\leq1$, $s^{-2}|Z((z-d)/s)|\leq C/(s^2+|z-d|^2)$, whose
integral on a fixed compact set in $\mathbb R^4$ is uniformly bounded.
The translation column tends to zero even for $s\to0$: its near-core
integral is $O(s^2)$, while the complement is bounded by the integral
of $Cs|z-d|^{-3}$, hence is $O(s)$. For $s\to\infty$ all columns are
$O(s^{-2})$. For comparable scales separation makes them vanish.
Multiplication by $s$ proves the relative off-diagonal limits.

To obtain a uniform physical inverse, take any sequence of separated
configurations and extract every scale ratio in $[0,\infty]$. Group
indices with finite nonzero limiting ratios, and order their finitely
many classes from small to large. Cross entries within a class vanish;
entries from larger columns to smaller rows vanish. All remaining
entries are bounded. A subsequential limiting matrix is block triangular
with fixed invertible single-core diagonal blocks. It is invertible.
This contradicts any sequence of vanishing smallest singular values,
and proves a uniform inverse. This ordering is a compactness argument,
not a hierarchy condition on the actual solution.

Derivative terms paired with the remainder are $O(k)$ times the physical
velocity vector, and the $g_t$ rows have bounded $L^2$ dual norm as
before. The uniform inverse therefore gives \eqref{cap:velocity} in
the engineered chart. The one-core kernel Gram is invertible for the
fixed tests, so the same compact-potential proof and the finite-profile
argument prove \eqref{cap:coercivity} for this chart as well (with its
own fixed constants). Matching and the fixed-test implicit uniqueness
give the physical compatibility proof of
Proposition~\ref{cap:physicalmatching} within this test family.
The graph and source estimates required by the later resolvent
argument are established separately; parameter invertibility alone
does not imply them.
\end{proof}

\subsection{Capture after subtracting the homogeneous background}

We now retain the second background allowed by the entropy theorem.
Subtracting it gives a small field in local $L^2$, but that field need
not be nonnegative. The proof therefore uses vanishing negative parts
on good slices and treats the background as a subcritical forcing.
Uniform smallness of this forcing is needed only after entry into
the continuation tube; no background-exclusion result is assumed.

\begin{capProposition}[Capture with a positive homogeneous background]
\label{cap:positivebackground}
Suppose instead of \eqref{cap:limits} that
\[
 U_j\to \hbg{}(t)=[(p-1)(-t)]^{-1/(p-1)},\qquad
 |\nabla U_j|^2\rightharpoonup N\Lambda\delta_0\otimes dt,
\]
\[
 U_j^q\rightharpoonup \hbg{}^q+N\Lambda\delta_0\otimes dt,
 \qquad (U_j)_t\to \hbg{}'\text{ strongly locally in }L^2,
\]
with the same subcritical and annular convergences. For
$g_j=\chi(U_j-\hbg{})$, the conclusions \eqref{cap:conclusions}, the compact
gauges, and physical compatibility hold. This statement applies in
every $n=3,4,5,6$ and for every fixed finite $N\geq1$.
\end{capProposition}
\begin{proof}
Write $f(s)=|s|^{p-1}s$ and $w=U_j-\hbg{}$. The signed power is
included in $f$, while the powers of $\hbg{}+g$ below have
nonnegative arguments. We have $g\geq-\hbg{}$ and
the exact equation is
\begin{align}\label{cap:backgroundequation}
 g_t&=\Delta g+f(g)+F_\hbg{}(g)+A_\chi,\notag\\
 F_\hbg{}(s)&=(\hbg{}+s)^p-\hbg{}^p-f(s),\qquad s\geq-\hbg{},\notag\\
 A_\chi&=\chi[(\hbg{}+w)^p-\hbg{}^p]-[(\hbg{}+\chi w)^p-\hbg{}^p]
                    -2\nabla\chi\cdot\nabla w-(\Delta\chi)w.
\end{align}
The last source is annular and tends smoothly to zero. On the fixed
slab, $|F_\hbg{}(s)|\leq C_J(|s|+|s|^{p-1})$. Also
$\sup_J\|g\|_2\to0$, $\int_J\|g_t\|_2^2\to0$, and
$\|g_-\|_q^q\leq C_J\|g\|_2^2\to0$.

Subtract the homogeneous energy and define the excess localized energy
\[
 H_j=\int\chi^2\left(\frac{|\nabla U_j|^2}{2}
                                      -\frac{U_j^q-\hbg{}^q}{q}\right),
\]
with exact derivative
\[
 H_j'=-\int\chi^2[(U_j)_t^2-(\hbg{}')^2]
               -2\int\chi(U_j)_t\nabla\chi\cdot\nabla U_j.
\]
Thus $\sup_J|H_j-NE_Q|\to0$ as before. The difference $E(g)-H_j$
is bounded by $o(1)+C\int_{\operatorname{supp}\chi}(|g|+|g|^p)$,
and first tends to zero in $L^1(J)$. The exact Nehari relation is
\[
 \|\nabla g\|_2^2-\|g\|_q^q
                  =-(g,g_t)+\int gF_\hbg{}(g)+(g,A_\chi).
\]
All its right-hand terms tend to zero in $L^1(J)$, since powers at most
$p$ are subcritical. The same good sets therefore exist. On good slices,
the fixed support and $(p-1)q'<q$ give
$\|F_\hbg{}(g)+A_\chi\|_{\dot H^{-1}}\to0$. Lemma~\ref{cap:positiveps},
in its vanishing-negative-part form, gives exactly $N$ positive bubbles.

Inside a fixed narrow $N$-bubble tube the $L^q$ norm is uniformly bounded.
Interpolation with $\sup_J\|g\|_2\to0$ on its fixed support makes both
the energy difference and the last forcing estimate uniformly small
in time, with a bound independent of the length of continuation. When
an exponent is below two, finite support controls it directly; when
$n=6$, the $|g|^p$ term is just $|g|^2$. Consequently the same
time-independent error $\delta_j\to0$ is available in the tube. No
small global $L^2$ assertion for $F_\hbg{}(g)$ is used. Every gauge,
coercivity, compact-amplitude, and active-index calculation is unchanged.

At a first separation exit rescale the actual positive $U_j$ as before.
The rescaled bounded background $\ell_j^a \hbg{}$ tends locally to zero;
its time derivative $\ell_j^{a+2}\hbg{}'$ does also. The stationary limit
is therefore again the positive finite-energy $W$ of the previous
contradiction. Finite-$j$ continuation uses smooth $g_j$ and its positive
bubble sum, not positivity of $g_j$ itself, so it is unchanged.

Finally the physical background is exactly independent of chart radius:
\[
 \rho^{-a}\hbg{}((\tau-T)/\rho^2)
                       =[(p-1)(T-\tau)]^{-1/(p-1)}.
\]
Both physical charts therefore use the same actual field $u$ minus this
common background on the common support. The matching and exact
implicit-uniqueness argument applies verbatim. These checks establish
positive-background capture independently of its later exclusion.
\end{proof}

The capture results therefore apply to either locked terminal
background. They provide a fixed finite number of separated positive
cores on every prescribed buffered slab, small action and normal
error, and compatible physical parameters. These are the inputs to
the positive-background exclusion and the dimension-specific terminal
estimates.

\section{Positive backgrounds in dimensions three and four}\label{sec:b-background}
The terminal classification allows a spatially constant positive
background to coexist with a stationary concentration defect. To rule
out this alternative, we use Proposition~\ref{cap:positivebackground}
to subtract the background and capture its concentrating part on a
whole time slab. The argument in dimension three selects a core with
maximal forcing; in dimension four it sums the scale equations before
estimating them. These choices retain a strictly signed background
term while controlling the motion of every core by the small action.

\begin{mainTheorem}[Positive-background exclusion]\label{bg:theorem}
For each $n=3,4,5,6$ and every fixed finite $N\geq1$, a
fixed-anchor terminal family of a nonnegative bounded-data solution
satisfying \eqref{eq:pE-tangent} cannot have background $\hbg$ and defect
$N\Lambda\delta_0\,dt$. The cases $n=3,4$ are proved here; the
five- and six-dimensional proofs are in Sections~\ref{sec:five-background}
and~\ref{sec:six}.
\end{mainTheorem}

Assume this alternative holds, and fix a nondegenerate compact interval
$I\Subset(-\infty,0)$ inside a larger buffered slab. Write $U$ for
the terminal rescaling and $h=\hbg$ for its background. Capture gives
\[
 g=\chi(U-h)=S+e,\quad S=\sum_{i=1}^NQ_i,\quad
 k=\sup_I\|\nabla e\|_2\to0,\quad
 v=\|g_t\|_2,\quad\int v^2\to0 .
\]
Here and below the limit is taken as the terminal radius tends to zero,
with $N$, the slab, and the compact tests fixed. We have
$|\lambda_i'|+|\xi_i'|\leq Cv$, while all scales and centers tend
uniformly to zero and the cores become critically separated.
The background $h$ is bounded above and below by positive constants
on the slab, and $U-h$ converges classically to zero on compact annuli.
Set $d_i=(\lambda_i^2+|x-\xi_i|^2)^{1/2}$,
$C_Q=[n(n-2)]^{(n-2)/4}$, $Q_i=C_Q\lambda_i^a d_i^{-2a}$, and write
\(S_{ij}=\lambda_i^2+\lambda_j^2+|\xi_i-\xi_j|^2\) and
\(\zeta_{ij}=\lambda_i\lambda_j/S_{ij}\).
All constants in this section may depend on the fixed $N$, the tests,
and the time buffers, but are uniform over the separated configurations.
The positive-background capture used here is independent of
Theorem~\ref{bg:theorem}; the latter is not an input to this argument.
For any smooth cutoff $\theta$ we use the commutator notation
\[
 J_\theta f=2\nabla\theta\cdot\nabla f+(\Delta\theta)f
          =\Delta(\theta f)-\theta\Delta f.
\]

\subsection{A uniform graph estimate in compact gauges}

The error equation will be tested in a norm that controls both its
Laplacian and its potential term. Smallness in $\dot H^1$ alone does
not control the local nonlinear error in these dimensions.

\begin{mainLemma}[Graph estimate for a separated positive sum]
\label{bg:graph}
For $n=3,4$, let $S$ be a separated sum of the fixed finite number $N$
of bubbles, and let $f\in\dot H^1$ satisfy the compact orthogonality
conditions \eqref{cap:gauges}. In dimension four the tests of
Proposition~\ref{cap:n4} are also allowed. If
$\Delta f,pS^{p-1}f\in L^2$, then, for sufficiently large separation,
\[
 G_n(f):=\|\Delta f\|_2+\|pS^{p-1}f\|_2
       \leq C\|(\Delta+pS^{p-1})f\|_2.
\]
The constant is independent of the scales and centers. The local
bounds in (L1) and the four-dimensional annular bounds below hold in
the same norms.
\end{mainLemma}
\begin{proof}

In dimension three set
\(G(f)=\|\Delta f\|_2+\|5S^4f\|_2\).
For every core frame
\(f_i(z)=\lambda_i^{-1/2}f(\xi_i+\lambda_i z)\),
Riesz estimates give
\(\|\nabla f_i\|_6+\|\nabla^2f_i\|_2\leq CG(f)\).
The inequality \(5S^4\geq5Q_i^4\) bounds the local mean by
\(\|Q^4f_i\|_2\leq G(f)/5\). Poincare and Morrey yield
\[
 \|f_i\|_{H^2(B_R)}\leq C_RG(f),\quad
 |f_i(z)|\leq CG(f)(1+|z|^{1/2}),\quad
 \|Q_i^3f\|_3\leq CG(f).                                   \tag{L1}
\]
We prove the inverse estimate first in dimension three:
\[
 G(f)\leq C\|(\Delta+5S^4)f\|_2.                            \tag{L2}
\]
Indeed normalize a contrary sequence by \(G=1\).
Core-frame limits are strongly local \(H^1\) and
\(C^{0,\gamma}\), \(\gamma<1/2\). Other normalized
fourth-power potentials converge to zero in \(L^1_{\rm loc}\):
the small-scale whole-space mass is \(O(s)\), the
large-scale bound is \(O(s^{-2})\), and comparable
centers escape. Their cross powers also vanish.
The limit solves \((\Delta+5Q^4)F=0\).
The growth in (L1) puts \(Q^4F\) in \(L^{6/5}\);
its Newton potential is in \(\dot H^1\cap L^6\).
The remaining harmonic function has gradient in
\(L^6+L^2\), hence is constant by expanding-ball
mean values. The regular radial average of the
kernel solution is a multiple of \(Z\) by uniqueness
of its radial ODE; \(Z\) decays, whereas the Newton
potential is in \(L^6\). This forces that constant
to vanish. The \(\dot H^1\) kernel and the limiting
compact Gram inverse now force \(F=0\).
The growth bound makes the \(L^2\) tails of \(Q^4F\)
uniformly small. Every core potential norm tends
to zero, and then the residual forces \(\Delta f\to0\),
a contradiction.

In dimension four use
\(G(f)=\|\Delta f\|_2+\|3S^2f\|_2\) and
\(f_i(z)=f(\xi_i+\lambda_i z)\).
Here \(\|\nabla f_i\|_4\leq C\|\Delta f\|_2\), and
\(\|Q^2f_i\|_2\) fixes the mean. On dyadic annuli,
Poincare and summation of differences of averages give
\[
 \|f_i\|_{L^r(R<|z|<2R)}
 \leq C_rG(f)R^{4/r}(1+\log R),\quad r<\infty,\ R\geq2,
 \qquad \|Q_if\|_4\leq CG(f).
 \]
The same compactness argument gives
\[
 G(f)\leq C\|(\Delta+3S^2)f\|_2.                            \tag{L3}
\]
For precision, the local convergence is strong in every
finite \(L^r\); other squared potentials vanish in
\(L^b_{\rm loc}\), \(1<b<2\), so there is no collapsed
point defect. The annular bound puts \(Q^2F\) in
\(L^{4/3}\), and the Newton, harmonic-constant, and
radial-average argument again gives the \(\dot H^1\)
kernel domain. Its potential tail is
\(O(R^{-2}(1+\log R))\). Thus the endpoint growth is controlled by
finite-exponent annular estimates.
The same proofs work for the engineered four-dimensional
compact gauges, since their limiting Gram matrix is
invertible and annihilates the same kernel.
\end{proof}

For each fixed preterminal chart, the error $e=g-S$ belongs to this
graph domain: $g$ is smooth and compactly supported, and $S$ is a
finite sum of smooth bubbles with $\Delta S,S^p\in L^2$.
Its compact orthogonality conditions are part of capture. The inverse
estimate may therefore be applied before deriving a uniform bound
for its graph norm.

\subsection{Dimension three: selecting the strongest forcing core}

\begin{mainProposition}[Three-dimensional exclusion]\label{bg:three}
The positive-background terminal family in
Theorem~\ref{bg:theorem} does not exist when $n=3$.
\end{mainProposition}
\begin{proof}
The graph estimate controls the error by the time derivative and the
core forcing. Selecting the largest such forcing also separates the
selected core from every other core in its own coordinates.

Define
\[
 H_i=h+\sum_{j\ne i}\sqrt{\lambda_j/S_{ij}},\quad
 E_i=\sqrt{\lambda_i}H_i=h\sqrt{\lambda_i}
                         +\sum_{j\ne i}\sqrt{\zeta_{ij}},
 \quad F_i=E_i/\lambda_i .
\]
Then \(E_*=\max_i E_i\to0\), and the error equation
and (L2) imply
\[
 G(e)\leq C(v+\sum_iF_i).                                  \tag{L4}
\]
The pair-source estimate used here is
\(\|Q_i^4Q_j\|_2\leq
C\lambda_i^{-1/2}\sqrt{\lambda_j/S_{ij}}\).
Normalize \(S_{ij}=1\) and integrate the two denominators:
the squared integral is
\(C\lambda_i^4\lambda_j\int d_i^{-8}d_j^{-2}
\leq C\lambda_i^{-1}\lambda_j\).
The two small-denominator regions are disjoint, their singular exponents
are integrable after their scale factors are retained,
and the exterior is integrable. Nonlinear terms are
absorbed using
\[
 \|S^3e^2\|_2\leq CkG,\quad
 \|e^5\|_2\leq Ck^4G,\quad
 \|e\|_\infty^2\leq CkG .
\]
The background polynomial is
\(5hg^4+10h^2g^3+10h^3g^2+5h^4g\).
Its highest term is bounded by
\(C\sum\lambda_i^{-1/2}+Ck^{7/2}G^{1/2}\).
Young absorbs the last quantity; all bounded terms
are dominated by \(\sum h\lambda_i^{-1/2}\).
This proves (L4) for the equation with the positive background retained.

At each time choose a measurable index maximizing \(F_i\).
For \(j\ne i\), write
\(M=S_{ij}/\lambda_i^2,\ r=\lambda_j/\lambda_i\).
Then \(F_i\geq F_j\) implies
\[
 E_i\geq r^{-1/2}M^{-1/2}\geq M^{-3/4},
 \quad M\geq E_i^{-4/3}\to\infty .
 \]
Thus this selected core has an empty inner neighborhood,
although the whole configuration may have arbitrary towers
and clusters. On its unit core,
\[
 0\leq\sqrt{\lambda_i}
       \left(h+\sum_{j\ne i}Q_j(\xi_i+\lambda_i z)\right)
 \leq CE_i,\qquad G(e)\leq C(v+F_i).                         \tag{L5}
\]

The scale tangent and the nonnegative convex remainder are
\[
 K_i=\frac {C_Q}2\frac{\lambda_i^2-|x-\xi_i|^2}
                         {(\lambda_i^2+|x-\xi_i|^2)^{3/2}},
 \quad C_i=U^5-Q_i^5-5Q_i^4(U-Q_i)\geq0 .
 \]
Choose a fixed nonnegative smooth cutoff $\theta_R$ equal to one on
$B_R$ and supported in $B_{2R}\Subset\{\chi=1\}$.
All core neighborhoods used below lie in $B_R$ at sufficiently small
terminal radii. The equation yields
\[
 \langle g_t,\theta_RK_i\rangle
 =\int(g-Q_i)J_{\theta_R}K_i+
             \int\theta_RK_i(C_i+5hQ_i^4-h^5).              \tag{L6}
\]
The contribution of the background on the selected core has coefficient
\(5\int Q^4Z=-\frac12\int Q^5=-c_0<0\).
The constant term is bounded by \(C_JR^2\), and the
commutator tends uniformly to zero.

The positive part of \(K_i\) is exactly its inner ball.
In that frame write
\(\sqrt{\lambda_i}U=Q+\epsilon_i+b_i\),
where \(0\leq b_i\leq CE_i\).
By (L1), \(\|\epsilon_i\|_{H^2(B_2)}
\leq C\lambda_iG(e)\), while
\(\|\epsilon_i\|_6\leq Ck\). Consequently
\[
 \int_{B_{\lambda_i}}K_iC_i
 \leq C\lambda_i^{-1/2}
       [\lambda_i^2G(e)^2(1+k^3)+E_i^2+E_i^5]
 \leq C\lambda_i^{3/2}v^2+CE_iH_i.                          \tag{L7}
\]
For the high power use
\(\int_{B_1}|\epsilon_i|^5\leq
\|\epsilon_i\|_\infty^2\int_{B_1}|\epsilon_i|^3
\leq C\lambda_i^2G(e)^2k^3\).
Thus the time integral of the normal contribution is controlled by
the available $L^2$ action.

Every other positive core contributes with the opposite
sign outside that ball:
\[
 -\int_{\mathbb R^3\setminus B_{\lambda_i}(\xi_i)}
                         \theta_RK_iC_i
 \geq c_N\sum_{j\ne i}\sqrt{\lambda_j/S_{ij}}.               \tag{L8}
\]
Indeed take a subball of volume \(c\lambda_j^3\)
inside \(B_{2\lambda_j}(\xi_j)\), shifted away from
\(\xi_i\) if needed. On it,
\(|x-\xi_i|\asymp\sqrt{S_{ij}}\geq2\lambda_i\),
\(Q_j\asymp\lambda_j^{-1/2}\),
\(-K_i\geq cS_{ij}^{-1/2}\), and
\(Q_i/Q_j\leq C\sqrt{\zeta_{ij}}\to0\), by (L5).
Chebyshev removes at most \(Ck^6\lambda_j^3\)
where \(e<-Q_j/2\). On the rest \(U\geq Q_j/2\)
and \(C_i\geq cQ_j^5\). Integrating proves the
corresponding summand in (L8); overlaps cost only
the fixed factor \(N-1\).

Insert (L7),(L8) into (L6), and absorb \(E_iH_i\)
into the background and cross-core favorable terms.
The time integral of the left side tends to zero because
\(\|\theta_RK_i\|_2\leq CR^{1/2}\), uniformly even for
the selected measurable index. The action error also
tends to zero. Choose \(R\) small and then the terminal
scale small. The resulting negative upper bound
\(-c\int h\) is impossible. No derivative of the
maximizing index is needed, including at a tie.
For \(N=1\) the exterior sum is absent and the own
background coefficient suffices.
\end{proof}

\subsection{Dimension four: summing the scale equations and controlling the tail}

\begin{mainProposition}[Four-dimensional exclusion]\label{bg:four}
The positive-background terminal family in
Theorem~\ref{bg:theorem} does not exist when $n=4$.
\end{mainProposition}
\begin{proof}
The scale tangents have a common nonintegrable $L^2$ tail in this
dimension. We first obtain a signed inequality for their sum, then
integrate the common tail by parts using an observable that tends to
zero at both endpoints.

Here $C=C_Q$, so \(Q_i=C\lambda_i/d_i^2\), and
\[
 P=\sum_{i<j}(\lambda_i+\lambda_j)/S_{ij},\quad
 G=\|\Delta e\|_2+\|3S^2e\|_2 .
 \]
Write $R_S=\Delta S+S^3=S^3-\sum_iQ_i^3$ for the stationary residual.
The error equation and (L3) give
\[
 G\leq C(v+1+P).                                           \tag{L9}
\]
The nonlinear terms cost \(C(k+k^2)G\);
use \(\|Q_ie\|_4\leq CG\) and
\(\|e^3\|_2\leq Ck^2G\).
The background source \(3hg^2+3h^2g\) is bounded in \(L^2\).
The pair bounds are
\[
 \|Q_i^2Q_j\|_2\leq C(\lambda_i+\lambda_j)/S_{ij},\quad
 \|Q_iQ_j\|_{4/3}\leq C\lambda_i\lambda_j/\sqrt{S_{ij}},\quad
 \|Q_i^2Q_j\|_{4/3}+\|Q_iQ_j^2\|_{4/3}\leq C\zeta_{ij}.
                                                               \tag{L10}
\]
For the first bound, normalization \(S_{ij}=1\)
reduces the squared integral to
\(\lambda_i^4\lambda_j^2\int d_i^{-8}d_j^{-4}\).
The \(i\)-sublevel costs \(C\lambda_j^2\);
the other logarithmic contribution is at most
\(C\lambda_i^4\lambda_j^2(1+|\log\lambda_j|)
\leq C(\lambda_i^2+\lambda_j^2)\).
The last bound follows from the positive projective
integral with endpoint majorant
\(v^{1/3}(1+v)^{-2}\). Thus the logarithmic endpoint
is covered by the symmetric bound in (L10).

Let \(\mathcal V=\sum_i\partial_{\lambda_i}\).
Then
\(\mathcal VD_{ij}
=-D_{ij}(\lambda_i^{-1}+\lambda_j^{-1})(1-2\zeta_{ij})\).
The exact projective formula for a mixed product
with total exponent \(m>2\) is
\[
 \int\prod_iQ_i^{b_i}
 =C_b\int_{\sum u_i=1}\prod u_i^{b_i-1}
       L^{m-4}H^{-(m-2)}\,du,\quad
 L=\sum u_i/\lambda_i,\quad
 H=\sum u_i^2+\sum_{i<j}D_{ij}u_iu_j .
 \]
For \(m=4\) this decreases in every \(D_{ij}\).
For \(m=3\) it increases under \(\mathcal V\),
because both \(\mathcal VL<0\) and \(\mathcal VH\leq0\).
The complete quartic energy expansion has negative
coefficients for every pair, triple, and four-core
mixed integral. Its pair \(I(D)=\int Q_i^3Q_j\)
satisfies \(I\sim cD^{-1},-I'\sim cD^{-2}\), by
differentiating its positive integral and scaling
the endpoint. For \(K_i=-\partial_{\lambda_i}Q_i\)
one therefore obtains
\[
 \int R_S\sum_iK_i\leq-cP,\qquad
 3h\int S^2\sum_iK_i
       =-h\mathcal V\int S^3\leq-Nh\int Q^3.                \tag{L11}
\]
The signs in (L11) concern the sum of the scale directions; a
separate sign for each cross-core term is not required.

The exact scalar row is
\[
\begin{aligned}
 \left\langle g_t,\theta_R\sum K_i\right\rangle
 ={}&\int eJ_{\theta_R}\sum K_i+\int\theta_R
       \left\{R_S\sum K_i+3e\sum_i(S^2-Q_i^2)K_i\right\}\\
 &+\int\theta_R(3hS^2+C_S-h^3)\sum K_i .
\end{aligned}
\]
On $\operatorname{supp}\theta_R\Subset\{\chi=1\}$ we have
$U-S=e+h$, and therefore
$C_S=U^3-S^3-3S^2(U-S)\geq0$ by convexity on $[0,\infty)$.
Use (L10) to bound the linear term by \(CkP\).
Only \((K_i)_+\), supported on \(B_{\lambda_i}\),
can hurt in the convex term. The estimate
\(\|e\|_8^2\leq CkG\), the middle bound in (L10),
and \(\|(K_i)_+\|_2\leq C\) give its normal cost
\(C(k+k^2)G\). Its remaining background cost tends
to zero. The constant term is bounded by \(C_JR^2\).
Together with (L9),(L11) and annular convergence this gives
\[
 \langle g_t,\theta_R\sum K_i\rangle
 \leq-bNh-cP+C_JR^2+a_R,\qquad
 b=\int Q^3>0,\quad\|a_R\|_{L^1}\to0 .                      \tag{L12}
\]

Since $K_i\notin L^2(\mathbb R^4)$, we estimate its time pairing
through the exact common-tail split
\[
 L_i=C/d_i^2,\qquad Y_i=K_i+L_i=2C\lambda_i^2/d_i^4,\qquad
 B(t)=\sum_i\int g\theta_RL_i .
 \]
Then \(\|Y_i\|_2\leq C\) and \(\sup|B|\to0\),
since \(\theta_RL_i\) is uniformly \(L^{3/2}\)
and \(\|g\|_3\to0\). Exactly,
\[
 \int_s^t\langle g_t,\theta_R\sum K_i\rangle
 =-[B]_s^t+\sum_i\int_s^t\langle g,\theta_R\partial_tL_i\rangle
                   +\sum_i\int_s^t\langle g_t,\theta_RY_i\rangle .
                                                               \tag{L13}
\]
Scale motion costs \(o(1)\), because
\(\|\partial_{\lambda_i}L_i\|_{4/3}\leq C\).
Each bubble translation coefficient satisfies
\(\int Q_j|\nabla L_i|\leq
C\lambda_j/\sqrt{S_{ij}}\leq C\);
this is the integrable two-denominator convolution.
For the normal translation part,
\(\|\theta_R\nabla L_i\|_{8/7}\leq C_R\), and thus its
time integral is at most
\[
 C_R\sqrt k\int v\sqrt G
 \leq C_R\sqrt k\int(v^{3/2}+v+v\sqrt P)
 \leq\varepsilon\int P+o(1).
 \]
Here (L9) and Young are used only on the last term.
Thus the absolute value of (L13) is at most
\(\varepsilon\int P+o(1)\).
Take \(\varepsilon<c/2\), then \(R\) small, and then
the terminal scale small. Equation (L12) is impossible.
This contradiction proves the proposition, including $N=1$.
The absorption of $\varepsilon\int P$ uses its favorable sign in
(L12); no prior bound on that integral is needed.
\end{proof}

Propositions~\ref{bg:three} and~\ref{bg:four} establish the first two
cases of Theorem~\ref{bg:theorem}. In both cases the argument starts
from the positive-background capture and its action bound, before any
zero-background terminal observable is introduced.

\section{A positive terminal observable and control of Gaussian tails}\label{sec:baseline}
\label{sec:terminal-input-r}
\newtheorem{termTheorem}[mainTheorem]{Theorem}
\newtheorem{termLemma}[mainTheorem]{Lemma}
\newtheorem{termProposition}[mainTheorem]{Proposition}
\newcommand{\termH}{\mathsf H}
\newcommand{\termN}{\mathsf N}

The capture theorem controls a compactly supported field, whereas the
terminal observables also involve the positive solution outside that
support. We first control finitely many Gaussian moments of this
exterior field and its nonlinear source by one later annular
observation. We then construct a positive observable $W$ and compare
its values in adjacent physical charts. The Gaussian observation
lemma applies in every dimension under consideration. The construction
of $W$, its positivity, and its relative transfer apply only to
$n=3,4,5$, where $\beta_0=(6-n)/2>0$. Dimension six is treated by the
logarithmic observable of Section~\ref{sec:six}.

\subsection{Capture assumptions and the choice of coordinates}

Fix an integer $1\leq N<\infty$ and a zero-background terminal family
of one solution at one fixed anchor. Throughout this section $u$
denotes the normalized solution $U_\rho$, with terminal radius $\rho$.
The capture theorem is applied on a fixed buffered interval
$I\Subset(-\infty,0)$; all limits below are uniform on $I$ as
$\rho\downarrow0$. Thus
\begin{gather}\label{term:capture}
 g=\chi u=S+e,\quad S=\sum_{i=1}^NQ_i,\quad
 Q_i=C_Q\lambda_i^a d_i^{-2a},\quad
 a=(n-2)/2,\quad C_Q=[n(n-2)]^{(n-2)/4},\\
 d_i=(\lambda_i^2+|x-\xi_i|^2)^{1/2},\quad d=\min_i d_i,\quad
 S_{ij}=\lambda_i^2+\lambda_j^2+|\xi_i-\xi_j|^2,\quad
 \zeta_{ij}=\lambda_i\lambda_j/S_{ij},\notag\\
 k=\sup_I\|e\|_{\dot H^1}\longrightarrow0,\quad
 \sup_I\max_i(\lambda_i+|\xi_i|)\longrightarrow0,\quad
 \zeta_*\longrightarrow0,\notag\\
 v=\|g_t\|_2,\quad |\lambda_i'|+|\xi_i'|\leq Cv,\quad
 \int_Iv^2\longrightarrow0.\notag
\end{gather}
The exact equation is
\begin{equation}\label{term:cutoff}
 g_t=\Delta g+g^p+A,\qquad
 A=(\chi-\chi^p)u^p-2\nabla\chi\cdot\nabla u-(\Delta\chi)u.
\end{equation}
The annular source has $\mu=\|A\|_2\to0$ uniformly; put $V=v+\mu$.
Fix a smooth compact cutoff $0\leq\theta\leq1$, equal to one near
the origin and supported strictly inside $\{\chi=1\}$.
Write $\lambda_* = \max_i\lambda_i$. All later physical copies of
$\theta$ are obtained by the terminal parabolic rescaling.
We write $\zeta_* = \max_{i\ne j}\zeta_{ij}$ when $N\geq2$.
For $N=1$, all pair sums and $\zeta_*$ below are zero.

The coordinates are those of \eqref{cap:gauges}. We recall the tests
because the physical velocity bound will be used in the dimensional
estimates. With the fixed capture cutoffs and their fixed parameters
$K$, $\eta$, and $\tau$, put
\[
 s_{ij}=\lambda_j/\lambda_i,\quad
 b_{ij}=(\xi_j-\xi_i)/\lambda_i,\quad
 M_i(z)=\prod_{j\ne i}[1-\beta(s_{ij})b_\eta(z-b_{ij})],
\]
\[
 Z_0=aQ+z\cdot\nabla Q,\quad Z_\ell=\partial_\ell Q,\quad
 \psi_{i,\ell}=-\Delta(\kappa_KZ_\ell M_i),\quad
 \int\lambda_i^ae(\xi_i+\lambda_i z)\psi_{i,\ell}(z)\,dz=0.
\]
Here $\beta$ is the cutoff function of \eqref{cap:masks}, distinct
from the scaling degree $\beta_0$ below. The Laplacian preimage is
punctured. When a
smaller pole has relative scale $s\to0$, transferring its Laplacian
to the tangent gives an off-diagonal physical Jacobian bound
$C_{K,\eta,N}s^{a+1}$.  The large-scale branch is $O(s^{-a-1})$;
the bounded-ratio branch tends to zero by center separation.  Multiplying
the scale column by $s$ gives the relative Jacobian.  Both matrices are
uniformly invertible.  Derivatives of the masks contribute at most
$Ck\sum_j(|\lambda_j'|+|\xi_j'|)$; for example
\[
 \lambda_i b_{ij}'=\xi_j'-\xi_i'-b_{ij}\lambda_i',\qquad
 \lambda_i s_{ij}'=\lambda_j'-s_{ij}\lambda_i'.
\]
The potentially large coefficients occur where the relevant mask
derivative vanishes. These facts give \eqref{cap:velocity} in the
coordinates just recalled. In dimension four, when the tests of
Proposition~\ref{cap:n4} are used instead, its uniform physical inverse
provides the same bound.

Put
\[
 P=\sum_{i<j}\frac{\lambda_i^a+\lambda_j^a}{S_{ij}^a}.
\]
Write $\mathsf G=\int_{\mathbb R^n}\nabla Q\otimes\nabla Q$ for the positive one-bubble translation Gram matrix.
All constants may depend on $N$, the fixed cutoffs, and the buffers;
they are uniform over the separated configurations. We first fix these
objects and the finite list of Gaussian weights needed later, and only
then let $\rho$ tend to zero. The full-interval capture and physical
uniqueness of Section~\ref{sec:positive-capture} are part of the
premises; a decomposition on selected time slices would not suffice.

\subsection{A finite heat history controls the exterior field}

Positivity allows a later annulus to observe the whole earlier heat
history. The variance of each Gaussian weight must be strictly smaller
than the available heat age; this strict inequality is the source of
the uniform tail estimate.

\begin{termLemma}[Gaussian moments from one annular observation]
\label{term:gaussian}
Let $U_\rho$ be a zero-background terminal family satisfying the
full-family conclusions of Theorem~\ref{thm:pE-package}. Fix
$J=[-B,-b]$, $0<b<B<\infty$, finitely many degrees $m\geq0$, and
Gaussian variances $h(t)$ satisfying
\[
 0<h_-\leq h(t)\leq\kappa_*(-t),\qquad 0<\kappa_*<1.
\]
Allow their centers $c(t)$ to vary arbitrarily with $|c(t)|\leq C_*$.
There is one later negative time $s_*$, one fixed annulus $A$ away
from zero, and a finite constant $C$, independent of $\rho$ and the
moving centers, such that
\begin{align}
 \sup_{t\in J}\int (1+|x-c(t)|)^m\mathsf H_{h(t)}(x-c(t))
                 U_\rho(x,t)\,dx
 &\leq C\int_A U_\rho(y,s_*)\,dy,\label{up:g-u}\\
 \int_J\int (1+|x-c(t)|)^m\mathsf H_{h(t)}(x-c(t))
                 U_\rho(x,t)^p\,dx\,dt
 &\leq C\int_A U_\rho(y,s_*)\,dy.\label{up:g-source}
\end{align}
The right side tends to zero. The same observation controls any finite
list of these moments and of integrals on fixed compact sets.
All source terms use the single Duhamel history beginning at $-B$.
No global energy, exterior $L^2$ norm of $U_t$, or finite Newton mass
is required.
\end{termLemma}
\begin{proof}
Put $d=(1-\kappa_*)b/2$, $s_*=-d$, and
$\kappa_+=(1+\kappa_*)/2$. For $t\in J$ the heat age
$L=s_*-t$ obeys
\[
 L\geq\kappa_+(-t),\quad L\in[b-d,B],\quad
 h/L\leq r:=\kappa_*/\kappa_+<1.
\]
Choose any annulus $A$ of positive volume with
$0<R_1<|y|<R_A<\infty$. Let
$\theta=(1-r)/(2(1+r))$ and $\alpha=(1-r)/(8\kappa_*B)$.
The inequalities
\[
 |x-c|^2\geq(1-\theta)|x|^2-(\theta^{-1}-1)|c|^2,
 \qquad
 |x-y|^2\leq(1+\theta)|x|^2+(1+\theta^{-1})|y|^2
\]
show, for every $y\in A$, that
\[
 \frac{\mathsf H_h(x-c)}{\mathsf H_L(x-y)}
 \leq C_0 e^{-\alpha|x|^2},
 \quad C_0=(B/h_-)^{n/2}
 \exp\left\{\frac{(\theta^{-1}-1)C_*^2}{4h_-}
       +\frac{(1+\theta^{-1})R_A^2}{4(b-d)}\right\}.
\]
Indeed the coefficient of $|x|^2$ in the negative exponent is
at least $(1-r)/(8h)\geq\alpha$. Thus the kernel domination
constant can explicitly be taken as
\begin{equation}\label{up:gaussconstant}
 C=\frac{C_0(1+C_*)^m2^m}{|A|}
       \left[1+\left(\frac{m}{2e\alpha}\right)^{m/2}\right],
\end{equation}
with the bracket replaced by $1$ for $m=0$. We used
$(1+s)^m\leq2^m(1+s^m)$ and
$\sup_{s\geq0}s^m e^{-\alpha s^2}=(m/(2e\alpha))^{m/2}$.
Consequently each desired kernel is at most
$C\int_A\mathsf H_{s_*-t}(x-y)\,dy$.

Positivity and the Duhamel formula from $t$ to $s_*$ prove
\eqref{up:g-u}. The formula from $-B$ to $s_*$, retaining its
nonnegative source integral over $J$, proves \eqref{up:g-source}.
There is no repeated start time in this argument. Annular classical
convergence at the single fixed time $s_*<0$ makes the common
right side tend to zero. For a compact set, the observed heat kernel
has a positive minimum on that set and on the compact age interval;
the same domination therefore controls its indicator. Finitely many
requirements are handled by the largest constant and largest
$\kappa_*<1$. If larger variances are needed in a later absorption,
choose them strictly between the original variances and $-t$ before
fixing $s_*$. This leaves the same finite-history argument intact.
\end{proof}

\subsection{Construction and positivity of the observable}

From now on $n\in\{3,4,5\}$ and $\beta_0=2-a>0$. A Newton
kernel has the tail needed to detect concentration but is not by
itself a suitable integrable terminal weight. Subtracting its heat
regularization retains positivity and gives a Gaussian tail. The
compact term below also subtracts the scale tangent's leading Newton
tail, so its remaining own-core integral is convergent.

Choose $0<\kappa<1$. The heat age is $h=\kappa(-t)$ in normalized
coordinates and $h=\kappa(T-t)$ in physical coordinates. Put
\[
 \termH_s(x)=(4\pi s)^{-n/2}e^{-|x|^2/(4s)},\quad
 \termN_i=|x-\xi_i|^{-2a},\quad
 H_i=e^{h\Delta}\termN_i,\quad G_i=\termN_i-H_i>0.
\]
With $c_n=(n-2)|S^{n-1}|$, at a fixed center
\begin{equation}\label{term:G}
 (\partial_t+\Delta)G_i=-c_n\delta_{\xi_i}
                         +c_n(1-\kappa)\termH_h(\cdot-\xi_i).
\end{equation}
Define
\[
 L_i=C_Qd_i^{-2a},\quad
 K_i=aC_Q(\lambda_i^2-|x-\xi_i|^2)d_i^{-2a-2},\quad
 R_i=K_i+aC_Q\termN_i,\quad Y_i=K_i+aL_i.
\]
Define the terminal observable
\begin{equation}\label{term:W}
 W=\frac{c_a}{\beta_0}\sum_i\lambda_i^{\beta_0}
      -\int u\sum_i\theta R_i+aC_Q\sum_i\int uG_i,
 \qquad \int Q_{\lambda,0}\partial_\lambda R_{\lambda,0}
                          =c_a\lambda^{\beta_0-1}.
\end{equation}
The identity on the right defines $c_a$, which is independent of
$\lambda$ by scaling. Its combined integral converges, although its
individual $L^2$ pieces diverge when $a\leq1$.

\begin{termLemma}[Positivity and decay of the terminal observable]
\label{term:positive}
Let $n=3,4,5$, and suppose the zero-background family satisfies
\eqref{term:capture} on a fixed buffered negative-time slab.
For $W$ defined by \eqref{term:W} with $h=\kappa(-t)$,
the following bounds hold uniformly on that slab as $\rho\downarrow0$:
\[
 W\asymp \sum_i\lambda_i^{2-a}+\sum_i\int U_\rho G_i>0,
 \qquad W\longrightarrow0.
\]
For $n=3,4$ one also has
\[
 \frac{W}{aC_Q\sum_i\int U_\rho G_i}\longrightarrow1,
 \qquad \frac{W}{\sum_i\lambda_i^{2-a}}\longrightarrow\infty.
\]
Every term has physical degree $2-a$. The conclusions include $N=1$.
\end{termLemma}
\begin{proof}
Write $\beta=2-a$ and $q'=2n/(n+2)$. The exact fixed-scale function
\[
 R_1(z)=aC_Q\left[
        \frac{1-|z|^2}{(1+|z|^2)^{a+1}}+|z|^{-2a}\right]
\]
belongs to $L^{q'}$: its origin order is $|z|^{-2a}$, and its
infinity order is $|z|^{-2a-2}=|z|^{-n}$. Since
$2aq'<n$ precisely for $n<6$, the singular origin is harmless here.
Critical duality gives
\[
 \left|\int e\theta R_i\right|\leq Ck\lambda_i^\beta.
\]
In the $i$ frame every other separated bubble converges weakly to zero
in $\dot H^1$, hence weakly in $L^q$. Pairing with the fixed
$R_1\in L^{q'}$ shows
\[
 \sum_{j\ne i}\int Q_j\theta R_i=o(\lambda_i^\beta).
\]
This is uniform in time: any failing sequence of times would give
the same weak-frame contradiction. The cutoff error in the own
pairing is also $o(\lambda_i^\beta)$ by its integrable tail. The
cutoff field equals $U_\rho$ on $\operatorname{supp}\theta$.
Therefore, with $H_\rho=\sum_i\int U_\rho G_i\geq0$,
\begin{equation}\label{up:baselineexpansion}
 W=aC_QH_\rho+c_+\sum_i\lambda_i^\beta
                         +o\left(\sum_i\lambda_i^\beta\right).
\end{equation}
The constants in this equality are evaluated as combined convergent
integrals. Explicitly,
\[
 \frac{c_a}{C_Q^2|S^{n-1}|}=(3a+2)\mathrm B(a+1,a+1),
 \quad
 \frac{\int Q R_1}{C_Q^2|S^{n-1}|}
 =\frac a2\int_0^\infty
 \left[\frac{x^a(1-x)}{(1+x)^{2a+1}}
                         +\frac1{(1+x)^a}\right]dx,
\]
and $c_+=c_a/\beta-\int QR_1$. These give
\[
 \begin{array}{c|ccc}
 n&3&4&5\\\hline
 c_+/(C_Q^2|S^{n-1}|)&\frac12-\frac{5\pi}{24}
        &-\frac16&\frac{63\pi}{128}-\frac32
 \end{array}.
\]
The last number is strictly positive.

For every fixed $R<\infty$, positivity outside
$B_{R\lambda_i}(\xi_i)$ and the captured decomposition inside it give
\begin{equation}\label{up:baselinecore}
 \liminf_{\rho\to0}\lambda_i^{-\beta}\int U_\rho G_i
 \geq\int_{|z|<R}Q(z)|z|^{-2a}\,dz.
\end{equation}
To justify the singular limit explicitly,
$\lambda_i^{2a}G_h(\lambda_i z)
=|z|^{-2a}-\lambda_i^{2a}(e^{h\Delta}|\cdot|^{-2a})(\lambda_i z)$;
the second term tends uniformly to zero on compact sets because
$h$ is bounded below. The error in the first term is at most
$C_R k$ by $L^q$--$L^{q'}$ duality. Other bubbles are nonnegative.
Thus \eqref{up:baselinecore} is valid also for concentric towers.
For $a\leq1$, its right side tends to infinity with $R$: the radial
tail is a positive constant times $r^{1-2a}$. Taking $R$ first and
$\rho$ afterward proves $H_\rho/\sum\lambda_i^\beta\to\infty$.
This dominates both negative coefficients in
\eqref{up:baselineexpansion}.
For $n=5$, the positive $c_+$ and $H_\rho\geq0$ prove the two-sided
comparison directly, after absorbing the relative error.

We also verify the uniform upper convergence, which cannot be deduced
from positivity alone. On $|x-\xi_i|<\varepsilon$, critical boundedness
of $g$ and $0<G_i\leq|x-\xi_i|^{-2a}$ give
\[
 \int_{|x-\xi_i|<\varepsilon}U_\rho G_i
 \leq C\varepsilon^{n/q'-2a}=C\varepsilon^\beta.
\]
The ball lies where $\chi=1$ at late radii. On a fixed compact set
outside these balls the kernels are uniformly bounded, and cutoff
$C_tL_x^2$ convergence makes their integrals tend uniformly to zero.
Outside that set use
\[
 G_h(x)=c_n\int_0^h\mathsf H_s(x)\,ds.
\]
For every fixed $d_0>0$ and $h_+>h$ in compact positive age ranges,
the ratio $G_h(x)/\mathsf H_{h_+}(x)$ is uniformly bounded on
$|x|\geq d_0$. This follows directly by integrating
$(h_+/s)^{n/2}\exp[-d_0^2(1/s-1/h_+)/4]$ over $0<s<h$.
Choose $h_+<(-t)$ with a fixed variance margin on the slab;
Lemma~\ref{term:gaussian} controls this tail.
First let $\rho\to0$, then $\varepsilon\to0$. Hence
$H_\rho\to0$, and \eqref{up:baselineexpansion} proves $W\to0$.
Finally the change $x=\rho z$, $u=\rho^{-a}U$, $\lambda=\rho\lambda_c$,
$h=\rho^2h_c$ multiplies each term of $W$ by
$\rho^{n-3a}=\rho^{2-a}$. Nothing in this proof uses a pair when $N=1$.
\end{proof}
\subsection{The heat identity and comparison of adjacent physical charts}

Here $\beta=2-a$. Let \(c_n=(n-2)|\mathbb S^{n-1}|\), so
\(-\Delta N=c_n\delta_0\). At a fixed center,
\[
 (\partial_t+\Delta)G_h
        =-c_n\delta_0+c_n(1-\kappa)\mathsf H_h.                      \tag{B11}
\]
The derivative due to center motion is retained
separately as \(-\xi_i'\cdot\nabla G_i\).
The heat-age sources and positive memories used in the dimensional
arguments retain this physical $h=\kappa(T-t)$ and a single initial
time on each prescribed finite buffer. This choice is made before
normalizing a chart, so that the same source history is retained
throughout each dyadic interval.

\begin{termLemma}[Relative transfer between physical charts]
\label{term:transfer}
Let $n=3,4,5$ and consider adjacent terminal charts of the family in
Lemma~\ref{term:positive}, using the same fixed $\kappa$, compact
gauge family, and rescaled outer cutoff. The physical observable has
degree $\beta=2-a$. On the overlap, changing the terminal chart
changes its value by a relative $o(1)$, uniformly in time. The same
conclusion holds after adding a correction which is $o(W)$ in each
chart.
\end{termLemma}
\begin{proof}

Under the parabolic change \(U(y,s)=\rho^au(\rho y,T+\rho^2s)\),
\[
 \ell_i=\rho\lambda_i,\qquad x_i=\rho\xi_i,\qquad
 W_{\rm phys}=\rho^\beta W_{\rm norm}.                       \tag{B12}
\]
This follows term by term from \eqref{term:W}; \(\ell_i^\beta\)
has that degree, and both \(R_i,G_i\) have spatial degree
\(-2a\). On adjacent scales the physical \(G_i\)'s agree
exactly, because their center, remaining time, and \(\kappa\)
agree. The unordered physical parameters agree exactly
by Proposition~\ref{cap:physicalmatching} and, for the
four-dimensional replacement tests, Proposition~\ref{cap:n4}.

Only the outer cutoff term in \eqref{term:W} can change. On the
fixed normalized annulus
\[
 |R_i(x)|\leq C\lambda_i^2,\qquad
 |\Delta W|\leq C\sum_i\lambda_i^2\int_{\rm annulus}U .
\]
Annular convergence and Lemma~\ref{term:positive} give
\[
 |\Delta W|/W\leq o(1)\lambda_*^{\,2-\beta}=o(1),              \tag{B13}
\]
since \(2-\beta=a>0\). A correction which is $o(W)$ in each chart
contributes a further relative $o(1)$ error. By (B12) and
Lemma~\ref{term:positive}, physical endpoint values are
$\rho^{2-a}o(1)$, and in particular $\rho^{2-a}O(1)$.
\end{proof}

The outputs used below are therefore the finite-history Gaussian
bounds in Lemma~\ref{term:gaussian}, the positive comparison in
Lemma~\ref{term:positive}, and the relative transfer in
Lemma~\ref{term:transfer}. The last two outputs require $n<6$.

\section{The three-dimensional anchored graph and scalar identity}\label{sec:three-graph}
\label{s107:r3}

\newcommand{\sN}{\mathcal N}
\newcommand{\sH}{\mathsf H}
\newcommand{\sX}{\mathcal X}

The common positive observable in Section~\ref{sec:baseline} leaves
two difficulties in dimension three. Its differentiation pairs the
normal error with singular core kernels, and it produces scale and
center velocities whose coefficients need more than critical Sobolev
smallness. We first establish an elliptic estimate with a weight capped
at the scale of each target core. The cap controls the contribution of
larger cores, while the minimum over all cores retains every smaller
pole. Positivity then controls the own scale coefficient. These estimates
give Proposition~\ref{three:prop:scalar}; the Newton-center work
is retained there and will be treated by heat histories in
Section~\ref{sec:three}.

Fix any $1\leq N<\infty$. All constants below may depend on $N$,
the fixed compact tests, and the fixed time and spatial buffers.
Set $n=3$, $a=1/2$, $C=3^{1/4}$ and
\[
 Q_j=C\sqrt{\lambda_j}/d_j,\quad
 d_j=(\lambda_j^2+|x-\xi_j|^2)^{1/2},\quad d=\min_jd_j,
 \quad S=\sum_jQ_j,\quad
 w_i=\min(d,\lambda_i)^{3/2},
\]
\[
 X_i(f)^2=\int w_i(|\Delta f|^2+S^8|f|^2),\quad
 S_{jl}=\lambda_j^2+\lambda_l^2+|\xi_j-\xi_l|^2,
 \quad \zeta_{jl}=\lambda_j\lambda_l/S_{jl},
\]
\[
 P_{jl}=(\sqrt{\lambda_j}+\sqrt{\lambda_l})/\sqrt{S_{jl}},
 \qquad P=\sum_{j<l}P_{jl}.
\]
For $N=1$ set $P=\zeta_*=0$. ``Separated'' means that $\zeta_*=
\max_{j\ne l}\zeta_{jl}$ tends to zero, with no ordering of scales
or restriction on centers. The gauges are exactly
\[
 \int f(\xi_j+\lambda_jz)\psi_{j,m}(z)\,dz=0,
 \quad \psi_{j,m}=-\Delta(\kappa_KZ_mM_j),
 \quad Z_0=\tfrac12Q+z\cdot\nabla Q,\quad Z_l=\partial_lQ,
\]
where, with fixed large $K$ and fixed small $\eta,\tau_*$,
\[
 M_j(z)=\prod_{l\ne j}\left[1-\beta(\lambda_l/\lambda_j)
 b_\eta\left(z-\frac{\xi_l-\xi_j}{\lambda_j}\right)\right].
\]
Here $\kappa_K=1$ on $B_K$, vanishes outside $B_{2K}$,
$b_\eta=1$ on $B_\eta$, vanishes outside $B_{2\eta}$, and
$\beta=1$ on $[0,\tau_*]$, vanishes on $[2\tau_*,\infty)$.
All are smooth, between zero and one. The punctures act on the
Laplacian preimage. Its one-core matrix is
$\int Z_l\psi_{j,m}=\int5Q^4\kappa_KM_jZ_lZ_m$.
It is uniformly invertible: the uncut weighted kernel Gram matrix
is positive; first take $K$ large and then $\eta$ small so deleting
at most $N-1$ balls changes every matrix entry by a sufficiently
small amount, uniformly in their centers.
Multiplying a gauge by a nonzero scale factor does not change it.

\subsection{The anchored domain and the captured remainder}

Let $\sN F=(4\pi|\cdot|)^{-1}*F$, so $-\Delta\sN F=F$.
Choose a smooth probability $\eta_j$ supported in $B_{2\lambda_j}(\xi_j)$
and obtained by scaling one fixed nonnegative probability. Define
\[
 \mathcal A_jF(x)=\int\left\{\frac1{4\pi|x-y|}
       -\int\frac{\eta_j(z)}{4\pi|z-y|}\,dz\right\}F(y)\,dy.
 \tag{D1}
\]
For $F\in L^2$ the difference kernel is in $L_y^2$ at each $x$.
It has decay $O((\lambda_j+|x-\xi_j|)|y|^{-2})$ at infinity.
Splitting at $D=\lambda_j+|x-\xi_j|$, squaring, and integrating gives
\[
 |\mathcal A_jF(x)|\leq C\sqrt{\lambda_j+|x-\xi_j|}\|F\|_2,
 \quad \langle \mathcal A_jF,\eta_j\rangle=0,
 \quad -\Delta \mathcal A_jF=F. \tag{D2}
\]
The near part of the squared-kernel integral is $O(D)$ because
$|\cdot|^{-2}$ is locally integrable in three dimensions; the far part
is $D^2\int_D^\infty r^{-2}dr=O(D)$. This proves the bound,
including the averaging in the second term.

\begin{termProposition}[Anchored completion]\label{s107:domain}
For a fixed configuration, the completion of $C_c^\infty(\mathbb R^3)$
in $X_i$ consists precisely of
\[
 \sX_i=\{f=a+\mathcal A_jF:\ F\in L^2(\mathbb R^3),\ a\in\mathbb R\}.
 \tag{D3}
\]
Here $a=\langle f,\eta_j\rangle$, $F=-\Delta f$, and the set is
independent of the chosen averaging center $j$. In particular every
$f\in\dot H^1$ with $\Delta f\in L^2$ belongs to this completion.
The graph inverse below is asserted on $\sX_i$, or on its
$\dot H^1$ subspace, and not on all locally smooth fields with finite
displayed graph integral.
\end{termProposition}
\begin{proof}
For a fixed configuration $0<c\leq w_i\leq C'<\infty$.
Equations (D2), the decay of the bubbles, and local Poincare show that
$X_i(a+\mathcal A_jF)$ is finite and equivalent, with configuration-dependent
constants, to $|a|+\|F\|_2$. Thus an $X_i$-Cauchy sequence has a
Cauchy Laplacian, and its mean is Cauchy because $S$ has a positive
lower bound on the averaging ball. Passing to (D1) identifies the
limit as (D3). This direction retains the potential component of $X_i$.

Conversely, approximate $F$ in $L^2$ by compact smooth sources.
Their anchored potentials and constants have $O(1)$ limits at infinity
and $O(r^{-2})$ gradients. Cutting them off at radius $R$ changes
the $L^2$ Laplacian norm by $O(R^{-1/2})$ and makes the potential
component error tend to zero. Smoothing and a diagonal argument give
density of $C_c^\infty$ in (D3). Different centers change $\mathcal A_jF$
only by a constant.

If $f\in\dot H^1$ and $\Delta f\in L^2$, then
$\nabla \mathcal A_j(-\Delta f)\in L^6$ by the Riesz-potential inequality.
The harmonic difference has gradient in $L^2+L^6$.
Expanding-ball mean values applied to this harmonic gradient make it
zero: the two contributions are bounded by $CR^{-3/2}$ and
$CR^{-1/2}$ times the corresponding norms. Hence the difference is
a constant, proving the last assertion.
\end{proof}

An actual captured remainder is $e=\chi u-\sum_jQ_j$ at a positive
preterminal time. The first term is smooth and compactly supported,
and $e=-S=O(r^{-1})$ outside a compact set. Hence
$e\in\dot H^1$, $\Delta e\in L^2$, and $S^4e\in L^2$.
The capped graph norm is finite. These statements hold at every
time of each fixed preterminal chart; they require no global energy
or decay of the uncut solution $u$. Proposition~\ref{s107:domain}
therefore places the captured remainder in the domain of the inverse.

The degree-two growing solution of $(\Delta+5Q^4)f=0$ with angular degree two is excluded by (D3): it grows as $r^2Y_2$, whereas (D2)
and the averaging constant allow at most $O(\sqrt r)$ growth.
Finite graph integral alone does not make it an element of this completion.

\subsection{Uniform Newton estimates with the minimum weight}

Write $I_\alpha$ for the positive Riesz kernel of order $\alpha$.
For $0<\alpha<s<3$,
\[
 I_\alpha(d^{-s})\leq C_{N,\alpha,s}d^{\alpha-s}. \tag{N1}
\]
For one regularized pole this follows by scaling and dividing the
integral into $|y|<|x|/2$, $|y-x|<|x|/2$, and their complement.
The inner and outer radial integrals converge precisely when
$s<3$ and $s>\alpha$. For a minimum, use
$d^{-s}\leq\sum_jd_j^{-s}$ and
$\sum_jd_j^{\alpha-s}\leq Nd^{\alpha-s}$.
Schur's test with comparison function $d^{-3/2}$ gives
\[
 \|d^{-5/4}\sN F\|_2+\|d^{-1/4}\nabla\sN F\|_2
  +\|d^{-1/4}\sN F\|_6\leq C\|d^{3/4}F\|_2. \tag{N2}
\]
For the first term the two convolution exponents in (N1) are
$9/4,11/4$ with $\alpha=2$; for the gradient they are
$9/4,7/4$ with $\alpha=1$. The third term follows by Sobolev applied
to $d^{-1/4}\sN F$; $d$ is Lipschitz with $|\nabla d|\leq1$.
Interpolation also gives
\[
 \|d^{-3/4}\sN F\|_3+\|d^{-1/2}\sN F\|_4
 \leq C\|d^{3/4}F\|_2. \tag{N3}
\]
One may first use compact sources and then pass to the weighted
completion. All constants are uniform when poles shrink, coalesce in
one frame, or escape in another; no pole was deleted in (N1).

For the cap, make the source split, not a replacement of the weight:
\[
 F=F_{\rm raw}+F_{\rm flat},\quad
 F_{\rm raw}=F\mathbf1_{d\leq\lambda_i},\quad
 F_{\rm flat}=F\mathbf1_{d>\lambda_i}. \tag{N4}
\]
Then $\|d^{3/4}F_{\rm raw}\|_2\leq\|\sqrt{w_i}F\|_2$ and
$\|F_{\rm flat}\|_2\leq\lambda_i^{-3/4}\|\sqrt{w_i}F\|_2$.
The raw part has compact support in a finite union of balls, so its
unanchored Newton potential is defined. The representation is exactly
\[
 f=\sN F_{\rm raw}+\mathcal A_jF_{\rm flat}+c_j,\quad
 c_j=\langle f,\eta_j\rangle-\langle\sN F_{\rm raw},\eta_j\rangle.
 \tag{N5}
\]
The second term in $c_j$ is necessary. In particular (N5) does not
identify an arbitrary solution of a Poisson equation with its raw
Newton potential.

Put $t_j=\min(\lambda_i,\lambda_j)$ and
$A_j(f)=\|\sqrt{w_i}Q_j^4f\|_2$. Weighted Cauchy gives
\[
 |\langle f,\eta_j\rangle|
 \leq C\lambda_j^{1/2}t_j^{-3/4}A_j(f),\qquad
 |\langle\sN F_{\rm raw},\eta_j\rangle|
 \leq C\lambda_j^{-1/4}\|d^{3/4}F_{\rm raw}\|_2. \tag{N6}
\]
For the second estimate,
$\|d^{-3/4}\sN\eta_j\|_2\leq C\lambda_j^{-1/4}$:
use $\sN\eta_j\leq C/(\lambda_j+|x-\xi_j|)$ and sum the inverse
minimum weights. The worst translated singular factor is bounded by
the concentric $|x|^{-3/2}$ integral, which scales as
$\lambda_j^{-1/2}$ before taking a square root. The same calculation
with $\eta_j^2/(w_iQ_j^8)$ proves the first estimate; both branches
$\lambda_i\leq\lambda_j$ and $\lambda_i>\lambda_j$ give exactly $t_j$.

For either target
$\|\sqrt{w_i}Q_j^4f\|_2$ or $\|\sqrt{w_i}Q_j^3f\|_3$,
the source terms in (N5) cost at most $C\|\sqrt{w_i}F\|_2$.
For the raw part use $Q_j^4\leq Cd^{-2}$ and
$Q_j^3\leq Cd^{-3/2}$ in (N2)--(N3). For the flat part use (D2).
If $\lambda_j\leq\lambda_i$, integrate with $w_i\leq d_j^{3/2}$;
if $\lambda_j>\lambda_i$, use $w_i\leq\lambda_i^{3/2}$.
These integrations give, respectively,
\[
 \|\sqrt{w_i}Q_j^4\mathcal A_jF_{\rm flat}\|_2+
 \|\sqrt{w_i}Q_j^3\mathcal A_jF_{\rm flat}\|_3
 \leq Ct_j^{3/4}\|F_{\rm flat}\|_2
 \leq C\|\sqrt{w_i}F\|_2. \tag{N7}
\]
The constant target norms are at most
$Ct_j^{3/4}\lambda_j^{-1/2}$, so (N6) controls the mean without a
scale loss. In particular
\[
 \|\sqrt{w_i}S^3f\|_3\leq CX_i(f),\qquad
 |f(x)|\leq CX_i(f)\{d(x)^{-1/4}+
       \lambda_i^{-3/4}\sqrt{\lambda_i+|x-\xi_i|}\}. \tag{N8}
\]
For the pointwise raw part use Cauchy and
$I_1(d^{-3/2})(x)\leq Cd(x)^{-1/2}$. The mean in frame $i$ is
bounded by $C\lambda_i^{-1/4}X_i(f)$ by (N6).

\subsection{The uniform inverse on the anchored completion}

\begin{termProposition}[Capped inverse in the compact gauges]\label{s107:inverse}\label{term:graph3}
There are $D_0,C_N$ such that for every configuration with
$\zeta_*<D_0^{-1}$, every target $i$, and every $f\in\sX_i$
satisfying all the compact gauges specified above,
\[
 X_i(f)\leq C_N\|\sqrt{w_i}(\Delta+5S^4)f\|_2. \tag{I1}
\]
\end{termProposition}
\begin{proof}
Suppose otherwise, and normalize $X_i(f_m)=1$ with residual tending
to zero along a sequence of increasingly separated configurations.
There are only finitely many target indices. For every core $j$ put
\[
 f_{m,j}(z)=t_j^{3/4}\lambda_j^{-1/2}f_m(\xi_j+\lambda_jz),
 \quad \delta_j(z)=d(\xi_j+\lambda_jz)/\lambda_j,
 \quad \rho_j(z)=w_i(\xi_j+\lambda_jz)/t_j^{3/2}.
 \tag{I2}
\]
The weighted Laplacian and own potential norms in these coordinates
are bounded by a constant. On a fixed ball
$\rho_j^{-1}\leq C(1+\delta_j^{-3/2})$ and
$\rho_j\leq C(1+|z|)^{3/2}$. Thus weighted Holder puts the
Laplacian in $L^r_{\rm loc}$ uniformly for every $r<4/3$.
Equations (N5)--(N7), with their mean terms included, also give
\[
 |f_{m,j}(z)|\leq C\{\delta_j(z)^{-1/4}+\sqrt{1+|z|}\}.
 \tag{I3}
\]
Indeed the raw coefficient is $(t_j/\lambda_j)^{3/4}\leq1$,
the flat coefficient is $(t_j/\lambda_i)^{3/4}\leq1$, and the
normalized mean is bounded by (N6). Every negative power of
$\delta_j$ is bounded by a sum over the actual, possibly smaller,
regularized poles. Hence (I3) gives local $L^b$ bounds for each $b<12$.
Interior Poisson estimates give local $W^{2,r}$ bounds. Choose
$6/5<r<4/3$; the embedding into local $L^6$ is compact.

The other potentials vanish away from finitely many smaller-core
points after extraction. At a small pole of relative scale $s$, their
product with (I3) has local $L^1$ mass $O(s^{3-2-1/4})=O(s^{3/4})$.
If another pole is closer still, bound its $-1/4$ power by
$|z-b|^{-1/4}$ and use translated decreasing-kernel rearrangement;
the same $Cs^{3/4}$ bound holds. Large relative scales vanish uniformly
and comparable scales escape. Thus the limiting equation is globally
\[
 (\Delta+5Q^4)f_{*,j}=0. \tag{I4}
\]
No delta source at any smaller pole is lost in this passage.
The residual itself tends to zero in local $L^r$ by the same
inverse-weight integrability, so it cannot supply such a delta either.

The growth estimate inherited from (I3) is
$\|f_{*,j}\|_{L^2(B_R)}\leq C(1+R)^2$.
It puts $5Q^4f_{*,j}$ in $L^{6/5}$; outside the finitely many
limiting punctures (I3) gives $O(\sqrt r)$ and local elliptic
regularity removes those punctures. Its Newton potential $v$ is in
$\dot H^1\cap L^6$. The entire harmonic difference $f_{*,j}-v$
has the same $O(R^2)$ local $L^2$ growth. The mean-value gradient
estimate is $CR^{-5/2}O(R^2)\to0$, so the difference is a constant.
The regular radial average of (I4) is a multiple of $Z_0$, by
uniqueness of the regular radial ODE at zero. It decays at infinity;
the radial average of $v$ tends to zero by Newton's formula and the
just established source decay. Hence the constant is zero.
Therefore $f_{*,j}\in\dot H^1$ and the Talenti kernel classification
applies. Its finite-energy version follows by writing
$f=(2/(1+|z|^2))^{1/2}\varphi$ in stereographic coordinates:
the linearized form becomes
$\int_{S^3}(|\nabla\varphi|^2-3\varphi^2)$.
Its kernel is the degree-one spherical eigenspace, hence exactly
$\operatorname{span}(Z_0,\partial_1Q,\partial_2Q,\partial_3Q)$.
Density is legitimate because a point has zero $H^1$ capacity in
dimension three. The limiting compact gauges, whose kernel matrix
remains invertible for the finite set of holes, eliminate all four modes.
So $f_{*,j}=0$.

It remains to exclude graph mass at infinity and at punctures.
The normalized own potential integral is
$\int\rho_jQ^8|f_{m,j}|^2$. On bounded balls (I3) bounds its
possible singular contributions by a finite sum of
$|z-b|^{-1/2}$, so uniform integrability and local convergence make
it tend to zero. Outside $B_R$, (I3) and
$\rho_j\leq C(1+|z|)^{3/2}$ bound its tail by
\[
 C\int_{|z|>R}(1+|z|)^{-13/2}
       \left[\sum_l|z-b_l|^{-1/2}+(1+|z|)\right]dz
 \leq C(R^{-4}+R^{-5/2}). \tag{I5}
\]
The first bound is uniform in every $b_l$: integrate on dyadic shells
and use $\int_{B_{CM}}|z-b|^{-1/2}dz\leq CM^{5/2}$.
Thus every physical own potential norm tends to zero. Since
$S^4\leq C_N\sum_jQ_j^4$, the full potential norm tends to zero.
The residual then forces the weighted Laplacian norm to zero,
contradicting $X_i(f_m)=1$. This proves (I1).
\end{proof}

\subsection{Normal error and singular convexity estimates}

Let $g=\chi u=S+e\geq0$ be the captured cutoff solution,
$k=\sup_I\|e\|_{\dot H^1}\to0$, $v=\|g_t\|_2$,
$\mu=\|A\|_2\to0$, and $V=v+\mu$. Its equation is exactly
\[
 (\Delta+5S^4)e=g_t-A-R_S-C_S,\quad
 R_S=S^5-\sum_jQ_j^5,\quad C_S=g^5-S^5-5S^4e\geq0. \tag{A1}
\]
Here $A$ has the convention of \eqref{term:cutoff}, namely
$g_t=\Delta g+g^5+A$. This fixes the sign in (A1).
The error satisfies $C_S\leq C_N(S^3e^2+|e|^5)$ and
\[
 \|\sqrt{w_i}S^3e^2\|_2\leq CkX_i(e),\qquad
 \|\sqrt{w_i}|e|^5\|_2\leq Ck^4X_i(e). \tag{A2}
\]
The first is Holder and (N8). For the second,
$|e-e^{t\Delta}e|\leq Ct\mathcal M(\Delta e)$ and
$\|e^{t\Delta}e\|_\infty\leq Ct^{-1/4}\|e\|_6$.
Optimizing $t$ gives $|e|^5\leq Ck^4\mathcal M(\Delta e)$.
The weight $w_i$ is uniformly $A_2$. Indeed, put
$v_0=\lambda_i^{3/2}$ and
$v_j=(\lambda_j^2+|x-\xi_j|^2)^{3/4}$ for $1\leq j\leq N$.
Then $w_i=\min_{0\leq j\leq N}v_j$,
$w_i^{-1}\leq\sum_{j=0}^Nv_j^{-1}$, and $w_i\leq v_j$.
On every ball, the product of the averages of $w_i$ and $w_i^{-1}$
is at most the sum of the $A_2$ products for the $v_j$.
Each is bounded uniformly in its scale and center.
Consequently the weighted maximal $L^2$ bound proves (A2).

Two-center integration gives, for every ordered pair,
\[
 \int Q_j^8Q_l^2\leq C\lambda_j^{-1}\lambda_l/S_{jl},\qquad
 \int d^{3/2}Q_j^8Q_l^2\leq C\sqrt{\lambda_j}\lambda_l/S_{jl}.
 \tag{A3}
\]
For the latter use $d\leq d_j$ and integrate
$\lambda_j^4\lambda_l d_j^{-13/2}d_l^{-2}$.
Normalize $S_{jl}=1$. On the $j$ sublevel neighborhood the other
denominator is bounded below, giving $C\lambda_j^{-7/2}$;
on the $l$ neighborhood and the complement the integral is bounded
by the same quantity since $\lambda_j\leq1$. The first bound uses
exponent $8$ instead of $13/2$ and gives $C\lambda_j^{-5}$.
The same partition works for concentric unequal scales: the two
small-denominator neighborhoods cannot overlap when $S_{jl}=1$.
The tail exponents exceed three.

Since $R_S\leq C_N\sum_{j\ne l}Q_j^4Q_l$, (A3) proves
\[
 \|\sqrt{w_i}R_S\|_2^2
 \leq C\min\{\zeta_*^{1/2}P,\sqrt{\lambda_i}P^2\}. \tag{A4}
\]
For the first branch each raw pair bound is at most
$\sqrt{\zeta_{jl}}P_{jl}$. For the second, if $\lambda_i\leq\lambda_j$
use the cap and the first bound of (A3); otherwise use its raw bound.
Both are at most $C\sqrt{\lambda_i}P_{jl}^2$.
Absorbing (A2) in (I1) gives
\[
 X_i(e)^2\leq C\lambda_i^{3/2}V^2+\delta_iP,\qquad
 \delta_i=C\min\{\zeta_*^{1/2},\sqrt{\lambda_i}P\}. \tag{A5}
\]

For $t_i=|x-\xi_i|^{-1}\mathbf1_{|x-\xi_i|\leq R\lambda_i}$,
the exact singular targets are
\[
 \|\sqrt{S^3t_i}f\|_2+\|\sqrt{t_i}f\|_4\leq C_RX_i(f).
 \tag{A6}
\]
For the raw source in (N4), introduce the extra regularized pole
\[
 d_\epsilon=\min\{d,\sqrt{\epsilon^2+|x-\xi_i|^2}\}.
\]
Apply (N2)--(N3) and let $\epsilon\downarrow0$.
The source norm decreases, all constants
remain uniform, and $S^3t_i\leq Cd_0^{-5/2}$.
For the flat source (D2) bounds its square by
$C_R\lambda_i\|F_{\rm flat}\|_2^2$ on this ball.
Decreasing-kernel rearrangement and radial integration give
\[
 \int_{|x-\xi_i|\leq R\lambda_i}Q_j^3/|x-\xi_i|\,dx
 \leq C_R\lambda_i^{1/2},\qquad
 \int_{|x-\xi_i|\leq R\lambda_i}|x-\xi_i|^{-2}dx=C_R\lambda_i.
\]
Thus both flat targets are at most
$C_R\lambda_i^{3/4}\|F_{\rm flat}\|_2$.
The mean costs $C\lambda_i^{-1/4}X_i(f)$ by (N6), while its
two constant target norms are $C_R\lambda_i^{1/4}$.
This proves (A6) with the minimum weight, retaining every smaller pole.
Finally Holder gives the required convexity cost
\[
 \sum_i\int_{|x-\xi_i|\leq R\lambda_i}\frac{C_S}{|x-\xi_i|}
 \leq C_R(1+k^3)\sum_iX_i(e)^2. \tag{A7}
\]
For the quintic term use
$\int t_i|e|^5\leq\|e\|_6^3\|\sqrt{t_i}e\|_4^2$.
No unweighted graph bound or time bound on $\int P^2$ was used.

\subsection{Scale motion in the capped graph}

We use the three-dimensional capped graph just proved. Let
\[
 Q_i=3^{1/4}\sqrt{\lambda_i}/d_i,\quad
 w_i=\min(d,\lambda_i)^{3/2},\quad
 X_i^2=\int w_i(|\Delta e|^2+S^8e^2),\quad G_i=X_i/\lambda_i^{3/4}.
\]
Suppose $u=S+e\geq0$ on each fixed ball $B_{r_0}(\xi_i)$,
as holds where the physical cutoff is one, and the positive baseline satisfies
\[
 \|e\|_6\leq Ck,\quad
 |e(x)|\leq CX_i\{d(x)^{-1/4}
 +\lambda_i^{-3/4}\sqrt{\lambda_i+|x-\xi_i|}\},
\]
\[
 W\geq c\lambda_i^{3/2},\quad
 W\geq c\int_{B_{r_0}(\xi_i)}u(x)|x-\xi_i|^{-1}\dd x,\quad
 |\lambda_i'|\leq Cv,
\]
where $r_0>0$ is fixed and small, and
\[
 X_i^2\leq C\lambda_i^{3/2}V^2+\delta_iP,\qquad
 0\leq\delta_i\leq C\min(\zeta_*^{1/2},\sqrt{\lambda_i}P).
\]
These estimates follow from (N8), (A5), and the positive baseline.
The assertion below makes no assumption on $\int P$.

\begin{proposition}[Scale-motion estimate, including $P=0$]\label{three:scale-motion}
For $R_i=K_i+\tfrac12 3^{1/4}|x-\xi_i|^{-1}$ with
$K_i=\tfrac12 3^{1/4}(\lambda_i^2-|x-\xi_i|^2)d_i^{-3}$,
and a fixed core cutoff $\theta$, for every $\varepsilon>0$,
\[
 \sum_i|\lambda_i'|\left|\int\theta e\,\partial_{\lambda_i}R_i\right|
 \leq\varepsilon P+Wr_\varepsilon,\qquad
 \int_Ir_\varepsilon\to0
\]
on a captured terminal slab with $\int_I V^2\to0$, $k\to0$, and
$\lambda_*\to0$.
\end{proposition}
\begin{proof}
Fix $i$ and abbreviate $\lambda=\lambda_i$, $G=G_i$.
If $G=0$ or $k=0$, the normal error and its pairing vanish, so
we may assume both quantities are positive in the following splits.
The kernel has size at most $C\lambda d_i^{-3}$. Critical
duality gives $A:=|\int\theta e\,\partial_\lambda R_i|
\leq Ck\sqrt\lambda$.
For a splitting radius $r\geq\lambda$, the exterior critical
norm is $C\lambda/\sqrt r$. The pointwise graph estimate gives
the interior bound $C\lambda G\sqrt r$: the raw term is bounded
by $C\lambda^{7/4}G\int d_i^{-3}d^{-1/4}
\leq C\lambda^{3/2}G$, using rearrangement of each translated
integrable pole, while the anchored term costs $C\lambda G\sqrt r$.
Consequently
\[
 A\leq C\lambda(G\sqrt r+k/\sqrt r),\qquad
 A\leq C\lambda\sqrt{kG}.
\]
For the second inequality choose $r=k/G$ if $r\geq\lambda$;
otherwise the critical bound is smaller than the stated right side.

Here is the needed positive-mass lower bound, including all other
poles. For $\lambda\leq r\leq r_0$, the own bubble contributes at
least $c\sqrt\lambda\,r$ to $\int_{B_r}Q_i/|x-\xi_i|$.
The anchored error contributes at most $CG r^{5/2}$.
The raw error contributes at most
$C_N\lambda^{3/4}G r^{7/4}$, because
\[
 \int_{B_r(\xi_i)} |x-\xi_i|^{-1}d(x)^{-1/4}\dd x
 \leq C_Nr^{7/4};
\]
bound the minimum by a sum and use translated radial rearrangement.
Other bubbles are nonnegative and may be discarded in this lower
bound. Choose
$r=c_0\min(r_0,(\sqrt\lambda/G)^{2/3})$.
If $\lambda G$ is below a fixed small constant, then $r\geq2\lambda$;
the two error-to-main ratios are bounded by $C c_0^{3/2}$
and $C c_0^{3/4}\sqrt{\lambda G}$.
Choosing constants in this order proves
\[
 W\geq c\min(\sqrt\lambda,\lambda^{5/6}G^{-2/3}).
\]
For the complementary case retain $W\geq c\lambda^{3/2}$.

Together these bounds imply
$A/W\leq C\sqrt{k}(G+\lambda)$.
If $G\leq C\sqrt\lambda$, use
$\sqrt{\lambda G}\leq(\lambda+G)/2$.
If $G\geq c\sqrt\lambda$ and $\lambda G$ is small, use
$\lambda^{1/6}G^{7/6}\leq CG$.
If $\lambda G$ is bounded below, use the critical estimate
$k\sqrt\lambda$ and $W\geq c\lambda^{3/2}$.

Set $M=W/\lambda^{3/2}$. On $M\delta_i\leq1$ the graph
budget and the last estimate give
\[
 vA\leq CW\sqrt{k}\,v(V+\lambda)
   +C\sqrt{k}\,v\sqrt{WP}.
\]
Young's inequality bounds the last term by
$\varepsilon P+C_\varepsilon kWv^2$.
On $M\delta_i>1$ one has
$1<M\delta_i\leq CW P/\lambda$; hence
$\lambda/P\leq CW$. The critical bound gives
$vA\leq Ckv\sqrt{WP}$, which is bounded by
$\varepsilon P+C_\varepsilon k^2Wv^2$.
All remaining divided terms have vanishing integral by Cauchy--Schwarz
and the stated slab bounds. The split is only an inequality;
no selector is differentiated. If $P=0$, then $\delta_i=0$ and
only the first branch occurs, with its pair term identically zero.
Finite summation finishes the proof.
\end{proof}

\subsection{Fast center motion and Newton-center replacement}
The fast center pairing obeys
$|\int\theta e\nabla Y_i|\leq C\lambda_i^{3/4}X_i$ by weighted
Newton duality. Multiplication by $v$ and (A5) give
$\varepsilon P+C_\varepsilon WV^2$ on sufficiently late charts by
Young's inequality and
$W\geq c\lambda_i^{3/2}$. The same bound holds with the combined
test $\nabla(L_i-CN_i)$. Thus these terms and
Proposition~\ref{three:scale-motion} control the own normal motion
coefficients. The Newton-center replacement has the following
estimates at fixed finite $N$:
\[
 \left|\int e\theta\nabla(L_i-C\termN_i)\right|
       \leq C\lambda_i^{3/4}X_i,
\]
and, for $j\ne i$,
\[
 \left|\int Q_j\theta\nabla(L_i-C\termN_i)\right|
 \leq C\frac{\lambda_i\sqrt{\lambda_j}}{\sqrt{S_{ij}}}
             \left(1+\log\frac{\sqrt{S_{ij}}}{\lambda_j}\right).
\]
The square of this coefficient is at most
$C\sqrt{\zeta_{ij}}(1+|\log\zeta_{ij}|)^2
(\lambda_i^{3/2}+\lambda_j^{3/2})P_{ij}$.
Splitting near the two poles proves the displayed integral: the
kernel is $C\min(r_i^{-2},\lambda_i^2r_i^{-4})$; only the coincident
large-scale branch has the logarithm.  The own integral is zero by
oddness up to fast cutoff tails.  Young and the speed bound therefore
bound every replacement error by $\varepsilon P+Wr$.

\subsection{The scalar differential inequality}

Define
\[
 C_S=g^5-S^5-5S^4e\geq0,\qquad
 R_S=S^5-\sum_iQ_i^5\geq0,\qquad T_i=K_i+aCH_i,
\]
and retain $a=1/2$, $C=3^{1/4}$. Set
\begin{gather*}
 B_{\rm cvx}=\int\theta C_S\sum_i(-T_i)_+,
 \qquad B_{\rm ext}=aC\int(1-\theta)u^5\sum_iG_i,\\
 B_{\rm heat}=4\pi aC(1-\kappa)\sum_i
                         \int u\termH_h(\cdot-\xi_i).
\end{gather*}

\begin{proposition}[Scalar differential inequality]\label{three:prop:scalar}
On the captured families and fixed buffered slabs considered above, for
every fixed $0<\varepsilon<1$ there are $c>0$ and $r\geq0$, with
$\int_Ir\to0$, such that
\begin{equation}\label{term:scalar3}
 W'\geq cP+B_{\rm cvx}+B_{\rm ext}
       +(1-\varepsilon)B_{\rm heat}
       -aC\sum_{i,j}\int Q_i^5H_j
       -aC\sum_j\xi_j'\cdot\int u\nabla G_j-Wr.
\end{equation}
The assertion includes $N=1$ and imposes no terminal integrability
condition on $P$ or $P^2$.
\end{proposition}
\begin{proof}
We retain the complete double heat loss and estimate the other terms
before integration in time. Write
$\lambda_* =\max_i\lambda_i$ and $\delta_* =\max_i\delta_i$.
The commutator is $J_\theta F=2\nabla\theta\cdot\nabla F+
(\Delta\theta)F$.

\paragraph{The differentiated identity.}
The explicit profiles satisfy
\[
 \partial_{\lambda_i}Q_i=-\lambda_i^{-1/2}K_i,
 \qquad (\Delta+5Q_i^4)K_i=0,
 \qquad \Delta R_i=\Delta K_i-4\pi aC\delta_{\xi_i}.
\]
Differentiating \eqref{term:W} and using \eqref{term:G} gives
\begin{align}
 W'={}&B_{\rm heat}+B_{\rm ext}
 -\int\theta R_S\sum_iK_i
 -5\int\theta e\sum_i(S^4-Q_i^4)K_i
 -\int\theta C_S\sum_iT_i\notag\\
 &-aC\int\theta(R_S+5S^4e)\sum_iH_i
 -aC\sum_{i,j}\int\theta Q_i^5H_j
 +\mathcal E_\theta+\mathcal M_s+\mathcal M_c
 -aC\sum_i\xi_i'\cdot\int u\nabla G_i,
 \label{three:eq:scalar-exact}
\end{align}
where
\begin{align*}
 \mathcal M_s&=\sum_i\lambda_i'
       \left(c_a\sqrt{\lambda_i}
                    -\int\theta u\partial_{\lambda_i}R_i\right),\\
 \mathcal M_c&=\sum_i\xi_i'\cdot\int\theta u\nabla R_i,\\
 \mathcal E_\theta&=-\sum_i\int eJ_\theta R_i
                    -aC\sum_{i,j}\int Q_jJ_\theta\termN_i.
\end{align*}
Indeed, integration by parts using $-\Delta S=\sum_jQ_j^5$ gives
\[
 \int\theta\left(5SQ_i^4K_i-K_i\sum_jQ_j^5\right)
       =\int S J_\theta K_i.
\]
Combining this term with $-\int uJ_\theta R_i$ yields exactly
$\mathcal E_\theta$, since $u=S+e$ on the commutator support.
The Dirac terms cancel against the heat identity. One may first excise
small balls around the poles; every remaining commutator is supported
away from them. The buffered heat bounds justify the limits at infinity.

\paragraph{The static sign.}
Only the explicit finite bubble sum is used in
\[
 E(S)=\tfrac12\int|\nabla S|^2-\tfrac16\int S^6,
 \qquad \mathcal L=\sum_i\sqrt{\lambda_i}\partial_{\lambda_i}.
\]
It has finite energy, regardless of the energy of $u$. Since
$\mathcal LS=-\sum_iK_i$, one has
$-\int R_S\sum_iK_i=-\mathcal LE(S)$.
After combining gradient and nonlinear cross terms, each unordered pair
contributes $-\int Q_i^5Q_j$ to $E(S)$; every other mixed monomial also
has a negative coefficient. If $\sum b_i=6$, Feynman parameters and the
substitution $t_i\propto u_i/\lambda_i$ write the corresponding integral
as a positive constant times
\[
 I_b(D)=\int_{\sum u_i=1}\prod_i u_i^{b_i/2-1}
 \left[\sum_i u_i^2+\sum_{i<j}D_{ij}u_iu_j\right]^{-3/2}du,
 \qquad D_{ij}=\frac{S_{ij}}{\lambda_i\lambda_j}.
\]
Only indices with $b_i>0$ enter the simplex. Each partial derivative
with respect to $D_{ij}$ is nonpositive, and
\[
 -\mathcal LD_{ij}=D_{ij}
 \left[\lambda_i^{-1/2}+\lambda_j^{-1/2}
       -\frac{2(\lambda_i^{3/2}+\lambda_j^{3/2})}{S_{ij}}\right]
 \geq(1-C\sqrt{\zeta_*})D_{ij}
                   (\lambda_i^{-1/2}+\lambda_j^{-1/2}).
\]
For the last inequality, the ratio of the subtracted term to the sum of
inverse square roots is
\[
 \frac{2\sqrt{\lambda_i\lambda_j}
       (\lambda_i+\lambda_j-\sqrt{\lambda_i\lambda_j})}{S_{ij}}
 \leq2\sqrt2\sqrt{\zeta_{ij}}.
\]
For the $(5,1)$ pair integral, restricting its differentiated parameter
integral to $D^{-1}\leq1-u\leq2D^{-1}$ proves
$-I_{51}'(D)\geq cD^{-3/2}$ for large $D$. Its contribution is at
least $cP_{ij}$, since
$D_{ij}^{-1/2}(\lambda_i^{-1/2}+\lambda_j^{-1/2})=P_{ij}$.
The other mixed monomials have favorable sign. The omitted fixed outer
tail is at most
$C_N(\sum_i\sqrt{\lambda_i})^5\leq C_N\lambda_*^{5/2}
\leq CW\lambda_*$. Hence
\begin{equation}\label{three:eq:static-scalar}
 -\int\theta R_S\sum_iK_i\geq cP-CW\lambda_*.
\end{equation}

\paragraph{The cross-linear coefficient.}
For $i\ne j$, two-center integration and (A3) give
\[
 \|Q_i^4Q_j\|_1\leq C\frac{\lambda_i\sqrt{\lambda_j}}{\sqrt{S_{ij}}},
 \qquad
 \|Q_i^4Q_j\|_2\leq C\frac{\lambda_i^{-1/2}\sqrt{\lambda_j}}
                                {\sqrt{S_{ij}}}.
\]
For the first bound normalize $S_{ij}=1$ and split into
$\{d_i<1/4\}$, $\{d_j<1/4\}$, and their complement. These small
sublevels are disjoint. The first uses $\int d_i^{-4}\leq C\lambda_i^{-1}$;
the second and the exterior give the same bound. This also covers
concentric unequal scales. Interpolation with weights $2/3$ and $1/3$
yields $\|Q_i^4Q_j\|_{6/5}\leq C\sqrt{\zeta_{ij}}$.
Now $|K_i|\leq C Q_i/\sqrt{\lambda_i}$ and
\[
 (S^4-Q_i^4)Q_i\leq C_N\sum_{j\ne i}(Q_i^4Q_j+Q_iQ_j^4).
\]
Consequently
\[
 \left\|\sum_i(S^4-Q_i^4)K_i\right\|_{6/5}
 \leq C_N\sum_{i<j}\sqrt{\zeta_{ij}}
             (\lambda_i^{-1/2}+\lambda_j^{-1/2})=C_NP.
\]
Pairing with $e$ costs at most $C_NkP$.

\paragraph{Scale and center motion.}
The explicit kernels obey
\[
 |\partial_{\lambda_i}R_i|\leq C\lambda_i d_i^{-3},
 \qquad |\nabla R_i|+|\nabla Y_i|+|\nabla(L_i-C\termN_i)|
 \leq C\min(r_i^{-2},\lambda_i^2r_i^{-4}),\quad r_i=|x-\xi_i|.
\]
For $i\ne j$ this gives the separate bounds
\begin{align*}
 A^s_{ij}:=\left|\int\theta Q_j\partial_{\lambda_i}R_i\right|
 &\leq C\frac{\lambda_i\sqrt{\lambda_j}}{\sqrt{S_{ij}}}
       \left(1+\log\frac{\sqrt{S_{ij}}}{\lambda_i}\right),\\
 A^c_{ij}:=\left|\int\theta Q_j\nabla R_i\right|
 &\leq C\frac{\lambda_i\sqrt{\lambda_j}}{\sqrt{S_{ij}}}
       \left(1+\log\frac{\sqrt{S_{ij}}}{\lambda_j}\right).
\end{align*}
For the scale bound, the same normalized sublevel split bounds
$\int d_i^{-3}d_j^{-1}$ by $C(1+\log(1/\lambda_i))$.
For the center bound write $\alpha=\lambda_i/\sqrt{S_{ij}}$,
$\beta=\lambda_j/\sqrt{S_{ij}}$. When $\alpha$ is small, near the
$i$ pole $d_j$ is bounded below and the kernel has integral $O(\alpha)$;
away from that pole its $\alpha^2r_i^{-4}$ branch is integrable against
$d_j^{-1}$. When $\alpha$ is bounded below, decreasing-kernel
rearrangement reduces the estimate to
$\int_0^\alpha(\beta^2+r^2)^{-1/2}dr$ and a convergent tail.
This proves the second bound, also for each of the other two center
kernels above. No symmetry of $u$ or $\theta$ is used.

Set $\eta_* =\max_{i\ne j}\sqrt{\zeta_{ij}}
(1+|\log\zeta_{ij}|)^2$, with value zero for $N=1$.
Both logarithms are bounded by $|\log\zeta_{ij}|$. Direct algebra gives
\[
 (A^s_{ij})^2+(A^c_{ij})^2
 \leq C\eta_*(\lambda_i^{3/2}+\lambda_j^{3/2})P_{ij}
 \leq C\eta_*WP_{ij}.
\]
The speed bound and Young's inequality therefore control all cross
motions by $\varepsilon P+C_\varepsilon\eta_*Wv^2$.
For the own normal center term, (N8) and the same kernels give
$|\int\theta e\nabla R_i|\leq C\lambda_i^{3/4}X_i$.
Indeed the raw integral of the kernel against $d^{-1/4}$ is
$O(\lambda_i^{3/4})$, and its integral against
$\sqrt{\lambda_i+r_i}$ is $O(\lambda_i^{3/2})$.
Using (A5) gives
\[
 v\lambda_i^{3/4}X_i
 \leq CWV^2+\varepsilon P+C_\varepsilon W\delta_*v^2.
\]
The own full-space center coefficient vanishes by oddness; its cutoff
tail is $O(\lambda_i^{5/2})$. The own scale coefficient cancels
$c_a\sqrt{\lambda_i}$, with cutoff tail $O(\lambda_i^{3/2})$.
These tails cost $CW(1+\lambda_*)v$. Proposition~\ref{three:scale-motion}
controls the own normal scale term. Finite summation yields
\[
 |\mathcal M_s|+|\mathcal M_c|
 \leq\varepsilon P+Wr_{\rm motion,\varepsilon},
 \qquad \int_Ir_{\rm motion,\varepsilon}\to0.
\]

\paragraph{Convexity and smooth heat terms.}
Fix a large $R_0$ and a small $r_0$, independently of the terminal
scale. Since $H_i$ is uniformly bounded on the fixed time buffer,
the explicit $K_i$ is sufficiently negative on
$R_0\lambda_i<r_i<r_0$ to give $T_i<0$ there. On the remaining regions,
\[
 (T_i)_+\leq C_{R_0}r_i^{-1}\one_{r_i\leq R_0\lambda_i}
                  +C\lambda_i^2\one_{r_i\geq r_0}
 \quad\hbox{on }\operatorname{supp}\theta.
\]
The core contribution is bounded by (A7) and (A5) by
$CWV^2+C_N\delta_*P$. All centers tend to zero, so the fixed outer
region is separated from every center; there $S\leq C_N\sqrt{\lambda_*}$.
Since $C_S\leq C_N(S^3e^2+|e|^5)$, its outer integral is at most
$C_N(\lambda_*^{3/2}k^2+k^5)$.
Multiplying by $\sum_i\lambda_i^2\leq CW\sqrt{\lambda_*}$ shows
\[
 -\int\theta C_S\sum_iT_i
 \geq B_{\rm cvx}-C_N\delta_*P-Wr_{\rm cvx},
 \qquad \int_Ir_{\rm cvx}\to0.
\]

For the normal heat term, (N8) gives
$\int\theta|e|Q_i^4\leq C_N\lambda_i^{3/4}X_i$.
The raw integral $\int Q_i^4d^{-1/4}$ is $O(\lambda_i^{3/4})$;
the anchored integral $\int Q_i^4\sqrt{\lambda_i+r_i}$ is
$O(\lambda_i^{3/2})$, before its factor $\lambda_i^{-3/4}$.
Thus (A5), the bounded $H_j$, and Young's inequality imply
\[
 \left|\int\theta eS^4\sum_jH_j\right|
 \leq C_N\sum_i\lambda_i^{3/4}X_i
 \leq\varepsilon P+C_\varepsilon W(V+\delta_*).
\]
The two-center $L^1$ estimate above also gives
$\int\theta R_S\sum_jH_j\leq C_N\lambda_*P$.
Positivity permits replacement of the remaining negative own heat
sum by $-aC\sum_{i,j}\int Q_i^5H_j$, with the full sum retained.

\paragraph{The combined annular error.}
The fixed commutator annulus stays away from every pole. Since $\theta=1$
near those poles, Green's formula gives, for distinct centers,
\[
 \int\termN_jJ_\theta\termN_i
 =-4\pi\termN_i(\xi_j)+4\pi\termN_j(\xi_i)=0.
\]
For coincident centers the integrand is
$\operatorname{div}(\termN_i^2\nabla\theta)$, again with zero integral.
On this annulus $J_\theta R_i=O(\lambda_i^2)$ and
$Q_j=C\sqrt{\lambda_j}\termN_j+O(\lambda_j^{5/2})$, uniformly with
the required derivatives. Substitution into the exact combined
commutator in \eqref{three:eq:scalar-exact} gives
\begin{equation}\label{three:eq:annular-scalar}
 |\mathcal E_\theta|
 \leq C_N\left[k\sum_i\lambda_i^2+\sum_j\lambda_j^{5/2}\right]
 \leq C_NW(k\sqrt{\lambda_*}+\lambda_*).
\end{equation}
The leading long tails have canceled before taking absolute values.

\paragraph{Assembly and time control.}
Choose the finitely many Young fractions small compared with the
constant in \eqref{three:eq:static-scalar}, and then take a late chart
so that $C_N(k+\delta_*+\lambda_*)$ is small. All terms proportional
to $P$ are absorbed pointwise. The preceding estimates give
\eqref{term:scalar3}, and $r$ can be chosen with
\[
 r\leq r_{\rm own\ scale,\varepsilon}
       +C_{N,\varepsilon}
          (V^2+V+\delta_*+k\sqrt{\lambda_*}+\lambda_*).
\]
The first term has vanishing integral by
Proposition~\ref{three:scale-motion}; the other terms do so by
$\int_I V^2\to0$, Cauchy--Schwarz on the fixed slab, and uniform
smallness of $k,\delta_*,\lambda_*$. The proof has not integrated $P$
or $P^2$. If $N=1$, all pair terms vanish and the own scale proposition
still applies; no step divides by $P$.
\end{proof}

\section{Three-dimensional causal sources and the physical endpoint}\label{sec:three}

\subsection{Hypotheses and terminal inequality}

Proposition~\ref{three:prop:scalar} controls every term except the
Newton-center work and the complete heat loss. The first term has no
useful sign, while the second has the same scaling as the desired
terminal inequality. We treat the center work by separating the heat
source into positive, signed linear, and exterior parts. Radial
transport produces small primitives without an upper source endpoint;
angular transport produces an endpoint that can be absorbed by the
positive interaction or convexity terms. A finite positive heat history
then gives a strict improvement over the physical degree $3/2$.

Throughout, we use the captured solution, capped graph estimates, scalar
identity, and uniqueness of the physical compact gauges from the
preceding sections. All histories are finite and share one starting
time on each fixed buffered chart. No decay or global Newton mass of
the uncut solution is assumed.

Write $C=3^{1/4}$, $a=1/2$, and
\[
 Q_i=C\sqrt{\lambda_i}/d_i,\quad
 d_i=(\lambda_i^2+|x-\xi_i|^2)^{1/2},\quad d=\min_i d_i,
 \quad S=\sum_iQ_i,
\]
\[
 S_{ij}=\lambda_i^2+\lambda_j^2+|\xi_i-\xi_j|^2,\quad
 \zeta_{ij}=\lambda_i\lambda_j/S_{ij},\quad
 P_{ij}=(\sqrt{\lambda_i}+\sqrt{\lambda_j})/\sqrt{S_{ij}},
 \quad P=\sum_{i<j}P_{ij}.
\]
Empty pair sums and $\zeta_*$ are zero. On a fixed buffered chart,
$g=\chi u=S+e\geq0$, $k=\sup\|e\|_{\dot H^1}\to0$,
$v=\|g_t\|_2$, $\mu=\|A\|_2$, $V=v+\mu$, and
\begin{equation}\label{three:input:action}
 \sum_i(|\lambda_i'|+|\xi_i'|)\leq C_Nv,\qquad
 E:=\int\sum_i(|\lambda_i'|^2+|\xi_i'|^2)\to0,
 \qquad \int V^2\to0.
\end{equation}
Scales and centers tend uniformly to zero there, and $\zeta_*\to0$,
without ordering the scales. For
$X_i^2=\int\min(d,\lambda_i)^{3/2}(|\Delta e|^2+S^8|e|^2)$,
the capped graph and singular-target estimates are
\begin{align}
 |e(x)|&\leq C_NX_i\{d^{-1/4}
       +\lambda_i^{-3/4}\sqrt{\lambda_i+|x-\xi_i|}\},\label{three:input:point}\\
 X_i^2&\leq C\lambda_i^{3/2}V^2+\delta_iP,
 \quad 0\leq\delta_i\leq
 C\min(\zeta_*^{1/2},\sqrt{\lambda_i}P),\label{three:input:graph}\\
 \sum_j\int_{|x-\xi_j|\leq R\lambda_j}
       \frac{C_S(x)}{|x-\xi_j|}\dd x
 &\leq C_R(1+k^3)\sum_iX_i^2.\label{three:input:convex}
\end{align}
Here $C_S=g^5-S^5-5S^4e\geq0$ and
$R_S=S^5-\sum_iQ_i^5\geq0$. These are (N8), (A5), and (A7) proved in Section~\ref{sec:three-graph}.

Put $N(x)=|x|^{-1}$, $H_\tau=e^{\tau\Delta}N$, and
$\HH_\tau=(4\pi\tau)^{-3/2}e^{-|x|^2/(4\tau)}$, so
$\partial_\tau H_\tau=-4\pi\HH_\tau$.
Let $s=T-t$, $h=\kappa s$, $0<\kappa<1$, and
$H_j=H_h(x-\xi_j)$, $G_j=N(x-\xi_j)-H_j>0$. In the buffered clock
$h_0\leq h\leq h_1$ and total source age is bounded.
The baseline observable is
\begin{align}
 K_j&=\tfrac C2(\lambda_j^2-|x-\xi_j|^2)d_j^{-3},\quad
 R_j=K_j+\tfrac C2N(x-\xi_j),\quad
 T_j=K_j+\tfrac C2H_h(x-\xi_j),\notag\\
 W&=\tfrac{2c_a}{3}\sum_j\lambda_j^{3/2}
       -\int u\sum_j\theta R_j+\tfrac C2\sum_j\int uG_j,
 \qquad
 W\asymp\sum_j\lambda_j^{3/2}+\sum_j\int uG_j>0.\label{three:input:W}
\end{align}
The own coefficient is the convergent combined integral
$\int Q_i\partial_{\lambda_i}R_i=c_a\sqrt{\lambda_i}$.
Equation~\eqref{term:scalar3}, after estimating scale and fast center
motion, is
\begin{equation}\label{three:input:scalar}
 W'\geq c_0P+B_{\rm cvx}+B_{\rm ext}
 +(1-\eps_0)B_{\rm heat}
 -\tfrac C2\sum_{i,j}\int Q_i^5H_j
 -\tfrac C2\sum_j\xi_j'\cdot\int u\nabla G_j-Wr_0,
\end{equation}
where $c_0>0$, $r_0\geq0$, $\int r_0\to0$ on each fixed slab, and
\[
 B_{\rm cvx}=\int\theta C_S\sum_j(-T_j)_+,\quad
 B_{\rm ext}=\tfrac C2\int(1-\theta)u^5\sum_jG_j,\quad
 B_{\rm heat}=2\pi C(1-\kappa)\sum_j\int u\HH_h(x-\xi_j).
\]
Every term in the double heat loss is retained. These estimates,
physical compact-gauge compatibility, and relative transfer of the
baseline under a change of cutoff are the inputs to this section.

We will also need the sharp baseline coefficient, which follows directly
from this formula and capture. In the unit frame $R_1\in L^{6/5}$:
it has origin order $r^{-1}$ and infinity order $r^{-3}$.
Consequently $|\int e\theta R_i|\leq Ck\lambda_i^{3/2}$.
Every other separated bubble tends weakly to zero in the $i$ frame in
$L^6$, giving $\sum_{l\ne i}\int Q_l\theta R_i=o(\lambda_i^{3/2})$.
The own pairing is a fixed convergent combined integral times
$\lambda_i^{3/2}$, with a negligible cutoff tail. Thus, writing
$H_u=\sum_i\int uG_i$,
\begin{equation}\label{three:sharpbaseline}
 W=\tfrac C2H_u+O\left(\sum_i\lambda_i^{3/2}\right),\qquad
 \frac{W}{(C/2)H_u}\longrightarrow1.
\end{equation}
To justify the second assertion rather than assume it, for every fixed
$R$ positivity outside the own ball and $g=S+e$ inside give
\[
 \liminf\lambda_i^{-3/2}\int uG_i
 \geq\int_{|z|<R}Q(z)|z|^{-1}\dd z.
\]
Indeed $\lambda_iG_h(\lambda_i z)
=|z|^{-1}-\lambda_iH_h(\lambda_i z)$, the latter term vanishes
uniformly on the fixed ball, and the singular error is $C_Rk$ by
critical duality. Other bubbles are nonnegative. The right side tends
to infinity with $R$. Taking $R$ first and the terminal chart second
gives $H_u/\sum_i\lambda_i^{3/2}\to\infty$, proving
\eqref{three:sharpbaseline}. These sequential arguments are uniform on the
fixed slab, since a sequence of failing times would satisfy the same
capture and separation conditions.

\begin{theorem}[Finite-history terminal inequality]\label{three:thm:closure}
Under the preceding captured-family hypotheses, there are fixed
$Y<\infty$, $0<\gamma<3/4$, and $q_*\geq0$ on $[0,Y]$
such that, for $M_Q=4\pi C$ and $D_N=NC M_Q/(2\sqrt\pi)$,
\[
 \Phi=W+D_N\sqrt s\int_0^Yq_*(y)e^{-y/4}
              \sum_i\sqrt{\lambda_i(T-se^y)}\dd y,
\]
the following holds. For each sufficiently small prescribed $\eps>0$
there are causal primitives $\mathcal C_Q,\mathcal C_L,\mathcal C_H$,
all with one common start, for which
\[
 F=\Phi+\tfrac C2(\mathcal C_Q+\mathcal C_L+\mathcal C_H)>0,
\]
\begin{equation}\tag{E1}\label{three:E1}
 |F-\Phi|\leq\eps\Phi,\qquad
 F'\geq-\frac{3/4-\gamma}{1-\eps}\frac F{T-t}
              -\frac r{1-\eps}F,\qquad r\geq0,
 \quad\int_Ir\to0.
\end{equation}
All terms have physical degree $3/2$. One buffer $[-B,-1]$ with
$B>4e^Y+4$ contains every history on an entire dyadic interval.
There is one boundary loss $\log((1+\eps)/(1-\eps))+o(1)$, and
$\eps$ can be chosen to satisfy
\begin{equation}\tag{E2}\label{three:E2}
 \frac{2(3/4-\gamma)}{1-\eps}\log2+
 \log\frac{1+\eps}{1-\eps}<\tfrac32\log2.
\end{equation}
The physical endpoint is $F_m=\rho_m^{3/2}O(1)$ and yields the
strict dyadic contradiction.
\end{theorem}

\subsection{Source decomposition and transport estimates}

Fix one starting time $t_0$. Choose an inner cutoff $\theta_0$ equal
to one near all centers, supported where $\theta=\chi=1$, on a fixed
ball small compared with $\sqrt{h_0}$. Define
\[
 H=\theta_0(R_S+C_S),\quad L=5\theta_0S^4e,\quad
 \mathrm{Tail}=(1-\theta_0)\sum_iQ_i^5,\quad
 S_{\rm out}=(1-\theta_0)u^5.
\]
Thus $H,\mathrm{Tail},S_{\rm out}\geq0$, $L$ is signed, and exactly
\begin{equation}\label{three:sources}
 u^5=S_{\rm out}+\sum_iQ_i^5+H+L-\mathrm{Tail},\qquad
 u=U_{\rm ini}+U_{\rm out}+U_Q+U_H+U_L-U_{\rm Tail},
\end{equation}
where $U_Z=\int_{t_0}^te^{(t-\sigma)\Delta}Z(\sigma)\dd\sigma$
and $U_{\rm ini}=e^{(t-t_0)\Delta}u(t_0)$.

\begin{lemma}[Reference from positive emissions]\label{three:lem:reference}
The positive nonlinear source gives
\begin{equation}\label{three:Istar}
 I_i^*(t):=\int_{t_0}^t\frac{\sqrt{\lambda_i(\sigma)}}
 {\sqrt{t-\sigma+\lambda_i(\sigma)^2}}\dd\sigma\leq CW(t).
\end{equation}
Also $\int_{t_0}^t\sqrt{\lambda_i(\sigma)}\dd\sigma\leq CW(t)$.
\end{lemma}
\begin{proof}
For a large fixed $R$ define
$F_i^{\rm clip}=\chi_R((x-\xi_i)/\lambda_i)Q_i^5
\min\{(u/S)^5,1\}$. Since $\sum_iQ_i^5\leq S^5$,
$\sum_iF_i^{\rm clip}\leq u^5$ even on overlapping core balls.
Its deficit from the clipped bubble is at most
$5\chi_RQ_i^5|e|/S\leq5\chi_RQ_i^4|e|$, of mass
$Ck\sqrt{\lambda_i}$ by critical H\"older. The emitted mass is
therefore at least $(m_R-Ck)\sqrt{\lambda_i}\geq c\sqrt{\lambda_i}$.
Here $R$ is fixed before the chart is chosen late enough that all
these cutoffs lie where $g=u$. The estimate does not require their
supports to be disjoint.
The formula $H_\tau(r)=\operatorname{erf}(r/(2\sqrt\tau))/r$ gives
the required one-sided bound on this emitting ball:
\[
 H_\tau(x-\xi_i(\sigma))\geq
             c_R(\tau+\lambda_i(\sigma)^2)^{-1/2}.
\]
An upper comparison there is false at the center as $\tau\downarrow0$
and is not used. The same formula gives
$|\nabla\log H_\tau|\leq C/\sqrt\tau$. Target motion is at most
$\sqrt{E\tau}$ and costs only $e^{C\sqrt E}$. On bounded distances
and ages, uniformly in $h\geq h_0$,
$H_\tau-H_{\tau+h}\geq cH_\tau$. Positivity and continuity prove
this away from the singular corner; at that corner the ratio tends
to one. Positive Duhamel paired with $G_i(t)$ now bounds $I_i^*$
by $C\int uG_i\leq CW$. Bounded ages and scales give the last claim.
\end{proof}

All source parameters below are frozen at emission $\sigma$.
In particular a radius, center, shell allocation, or graph norm inside
a history integral is a function of $\sigma$, not of its upper time
limit $t$. Only the age $t-\sigma$, the observation center, and the
accumulated target action depend on $t$.
The field $\int U_Z\nabla N(x-\xi(t))$ equals minus the gradient
of the emitted Newton potential at the target; this fixes the signs.

\begin{lemma}[Radial and angular transport with small action]\label{three:lem:transport}
Fix $0<c_-<c_+<\infty$. Each emission annulus of radius
$\ell_\sigma$ is supported where
$c_-\ell_\sigma\leq |x-\xi(\sigma)|\leq c_+\ell_\sigma$.
Assume $\xi$ is absolutely continuous on the finite history interval
$[t_0,t_1]$ and
\[
 E:=\int_{t_0}^{t_1}|\xi'(s)|^2\,ds
       \leq E_0:=\min\{1,c_-^2\}.
\]
Constants may depend on $c_-,c_+$.
For radial signed target-centered annuli of radii $\ell_\sigma$ and
absolute masses $m_\sigma$, put $\tau=t-\sigma$,
$d_\sigma=\xi(t)-\xi(\sigma)$, $E_\sigma=\int_\sigma^t|\xi'|^2$,
and $V_\sigma(\tau,z)=H_\tau*Z_\sigma(z)$. All integrals start at $t_0$.
Set
\[
 \begin{gathered} I=\int\sum\frac m{\sqrt{\tau+\ell^2}},\quad
 D=\int\sum[V_\sigma(\tau,0)-V_\sigma(\tau,d_\sigma)],\\
 A_E=\int\sum\frac{E_\sigma m}{\sqrt{\tau+\ell^2}},\quad
 J_1=\int\sum\frac{E_\sigma m}{(\tau+\ell^2)^{3/2}}.\end{gathered}
\]
There is $\mathcal R=D-2C_1A_E$ such that, for
$P_{\rm rad}=-\int\sum\nabla V_\sigma(\tau,d_\sigma)$,
\begin{equation}\label{three:radial}
 |\mathcal R|\leq CEI,\qquad
 -\xi'\cdot P_{\rm rad}\geq-\mathcal R'-CI|\xi'|^2.
\end{equation}
For the angular remainder of an emission annulus let
\[
 K=\tfrac23\int\sum\frac{m\ell^2}{(\tau+\ell^2)^{3/2}},\quad
 B=\int\sum\frac{m\ell^2}{(\tau+\ell^2)^{5/2}},\quad J=\sum m(t)/\ell(t).
\]
Then $K'=(2/3)J-B$, $K\leq CI$, and
\begin{equation}\label{three:angular}
 -\xi'\cdot P_{\rm ang}\geq
     \delta K'-\tfrac23\delta J-C_\delta I|\xi'|^2.
\end{equation}
The primitives are zero at $t_0$. Both radial upper source endpoints
are zero; the angular upper endpoint is exactly $(2/3)J$.
\end{lemma}
\begin{proof}
A positive radial shell has decreasing Newton potential. Pairing opposite
Gaussian shifts for an even nonnegative $v$ proves
$e^{\tau\Delta}v(d)\geq e^{-|d|^2/(4\tau)}e^{\tau\Delta}v(0)$.
Use $|d_\sigma|^2\leq\tau E_\sigma$ separately on the positive and
negative radial parts to obtain $|D|+A_E\leq CEI$.
Taylor's formula and radiality give
\[
 |e^{\tau\Delta}Z_\sigma(0)-e^{\tau\Delta}Z_\sigma(d_\sigma)|
 \leq CE_\sigma m(\tau+\ell^2)^{-3/2}.
\]
For $\tau\geq\ell^2/16$ use the Gaussian Hessian $C\tau^{-5/2}$;
for smaller ages,
$|d_\sigma|\leq\sqrt{\tau E_0}\leq c_-\ell/4$.
The Taylor segment therefore remains in the central hole of the shell
at distance at least $3c_-\ell/4$ from its support. The Gaussian
source estimate gains $e^{-c\ell^2/\tau}$.
Absolute values precede integration.
Differentiating gives
\[
 D'=\xi'\cdot P_{\rm rad}-A_1,\quad |A_1|\leq C_1J_1,
 \qquad A_E'=I|\xi'|^2-J_1/2.
\]
At $\sigma=t$, $d_t=E_t=0$, so both upper endpoints vanish. Combining
the identities proves \eqref{three:radial} with the indicated sign.
The angular force at old ages is $Cm\ell\tau^{-3/2}$ by its zero
mass and first moment. At recent ages the target remains in the
central hole, separated from the emission support, and each gradient
is bounded by $Cm/\ell^2$. Thus the force is bounded by
$Cm\ell(\tau+\ell^2)^{-3/2}$, and Cauchy gives
$|P_{\rm ang}|^2\leq CIB$. Young and $B=(2/3)J-K'$ prove
\eqref{three:angular}.
\end{proof}

\begin{lemma}[Refinement about the target center]\label{three:lem:refinement}
Let $Z_\sigma$ be a signed integrable emission and let
$\nu_\sigma=|Z_\sigma(x)|\dd x$. For a target path $\xi_j$, suppose
\[
 \mathfrak I_Z(t):=\int_{t_0}^t
       (H_{t-\sigma}*\nu_\sigma)(\xi_j(\sigma))\dd\sigma<\infty,
\]
locally bounded in $t$ before the terminal endpoint.
Choose any positive measurable reference radius $b(\sigma)$, and a
smooth radial dyadic partition $\sum_{\nu\in\mathbb Z}
\varphi_\nu(r/b)=1$ for $r>0$, with
$\varphi_\nu$ supported where
$\tfrac12 2^\nu b\leq r\leq2\,2^\nu b$.
Take the spherical average of $Z_\sigma$ about $\xi_j(\sigma)$
and multiply it by these cutoffs. The resulting signed radial
emissions have absolute masses bounded by
\[
 m_\nu(\sigma)=\int
  \varphi_\nu(|x-\xi_j(\sigma)|/b(\sigma))\dd\nu_\sigma(x).
\]
Their total reference obeys
\begin{equation}\label{three:refinement-reference}
 \int_{t_0}^t\sum_\nu
 \frac{m_\nu(\sigma)}{\sqrt{t-\sigma+(2^\nu b(\sigma))^2}}
                  \dd\sigma\leq C\mathfrak I_Z(t).
\end{equation}
Consequently the radial part has the estimates \eqref{three:radial},
with $I\leq C\mathfrak I_Z$, whenever the target action on the
entire causal buffer satisfies $E\leq\min(1,1/4)$. Both radial upper
endpoints remain zero. The derivative conclusion is local in time:
the reference is locally bounded and the target action is finite up to
each fixed preterminal endpoint.
\end{lemma}
\begin{proof}
Spherical averaging commutes with multiplication by a radial cutoff,
and its absolute value is bounded by the spherical average of $|Z_\sigma|$.
Thus the displayed $m_\nu$ dominate the absolute masses of the
signed pieces. The elementary bound
\[
 H_\tau(r)\asymp(\tau+r^2)^{-1/2}
\]
holds for all $r>0$, $\tau\geq0$. On each annulus its right side
is comparable to $(\tau+(2^\nu b)^2)^{-1/2}$. Summing the partition
and using Tonelli proves \eqref{three:refinement-reference}.
Apply Lemma~\ref{three:lem:transport} to finite radial sums,
separately to their positive and negative parts. The annular factors
are fixed, so its small-action constant is uniform in $\nu$ and
$b(\sigma)$. The local derivative convergence needed to pass to
the full sum is established below. This refinement differentiates
neither the partition nor any emitting parameter.
\end{proof}

\subsection{Full bubble and signed linear histories}
In each application of Lemma~\ref{three:lem:transport}, the finite
history lies in the fixed buffered slab. The capture estimate
$|\xi_i'|\leq Cv$ and $\int v^2\to0$ imply $E\to0$, uniformly in
the finitely many target centers. Its small-action hypothesis thus
holds at all sufficiently small terminal radii. The dyadic annuli
have fixed thickness factors, so one small-action threshold works for
every shell, including Lemma~\ref{three:lem:refinement}. This action
is taken from the common causal start, not only over the main interval
on which the terminal inequality will be integrated.

\subsubsection{Every crossed bubble, including its noncompact tail}

The exact Newton equation $-\Delta Q_i=Q_i^5$ gives
\begin{equation}\label{three:Qpotential}
 H_\tau*Q_i^5=4\pi e^{\tau\Delta}Q_i,\quad
 H_\tau*Q_i^5(x)\asymp
 \frac{\sqrt{\lambda_i}}{\sqrt{\tau+\lambda_i^2+|x-\xi_i|^2}},\quad
 |\nabla(H_\tau*Q_i^5)(x)|\leq
 \frac{C\sqrt{\lambda_i}}{\tau+\lambda_i^2+|x-\xi_i|^2}.
\end{equation}
To check the bounds, average $(\lambda_i^2+r^2)^{-1/2}$ against the
Gaussian. For observation distance below $2\sqrt\tau$, rescale and
split at radius $\lambda_i$. Above that distance, the Gaussian ball
gives the lower estimate; split the upper integral at half the
observation distance, with the Gaussian tail paying the nearer part.
The same split applied to $Cr(\lambda_i^2+r^2)^{-3/2}$ proves the
gradient bound. Thus the entire noncompact tail is included. Its mass
is $m_i=M_Q\sqrt{\lambda_i}$, $M_Q=4\pi C$, and its first moment is
$O(m_i\lambda_i)$.

For $i\ne j$ take the spherical average about $\xi_j(\sigma)$ and put
$\ell=(\lambda_i^2+|\xi_i-\xi_j|^2)^{1/2}$,
$a_{ji}=\max(\ell,\lambda_j)$. Define
\[
 K_{ji}=\tfrac23\int\frac{m_i a_{ji}^2}{(\tau+a_{ji}^2)^{3/2}},
 \qquad B_{ji}=\int\frac{m_i a_{ji}^2}{(\tau+a_{ji}^2)^{5/2}}.
\]
Then $K_{ji}'=(2/3)m_i(t)/a_{ji}(t)-B_{ji}$,
$K_{ji}\leq CI_i^*\leq CW$, and $m_i/a_{ji}\leq CP_{ij}$,
since $a_{ji}\geq c\sqrt{S_{ij}}$.
The angular force is $Cm_i\ell(\tau+\ell^2)^{-3/2}$: old ages
use cancellation and the first moment; recent ages use
\eqref{three:Qpotential}, either near the emitting core or, for separated
centers, at each rotated core center after the small target shift.
On
\[
 \{\lambda_j(\sigma)\leq\ell(\sigma)\}
       \ \cup\ \{\tau\geq\lambda_j(\sigma)^2\},
\]
Cauchy gives squared integrated force $CWB_{ji}$: either $a=\ell$
or $\tau\geq a^2$, so the denominators are comparable. Young's inequality
controls its work through $\delta K_{ji}'-C\delta P_{ij}-C_\delta Wv^2$,
using the full nonnegative $B_{ji}$, without differentiating selectors.

On the complementary recent set put $L_j=\lambda_j(t)$.
Small action gives $\lambda_j(\sigma)\asymp L_j$ and
$\tau\leq CL_j^2$, since
$|\lambda_j(t)-\lambda_j(\sigma)|\leq\sqrt{E\tau}
<\sqrt E\lambda_j(\sigma)$. The current center distance is $O(L_j)$.
For $\Lambda=\max(\lambda_i(t),\lambda_j(t))$ this implies
$S_{ij}(t)\leq C\Lambda^2$, $P_{ij}\geq c\Lambda^{-1/2}$,
and $W\geq c\Lambda^{3/2}$; hence
\begin{equation}\label{three:WP}
 WP_{ij}\geq c\Lambda\geq cL_j.
\end{equation}
Since $\sqrt\lambda/(\tau+\lambda^2)\leq C\tau^{-3/4}$,
the integrated recent force is $C\sqrt{L_j}$, and its work is bounded by
$\eta P_{ij}+C_\eta Wv^2$ for arbitrary fixed $\eta>0$.
Apply Lemma~\ref{three:lem:refinement} and \eqref{three:radial}
to all radial parts, including $i=j$. Their reference is $CW$ by
\eqref{three:Qpotential} and \eqref{three:Istar}. The own source has no angular
correction. The smooth $H_h$ work costs $CWv$, since its absolute
emitted mass is $CW$. Thus, with angular primitive
$-\delta\sum_{i\ne j}K_{ji}$,
\begin{equation}\label{three:Qclosure}
 |\mathcal C_Q|\leq C(E+\delta)W,\qquad
 -\sum_j\xi_j'\cdot\int U_Q\nabla G_j
 \geq-\mathcal C_Q'-(C\delta+\eta)P-Wr_Q,
 \qquad\int_Ir_Q\to0.
\end{equation}
The fixed number of pairs has been incorporated into $\eta$.

\subsubsection{The exact signed source and all of its endpoints}

Allocate $L_i=5\theta_0S^4e\,Q_i^4/\sum_lQ_l^4$ exactly, so
$\sum_iL_i=L$ and $|L_i|\leq C_NQ_i^4|e|$.
Fix a nonnegative smooth partition on $(0,\infty)$ subordinate to
the annuli $1/2<2^{-\ell}r<2$, and set
$L_{i\ell}(x,\sigma)=
 \varphi_\ell(|x-\xi_i(\sigma)|/\lambda_i(\sigma))L_i(x,\sigma)$.
Thus $\sum_\ell L_{i\ell}=L_i$ almost everywhere, and the sum of
their absolute values is $|L_i|$.
For emission shells $R=2^\ell$ of radius $r=\lambda_iR$, critical
H\"older and \eqref{three:input:point} give
\begin{equation}\label{three:Lmass}
 \int|L_{i\ell}|\leq C\sqrt{\lambda_i}a_{i\ell},\quad
 a_{i\ell}=\begin{cases}
 \min(kR^{5/2},\lambda_i^{1/4}X_iR^{11/4}),&R\leq1,\\
 \min(kR^{-3/2},\lambda_i^{1/4}X_iR^{-1/2}),&R\geq1.
 \end{cases}
\end{equation}
Indeed $Q_i^4\leq C\lambda_i^{-2}(1+R)^{-4}$ and
$\int_{B_r}d^{-1/4}\leq C_Nr^{11/4}$ by summing all translated
poles and rearranging each decreasing singular kernel. The anchored
square-root term supplies the exterior $R^{-1/2}$ bound. Every smaller
pole is retained.

For the own angular part put $(c_\ell,\omega_\ell)=(R,R)$ for
$R\leq1$ and $(R^2,R^{-1})$ for $R\geq1$. Define
\[
 K_{i\ell}=\tfrac23\int\frac{\lambda_i^{5/2}a_{i\ell}^2c_\ell}
                         {(\tau+\lambda_i^2R^2)^{3/2}},\quad
 B_{i\ell}=\int\frac{\lambda_i^{5/2}a_{i\ell}^2c_\ell}
                         {(\tau+\lambda_i^2R^2)^{5/2}}.
\]
Cauchy with $I_i^*$ gives squared force $CWB_{i\ell}$: the extra
square-root ratio is at most $R^{-1}$ for $R\leq1$ and one otherwise.
The exact endpoint is
\[
 K_{i\ell}'=J_{i\ell}-B_{i\ell},\qquad
 J_{i\ell}=\tfrac23\lambda_i^{-1/2}a_{i\ell}^2c_\ell/R^3.
\]
The graph and critical branches of \eqref{three:Lmass}, respectively, give
\begin{equation}\label{three:Lseries}
 \sum_\ell J_{i\ell}/\omega_\ell\leq CX_i^2,
 \qquad\sum_\ell K_{i\ell}/\omega_\ell\leq Ck^2W.
\end{equation}
The four series are $X_i^2\sum_{R\leq1}R^{5/2}$,
$X_i^2\sum_{R\geq1}R^{-1}$, $k^2\sum_{R\leq1}R^2$,
and $k^2\sum_{R\geq1}R^{-2}$.
The envelopes $a_{i\ell}(\sigma)$ need only be measurable. Their
dependence on $X_i(\sigma)$ introduces no time derivative: the
derivative of $K_{i\ell}$ differentiates only its age kernel and
its upper limit.
Since $\sum\omega_\ell<\infty$, Young bounds the entire own work
below by $(\sum K_{i\ell}/\omega_\ell)'-CX_i^2-CWv^2$.
The primitive is the negative of that sum and its full endpoint costs
$o(P)+CWV^2$ by \eqref{three:input:graph} and \eqref{three:input:W}.

For the crossed histories fix $i\ne j$. All the quantities in the
next construction, apart from $\tau=t-\sigma$ and the moving target,
are evaluated at the emission time $\sigma$. Put
\[
 r=\lambda_iR,\quad d_{ij}=|\xi_i-\xi_j|,\quad
 M_{i\ell}=Ck\sqrt{\lambda_i}b_\ell,\qquad
 b_\ell=\begin{cases}R^{5/2},&R\leq1,\\R^{-3/2},&R\geq1,\end{cases}
\]
\[
 \ell_{ji\ell}=(r^2+d_{ij}^2)^{1/2},\qquad
 a_{ji\ell}=\max(\ell_{ji\ell},\lambda_j).
\]
Here $M_{i\ell}$ is an upper bound for the absolute source mass,
not a replacement for the signed emission. Denote spherical
averaging about $\xi_j(\sigma)$ by $\Pi_j$. The angular source is
$L_{i\ell}-\Pi_jL_{i\ell}$; its mass is zero and its absolute first
moment about that center is at most $CM_{i\ell}\ell_{ji\ell}$.

We record estimates that are uniform even when the target lies in the
emission shell. Critical Sobolev smallness gives
\begin{equation}\label{three:cross-shell-local}
 \|L_{i\ell}\|_6\leq A_{i\ell}:=
 Ck\lambda_i^{-2}(1+R)^{-4},\qquad
 A_{i\ell}r^{5/2}\leq CM_{i\ell}.
\end{equation}
If $d_{ij}<8r$, the support lies in $B_{Cr}(\xi_j(\sigma))$.
H\"older's inequality, using
$\||x|^{-2}\|_{6/5,B_{Cr}}\leq Cr^{1/2}$ and
$\||x|^{-1}\|_{6/5,B_{Cr}}\leq Cr^{3/2}$, bounds the Newton
force and potential everywhere by $CM_{i\ell}/r^2$ and
$CM_{i\ell}/r$. The same bounds hold for the spherical average,
since averaging contracts $L^6$ and preserves the containing ball.
At old ages the heat bounds and zero angular mass give the required
decay. If $d_{ij}\geq8r$, recent target displacements are separated
from the shell and its radial average: split at
$\tau=c\ell_{ji\ell}^2$ with a sufficiently small fixed $c$,
and use $|\xi_j(t)-\xi_j(\sigma)|\leq\sqrt{E\tau}$.
The remaining ages use the global heat bounds. In both cases,
\begin{align}
 H_\tau*|L_{i\ell}|(\xi_j(\sigma))
 &\leq\frac{CM_{i\ell}}{\sqrt{\tau+\ell_{ji\ell}^2}},\notag\\
 \left|\nabla H_\tau*(L_{i\ell}-\Pi_jL_{i\ell})
                 (\xi_j(t))\right|
 &\leq\frac{CM_{i\ell}\ell_{ji\ell}}
                    {(\tau+\ell_{ji\ell}^2)^{3/2}}.
 \label{three:cross-shell-force}
\end{align}

To make the radial refinement explicit, choose
$b(\sigma)=\ell_{ji\ell}(\sigma)$ in
Lemma~\ref{three:lem:refinement}, and use the masses
\[
 m_{i\ell j\nu}(\sigma)=\int
 \varphi_\nu(|x-\xi_j(\sigma)|/b(\sigma))
                     |L_{i\ell}(x,\sigma)|\dd x.
\]
If $d_{ij}\geq8r$, only a bounded number of these annuli are
nonempty, all with radius comparable to $d_{ij}$, and their masses
sum to at most $M_{i\ell}$. If $d_{ij}<8r$, writing
$b_\nu=2^\nu b(\sigma)$ gives
$m_{i\ell j\nu}\leq CA_{i\ell}b_\nu^{5/2}$ and
$b_\nu\leq Cr$ for every nonempty annulus. Therefore
\[
 \sum_\nu\frac{m_{i\ell j\nu}}{\sqrt{\tau+b_\nu^2}}
 \leq CA_{i\ell}\sum_{b_\nu\leq Cr}
            \frac{b_\nu^{5/2}}{\sqrt{\tau+b_\nu^2}}
 \leq\frac{CM_{i\ell}}{\sqrt{\tau+r^2}}.
\]
The last geometric sum follows by splitting at $b_\nu=\sqrt\tau$;
it includes arbitrarily small target radii. Together the two cases
bound the radial reference by $CM_{i\ell}/\sqrt{\tau+\ell_{ji\ell}^2}$.
Moreover
\[
 \frac{M_{i\ell}}{\sqrt{\tau+\ell_{ji\ell}^2}}
 \leq Ck\frac{\sqrt{\lambda_i}}{\sqrt{\tau+\lambda_i^2}}
 \begin{cases}b_\ell/R,&R\leq1,\\b_\ell,&R\geq1.\end{cases}
\]
Both shell series converge. Integration and \eqref{three:Istar}
give the total reference $CkW$, including every smaller pole.

Define crossed $K,B$ by the bubble formulas with $m=M_{i\ell}$
and $a=a_{ji\ell}$. Then $\sum K\leq CkW$ and the full upper
endpoints sum to $CkP_{ij}$: for $R\leq1$ one has
$a\geq cR\sqrt{S_{ij}}$, and for $R\geq1$ one has
$a\geq c\sqrt{S_{ij}}$. On
$\{\lambda_j(\sigma)\leq\ell_{ji\ell}(\sigma)\}
 \cup\{\tau\geq\lambda_j(\sigma)^2\}$,
\eqref{three:cross-shell-force} and Cauchy's inequality give squared
integrated force at most $CkW\sum B$. Young's inequality bounds its
work below by $(\sum K)'-CkP_{ij}-CkWv^2$. Here the full $B$
history is used; the good-age selector is not differentiated.

On the complementary recent ages \eqref{three:WP} remains valid even if
the emitting $i$ scale is larger on a tiny shell. Indeed
$\tau<\lambda_j(\sigma)^2$ and small action give
$\lambda_j(\sigma)\asymp L_j=\lambda_j(t)$ and
$\tau\leq CL_j^2$. The emission centers are within
$\ell_{ji\ell}<\lambda_j(\sigma)$, so the present centers are within
$CL_j$. With $\Lambda=\max(\lambda_i(t),L_j)$ this gives
$S_{ij}(t)\leq C\Lambda^2$, independently of the emission scale
$\lambda_i(\sigma)$. The two baseline bounds yield
$WP_{ij}\geq c\Lambda\geq cL_j$, as claimed. The universal force
bound is $CM/(\tau+\lambda_i^2R^2)$, combining the mass heat bound
and the preceding local bound. With $z=\lambda_iR/\sqrt\tau$,
\[
 \frac{\sqrt{\lambda_i}}{\tau+\lambda_i^2R^2}
  =\tau^{-3/4}R^{-1/2}\frac{\sqrt z}{1+z^2}.
\]
The shell bound is therefore $Ck c_\ell^*\tau^{-3/4}$ with
$c_\ell^*=R^2$ for $R\leq1$ and $R^{-2}$ otherwise. Summing and
integrating to $CL_j^2$ gives $Ck\sqrt{L_j}$. By \eqref{three:WP} its
work costs $CkP_{ij}+CkWv^2$. Every recent age is covered.

Apply signed radial transport to the refinement just constructed.
Its reference is $CkW$, hence its primitive is $CEkW$ and its cost
is $CkWv^2$. Both radial upper endpoints are zero for both signs.
The smooth $H_h$ work costs $CkWv$ using the absolute emitted mass.
Adding radial primitives and subtracting
the own weighted and crossed $K$ sums gives
\begin{equation}\label{three:Lclosure}
 |\mathcal C_L|\leq C(Ek+k^2+k)W,\qquad
 -\sum_j\xi_j'\cdot\int U_L\nabla G_j
 \geq-\mathcal C_L'-\eps_*P-Wr_L,
 \quad\sup\eps_*\to0,\quad\int_Ir_L\to0.
\end{equation}
Its divided remainder is bounded by $C(V^2+kv)$.
For $k=0$ the signed source and all its primitives vanish exactly.

\subsection{Positive nonlinear, negative-tail, initial, and exterior sources}

\subsubsection{The positive nonlinear source}

We first prove a uniform bound for every observation point $y$:
\begin{equation}\label{three:Hstatic}
 \sup_y\int\frac{Q_i^4(x)Q_l(x)}{|x-y|}\dd x
                  \leq C\sqrt{\lambda_l/S_{il}}\qquad(i\ne l).
\end{equation}
Scale to $S_{il}=1$ and factor out $\sqrt{\lambda_l}$.
If $\lambda_i$ is bounded below, the remaining product is uniformly
bounded in $L^1\cap L^2$. This includes $\lambda_l\to0$ because
its only new local singularity is $|x-\xi_l|^{-1}$, locally in
$L^2$ in dimension three. Split the Newton kernel at radius one
to bound its potential. If $\lambda_i$ is small, $d_l$ is bounded
below in a fixed small ball about $\xi_i$, since $S_{il}=1$.
There the potential is at most
$C\lambda_i^2\sup_y\int d_i^{-4}|x-y|^{-1}\dd x\leq C$
by decreasing-kernel rearrangement and scaling. Outside this ball
the remaining product has bounded $L^1\cap L^2$ norms as above.
This proves \eqref{three:Hstatic}, also for concentric unequal scales.
Since $R_S\leq C_N\sum_{i\ne l}Q_i^4Q_l$, its endpoint summed
over every target is at most $CP$.

For the convex part choose fixed large $R_0$ and apply
\eqref{three:input:convex} on $|x-\xi_j|\leq R_0\lambda_j$.
Outside that core on $\operatorname{supp}\theta_0$,
$K_j\leq-c/|x-\xi_j|$ and
$T_j=K_j+(C/2)H_h\leq-c'/|x-\xi_j|$.
For the second inequality choose the fixed inner support small
compared with $\sqrt{h_0}$ and use $H_h\leq C/\sqrt{h_0}$.
Here $\theta=1$, so $B_{\rm cvx}$ controls the outside-core part.
Equations \eqref{three:input:graph} and \eqref{three:input:W} give the
upper source endpoint
\begin{equation}\label{three:JH}
 J_H:=\sum_j\int H/|x-\xi_j|
              \leq C(P+B_{\rm cvx})+CWV^2.
\end{equation}
This uses no time-integral bound for $P$.

We next derive the reference for this actual $H$, rather than treating
it as a pointwise positive subsource. At every target $y$,
\begin{equation}\label{three:Labs}
 H_\tau*(Q_i^4|e|)(y)
       \leq Ck\sqrt{\lambda_i}/\sqrt{\tau+\lambda_i^2}.
\end{equation}
For $\tau\geq\lambda_i^2$, use $\|H_\tau\|_\infty\leq C/\sqrt\tau$
and $\int Q_i^4|e|\leq Ck\sqrt{\lambda_i}$.
For shorter ages use $H_\tau\leq N$ and
$\sup_y\|Q_i^4/|x-y|\|_{6/5}\leq C\lambda_i^{-1/2}$.
The latter follows by raising to $6/5$, rearranging decreasing
kernels, and radial integration; the integral converges at both
endpoints and scaling gives the stated power. Hence the Newton mass
of $U_{|L|}$ at every target is $CkW$ by \eqref{three:Istar}.
The tail estimate below is $CW$. The exact identity \eqref{three:sources},
whose other terms are nonnegative, gives
\[
 0\leq U_H\leq u+U_{|L|}+U_{\rm Tail},\qquad
 \sum_j\int U_HG_j\leq CW.
\]
The source $H$ is supported on a fixed bounded set. There
$H_\tau-H_{\tau+h}\geq cH_\tau$ for bounded ages. Moving the
target back to the emitting position costs at most $e^{C\sqrt E}$
by the log-gradient bound. Its complete centered annular reference
is therefore $CW$. Since $H_\tau$ has a positive lower bound on
bounded distances and ages, the same reference bounds its absolute
emitted mass. Apply Lemmas~\ref{three:lem:refinement}
and~\ref{three:lem:transport} to each target.
The angular endpoint is \eqref{three:JH}; the radial upper endpoint is
zero. The smooth $H_h$ work costs $CWv$. The resulting primitive,
the sum of radial primitives minus $\delta K$, satisfies
\begin{equation}\label{three:Hclosure}
 |\mathcal C_H|\leq C(E+\delta)W,\qquad
 -\sum_j\xi_j'\cdot\int U_H\nabla G_j
 \geq-\mathcal C_H'-C\delta(P+B_{\rm cvx})-Wr_H,
 \qquad\int_Ir_H\to0.
\end{equation}
The term $\delta WV^2$ from the full endpoint is in $Wr_H$.

\subsubsection{The negative tail, with its sign retained}

Its source points stay a fixed distance from every target and
$\int\mathrm{Tail}\leq C\sum_i\lambda_i^{5/2}$, since there
$Q_i^5\leq C\lambda_i^{5/2}|x-\xi_i|^{-5}$.
Both $\nabla H_\tau$ and $\nabla H_{\tau+h}$ are uniformly bounded
on this separated region down to age zero, as is their potential
difference. Thus, for
$\lambda_*=\sup_{[t_0,t]}\max_i\lambda_i$,
\[
 \left|\int U_{\rm Tail}\nabla G_j\right|+\int U_{\rm Tail}G_j
 \leq C\lambda_*^2\sum_i\int_{t_0}^t\sqrt{\lambda_i(\sigma)}\dd\sigma
 \leq C\lambda_*^2W.
\]
Because its sign in \eqref{three:sources} is negative, take the work in
absolute value. It costs $CWv=Wr_{\rm Tail}$ with
$\int_Ir_{\rm Tail}\to0$. This also proves the tail reference used
in the preceding subsection.

\subsubsection{The entire positive initial and exterior field}

Put $V_0=U_{\rm ini}+U_{\rm out}$. Positive Duhamel gives
$0\leq V_0\leq u$. Choose $b>0$ so exterior emissions lie outside
$B_{4b}$ and late centers are in $B_{b/4}$. With a fixed cutoff
$\chi_b$ supported on $B_b$ and equal to one on $B_{b/2}$, split
\[
 \nabla G_j=K_j^{\rm sing}+R_j^{\rm sm},\qquad
 K_j^{\rm sing}=\chi_b\nabla N(x-\xi_j(t)).
\]
For every exterior emission point $y$ and all ages,
\begin{equation}\label{three:gausscompare}
 e^{\tau\Delta}|K_j^{\rm sing}|(y)
      \leq C_b e^{\tau\Delta}{\bf1}_{B_{2b}}(y).
\end{equation}
At small ages the numerator is bounded by its uniform $L^1$ norm
times $C\tau^{-3/2}e^{-(|y|-b)^2/(4\tau)}$.
For the denominator integrate on the ball of radius $b/8$ centered
at $3by/(2|y|)$. Its entire distance to $y$ is strictly smaller
than $|y|-b$, so the Gaussian lower bound absorbs the numerator
uniformly for $|y|\geq4b$. For ages bounded below the comparison
has bounded constants. The same inequality holds at every $y$ for
the initial source, whose age is bounded below by the fixed left
buffer: use continuity on bounded $y$ and the preceding distance
comparison at infinity. Tonelli therefore gives
\[
 \int V_0|K_j^{\rm sing}|\leq C_b\int_{B_{2b}}V_0
        \leq C\int uG_j\leq CW,
\]
using the positive lower bound for $G_j$ on $B_{2b}$.
This singular work costs $CWv$.

The smooth complement satisfies
\begin{equation}\label{three:smoothweight}
 |R_j^{\rm sm}|^2\leq C_bG_j\HH_h(x-\xi_j).
\end{equation}
Near the target the singular gradients cancel, leaving
$-\nabla H_h$, whereas the right side has a favorable $r^{-1}$
singularity. Intermediate compact sets use positivity and continuity
uniformly for $h\in[h_0,h_1]$. At infinity
$G_h(r)=\operatorname{erfc}(r/(2\sqrt h))/r
\asymp\sqrt h\,r^{-2}e^{-r^2/(4h)}$; its squared gradient has
exactly the Gaussian exponent $e^{-r^2/(2h)}$ in
\eqref{three:smoothweight}. Weighted Cauchy and Young yield, for every
$\eta_h>0$,
\begin{equation}\label{three:V0closure}
 \sum_j|\xi_j'|\int V_0|R_j^{\rm sm}|
 \leq\eta_h\sum_j\int u\HH_h(x-\xi_j)+C_{\eta_h}Wv^2.
\end{equation}
Any prescribed positive fraction of the reserved heat term absorbs this work.
Only $G_j$ and compact kernels were integrated against $u$; no
global Newton mass was assumed.

\subsection{Countable derivatives with the same causal start}

All derivative identities above are first applied to finite sums of
emission shells and target annuli, with smooth compact truncations in
the emission time and the same start $t_0$. We now justify removing
these truncations. Fix $b$ strictly before the terminal time of the
chart. On $[t_0,b]$ the scales have positive minima, $W$ is bounded,
and the cutoff solution and its parameters are smooth. In particular
$P$, $\sum_iX_i^2$, and $B_{\rm cvx}$ are integrable there. These
bounds may depend on $b$ and on the chart; they are not terminal
integrability estimates.

For an angular history, including a fixed positive weighting of one,
write its exact identity as $K'=J-B$, with $J,B\geq0$ and
$K(t_0)=0$. The endpoint estimates \eqref{three:Lseries},
\eqref{three:JH}, and the bubble and crossed-shell estimates give
\[
 \int_{t_0}^b\sum J<\infty,\qquad
 \int_{t_0}^b\sum B\leq\int_{t_0}^b\sum J<\infty.
\]
For bubble and nonlinear histories the factor $2/3$ is included in
$J$. It follows that $\sum|K'|$ is integrable. The reference bounds
give an integrable majorant for $\sum K$, so the angular primitives
converge in $W^{1,1}([t_0,b])$. For their forces, Cauchy's inequality
uses the same reference and $B$ bounds; the weighted own signed
series also uses $\sum_\ell\omega_\ell<\infty$. The exceptional
recent crossed forces converge absolutely by the summable
coefficients $c_\ell^*$. Thus the angular work converges in
$L^1([t_0,b])$ to the work of the full source.

For the radial histories apply the construction separately to positive
and negative parts and use their nonnegative mass envelopes. Denote
their aggregate reference by $I$. It is bounded by $CW$ (or $CkW$
for the signed linear source). Positivity of $A_E$ and
$A_E'=I|\xi'|^2-J_1/2$ give, first for finite sums and then by
Tonelli,
\[
 \int_{t_0}^b\sum J_1
       \leq2\int_{t_0}^b I|\xi'|^2<\infty.
\]
For each radial annulus, the heat-Newton Hessian gives
\[
 |\nabla V_\sigma(\tau,d_\sigma)|
       \leq Cm|d_\sigma|(\tau+\ell^2)^{-3/2}.
\]
At recent ages the unsmoothed radial Newton potential is constant
in the central hole, and integration of the Gaussian Hessian from
age zero proves the same bound. Small action keeps the whole
observation segment in that hole. Cauchy's inequality and
$|d_\sigma|^2\leq\tau E_\sigma$ consequently give
\[
 \sum_\nu|P_{{\rm rad},\nu}|
       \leq C\sqrt{I\sum_\nu J_{1,\nu}}.
\]
Their work is integrable by Cauchy in time. The heat-age differences
are bounded by $C\sum J_1$ and are also integrable. The formulas
for $D'$ and $A_E'$ now show convergence of the radial primitives
in $W^{1,1}([t_0,b])$, with their stated derivatives and zero upper
endpoints. The tail of the $W^{1,1}$ norm tends to zero by the same
absolute majorants. Noncompact bubble emissions use
\eqref{three:Qpotential}; all signed refinements use
\eqref{three:refinement-reference} and the geometric shell sums.

Replacing $N$ by $G_h$ adds the smooth work already controlled by absolute
emitted masses. The time dependence of $h$ is not differentiated in
this work estimate. Good/bad sets were used only in inequalities
against full nonnegative $B$ histories. Sources, allocations,
selectors, emitting centers, radii, and $X_i(\sigma)$ were never
differentiated. Only local preterminal integrability of $P$ was used
to justify these identities. In the terminal inequalities its
coefficient is absorbed pointwise before integration; neither
$\int^T P$ nor $\int^T P^2$ is assumed finite or uniformly bounded.

\subsection{Finite positive memory and the corrected scalar}

We derive the finite-history surplus to fix its constants and keep the
positive lag as part of $\Phi$. Write $x=-\log s$ and
$A(x)=s^{-1/4}\sum_i\sqrt{\lambda_i(t)}$.
Use the clipped positive emissions from
Lemma~\ref{three:lem:reference}. For each fixed large core radius
$R$, their sum is a subsource of $u^5$ and their total mass is at
least
\[
 (M_Q-\eta_R-Ck)\sum_i\sqrt{\lambda_i(\sigma)},\qquad
 \eta_R=\int_{|z|>R}Q^5(z)\dd z\longrightarrow0.
\]
For lags $y\in[y_0,Y]$, with $0<y_0<Y<\infty$ fixed, the kernel
$H_\tau-H_{\tau+h}$ is smooth on all emitting cores and converges
there, uniformly in the targets, to its value at the origin. The
centers and the radii $R\lambda_i(\sigma)$ tend uniformly to zero.
The same statement for $\HH_{\tau+h}$ includes $y=0$, since
$h\geq h_0$. First choose $R$ large and then the chart late. Positive
Duhamel therefore gives the sharp coefficient $M_Q$ up to an
arbitrarily small fixed relative error, without disjointness of core
balls or a global comparison between $u^5$ and the bubble source.
Combining this fact with \eqref{three:sharpbaseline} gives the
baseline lower kernel with the same $D_N$ as the complete heat loss.
The resulting causal kernels are
\[
 K(y)=e^{5y/4}\{(e^y-1)^{-1/2}-(e^y-1+\kappa)^{-1/2}\},\qquad
 b(y)=\tfrac{1-\kappa}{2}e^{5y/4}(e^y-1+\kappa)^{-3/2}.
\]
Here a convolution means $(k*A)(x)=\int k(y)A(x-y)\dd y$.
The full double heat loss in \eqref{three:input:scalar} is
$(1+o(1))D_N\sum_i\sqrt{\lambda_i}/\sqrt{\kappa s}$.
Since $K,b\geq0$, replace $e^{5y/4}$ by $e^y$ and put $z=e^y-1$:
\[
 \int_0^\infty(b+\tfrac34K)\dd y
 \geq\frac{1-\kappa}{\sqrt\kappa}+\frac32\sqrt\kappa
 =\frac1{\sqrt\kappa}+\frac12\sqrt\kappa.
\]
Here $\int_0^\infty[z^{-1/2}-(z+\kappa)^{-1/2}]\dd z=2\sqrt\kappa$.
This is a strict surplus. Reserve a small positive heat fraction,
cut off the lower lag only in $K$, and cut both upper tails at a fixed
$Y$. Make the sharp coefficient errors small. For small fixed
$0<\gamma<3/4$ the resulting nonnegative $\bar K,\bar b$ satisfy
\[
 J_\gamma=\int_0^Ye^{-\gamma y}
       [\bar b+(3/4-\gamma)\bar K](y)\dd y>c,
 \qquad c=(1+\eta_0)/\sqrt\kappa.
\]
Set $\vartheta=c/J_\gamma<1$ and
\[
 q_*(y)=\vartheta e^{\gamma y}\int_y^Ye^{-\gamma z}
                   [\bar b+(3/4-\gamma)\bar K](z)\dd z.
\]
Then $q_*(0)=c$, $q_*(Y)=0$, and
$q_*'=\gamma q_*-\vartheta[\bar b+(3/4-\gamma)\bar K]$.
For $w=W/(D_Ns^{3/4})$, the resulting inequalities are
$w\geq\bar K*A$ and
$w_x\geq(3/4)w-cA+\bar b*A+$ retained sources.
Integration by parts gives $(q_* *A)_x=cA+q_*' *A$.
Thus $f=w+q_* *A$ satisfies
\[
 f_x\geq\gamma f+(3/4-\gamma)(w-\vartheta\bar K*A)
                   +(1-\vartheta)\bar b*A+\text{retained sources}.
\]
The extra terms are nonnegative. Returning to physical time, with
$\alpha=3/4-\gamma$, proves
\begin{equation}\label{three:Phiscalar}
 \Phi'\geq-\alpha\Phi/s+c_0P+B_{\rm cvx}+B_{\rm ext}
 +\eta_*\sum_j\int u\HH_h(x-\xi_j)
 -\tfrac C2\sum_j\xi_j'\cdot\int u\nabla G_j-\Phi r_0
\end{equation}
for fixed $\eta_*>0$. The center-work coefficient inside $C/2$ is
exactly one. The positive memory is not estimated by $o(W)$.
No comparison between scale values at different times was used.

Insert the exact source identity \eqref{three:sources} into this work.
Equations \eqref{three:Qclosure}, \eqref{three:Lclosure}, and \eqref{three:Hclosure}
are derivatives of precisely
$(C/2)(\mathcal C_Q+\mathcal C_L+\mathcal C_H)$.
Use \eqref{three:V0closure} with $(C/2)\eta_h<\eta_*/2$ and take the
negative tail work in absolute value. Choose the Young parameter
$\eta$ and then angular $\delta$ small enough that all fixed
$(C/2)(C\delta+\eta+C\delta)P$ costs less than $c_0P/2$ and
$(C/2)C\delta B_{\rm cvx}<B_{\rm cvx}/2$.
Make the chart late so $(C/2)\eps_*P<c_0P/2$.
These pointwise absorptions precede time integration. They give
\begin{equation}\label{three:Fbefore}
 F'\geq-\alpha\Phi/s-\Phi r,
 \qquad r\geq0,\quad\int_Ir\to0.
\end{equation}
For the fixed choices made, all divided remainders are bounded by
fixed multiples of $r_0+V^2+v+kv$ and earlier errors already in
$r_0$. Their integrals vanish by \eqref{three:input:action} and
Cauchy--Schwarz. We used $W\leq\Phi$ and no time bound for $P$.

The size estimates give
$|F-\Phi|\leq C_N(E+\delta+k+k^2+Ek)W$.
For prescribed $\eps$, decrease $\delta$ if necessary, then take a
late chart. This yields $|F-\Phi|\leq\eps W\leq\eps\Phi$,
$F>0$, and $\Phi\leq F/(1-\eps)$. Since $\alpha,r\geq0$,
\eqref{three:Fbefore} becomes exactly \eqref{three:E1}, with both denominators
$1-\eps$ as stated.

\subsection{A single buffer and the physical endpoint}

Let $\rho_m=\rho_02^{-m}$, $t_m=T-\rho_m^2$. Use chart $m$
of radius $\rho_m$ on the entire interval $[t_{m-1},t_m]$,
whose normalized clock is $[-4,-1]$. Fix $B>4e^Y+4$ once.
Every Duhamel source and every signed, radial, and angular primitive
in chart $m$ starts at its one normalized time $-B$.
The positive memory at time $-s\in[-4,-1]$ only requests times
$-se^y\in[-4e^Y,-1]$, strictly inside the same buffer. The initial
field has a fixed positive age gap to the main interval. There is
no internal causal restart or interval subdivision.
More explicitly, if $x_0=-\log(T-t_0)$, define the positive
convolution on the whole causal buffer by
\[
 M(t)=D_Ns^{3/4}\int_0^{\min(Y,x-x_0)}q_*(y)A(x-y)\dd y.
\]
It is zero at the same starting time $t_0$ and never requests an
earlier value. On the main slab $x-x_0\geq\log(B/4)>Y$, so this
causal definition equals precisely the full positive-memory term in
$\Phi$. Its differentiation there consequently has no extra
left-buffer endpoint. Thus the positive history also has a literal
common-start realization, in addition to being contained in the buffer.

Under $x=\rho z$, $t-T=\rho^2\tau$, $u=\rho^{-1/2}U$,
$\lambda=\rho\lambda_c$, and $\xi=\rho\xi_c$, all baseline
terms have degree $3/2$. The memory factor has degree $1+1/2=3/2$.
A source mass has degree $1/2$, an age integral degree $2$, and a
Newton kernel degree $-1$, so radial differences have degree $3/2$;
$E_\sigma$ is dimensionless. The angular integral
$ma^2(\tau+a^2)^{-3/2}\dd\sigma$ has degree $1/2+2-3+2=3/2$.
For the own linear integral its degree is $5/2-3+2=3/2$:
$\lambda_i^{1/4}X_i$ and $a_{i\ell}$ are dimensionless. Thus
the corrected observable $F$ has physical degree $3/2$.

Adjacent physical compact-gauge parameters agree exactly up to
permutation on their overlap. To recall this interface, cut both
actual fields to a common smaller physical neighborhood. Their
bubble sums differ by $o(1)$ in $\dot H^1$. In each bubble frame
there is exactly one matching bubble from the other sum, while
separation removes all others; matching parameters have relative
error $o(1)$. All compact mask supports eventually lie in the common
neighborhood. The matched parameters therefore solve the identical
compact equations for the identical actual field. Uniform local
implicit uniqueness makes the parameters exactly equal.

The physical $h=\kappa(T-t)$ is common. Fixed baseline cutoff
changes have relative $o(1)$ size by the fast $R_i$ tails
and positive baseline estimate. The positive memory uses identical
physical scales throughout its lag interval at the boundary, all
contained in both buffers, so that memory agrees exactly. Since
it is nonnegative and $W\leq\Phi$, the baseline error is relative
$o(1)$ for $\Phi$ as well. In physical units,
$\Phi^{m+1}(t_m)=\Phi^m(t_m)(1+o(1))$.
Although the signed primitives in adjacent charts can have different
causal starts, their sizes suffice:
\[
 F^{m+1}(t_m)\geq(1-\eps)\Phi^{m+1}(t_m)
    \geq\frac{1-\eps}{1+\eps}(1-o(1))F^m(t_m).
\]
Consequently there is exactly one boundary loss
\begin{equation}\label{three:boundary}
 j_m\leq j+o(1),\qquad j=\log\frac{1+\eps}{1-\eps}.
\end{equation}
No signed history was reset within an interval and the positive
lag was not treated as a negligible correction.

The normalized baseline is bounded (indeed it tends to
zero). Normalized scales are bounded on the fixed buffer, $q_*$ is
fixed and integrable, and $1\leq s\leq4$ on the main interval.
Thus the normalized memory is bounded. The corrections are bounded
by $\eps\Phi$. Thus the physical endpoint satisfies
\begin{equation}\label{three:endpoint}
 0<F_m:=F^m(t_m)\leq M\rho_m^{3/2},
 \qquad F_m=\rho_m^{3/2}O(1).
\end{equation}
Only this upper estimate is used.

The left side of \eqref{three:E2} at $\eps=0$ is
$(3/2-2\gamma)\log2<(3/2)\log2$. Continuity gives the strict
choice. More explicitly, for $\eps\leq1/2$ its excess over that
value is at most $(3\log2+4)\eps$; hence any
\[
 0<\eps<\min\{1/2,\;2\gamma\log2/(3\log2+4)\}
\]
satisfies \eqref{three:E2}. Integrate \eqref{three:E1} on the next full dyadic
interval and apply \eqref{three:boundary} once:
\[
 \log F_{m+1}-\log F_m
 \geq-\frac{2(3/4-\gamma)}{1-\eps}\log2-j-o(1),
\]
since $\int_{t_m}^{t_{m+1}}(T-t)^{-1}\dd t=2\log2$ and
the divided remainder has integral $o(1)$. Ces\`aro summation gives
\[
 \liminf_m\frac{\log F_m}{m}
 \geq-\frac{2(3/4-\gamma)}{1-\eps}\log2-j
 >-\tfrac32\log2.
\]
But \eqref{three:endpoint} gives
$\limsup_m m^{-1}\log F_m\leq-(3/2)\log2$, a contradiction.
Vanishing slab errors and relative $o(1)$ boundary errors contribute
$o(m)$; no summability assumption is needed.

For $N=1$, $P=0$ and all crossed constructions are empty. No step
divides by $P$. Own bubble radial transport, the own linear graph
endpoint, and the convexity and heat estimates remain. The same $\Phi$,
$F$, common buffer, one boundary loss, and strict degree-$3/2$
comparison apply. This proves Theorem~\ref{three:thm:closure}.

\section{Uniform inverses and radial threshold estimates in dimension four}\label{sec:four-analytic}
The four-dimensional terminal argument requires two analytic constructions.
The first separates the error into a constrained static response and a
dynamic response whose translation momentum can be estimated at every
radius. The second constructs a quadratic scalar correction from two
radial heat flows. These constructions address different difficulties:
the error has an inverse-square tail and need not belong to $L^2$, while
the radial linearized operator has a zero resonance.

We first establish the compact chart and the weighted Laplacian
estimates, then the bordered inverse and the arbitrary-radius momentum
bound. The final subsection supplies the heat-product estimate used in
Section~\ref{sec:four}. Appendices~\ref{app:contour}--\ref{app:source}
give the associated contour, outgoing-solution, and source-kernel
constructions. All estimates concern a fixed finite number of cores;
uniformity refers to their relative scales and locations.

Throughout this section $n=4$ and
\[
 \begin{gathered}
 Q(z)=\frac{\sqrt8}{1+|z|^2},\qquad
 Q_j(x)=\lambda_j^{-1}Q((x-\xi_j)/\lambda_j),\\
 d_j=(\lambda_j^2+|x-\xi_j|^2)^{1/2},\qquad
 d=\min_jd_j,\qquad S=\sum_jQ_j.
 \end{gathered}
\]
Fix $N<\infty$. For $i\ne j$ put
\[
 R_{ij}=(\lambda_i^2+\lambda_j^2+|\xi_i-\xi_j|^2)^{1/2},
 \quad \zeta_{ij}=\lambda_i\lambda_j/R_{ij}^2,\quad
 P=\sum_{i<j}\frac{\lambda_i+\lambda_j}{R_{ij}^2},\quad
 Z_*=\sum_{i<j}\zeta_{ij},\quad \Lambda_0=\sum_j\lambda_j.
\]
Thus $R_{ij}$ is a length in the coordinates of the current chart,
whereas $D_{ij}=\zeta_{ij}^{-1}$ is dimensionless. We use
$R_{jj}=\lambda_j$ only for the diagonal weighted estimates below.
Separation means $\zeta_*=\max_{i\ne j}\zeta_{ij}\to0$.
For $N=1$ all these pair expressions are zero. Constants below depend
only on $N$ and fixed tests, unless an additional dependence is explicitly
shown. They do not depend on a scale ratio or a collision distance.

Let $Z_0=Q+z\cdot\nabla Q$ and $Z_a=\partial_aQ$, $1\leq a\leq4$.
Fix the smooth compact scale and translation tests $\psi_a$ of
Proposition~\ref{cap:n4},
where $\psi_0$ is radial, the other four are odd, and
\[
 m=\int\psi_0\ne0,\qquad
 M_{ab}=\int\psi_aZ_b
 \quad\hbox{is invertible}.
\]
Their physical versions are
\[
 \psi_{j,a}(x)=\lambda_j^{-3}\psi_a((x-\xi_j)/\lambda_j).
\]
The constraints throughout are $\ip{f}{\psi_{j,a}}=0$. In the final
subsection the scale test is the particular $\psi_0$ of
\eqref{cap:n4tests}; the same test is used in the scalar correction.

A captured field has $g=\chi u=S+e$ with $\chi$ smooth and
compactly supported. At each fixed preterminal time, $g$ is smooth,
$e\in\D(\R^4)$, $\Delta e\in L^2$, and
\[
 e=-S=O(|x|^{-2}),\quad \nabla e=O(|x|^{-3}),\quad
 \Delta e=\sum_jQ_j^3=O(|x|^{-6})
\]
outside a ball. In particular, a global $L^2$ hypothesis on $e$ is neither
available nor needed. The exact source is
\[
 A=(\chi-\chi^3)u^3-2\nabla\chi\cdot\nabla u-(\Delta\chi)u,\qquad
 g_t=\Delta g+g^3+A.
\]

\subsection{Relative parameters and physical velocities}

The implicit construction measures parameter changes relative to each
core scale. Differentiating in time instead gives physical velocities.
The corresponding matrices have different off-diagonal behavior when
one core is much smaller than another, so their inverses must be
established separately.

\begin{theorem}[Both chart inverses]\label{foura:thm:chart}
For all sufficiently separated configurations, both the relative chart
matrix and the physical velocity matrix in the fixed compact tests have
uniform inverses. A small $\D$ remainder preserves these inverses. In
particular differentiating the compact constraints gives
\[
 \sum_j(|\lambda_j'|+|\xi_j'|)\leq C_N\|g_t\|_2.
\]
\end{theorem}
\begin{proof}
After multiplying physical row $(i,a)$ by $\lambda_i$, the tangent
coefficient from core $j$ is, apart from a fixed choice of signs,
\[
 C_{ij}^{ab}=s^{-2}\int Z_b((z-b_{ij})/s)\psi_a(z)\dd z,\qquad
 s=\lambda_j/\lambda_i,\quad b_{ij}=(\xi_j-\xi_i)/\lambda_i.
\]
If $s\to\infty$, boundedness of $Z_b$ gives $O(s^{-2})$.
For $s$ in a fixed compact subset of $(0,\infty)$, separation forces
$|b_{ij}|\to\infty$, so the coefficient vanishes.
For $s\to0$,
\[
 |s^{-2}Z_0((z-b)/s)|\leq C(s^2+|z-b|^2)^{-1},\qquad
 |s^{-2}Z_a((z-b)/s)|\leq Cs(s^2+|z-b|^2)^{-3/2}.
\]
Integration over a fixed compact set in four dimensions bounds the
first expression uniformly and makes the second $O(s)$. These estimates
are uniform in $b$: translate the integrable radial majorant to maximize
its integral over a containing ball.

The relative coefficient is $sC_{ij}^{ab}$; it tends to zero in all
three cases. Hence the relative matrix is its fixed invertible block
diagonal plus $o(1)$.

The physical matrix requires a different argument. From any contrary
sequence extract every pairwise scale ratio in $[0,\infty]$. Indices
with finite positive relative ratios form equivalence classes. Order
these finitely many classes by increasing scale. The bounded entries
admit a further subsequential limit. Entries from a larger-scale column
to a smaller-scale row vanish, as do off-diagonal entries within each
class. The limit is block lower triangular, with diagonal copies of
$M$ and all other entries bounded. Its determinant is $(\det M)^N\ne0$.
This contradicts a sequence of unbounded inverse norms. This extraction
proves existence of a single separation threshold and constant for
all configurations; it places no hierarchy assumption on the
configuration.

The differentiated test contributes only to its own parameter block.
After multiplying its row by $\lambda_i$, Sobolev duality bounds this
block by $C\|e\|_{\D}$: its tests are a fixed test, its first
derivatives, and its dilation derivative, all in $L^{4/3}$. The
right side has size at most $C\|g_t\|_2$, since
$\lambda_i\|\psi_{i,a}\|_2$ is fixed. Absorb the small remainder
matrix. Local implicit uniqueness uses the relative matrix and its
uniformly bounded relative derivatives. The two matrices have thus
been used for their respective purposes.
\end{proof}

\subsection{Anchored potentials and capped Laplacian estimates}

At the four-dimensional $L^2$ Poisson endpoint, a Newton potential is
defined only after a constant is fixed. The nonzero mean of the compact
scale test provides that constant. The source must also be split before
the weighted estimate is applied: the weight near smaller cores and its
constant cap require compatible, but different, Poisson constructions.

Set
\[
 \begin{gathered}\rho_i=d^{3/2}d_i^{-1/2},\quad w_i=\min(\lambda_i,\rho_i),\quad
 a_{ij}=\lambda_j^{3/2}R_{ij}^{-1/2},\\
 \widehat a_{ij}=\min(\lambda_i,a_{ij}),\quad
 X_i(f)=\|\sqrt{w_i}\Delta f\|_2.\end{gathered}
\]
The domain for the remainder is $\D\cap\{f:\Delta f\in L^2\}$.
For a fixed positive-scale configuration $w_i$ is bounded above and
below by positive constants depending on that configuration. It is
therefore legitimate to use the $L^2$ Poisson construction for each
fixed configuration; all estimates proved below are uniform.

\begin{lemma}[Dyadic potential estimates]\label{foura:lem:raw}
For $0<\beta<a<4$, $b\geq0$, $a+b<4$,
\[
 I_\beta(d^{-a}d_i^{-b})(x)\leq C_{N,a,b,\beta}
 d(x)^{\beta-a}d_i(x)^{-b}.
\]
Consequently
\[
 \|\sqrt{\rho_i}d^{-2}\N F\|_2+
 \|\sqrt{\rho_i}d^{-1}\nabla\N F\|_2+
 \|\sqrt{\rho_i}S\N F\|_4
 \leq C_N\|\sqrt{\rho_i}F\|_2.
\]
\end{lemma}
\begin{proof}
The ball mass used in the dyadic sum is
\[
 \int_{B_R(x)}d^{-a}d_i^{-b}
 \leq C_NR^{4-a}(d_i(x)+R)^{-b}\qquad(R\geq d(x)/2).
\]
If $R<d_i(x)/2$, freeze $d_i$ and bound $d^{-a}$ by the sum of
the $N$ translated singular powers. Otherwise apply H\"older to each
product, with exponents $(a+b)/a,(a+b)/b$. The required radial
power is $a+b<4$. On $R<d(x)/2$ both distance functions are
comparable to their values at $x$. Multiplication by $R^{\beta-4}$
and summation gives the displayed potential estimate, because
$\beta<a$. A positive quarter-power of $d_i(y)$ is handled by
$d_i(y)^{1/4}\leq C(d_i(x)^{1/4}+|x-y|^{1/4})$.

For the Newton kernel conjugated to unweighted $L^2$, use Schur's
function $h=d^{-2}$. The row and column estimates are exactly
\[
 I_2(d^{-11/4}d_i^{1/4})\leq Cd^{-3/4}d_i^{1/4},\qquad
 I_2(d^{-13/4}d_i^{-1/4})\leq Cd^{-5/4}d_i^{-1/4}.
\]
For the gradient replace $I_2$ by $I_1$; the respective source
powers are $(-11/4,1/4)$ and $(-9/4,-1/4)$. All inequalities
are strictly within the integrable exponent ranges just proved.
Finally $S\leq C_N/d$, $|\nabla S|\leq C_NS/d$, and
$|\nabla\rho_i|\leq C_N\rho_i/d$ almost everywhere.
Apply ordinary Sobolev to $\sqrt{\rho_i}S\N F$.
One may smooth the minimum and pass monotonically, or use its
Lipschitz weak derivative. Compact smooth sources are dense in the
weighted source space; the first two targets give local distributional
convergence and define the raw Newton representative.
\end{proof}

Let
\[
 \vartheta_j(x)=m^{-1}\lambda_j^{-4}
 \psi_0((x-\xi_j)/\lambda_j),\qquad \int\vartheta_j=1.
\]
The sign of $\vartheta_j$ is unrestricted.

\begin{lemma}[A single anchored representative]\label{foura:lem:anchor}
The operator
\[
 {\cal A}_jF=\N F-\ip{\N F}{\vartheta_j}
\]
has compatible distributional definitions on
$L^2(\rho_i\,dx)$ and $L^2(dx)$. On the latter it is the unique
solution with $D^2{\cal A}_jF\in L^2$, $\nabla{\cal A}_jF\in L^4$,
and $\ip{{\cal A}_jF}{\vartheta_j}=0$. Uniformly,
\[
 \|\sqrt{\rho_i}Q_j^2{\cal A}_jF\|_2+
 \|\sqrt{\rho_i}Q_j{\cal A}_jF\|_4
 \leq C_N\|\sqrt{\rho_i}F\|_2,
\]
\[
 \|Q_j^2{\cal A}_jF\|_2+\|Q_j{\cal A}_jF\|_4\leq C\|F\|_2.
\]
The two $L^2$ potential targets outside $d_j>R\lambda_j$ gain
respectively $C(R^{-2}+R^{-5/4})$ for the raw source norm and
$CR^{-2}(1+\log R)$ for the constant source norm.
\end{lemma}
\begin{proof}
Smooth compactness gives $|\N\vartheta_j|\leq Cd_j^{-2}$. Shells
about $\xi_j$ and $\int_{B_r(\xi_j)}d^{-3/2}\leq C_Nr^{5/2}$
give
\[
 \int \frac{|\N\vartheta_j|^2}{\rho_i}\leq
 C_N\lambda_j^{-3/2}R_{ij}^{1/2}=C_Na_{ij}^{-1}.
\]
Indeed a shell of radius $r\geq\lambda_j$ costs at most
$Cr^{-3/2}(R_{ij}+r)^{1/2}$, and the geometric sum is dominated
by its first shell. Conversely the ball estimate
\[
 \int_{B_r(\xi_j)}d_i^{-b}\leq Cr^4(R_{ij}+r)^{-b},
 \qquad 0<b<4,\quad r\geq\lambda_j,
\]
implies
\[
 \|\sqrt{\rho_i}Q_j^2\|_2+
 \|\sqrt{\rho_i}Q_j\|_4\leq C_N\sqrt{a_{ij}}.
\]
Use $\rho_iQ_j^4\leq C\lambda_j^4d_j^{-13/2}d_i^{-1/2}$
and $\rho_i^2Q_j^4\leq C\lambda_j^4d_j^{-5}d_i^{-1}$.
The first squared target beyond $R\lambda_j$ gains $R^{-5/2}$.
Thus the mean correction and its tail are controlled by reciprocal factors
$a_{ij}^{-1/2}$ and $a_{ij}^{1/2}$. The uncorrected tail gains
$R^{-2}$ from $Q_j^2d^2\leq CR^{-2}$.

For an $L^2$ source, the homogeneous estimates
$\|D^2\N F\|_2+\|\nabla\N F\|_4\leq C\|F\|_2$,
followed by subtraction of the fixed normalized mean, construct a
locally $W^{2,2}$ representative. A harmonic difference with gradient
in $L^4$ is constant by expanding-ball mean values on its derivatives;
its normalized mean is zero. In the $j$ frame, Poincar\'e on a fixed
ball controls the mean, while doubled-ball telescoping gives
\[
 \|{\cal A}_jF(\xi_j+\lambda_j\cdot)\|_{L^p(B_R)}
 \leq C_pR^{4/p}(1+\log R)\|F\|_2,\qquad p=2,4.
\]
Multiplication by the $r^{-4}$ or $r^{-2}$ bubble tails proves
the constant-source targets and their tail.

On the intersection of the two source spaces approximate by the
same compact smooth sources in the sum of both norms. The raw
construction and the anchored $L^2$ construction converge locally,
and their means converge by the reciprocal estimate above.
Their limits are identical distributions. This verifies compatibility,
including on the algebraic sum of the source spaces.
\end{proof}

\begin{theorem}[Capped targets and core targets]\label{foura:thm:targets}
If $f\in\D$, $\Delta f\in L^2$, and all scale constraints hold, then
\[
 \|\sqrt{w_i}S^2f\|_2+\|\sqrt{w_i}Sf\|_4\leq C_NX_i(f),
\]
\[
 \|\one_{d_j>R\lambda_j}\sqrt{w_i}Q_j^2f\|_2
 \leq C_N\omega(R)X_i(f),\quad
 \omega(R)=R^{-5/4}+R^{-2}(1+\log R).
\]
For fixed $R_0$ and $t_i=\lambda_i^{-2}\one_{|x-\xi_i|<R_0\lambda_i}$,
\[
 \|\sqrt{St_i}f\|_2+\|\sqrt{t_i}f\|_{8/3}
 \leq C_{N,R_0}X_i(f).
\]
\end{theorem}
\begin{proof}
For $F=-\Delta f$, split $F_1=F\one_{\rho_i\leq\lambda_i}$,
$F_2=F\one_{\rho_i>\lambda_i}$. Since $\nabla f\in L^4$ and the
compact scale constraint fixes its mean, uniqueness in
Lemma~\ref{foura:lem:anchor} gives the exact identity
\[
 f={\cal A}_jF_1+{\cal A}_jF_2
\]
for every $j$. Apply the raw estimate to the first term and the
constant estimate to the second. The total source norm is at most
$\sqrt2 X_i(f)$. Summing finitely many targets proves the first
two assertions. Neither source branch has been assigned a false
vanishing moment.

For the core use ${\cal A}_i$ on both branches. There $d_i\asymp\lambda_i$
and $St_i\leq C\rho_i d^{-4}$. In addition, the raw first-order
Sobolev estimate gives
$\|d^{-1/4}d_i^{-1/4}\N F\|_4\leq C\|\sqrt{\rho_i}F\|_2$.
H\"older on the core with exponents $4,8$ gives
$\lambda_i^{-1}\|\N F\|_{8/3,\mathrm{core}}
\leq C\|\sqrt{\rho_i}F\|_2$, since the compensating $L^8$
factor $d^{1/4}d_i^{1/4}$ has norm $O(\lambda_i)$.
The constant field has norm $O(\sqrt{\lambda_i})$ in both targets,
and the mean correction is $O(\lambda_i^{-1/2})$ times the
raw source norm. For the constant branch, anchored local $W^{2,2}$
gives core $L^4$ and $L^{8/3}$ norms at most
$C\lambda_i\|F\|_2$ and $C\lambda_i^{3/2}\|F\|_2$.
Also $\|S\|_{2,\mathrm{core}}\leq C_N\lambda_i$.
The same exact source split now proves both core assertions.
\end{proof}

The next two lemmas describe the limits needed in a uniform inverse
argument. Smaller cores may remain as punctures in a rescaled frame.
The weight records every such puncture; local compactness and the
limiting kernel classification must therefore be proved on full balls.

\begin{lemma}[Limits of the normalized weights]\label{foura:lem:weights}
In frame $j$, put
\[
 s_l=\lambda_l/\lambda_j,\ b_l=(\xi_l-\xi_j)/\lambda_j,\quad
 \delta=\min_l(s_l^2+|z-b_l|^2)^{1/2},\quad
 W_j=w_i(\xi_j+\lambda_jz)/\widehat a_{ij}.
\]
On $B_R$, uniformly for every configuration,
\[
 c_R\min(1,\delta^{3/2})\leq W_j\leq C_R,\qquad
 \int_{B_R}W_j^{-r/(2-r)}\leq C_{N,R,r}\quad(1<r<16/11).
\]
For separated sequences, after extraction
\[
 \delta\longrightarrow\delta_\infty=
 \min\{\sqrt{1+|z|^2},\,|z-p|:p\in{\cal P}\}
\]
locally uniformly, where ${\cal P}$ is finite. If $i=j$, the limiting
weight is
$\min(1,\delta_\infty^{3/2}(1+|z|^2)^{-1/4})$.
If $i\ne j$ and $R_{ij}/\lambda_j$ is bounded, the limit is one
off ${\cal P}$. In the remaining case set $c=\lim\lambda_i/a_{ij}$.
The possible limits off ${\cal P}$ are
\[
 1\ (c=0),\qquad
 \frac{\min(c,\delta_\infty^{3/2})}{\min(c,1)}
 \ (0<c<\infty),\qquad
 \delta_\infty^{3/2}\ (c=\infty).
\]
Each limiting weight is at least one outside a sufficiently large
ball, which may depend on its finite limiting punctures.
\end{lemma}
\begin{proof}
For $i\ne j$, write $A=R_{ij}/\lambda_j$, $\delta_i=(s_i^2+|z-b_i|^2)^{1/2}$.
The exact formula is
\[
 W_j=\frac{\min(c_n,\delta^{3/2}(A/\delta_i)^{1/2})}
 {\min(c_n,1)},\qquad c_n=s_i\sqrt A.
\]
On $B_R$, $\delta_i\leq C_RA$. This proves the lower bound.
If $c_n\leq1$, the upper bound is one. Otherwise either $A$ is
large and $\delta_i\asymp A$, or $A\leq2(R+1)$ and
$\delta\leq\delta_i$ bounds the raw branch by $\delta\sqrt A$.
The inverse power is bounded by a finite sum of translated powers
of exponent $3r/[2(2-r)]<4$, proving its integrability.

Extract all $s_l,b_l$. A comparable non-own scale has escaping
center by separation; a large scale disappears from the minimum.
Only small scales at finite centers survive as $|z-p|$.
For bounded $A$ and $i\ne j$, separation forces $s_i\to0$, so
the cap dominates off the finite punctures. For $A\to\infty$,
$\delta_i/A\to1$ locally uniformly and the exact formula gives the
three cases. The diagonal formula follows directly. Finally
$\delta_\infty\asymp |z|$ at infinity. This proves the exterior
lower bound without demanding a uniform location for the punctures.
\end{proof}

\begin{lemma}[The critical limiting kernel]\label{foura:lem:kernel}
A distributional solution of $(\Delta+3Q^2)h=0$ on $\R^4$ with
$h\in L^q_{\rm loc}$ for some $q>1$ and $\Delta h\in L^2$ is a
linear combination of $Z_0,\ldots,Z_4$.
\end{lemma}
\begin{proof}
Elliptic bootstrapping makes $h$ smooth. A degree-$l$ spherical
coefficient solves
\[
 u''+3r^{-1}u'-l(l+2)r^{-2}u+24(1+r^2)^{-2}u=0.
\]
Regularity at zero gives a one-dimensional regular solution space.
For $l=0,1$ its solutions are the stated tangents. At infinity for
$l\geq2$ the two leading behaviors are $r^l$ and $r^{-l-2}$.
This follows from the regular-singular equation after $t=1/r$;
the possible logarithm is a lower-order multiple of the decaying
solution. A nonzero growing coefficient would give a spherical
coefficient of $\Delta h$ asymptotic to $-24Ar^{l-4}$.
Its squared radial integral is $\int^\infty r^{2l-5}\dd r$.
It diverges already logarithmically for $l=2$.
If that coefficient is zero, the individual mode belongs to $\D$.
The stereographic conformal identity transforms the equation to
$(-\Delta_{S^4}-4)v=0$ in $H^1(S^4)$. A point has zero
$H^1$ capacity, so no missing pole condition occurs. The eigenvalue
$4$ eigenspace consists of the five coordinate functions, whose
Euclidean angular degrees are zero and one. Thus the degree-$l$
mode is zero for $l\geq2$. Completeness on each sphere finishes the
proof. The square-integrable Laplacian, rather than an assumed global
$\D$ norm, excludes the growing angular modes.
\end{proof}

\begin{theorem}[Uniform capped and constant inverses]\label{foura:thm:inverse}
There exist $\varepsilon_N,C_N>0$ such that, if
$\zeta_*\leq\varepsilon_N$, all constrained
$f\in\D$, $\Delta f\in L^2$, satisfy
\[
 X_i(f)\leq C_N\|\sqrt{w_i}(\Delta+3S^2)f\|_2,\qquad
 \|\Delta f\|_2\leq C_N\|(\Delta+3S^2)f\|_2.
\]
There is no separation requirement for $N=1$.
\end{theorem}
\begin{proof}
Normalize a contrary sequence by $X_i(f)=1$ and residual tending
to zero; fix $i$ after extraction. In every frame set
$F_j(z)=\sqrt{\widehat a_{ij}}f(\xi_j+\lambda_jz)$.
The scaled weighted Laplacian norm is one, and the own weighted
potential norm is bounded by Theorem~\ref{foura:thm:targets}.
Lemma~\ref{foura:lem:weights} therefore bounds $F_j,\Delta F_j$ in
$L^r_{\rm loc}$ for every $1<r<16/11$. Choose $r>4/3$.
Interior estimates and Rellich give strong $L^q_{\rm loc}$
convergence for some $q>4$, on full balls including punctures.

Every other normalized squared bubble tends to zero in local
$L^p$, $1<p<2$: a small scale has norm $O(s^{4/p-2})$,
a large scale vanishes uniformly, and an escaping center uses
$s/(s^2+|z-b|^2)\leq(2|z-b|)^{-1}$. Finite sums handle
cross potentials. H\"older with $1/p+1/q<1$ passes the entire
equation through each puncture. The limit solves
$(\Delta+3Q^2)F_{j,*}=0$ and satisfies all compact constraints.

On compact sets avoiding ${\cal P}$, weak lower semicontinuity
with the uniformly convergent positive weights gives
$\int W_{j,\infty}|\Delta F_{j,*}|^2\leq1$.
Exhaust those sets and use the exterior lower bound of
Lemma~\ref{foura:lem:weights}. The limit has square-integrable Laplacian
outside a ball, and is smooth inside it by the equation.
Lemma~\ref{foura:lem:kernel} and the unchanged matrix $M$ give $F_{j,*}=0$.
On fixed balls the own potential norms now vanish by strong local
convergence and the uniform upper weight bound. Outside them the
uniform $\omega(R)$ tail in Theorem~\ref{foura:thm:targets} applies.
Thus $\|\sqrt{w_i}S^2f\|_2\to0$, contradicting the normalized
Laplacian and vanishing residual. For constant weight the same
proof uses the constant-source targets; global $\Delta F_{j,*}\in L^2$
then follows directly by exhaustion. This sequential contradiction
establishes uniform constants, including $N=1$.
\end{proof}

\subsection{The nonlinear source and translation test}

We now apply the inverse estimates to the cutoff equation. The
nonlinear remainder is controlled in the capped norm by smallness in
$\dot H^1$; its nonnegativity will later supply a favorable scalar term.
The translation test below decays faster than the Newton tail and is
estimated by the same capped norm.

\begin{proposition}[Capped nonlinear estimate and translation test]\label{foura:prop:budget}
Let $g=S+e\geq0$ satisfy the exact cutoff equation and constraints.
Set $k=\|\nabla e\|_2$, $V=\|g_t\|_2+\|A\|_2$. For small
$k,\zeta_*$,
\[
 \sum_iX_i(e)^2\leq C_N(\Lambda_0V^2+\zeta_*P),\qquad
 \|\Delta e\|_2+\|3S^2e\|_2\leq C_N(V+P).
\]
For $Y_i=2\sqrt8\,\lambda_i^2d_i^{-4}$,
\[
 \left|\int e\nabla Y_i\right|\leq C_N\sqrt{\lambda_i}X_i(e).
\]
Also, with the core $t_i$ of Theorem~\ref{foura:thm:targets},
\[
 C_S=(S+e)^3-S^3-3S^2e\geq0,\qquad
 \int t_iC_S\leq C_{N,R_0}(1+k)X_i(e)^2.
\]
\end{proposition}
\begin{proof}
The exact equation is
\[
 (\Delta+3S^2)e=g_t-A-R_S-C_S,\qquad R_S=S^3-\sum_jQ_j^3.
\]
The quadratic error is at most
$C\|e\|_4\|\sqrt{w_i}Se\|_4\leq CkX_i$.
The heat identity and its maximal-function bound give
\[
 |e|\leq Ct^{-1/2}\|e\|_4+Ct\,{\cal M}(\Delta e),\qquad
 |e|^3\leq Ck^2{\cal M}(\Delta e).
\]
The weight $d_j^{3/2}d_i^{-1/2}$ has a uniform $A_{3/2}$
constant: on a ball of radius $R$, its mean is at most
$C(d_j(x)+R)^{3/2}(d_i(x)+R)^{-1/2}$ and the mean of
its inverse square is at most the inverse square of this expression
times a constant. The only singular powers are $3$ and $1/2$,
both below four. The minimum of finitely many $A_p$ weights,
including the constant cap, has a controlled $A_p$ constant:
bound its reciprocal power by the sum of reciprocal powers.
Weighted weak type at $3/2$, followed by interpolation with
$L^\infty$, yields maximal boundedness on $L^2(w_i\,dx)$.
Thus the cubic term is at most $Ck^2X_i$ and is absorbed.

Since $w_i\leq d$ and $R_S^2\leq C_N\sum_{j\ne l}Q_j^4Q_l^2$,
split a pair into $d_l\geq cR_{jl}$ and its complement.
The first region uses $d\leq d_j$, $\int d_j^{-7}=C\lambda_j^{-3}$;
the second uses $d_j\geq c'R_{jl}$, $d\leq d_l$, and
$\int_{d_l<CR_{jl}}d_l^{-3}\leq CR_{jl}$.
The sum is at most
$C\lambda_j\lambda_l(\lambda_j+\lambda_l)/R_{jl}^4$.
This proves the capped budget after summing over the fixed $N$.
For constant weight the same split gives
$\|Q_j^2Q_l\|_2\leq C(\lambda_j+\lambda_l)/R_{jl}^2$;
the borderline complementary logarithm is controlled by
$b^2(1+|\log b|)$, $b=\lambda_l/R_{jl}\leq1$.
Apply the constant inverse.

For the fast test let $V_i=\N\nabla Y_i$. The radial Newton formula
gives
$|V_i|\leq C\lambda_i^2d_i^{-3}[1+\log(d_i/\lambda_i)]$.
The cap contribution to $\int|V_i|^2/w_i$ is $O(\lambda_i)$.
On a shell $d_i\asymp R\geq\lambda_i$, the raw contribution is
at most $C_N\lambda_i^4R^{-3}[1+\log(R/\lambda_i)]^2$,
by $\int_{B_{CR}}d^{-3/2}\leq C_NR^{5/2}$.
Its geometric sum is $O(\lambda_i)$. Weighted Newton duality
proves the fast estimate. It requires no $L^2$ norm of $e$.
Finally $C_S=e^2(3S+e)\geq0$ since $e\geq-S$, and
$C_S\leq3Se^2+|e|^3$. Apply the two core targets and
$\int t_i|e|^3\leq\|e\|_4\|\sqrt{t_i}e\|_{8/3}^2$.
\end{proof}

\subsection{The bordered inverse and the dynamic momentum}

The static source $-R_S$ requires two estimates on the same constrained
solution. Its $L^{4,1}$ bound controls compact momentum pairings, while
its signed Newton representation controls the absolute source mass.
The latter is an output of the construction; it is not a decay
assumption on the underlying solution $u$.

Lorentz spaces use any fixed equivalent rearrangement norm.
The elementary potential and product inequalities used below are
\[
 I_2:L^{4/3,1}\to L^{4,1},\quad I_2:L^1\to L^{2,\infty},
\]
\[
 L^{2,\infty}L^{4,1}\subset L^{4/3,1},\quad
 L^{2,1}L^{2,\infty}\subset L^1,\quad
 \D\subset L^{4,2}.
\]
These follow by rearrangement of the Newton kernel and one-dimensional
Hardy integration; the product statements follow from
$(fg)^*(2t)\leq f^*(t)g^*(t)$. In particular all endpoints here
refer to Lorentz norms of the constructed fields.

\begin{theorem}[Simultaneous constrained response]\label{foura:thm:border}
For $\|e\|_{\D}\leq k$ small and separated configurations put
$E=3Se+e^2$. The constrained problem
\[
 (\Delta+3S^2+E)f+\sum_\alpha c_\alpha\psi_\alpha=F,\qquad
 \ip{f}{\psi_\alpha}=0
\]
has a unique $f\in\D\cap L^{4,1}$ for $F\in L^{4/3,1}$, with
\[
 \|f\|_{4,1}+\sum_\alpha|c_\alpha|\leq C_N\|F\|_{4/3,1}.
\]
For $F=-R_S$ its solution $r$ additionally has a signed Newton
representation
\[
 r=\N{\cal M},\qquad \|{\cal M}\|_1+\|r\|_{2,\infty}\leq C_N\Lambda_0.
\]
\end{theorem}
\begin{proof}
The elementary two-center split used in Proposition~\ref{foura:prop:budget}
also gives
\[
 \|Q_iQ_j\|_{2,\infty}\leq C\zeta_{ij},\quad
 \|Q_i^2Q_j\|_{4/3,1}\leq C\zeta_{ij},\quad
 \|R_S\|_{4/3,1}\leq C_NZ_*,\quad \|R_S\|_1\leq C_N\Lambda_0.
\]
For the first use $Q_iQ_j\leq C\zeta_{ij}(d_i^{-2}+d_j^{-2})$.
For the second, on $d_j\geq cR_{ij}$ use
$\lambda_i^2\lambda_jR_{ij}^{-2}d_i^{-4}$; on the complement use
$\lambda_i^2\lambda_jR_{ij}^{-4}d_j^{-2}\one_{d_j<CR_{ij}}$.
Their $L^{4/3,1}$ norms have the stated bound by scaling and radial
integration. Triple terms reduce to pair terms.

First take $E=0$. Pairing the equation with the critical tangents
$Z_{i,a}=\lambda_i^{-1}Z_a((x-\xi_i)/\lambda_i)$ yields
\[
 \sum|c_\alpha|\leq C\|F\|_{4/3,1}+o(1)\|f\|_{4,1},
\]
because the relative compact Gram is invertible and
$(\Delta+3S^2)Z_{i,a}=3(S^2-Q_i^2)Z_{i,a}$ is small in
$L^{4/3,1}$. A contrary sequence normalized in $L^{4,1}$
therefore has $c\to0$. In each frame local elliptic estimates give
$W^{2,r}$ for $1<r<4/3$. Other small-scale potentials times the
bounded $L^4$ field tend to zero in such $L^r$, using an exponent
$p<2$ with $1/r=1/p+1/4$. Small border sources have norm
$O(s^{4/r-3})$ and cannot leave a delta. Compactness gives local
strong $L^q$ convergence for some $q>4/3$.
The limit lies in $L^4$, solves the single-core equation, and belongs
to $\D$ by its Newton representation; its harmonic $L^4$
difference is zero. The compact moments kill the tangents.
Own potential products now tend to zero in $L^{4/3,1}$ locally
by $q>4/3$ and on the exterior by
$\|Q^2\one_{|z|>R}\|_{2,\infty}\leq CR^{-2}$.
The full Newton equation contradicts normalization.

Existence follows from the symmetric bordered Fredholm operator on
$\D\times\R^{5N}$. Multiplication by the fixed decaying potential is
compact into $(\D)^*$; the index of the bordered operator is zero.
A homogeneous kernel vector first belongs to $L^{4,1}$ because
$f\in L^{4,2}$, $S^2\in L^{2,2}$, and the Newton equation improves
their product to the required source space. The just-proved estimate
kills the kernel. The same improvement applies to the inhomogeneous
solution.

Next $\|E\|_{2,1}+\|E\|_{2,\infty}\leq C_N(k+k^2)$.
The bordered unperturbed inverse applied to $F-Ef$ is a contraction
on $L^{4,1}$, proving the first assertion.
For $F=-R_S$, write the exact Newton equation
\[
 r=\N(F_0+Er),\quad F_0=R_S+3S^2r+\sum c_\alpha\psi_\alpha.
\]
The already established $L^{4,1}$ estimate, together with
$\|Q_j^2\|_{4/3,\infty}=C\lambda_j$ and
$\|\psi_{j,a}\|_1=C_a\lambda_j$, gives
$\|F_0\|_1\leq C_N\Lambda_0$ and $F_0\in L^{4/3,1}$.
Starting with $\N F_0$, the same finite Neumann sums converge both
in $L^{4,1}$ and in $L^{2,\infty}$, since
$\|Ew\|_1\leq C\|E\|_{2,1}\|w\|_{2,\infty}$.
Their distributional limits agree. Uniqueness identifies the latter
with $r$, and ${\cal M}=F_0+Er$ has the claimed absolute mass.
No weak-$L^2$ assumption was used to start the construction.
\end{proof}

\begin{theorem}[Adjoint and arbitrary-radius momentum]\label{foura:thm:adjoint}
Let $T_i=\nabla(\sqrt8\,d_i^{-2})$. The perturbed bordered adjoint
of each scalar component satisfies
\[
 \|\phi_i\|_{4,\infty}+\sum|a_\alpha|\leq C_N,\qquad
 |\phi_i(x)|\leq C_N/d(x).
\]
For a captured field in the domain specified above, let $r$ be the
response to $-R_S$ in Theorem~\ref{foura:thm:border}, put $f=e-r$, and
set $V=\|g_t\|_2+\|A\|_2$. Suppose the positive baseline satisfies
$\int g|x-\xi_j|^{-2}\leq CW$ and $\Lambda_0\leq CW$.
Then, for every $R>0$,
\[
 \left|\int fT_i\right|\leq C_N(RV+W/R+Z_*),\qquad
 \left|\int fT_i\right|^2\leq C_N(WV+Z_*^2).
\]
\end{theorem}
\begin{proof}
\emph{The adjoint bounds.}
Symmetry and duality of the full bordered operator give
$R_0:L^{4/3,\infty}\to L^{4,\infty}$, including its coefficient
rows. To see boundedness of those rows directly, lift arbitrary
compact moments by the tangents using the relative Gram inverse;
the lifts have bounded $L^{4,1}$ norm and controlled residual.
Apply Theorem~\ref{foura:thm:border}, then dualize.

On the ball of radius $d(x)/8$, the potential is $O(d(x)^{-2})$;
any meeting border support has scale at least $cd(x)$. Subtracting
the local Newton potential of a source $H\in L^{4/3,1}$ and
using local $W^{2,3}$ estimates on the remaining field yields
\[
 |R_0H(x)|\leq C\{d(x)^{-1}\|H\|_{4/3,1}+I_2|H|(x)\}.
\]
The local $L^3$ bound follows from weak $L^4$ on the rescaled
ball. The unperturbed adjoint has $|T_i|\leq Cd(x)^{-3}$ there,
so the same argument gives $|\phi_i^0|\leq C/d$.
For the perturbation use
\[
 \frac{d(x)}{|x-y|^2d(y)}
 \leq |x-y|^{-2}+|x-y|^{-1}d(y)^{-1}.
\]
Both kernels have a uniformly bounded weak-$L^2$ norm in $y$;
the second uses weak H\"older and
$\|d^{-1}\|_{4,\infty}\leq C_N$. The preceding pointwise bound
therefore makes $R_0(E\cdot)$ contract in $\sup d|\phi|$.
The same sums converge in weak $L^4$ and identify the adjoint.
No derivative of $E$ appears.

Let
\[
 U=3S^2,\qquad {\cal L}_E=\Delta+U+E,\qquad F=g_t-A.
\]
\emph{The equation and mass bounds for the dynamic response.}
The cutoff equation and $\Delta S=-\sum_jQ_j^3$ give
\[
 {\cal L}_E e=F-R_S,\qquad \|F\|_2\leq V.
\]
Write the simultaneous static response equation as
\[
 {\cal L}_E r+\sum_\alpha c_\alpha\psi_\alpha=-R_S,
 \qquad \langle r,\psi_\alpha\rangle=0.
\]
The preceding theorem gives $\sum|c_\alpha|\leq C_NZ_*$ and
$r=\N{\cal M}$ with $\|{\cal M}\|_1\leq C_N\Lambda_0$.
Consequently $f=e-r$ satisfies, with the exact sign,
\begin{equation}\label{foura:eq:expanded-primal}
 {\cal L}_Ef+\sum_\alpha\widetilde c_\alpha\psi_\alpha=F,
 \qquad \widetilde c_\alpha=-c_\alpha,
 \qquad \sum|\widetilde c_\alpha|\leq C_NZ_*,
 \qquad \langle f,\psi_\alpha\rangle=0.
\end{equation}
Let $(\phi,a)$ be the bordered adjoint for the chosen scalar component
$t$ of $T_i$:
\begin{equation}\label{foura:eq:expanded-adjoint}
 {\cal L}_E\phi+\sum_\alpha a_\alpha\psi_\alpha=t,
 \qquad \langle\phi,\psi_\alpha\rangle=0.
\end{equation}
We use the already established uniform bounds
\[
 \|\phi\|_{4,\infty}+\sum|a_\alpha|\leq C_N,
 \qquad |\phi(x)|\leq C_N/d(x).
\]
Here $\phi$ is not assigned a global $\dot H^1$ or $L^2$ norm.

For any $y\in\mathbb R^4$, rearrangement of the Newton kernel gives
\[
 \int_{B_R(\xi_i)}|x-y|^{-2}\,dx\leq CR^2.
\]
Since $S=\N(\sum_jQ_j^3)$ and
$\|\sum_jQ_j^3\|_1=C\Lambda_0$, positivity of $g$ and its assumed
Newton mass yield, for every $R>0$,
\begin{equation}\label{foura:eq:expanded-ballmass}
 \int_{B_R(\xi_i)}|f|
 \leq R^2\int g|x-\xi_i|^{-2}
       +CR^2(\Lambda_0+\|{\cal M}\|_1)
 \leq C_NWR^2.
\end{equation}
This estimate is valid without a sign on $r$ or $f$.

For completeness, fix a bounded basis of spherical harmonics of degree
$l=1$ or $2$ about $\xi_i$, and let $\Pi_l$ denote its coefficient vector.
The positive field $g$ satisfies
\[
 \int_0^\infty s|\Pi_lg(s)|\,ds
 \leq C_l\int g|x-\xi_i|^{-2}\,dx\leq C_lW.
\]
For a point Newton source at distance $\rho>0$, its degree-$l$ radial
kernel is a fixed harmonic factor times
$\min(s,\rho)^l/\max(s,\rho)^{l+2}$, and
\[
 \int_0^\infty
 s\frac{\min(s,\rho)^l}{\max(s,\rho)^{l+2}}\,ds
 =\frac1{l+2}+\frac1l.
\]
The coefficient vanishes if $\rho=0$. Tonelli's theorem applied to the
absolute source measure therefore gives
\begin{equation}\label{foura:eq:expanded-angular}
 \int_0^\infty s|\Pi_lf(s)|\,ds\leq C_NW,
 \qquad l=1,2.
\end{equation}
Only the signed angular coefficient of $f$ appears; it is not assumed
positive.

\emph{A transition annulus at an arbitrary radius.}
Fix $R>0$. Choose $K\geq1$ containing the supports of
all fixed tests, and then choose
$0<\varepsilon<[100N(K+1)]^{-1}$.
For every $j$ with $\lambda_j<\varepsilon R$, remove from $(R,3R)$
the interval of radius $(K+1)\varepsilon R$ about
$|\xi_j-\xi_i|$. The total deleted length is at most
$2N(K+1)\varepsilon R$. One of the at most $N+1$ remaining components
therefore has length at least $c_NR$; call it $J$.
For every radius in $J$ and every such small core,
\[
 |x-\xi_j|\geq\big||x-\xi_i|-|\xi_j-\xi_i|\big|
 \geq(K+1)\varepsilon R.
\]
For all other cores $d_j\geq\lambda_j\geq\varepsilon R$.
Thus $d\geq\varepsilon R$ on this radial component, and no compact
test support belonging to a small core meets it. In particular,
\[
 |U|\leq C_NR^{-2},\qquad |t|\leq C_NR^{-3}
\]
there.
Choose a radial cutoff $\vartheta$ which is one on the inner side of
an interior portion of $J$, zero on the outer side, and whose transition
has width at least $c_NR$. It satisfies
\[
 \vartheta=1\text{ on }B_R(\xi_i),\quad
 \operatorname{supp}\vartheta\subset B_{3R}(\xi_i),\quad
 |\nabla\vartheta|\leq C_NR^{-1},\quad
 |\Delta\vartheta|\leq C_NR^{-2}.
\]
Its transition is contained in an annulus $A_0$, and we choose a family
$A_s$, $0\leq s<1$, of increasing concentric annuli around this
transition with closures inside the radial component $J$.
Their total widths and margins are comparable to $R$, and there are
cutoffs from $A_s$ to $A_t$ with first derivative bounded by
$C_N[R(t-s)]^{-1}$. Denote an outer containing annulus by $A_*$.
Every small test support lies wholly on one side of the transition;
$\vartheta$ is constant, either zero or one, on that entire support.
These choices use only finite $N$ and the fixed supports, not a hierarchy
of scales or locations.

On $A_*$ the equation for $f$ has source
$h=F-\sum\widetilde c_\alpha\psi_\alpha$.
Every nonzero test on this annulus has $\lambda_j\geq\varepsilon R$,
so
\[
 \|\psi_{j,a}\|_{L^2(A_*)}
 \leq C\lambda_j^{-3}|A_*|^{1/2}\leq C_NR^{-1}.
\]
Consequently
\begin{equation}\label{foura:eq:expanded-annular-source}
 \|h\|_{L^2(A_*)}\leq V+C_NZ_*/R.
\end{equation}
\emph{Local $L^2$ and gradient estimates.}
For each fixed positive-scale configuration, $e\in\D$ and
$r\in\D$ imply $f\in H^1_{\rm loc}$. Thus the following cutoff
energy calculation is legitimate in the weak equation
\eqref{foura:eq:expanded-primal}. The perturbation $E\in L^2$ is
absorbed by the four-dimensional Sobolev inequality; no global
$L^2$ norm or square-integrable Laplacian of $r$ is required.
Set
$v(y)=f(\xi_i+Ry)$ on the rescaled annuli. Then
\[
 \Delta_yv+(\widehat U+\widehat E)v=\widehat h,
 \quad \|\widehat U\|_\infty\leq C_N,
 \quad \|\widehat E\|_2\leq\|E\|_2,
 \quad \widehat h(y)=R^2h(\xi_i+Ry),
\]
where $\widehat U=R^2U(\xi_i+R\cdot)$ and similarly for
$\widehat E$. Write
\[
 M=\|v\|_{L^1(\widehat A_*)}\leq C_NW/R^2,
 \qquad H=\|\widehat h\|_{L^2(\widehat A_*)}
          =\|h\|_{L^2(A_*)}\leq V+C_NZ_*/R,
 \qquad y_s=\|v\|_{L^2(\widehat A_s)}.
\]
Let $\eta$ be a cutoff from $\widehat A_s$ to $\widehat A_t$.
Testing the equation with $\eta^2v$ gives
\[
 \|\nabla(\eta v)\|_2^2
 \leq C_N(t-s)^{-2}y_t^2+H y_t
       +\int|\widehat E||\eta v|^2.
\]
By the ordinary four-dimensional Sobolev inequality, the last term is
at most $C\|E\|_2\|\nabla(\eta v)\|_2^2$ and is absorbed by the
already assumed smallness of $E$.
The Nash inequality in four dimensions is
\[
 \|\eta v\|_2^3\leq C\|\eta v\|_1
                              \|\nabla(\eta v)\|_2^2.
\]
It follows that
\[
 y_s^3\leq C_N M\{(t-s)^{-2}y_t^2+H y_t\}.
\]
Raising to the power $2/3$ and using Young's inequality gives, for
any fixed $0<\theta<1$,
\[
 y_s^2\leq\theta y_t^2+
 C_{N,\theta}(t-s)^{-4}(M^2+H^2).
\]
Indeed the first term before Young is
$C M^{2/3}(t-s)^{-4/3}y_t^{4/3}$, whose remainder is
$C_\theta(t-s)^{-4}M^2$; the second has remainder
$C_\theta MH\leq C_\theta(M^2+H^2)$.
Iterate with $s_m=1-2^{-m}$ and $\theta<1/16$.
The geometric series converges and the terminal term tends to zero,
since $\|v\|_{L^2(\widehat A_*)}$ is finite on this one bounded
annulus. Rescaling therefore proves
\begin{equation}\label{foura:eq:expanded-local-L2}
 \|f\|_{L^2(A_0)}
 \leq C_NR^2(M+H)
 \leq C_N(W+R^2V+RZ_*).
\end{equation}
No global $L^2$ norm has entered this estimate.

Weak $L^4$ gives, on every ball of the indicated size,
\begin{equation}\label{foura:eq:expanded-phi-L2}
 \|\phi\|_{L^2(B_{3R}(\xi_i))}\leq C_NR.
\end{equation}
We also need an annular gradient estimate. On $A_*$,
$|\phi|\leq C_N/R$. The adjoint equation and the exclusion of small
supports give
\[
 \|\Delta\phi\|_{L^2(A_*)}
 \leq\|t\|_{2,A_*}+\|U\phi\|_{2,A_*}
     +\|E\phi\|_{2,A_*}
     +\sum|a_\alpha|\|\psi_\alpha\|_{2,A_*}
 \leq C_N/R.
\]
For the perturbation we used
$\|E\phi\|_{2,A_*}\leq C_NR^{-1}\|E\|_2$.
Local elliptic regularity first makes $\phi$ locally $W^{2,2}$ on
this annulus, so an interior Caccioppoli estimate is legitimate.
Using a fixed margin within $A_*$ yields
\begin{equation}\label{foura:eq:expanded-phi-gradient}
 \|\nabla\phi\|_{L^2(A_0)}
 \leq C_N\{R^{-1}\|\phi\|_{L^2(A_*)}
               +R\|\Delta\phi\|_{L^2(A_*)}\}\leq C_N.
\end{equation}
One may enlarge $A_0$ slightly before applying the preceding local
estimate for $f$ so that both bounds hold on the entire transition.
There is no derivative of $E$ and no global energy requirement on
$\phi$.

\emph{Cutoff duality and the border terms.}
The exact compactly supported integration by parts gives
\begin{align*}
 \langle\vartheta f,t\rangle
 ={}&\langle\vartheta\phi,F\rangle
   -\sum_\alpha\widetilde c_\alpha
                    \langle\vartheta\phi,\psi_\alpha\rangle
   +\sum_\alpha a_\alpha
                    \langle\vartheta f,\psi_\alpha\rangle\\
 &-\int f(2\nabla\vartheta\cdot\nabla\phi
                               +\phi\Delta\vartheta).
\end{align*}
For example, this identity follows by inserting the adjoint equation
and moving $\Delta$ across $\vartheta f$; integrating the term
$2\phi\nabla\vartheta\cdot\nabla f$ once more produces the displayed
negative commutator. All pairings are local here.

On a small test support $\vartheta$ is constant. Its term in the first
border row vanishes by $\langle\phi,\psi_\alpha\rangle=0$, and its
term in the second row vanishes by
$\langle f,\psi_\alpha\rangle=0$.
For every remaining support $\lambda_j\geq\varepsilon R$.
By weak $L^4$,
\[
 \int_{B_{3R}(\xi_i)}|\phi|\leq C_NR^3.
\]
Thus
\[
 \left|\sum_\alpha\widetilde c_\alpha
             \langle\vartheta\phi,\psi_\alpha\rangle\right|
 \leq C_N\sum|\widetilde c_\alpha|
             \sup_{\lambda_j\geq\varepsilon R}(R/\lambda_j)^3
 \leq C_NZ_*.
\]
For the other row the ball mass estimate gives
\[
 \left|\sum_\alpha a_\alpha
             \langle\vartheta f,\psi_\alpha\rangle\right|
 \leq C_N\sum|a_\alpha|
              \sup_{\lambda_j\geq\varepsilon R}
                    \lambda_j^{-3}WR^2
 \leq C_NW/R.
\]
These estimates do not require a large support to be contained in the
cutoff ball.
The source term is bounded by
\[
 |\langle\vartheta\phi,F\rangle|\leq C_NRV.
\]
The local estimates and cutoff derivative bounds give
\[
 \left|\int f(2\nabla\vartheta\cdot\nabla\phi
                               +\phi\Delta\vartheta)\right|
 \leq C_NR^{-1}\|f\|_{2,A_0}
 \leq C_N(W/R+RV+Z_*).
\]
We conclude that
\[
 |\langle\vartheta f,t\rangle|
 \leq C_N(RV+W/R+Z_*).
\]

\emph{The exterior pairing and optimization.}
The cutoff $\vartheta$ is radial about $\xi_i$, and
\[
 T_i(\xi_i+s\omega)
   =-2\sqrt8\,\frac{s\omega}{(\lambda_i^2+s^2)^2}.
\]
Only the genuine signed degree-one coefficient of $f$ contributes to
the exterior integral. Since
$s^4/(\lambda_i^2+s^2)^2\leq1$ and $1-\vartheta$ vanishes for $s<R$,
\[
 \left|\int(1-\vartheta)fT_i\right|
 \leq C\int_R^\infty|\Pi_1f(s)|\,ds
 \leq C_NR^{-1}\int_0^\infty s|\Pi_1f(s)|\,ds
 \leq C_NW/R.
\]
Absolute convergence of this exterior pairing can also be seen directly
from the ball mass bound:
\[
 \int_{|x-\xi_i|>R}|f||T_i|
 \leq C\sum_{m\geq0}(2^mR)^{-3}
           \int_{B_{2^{m+1}R}(\xi_i)}|f|
 \leq C_NW/R.
\]
The interior pairing is finite because $T_i$ is smooth for each positive
scale and $f$ is locally integrable. Hence the full pairing is
well-defined, and
\[
 \left|\int fT_i\right|
 \leq C_N(RV+W/R+Z_*)\qquad\text{for every }R>0.
\]
Since the baseline is positive, if $V>0$ take $R=(W/V)^{1/2}$ to obtain
\[
 \left|\int fT_i\right|\leq C_N(\sqrt{WV}+Z_*),\qquad
 \left|\int fT_i\right|^2\leq C_N(WV+Z_*^2).
\]
If $V=0$, send $R$ to infinity in the every-radius bound and obtain the
same conclusion. All constants depend only on fixed $N$, the fixed
compact tests, and the established smallness threshold. In particular
they do not depend on a scale ratio, collision distance, or the value of
$R$. When $N=1$, $Z_*=0$ and all static border coefficients vanish;
the same proof applies.
\end{proof}

\subsection{The radial heat-product estimate}

The scalar correction uses the radial stable projection of the error.
The heat flows in this subsection act on radial test functions; no
radial assumption is made on the solution of the nonlinear equation.
Their product must be integrable in absolute value, including spatial
derivatives, so that it defines a bounded quadratic form on $\D$.
Write $C=\sqrt8$, $\Omega=|S^3|$, and
\[
 L=\partial_r^2+3r^{-1}\partial_r+U,\quad
 U=24(1+r^2)^{-2},\quad
 \phi_0=(1-r^2)(1+r^2)^{-2},\quad Z=C\phi_0.
\]
Let $LY=\nu Y$, $\nu>0$, be the normalized radial positive
eigenfunction. The regular zero solution $\phi_0$ has exactly one
zero. Sturm oscillation on expanding balls, followed by the
limit-point construction at infinity, therefore gives exactly one
positive radial eigenvalue. There is no radial $L^2$ zero eigenfunction:
the regular solution is $\phi_0\sim-r^{-2}$. Thus the restriction
$L_s$ to $Y^\perp$ has spectrum in $(-\infty,0]$.
Let $\chi_* = \chi_{\rm test}$ be the compact radial function in
\eqref{cap:n4tests}, and set
\[
 \ip{\chi_*}{Y}=0,\quad J=\nu\ip{\chi_*}{Z}\ne0,\quad
 \psi=(L+\nu)\chi_*,\quad F=L\psi/J,
\]
\[
 V_*=\frac{2C(-1+3r^2)}{(1+r^2)^3}
       +\frac{C^2\Omega}{2J}\psi,\qquad
 V=V_*-\ip{V_*}{Y}Y.
\]
The pairings here use $\Omega r^3\,dr$.
The identity $\ip{\psi}{Z}=J$ and direct radial integration give
$\ip{V}{Z}=\ip{F}{Z}=0$; for the rational term the integral
is $-C^2\Omega/2$. Also $V,F\perp Y$.
We use $|V|=O((1+r)^{-4})$, $|V'|=O((1+r)^{-5})$,
and smoothness, all immediate from these definitions and the
exponential eigenfunction decay.

\begin{lemma}[Sector estimates with the same exterior exponent]
\label{foura:lem:sector}
Fix $\pi/2<\theta<\pi$, $z=q e^{\pm i\theta}$,
$\sigma=\sqrt z$, $\alpha=\sqrt q$, $a=\Re\sigma$,
$R=\alpha^{-1}$, and $\ell=1+\log R$.
For fixed large $R_0$ and sufficiently small $q$, the regular
solution $\phi_z$ and the outgoing solution $h_z$ of $(L-z)h=0$
have, on $R_0\leq r\leq R$,
\[
 |\phi_z-\phi_0|+r|\phi_z'-\phi_0'|
       \leq Cq(1+\log r),
\]
\[
 |h_z-h_0|+r|h_z'-h_0'|
       \leq Cq\{b_r+r^{-2}b_r^2\},\quad
 h_0=-\phi_0,\quad b_r=1+\log(R/r).
\]
On $r\geq R_0$,
\[
 |h_z|+\frac r{1+\alpha r}|h_z'|
       \leq Cr^{-2}(1+\alpha r)^{1/2}e^{-ar};
\]
on $r\geq R$,
\[
 |\phi_z|+\alpha^{-1}|\phi_z'|
       \leq C\alpha^{1/2}\ell r^{-3/2}e^{ar}.
\]
The constant Wronskian $W_z=r^3(\phi_zh_z'-\phi_z'h_z)$ satisfies
\[
 W_z=z\{\log(1/\sigma)+O(1)\},\qquad
 c q\ell\leq |W_z|\leq Cq\ell .
\]
Every bound is uniform on both rays.
\end{lemma}
\begin{proof}
The free solutions are
$f_z=\sigma K_1(\sigma r)/r$ and $p_z=2I_1(\sigma r)/(\sigma r)$,
with Wronskian $-2$. The integral formulas
\[
 \frac{2I_1(w)}w=\frac2\pi\int_{-1}^1e^{wt}\sqrt{1-t^2}\,dt,\quad
 K_1(w)=e^{-w}\int_0^\infty e^{-wu}
                         \frac{1+u}{\sqrt{u(u+2)}}\,du
\]
and their differentiated integrals imply, for
$\Re w\geq\cos(\theta/2)|w|$,
the large-argument bounds $O(|w|^{-3/2}e^{\Re w})$
for $2I_1(w)/w$ and $O(|w|^{-1/2}e^{-\Re w})$ for $K_1(w)$.
The density of the latter integral is
$2^{-1/2}u^{-1/2}+O(u^{1/2})$ near zero; integration gives its
nonzero leading coefficient
$\sqrt{\pi/(2w)}e^{-w}(1+O(1/|w|))$.
The convergent local series give, with their derivatives,
\[
 |f_z-r^{-2}|+r|(f_z-r^{-2})'|\leq Cqb_r,\qquad
 |p_z-1|+r|p_z'|\leq Cqr^2\quad(r\leq R).
\]
In particular, putting
$H=r^{-2}(1+\alpha r)^{1/2}e^{-ar}$,
$P=(1+\alpha r)^{-3/2}e^{ar}$ and
$b=r/(1+\alpha r)$, the free bounds are
$|f_z|+b|f_z'|\leq CH$, $|p_z|+b|p_z'|\leq CP$.

Define the backward kernel
\[
 B_z(r,s)=\tfrac12s^3(f_z(r)p_z(s)-p_z(r)f_z(s)),\quad s\geq r.
\]
It vanishes on the diagonal and its $r$ derivative there is $-1$.
The equation
\[
 h_z(r)=f_z(r)-\int_r^\infty B_z(r,s)U(s)h_z(s)\,ds
\]
defines a contraction in the norm $\sup (|h|+b|h'|)/H$ on
$[R_0,\infty)$.
Indeed the first kernel term is bounded after conjugation by
$s^3P(s)H(s)=s/(1+\alpha s)\leq s$. For the other term,
\[
 \frac{s^3P(r)H(s)^2}{H(r)}
 =s(r/s)^2\frac{1+\alpha s}{(1+\alpha r)^2}
                       e^{-2a(s-r)}\leq s.
\]
Its norm is at most
$C\int_{R_0}^\infty sU(s)\,ds=C\,12/(1+R_0^2)$.
Choose $R_0$ to make this below $1/4$.
The same bound on $[r,\infty)$ shows
$h_z/f_z\to1$ at infinity. Reduction of order gives a second,
growing solution $r^{-3/2}e^{\sigma r}$, so this normalization is
unique. At zero frequency it identifies the explicit function
$h_0=(r^2-1)/(1+r^2)^2$, not the free function $r^{-2}$.

The logarithmic error follows from a contracting
norm. On $r\leq s\leq R$,
\[
 |B_z|+r|\partial_rB_z|\leq Cs^3/r^2,\quad
 |B_z-B_0|+r|\partial_r(B_z-B_0)|
                 \leq Cq s^3(b_r+s^2/r^2).
\]
Multiply the second bound by $U(s)|h_0(s)|\leq Cs^{-6}$.
Its integral is at most $Cqr^{-2}b_r$.
The portions beyond $R$ of the two Volterra equations have size
at most $Cqr^{-2}$, with the same derivative bound: the two
free-factor integrals are respectively $O(q)$ and $O(q^2)$,
since their exact opposite exponentials cancel.
Thus $d_z=h_z-h_0$ satisfies
$d_z=g-\int_r^R B_zUd_z$, with $|g|+r|g'|\leq Cqb_r$.
In the norm with denominator
$q(b_r+M r^{-2}b_r^2)$ its integral operator has norm
at most $C(M^{-1}+R_0^{-2})$. This uses precisely
\[
 \int_r^R b_s\,ds/s=(b_r^2-1)/2,\qquad
 \int_r^R b_s^2\,ds/s^3\leq b_r^2/(2r^2).
\]
Choose the fixed $M$, then $R_0$, to make that norm below $1/4$.
This proves the asserted outgoing difference and its derivative.

The regular Volterra equation on $[0,R_0]$ gives
$\phi_z-\phi_0=O(q)$ in $C^1$.
On $[R_0,\infty)$ the zero basis is
$u=h_0$, $v=u\int_{R_0}^r t^{-3}u(t)^{-2}\,dt$.
Its forward kernel $D_0(r,s)=s^3(v(r)u(s)-u(r)v(s))$
obeys $|D_0|+r|\partial_rD_0|\leq Cs$.
Variation of constants and Gronwall give
\[
 |\phi_z-\phi_0|+r|\phi_z'-\phi_0'|
       \leq Cq(1+\log r)e^{Cqr^2}.
\]
At $r=R$ this is $Cq\ell$.
For $r\geq R$, set $y=r^{3/2}\phi_z$. Then
$y''-\sigma^2y=(3/(4r^2)-U)y$.
The free evolution has norm $Ce^{a(r-s)}$ in
$|y|+\alpha^{-1}|y'|$, and
$\alpha^{-1}\int_R^\infty(3/(4s^2)+U(s))\,ds\leq C$.
Gronwall with this exact exponential proves the stated exterior
bound. In particular no two different exterior exponential rates
have been multiplied in this argument.

Finally the mixed Lagrange identity gives
\[
 W(\phi_0,h_z)(R_0)
       =-z\int_{R_0}^\infty s^3\phi_0h_z\,ds.
\]
The integral of $s^3\phi_0h_0=-s^3h_0^2$ up to $R$ is
$-\log R+O(1)$.
The error is bounded by
$Cq\int_{R_0}^R(sb_s+s^{-1}b_s^2)\,ds
\leq C(1+q\ell^3)$.
The exterior integral is $O(1)$ by the exact decaying envelope.
Replacing $\phi_0$ by $\phi_z$ at $R_0$ changes the Wronskian
by $O(q)$. Since $q\ell^3$ is bounded and
$\log(1/\sigma)-\log R$ is a fixed imaginary constant, the
claimed asymptotic, including the leading coefficient and sign,
follows. Its real logarithmic part proves the lower bound.
\end{proof}

\begin{lemma}[Forced derivative without an algebraic loss]
\label{foura:lem:source-sector}
Let $R_z=(z-L_s)^{-1}$. On $R_0\leq r\leq q^{-1/2}$,
\[
 |R_zV|+r|(R_zV)'|\leq C\ell r^{-2}.
\]
On the fixed core the bound is $C\ell$ in $C^1$.
For the compact source
$R_zF=-\psi/J+zR_z\psi/J$, with the second term of
local $C^1$ size $C/\ell$. Outside its support it is a
multiple of $h_z$ with coefficient of size $C/\ell$.
On $r\geq q^{-1/2}$,
\[
 |R_zV|+r|(R_zV)'|
 \leq Cq^{-1}r^{-4}
    +C\ell r^{-2}(1+\sqrt q\,r)^{3/2}e^{-c\sqrt q\,r}.
\]
The compact source has only the second term with $\ell$ replaced
by $\ell^{-1}$.
\end{lemma}
\begin{proof}
Appendix~\ref{app:outgoing} constructs the homogeneous solutions;
Appendix~\ref{app:source} gives the forced estimates in detail.
The radial Green formula, including its sign, is
\[
 R_zV(r)=-W_z^{-1}
 \left[h_z(r)\int_0^r\phi_z V s^3\,ds
       +\phi_z(r)\int_r^\infty h_z V s^3\,ds\right].
\]
Put $I_0=-\int_r^\infty\phi_0Vs^3\,ds$.
Orthogonality to $Z$ makes both zero-frequency integrals equal
to $I_0=O(r^{-2})$ and their numerator identically zero.
Writing $A_r=1+\log r$, $B_r=1+\log(R/r)$, the differences of
the two integrals are bounded by $CqA_r^2$ and $CqB_r^2$:
on $[r,R]$ integrate
$Cq(B_s+s^{-2}B_s^2)/s$; the tail is $O(q)$.
The four surviving numerator terms are bounded by
\[
 Cqr^{-2}A_r^2,\quad
 Cqr^{-2}(B_r+r^{-2}B_r^2),\quad
 Cqr^{-2}A_r,\quad Cq(r^{-2}+qA_r)B_r^2.
\]
All are at most $Cq\ell^2r^{-2}$; for the last use
$qr^2B_r^2=e^{-2y}(1+y)^2\leq C$, $y=\log(R/r)$.
The same proof applies to the logarithmic derivative because
the differentiated integral endpoints cancel exactly.
Divide by Lemma~\ref{foura:lem:sector}.
On the core the regular radial Dirichlet problem with endpoint
$R_0$ is uniformly invertible, since $\phi_0(R_0)\ne0$.
This proves the core claim and the resolvent identity for $F$,
whose exterior coefficient is explicitly
$-z(JW_z)^{-1}\int\phi_z\psi s^3\,ds$.

For exterior arguments the Green kernel has the bound
\[
 |\phi_z(r_<)h_z(r_>)/W_z|
 \leq Cq^{-1/2}(rs)^{-3/2}e^{-a|r-s|}.
\]
The interior integral coefficient at $R$ is at most $Cq\ell^2$.
For the remaining source, split
$\int_R^\infty s^{-5/2}e^{-a|r-s|}\,ds$
at $s=r/2,2r$. The middle is at most
$Cq^{-1/2}r^{-5/2}$, and the other pieces are controlled by the
same bound using their exponential. This proves the value bound.

It is essential to obtain the algebraic derivative from its
equation. With $v=R_zV$ and $b=v'$,
\[
 (z-\partial_r^2-3r^{-1}\partial_r+3r^{-2}-U)b=V'+U'v.
\]
The value bound makes $v=O(1)$ for $r\geq R$, so the source
is $O(r^{-5})$. The boundary datum is $O(\ell R^{-3})$.
The free exterior Dirichlet kernel uses $I_2(\sigma r)/r$
and $K_2(\sigma r)/r$ and has the same Green majorant,
plus a reflected term bounded with $e^{-a(r+s-2R)}$.
Its fixed scaled boundary denominator is nonzero: a zero would
be a nonreal Dirichlet eigenvalue of a self-adjoint operator.
The Bessel integral bounds in Lemma~\ref{foura:lem:sector}, or their
recurrences, bound that denominator uniformly on the two fixed rays.
Convolution against $r^{-5}$ costs $Cq^{-1}r^{-5}$.
Multiplication by $U$ followed by this operator has norm $Cq$
in the corresponding polynomial weighted supremum space, since
$q^{-1}U\leq Cq$ on $r\geq R$. It also preserves and contracts
the decaying boundary envelope. Its Neumann sum therefore gives
\[
 |b(r)|\leq Cq^{-1}r^{-5}
      +C\ell R^{-3}(r/R)^{-3/2}e^{-c\sqrt q(r-R)}.
\]
Multiplication by $r$ gives the asserted derivative bound.
The compact source derivative follows directly from $h_z$.
\end{proof}

\begin{theorem}[Absolute product and its differentiated endpoints]
\label{foura:thm:threshold}
For the exact sources just defined, let
$F_t=e^{tL_s}F$, $V_t=e^{tL_s}V$.
The integral of the absolute values of
$V_t(r)F_t(s)$, $F_t(r)V_t(s)$ and each of their first
logarithmic spatial derivatives is at most
\[
 \frac{C(1+|\log(1+r)-\log(1+s)|)^2}
 {(1+r)^2(1+s)^2(2+r+s)^2}.
\]
Replacing a logarithmic derivative at $s\leq1$ by
$\partial_s$ instead gives the bound
$Cs(1+r)^{-4}(1+\log(1+r))^2$, and symmetrically at $r\leq1$.
\end{theorem}
\begin{proof}
We give the contour and the time integration, to specify the
domain and derivative endpoints. The exact identity
\[
 A_3=\frac{F}{1+z}-\frac{F+\psi/J}{(1+z)^2}
             +\frac{z(L+1)^2\psi}{J(1+z)^3},\qquad
 R_zF-A_3=\frac{z}{(1+z)^3}R_z\frac{(L+1)^3\psi}{J}
\]
is obtained by successively using
$R_z(L+1)=(z+1)R_z-1$.
The rational inverse is
$e^{-t}F-te^{-t}(F+\psi/J)
 +(t-t^2/2)e^{-t}(L+1)^2\psi/J$.
Its remainder, and the remainder multiplied by $z$, are
absolutely integrable at high frequency in every fixed graph norm:
the self-adjoint resolvent is $O(1/q)$ off its real spectrum,
and the fixed compact smooth source belongs to every graph domain.
This justifies differentiated contour inversion.
At low frequency $A_3=-\psi/J+O(q)$, so the compact constant
term in Lemma~\ref{foura:lem:source-sector} cancels.

The spatial high-frequency bounds also retain the source tails.
The free resolvent kernel is a constant times
$\sigma K_1(\sigma|x|)/|x|$ and has absolute weighted $L^1$
norm $C/q$ for any fixed polynomial weight and for a fixed
exponential weight once $q$ is large.
This follows by $y=\sqrt q\,x$ in its sector bounds.
Neumann inversion of $1-U R_z^{\rm free}$ and differentiation
on the source show
\[
 R_zV-V/(1+z)=O(q^{-2}(1+r)^{-4}),\quad
 \partial_r[R_zV-V/(1+z)]=O(q^{-2}(1+r)^{-5}),
\]
and an exponentially spatially decaying $O(q^{-3})$ bound
for $R_zF-A_3$ and its derivative.
On a compact frequency interval away from zero, regular ODE
dependence and the free exterior inverse beyond a fixed large
radius give the same tails with finite constants. There is no
pole on the nonreal rays. These parts of the inverse contour
are exponentially small for $t\geq1$.

Put $R_r=1+r$ and $w(a)=1+\log(1+a)$.
Lemma~\ref{foura:lem:source-sector} on the rays, with
Re$\,z=-c_\theta q$, now gives, for $t\geq1$,
\[
 |F_t(r)|+|r\partial_rF_t(r)|
 \leq \frac{CR_r^{-2}}{(R_r^2+t)w(R_r^2+t)}+Ce^{-c(t+r)},
\]
\[
 |V_t(r)|+|r\partial_rV_t(r)|
 \leq \frac{CR_r^{-2}w(R_r^2+t)}{R_r^2+t}
     +CR_r^{-4}\log(1+R_r^2/t)+Ce^{-c(t+r)}.
\]
Here are the integral details at both ends. If $A=t+R_r^2$,
changing $q=x/A$ and splitting at $x=A^{1/2}$ gives
\[
 \int_0^{q_0}\frac{e^{-c(tq+R_r\sqrt q)}}{1+|\log q|}\,dq
                 \leq C/(Aw(A)).
\]
On the first interval its denominator is at least $cw(A)$;
on the second the exponential is at most $e^{-c\sqrt x}$.
With a logarithm in the numerator the same substitution costs
$Cw(A)/A$, since $\int_0^\infty e^{-c\sqrt x}|\log x|\,dx<\infty$.
The forced algebraic branch costs
$CR_r^{-4}\int_{r^{-2}}^{q_0}e^{-ctq}\,dq/q
\leq CR_r^{-4}\log(1+R_r^2/t)$.
An empty interval contributes zero.
For $t\leq1$ Gaussian Duhamel with bounded $U$ gives
$C e^{-cr}$ for $F_t$ and $CR_r^{-4}$ for $V_t$,
including their logarithmic derivatives; smooth initial data
give uniformly bounded core time derivatives.

On $r\leq1$, inserting the extra factor $z$ in the absolutely
convergent contour gives time derivative bounds
$C/(t^2w(t))+Ce^{-ct}$ and $Cw(t)/t^2+Ce^{-ct}$.
The radial equation therefore yields
\[
 r^3\partial_r H_t(r)=
    \int_0^r s^3(\partial_tH_t(s)-U(s)H_t(s))\,ds.
\]
Thus the first radial derivative on the core is bounded by
$Cr$ times its own core time envelope, also for short times.
This proves the required vanishing order separately.

It remains to integrate products, without cancellation.
Suppose $R=1+r\geq S=1+s\geq1$, set
$w_R=w(R^2)$, $w_S=w(S^2)$.
Short times and exponential terms cost $CR^{-4}S^{-2}$.
On $1\leq t\leq S^2$, the cost is
$CR^{-4}S^{-2}(w_R/w_S+w_S/w_R)$.
On $S^2\leq t\leq R^2$, use
\[
 |F_t(r)|\leq CR^{-4}/w_R,\quad
 |V_t(r)|\leq CR^{-4}w_R,\quad
 |F_t(s)|\leq CS^{-2}/(t w(t)),\quad
 |V_t(s)|\leq CS^{-2}w(t)/t .
\]
Integration costs
$CR^{-4}S^{-2}\{w_R\log(w_R/w_S)+\log(R/S)\}$.
The bound for the second product follows also from
$w(t)\leq Cw_R$ on this interval.
For $t\geq R^2$ the logarithms cancel in the two envelopes
and the cost is $CR^{-4}S^{-2}$.
The algebraic term of $V_t$ is below the same envelopes:
use $\log(1+R^2/t)\leq Cw_R$ before $R^2$ and
$\log(1+R^2/t)\leq R^2/t$ afterwards.
Finally, with $D=\log(R/S)$,
$w_R\leq w_S+2D$ and
$(w_S+2D)\log(1+2D/w_S)\leq C(D+D^2)$.
This proves $CR^{-4}S^{-2}(1+D)^2$, which is equivalent
to the asserted symmetric denominator.
Every logarithmic derivative has the same envelopes, so the
calculation applies to its absolute value. The separate core
derivative calculation supplies the factor $s$ when $s\leq1$,
with the identical time integration at $S=1$.
\end{proof}

\section{Corrected observables in dimension four}\label{sec:four}
The baseline of Section~\ref{sec:baseline} is positive and has physical
degree one in dimension four. Its derivative contains scale and center
work with no favorable sign. We remove the scale work by a quadratic
form built from the radial threshold heat flows, and remove the center
work by a quadratic expression in the translation momenta. The estimates
of Section~\ref{sec:four-analytic} control the remaining terms uniformly
even when scales are nested.

The conclusion is a logarithmic differential inequality with a vanishing
integrated error on each terminal interval. The last subsection returns
this inequality to physical coordinates and proves that it is
incompatible with an all-radius concentrating family. The analytic
argument uses local cutoff remainders and positive heat observations;
it does not require finite energy or decay of the uncut solution.

\subsection{Captured-family hypotheses and terminal inequality}

Let $I=[-4,-1]$ be a normalized terminal slab of the zero-background
family obtained by capture, with the larger buffer required in
Lemma~\ref{term:gaussian}. The terminal time is $T=0$ in these
coordinates. Constants may depend on a fixed $N<\infty$ and the
fixed tests and cutoffs, but never on ratios of scales or distances.
Proposition~\ref{cap:n4} supplies the compact constraints throughout.
The cutoff field is
\[
 g=\chi u=S+e\geq0,\qquad
 Q_i(x)=\frac{C\lambda_i}{\lambda_i^2+|x-\xi_i|^2},\quad
 C=\sqrt8,\quad S=\sum_iQ_i,
\]
\[
 g_t=\Delta g+g^3+A,\qquad
 A=(\chi-\chi^3)u^3-2\nabla\chi\cdot\nabla u-(\Delta\chi)u.
\]
Put
\[
 d_i=(\lambda_i^2+|x-\xi_i|^2)^{1/2},\quad d=\min_i d_i,
 \quad R_{ij}=(\lambda_i^2+\lambda_j^2+|\xi_i-\xi_j|^2)^{1/2},
\]
\[
 \zeta_{ij}=\lambda_i\lambda_j/R_{ij}^2,\quad
 P_{ij}=(\lambda_i+\lambda_j)/R_{ij}^2,\quad
 P=\sum_{i<j}P_{ij},\quad Z_*=\sum_{i<j}\zeta_{ij},\quad
 \Lambda_0=\sum_i\lambda_i.
\]
For $N=1$, all pair expressions are zero. Along the captured sequence,
\[
 k=\sup_I\|e\|_{\D}\longrightarrow0,\quad
 \zeta_*\longrightarrow0,\quad \lambda_*:=\sup_I\max_i\lambda_i
 \longrightarrow0,\quad \sup_I\max_i|\xi_i|\longrightarrow0.
\]
Write $v=\|g_t\|_2$, $V=v+\|A\|_2$; capture and annular convergence give
$\int_I V^2\to0$. On each compact preterminal time interval the captured
field is smooth, $e\in\D$, $\Delta e\in L^2$, and outside a fixed ball
$e=-S$. In particular, no global $L^2$ condition on $e$ is imposed.

Fix nested cutoffs $0\leq\theta\leq\sigma\leq\chi\leq1$, equal to one
on $B_{3b},B_{5b},B_{8b}$ and supported in $B_{4b},B_{6b},B_{10b}$,
respectively, with $\xi_i\in B_b$. The fixed number $b$ is sufficiently
small relative to the positive lower heat-age buffer. Set
\[
 h=\kappa(T-t),\quad0<\kappa<1,\quad
 N_i=|x-\xi_i|^{-2},\quad H_i=e^{h\Delta}N_i,\quad G_i=N_i-H_i,
\]
\[
 L_i=Cd_i^{-2},\quad K_i=C(\lambda_i^2-|x-\xi_i|^2)d_i^{-4}
       =-\partial_{\lambda_i}Q_i,\quad
 R_i=K_i+CN_i,\quad Y_i=K_i+L_i=2C\lambda_i^2d_i^{-4}.
\]
The positive baseline \eqref{term:W} takes the form
\begin{equation}\label{four:eq:W}
 W=c_a\Lambda_0-\sum_i\int u\theta R_i+C\sum_i\int uG_i,
 \quad c_a=5C^2|S^3|/6,
 \quad G_0=C^2|S^3|/6.
\end{equation}
Lemma~\ref{term:positive} gives
\begin{equation}\label{four:eq:baseline}
 W\asymp\Lambda_0+\sum_i\int uG_i>0,\qquad
 \sup_IW\to0,\qquad \sup_I\Lambda_0/W\to0.
\end{equation}
These estimates give the Newton-mass hypothesis of
Theorem~\ref{foura:thm:adjoint}. In dimension four,
$G_i=N_i\exp(-|x-\xi_i|^2/(4h))$; on the fixed support of $g$,
the ratio $N_i/G_i$ is uniformly bounded. Since $0\leq g\leq u$,
\[
 \int g|x-\xi_i|^{-2}\leq C_NW.
\]
Lemma~\ref{term:gaussian} gives vanishing uniform Gaussian
moments of $u$, vanishing spacetime Gaussian moments of $u^3$, and smooth
convergence to zero on the fixed annuli used below. Every larger Gaussian
variance in this proof is fixed strictly below the remaining physical
time. These conclusions are obtained from the same buffered solution.

The uniform graph, source, adjoint, and threshold estimates used
below were proved in Section~\ref{sec:four-analytic}; in particular see
Theorems~\ref{foura:thm:chart}, \ref{foura:thm:targets},
\ref{foura:thm:inverse}, \ref{foura:thm:border},
\ref{foura:thm:adjoint}, and \ref{foura:thm:threshold}, and
Proposition~\ref{foura:prop:budget}. The precise inequalities are
restated when used. The baseline and Gaussian premises are
Lemma~\ref{term:positive} and Lemma~\ref{term:gaussian}.

\begin{theorem}[Corrected four-dimensional observable]\label{four:thm:main}
For the captured families satisfying the hypotheses above, define
\[
 \mathcal P_i=\theta(L_i-CN_i)+CG_i,\qquad
 \Psi_i=-\partial_{\xi_i}\mathcal P_i
       =\theta\nabla L_i+C(1-\theta)\nabla N_i-C\nabla H_i,
 \quad b_i=\int u\Psi_i.
\]
There is the explicit continuous homogeneous quadratic form $\Gamma$
constructed in Section~\ref{four:sec:form} such that
\begin{equation}\label{four:eq:final}
 \widetilde W_4=W+\sum_i\lambda_i\Gamma(\epsilon_i)
                  +\sum_i\frac{\lambda_i|b_i|^2}{2G_0},
 \qquad \epsilon_i(z)=\lambda_i e(\xi_i+\lambda_i z),
\end{equation}
satisfies uniformly on $I$
\[
 \widetilde W_4/W\longrightarrow1,\qquad
 (\log\widetilde W_4)'\geq-r,\qquad r\geq0,
 \quad\int_I r\longrightarrow0.
\]
The observable has physical degree one and relative $o(1)$ transfer at
overlapping physical endpoints with the compact parameter matching of
capture. The assertion includes
$N=1$ and all positive scale ratios.
\end{theorem}

\subsection{The quadratic correction and its test functions}\label{four:sec:form}

The compact scale constraint couples the scale velocity to a scalar
projection of the error. The quadratic form below is chosen so that its
linearized derivative is the negative product of exactly those two
projections. The unstable radial projection must be included in this
identity even though the integral kernel uses only stable heat flows.

\begin{proposition}[Quadratic cancellation in the compact scale gauge]
\label{four:prop:quadratic}
For the scale test in \eqref{cap:n4tests}, there is a continuous
homogeneous quadratic form $\Gamma$ on $\D(\R^4)$ with
$|\Gamma(f)|\leq C\|f\|_{\D}^2$. For compact smooth $f$ it satisfies
\eqref{four:eq:cancel}. Its definition uses only the spherical average
and the unstable radial coefficient of $f$.
\end{proposition}
\begin{proof}
Write $Q=C/(1+r^2)$, $Z=Q+rQ'$, $L=\Delta+3Q^2$, $\Omega=|S^3|$.
Let $LY=\nu Y$, $\nu>0$, $\|Y\|_2=1$, and set
$\chi_*=\chi_{\rm test}$ from \eqref{cap:n4tests}. Thus
$\ip{\chi_*}{Y}=0$. Define
\[
 J=\nu\ip{\chi_*}{Z}\ne0,\quad
 \psi=(L+\nu)\chi_*,\quad \int\psi\ne0,\quad
 F=L\psi/J,\quad\eta=L\chi_*/J,
\]
\[
 V_*={2C(-1+3r^2)\over(1+r^2)^3}+{d_0\over J}\psi,
 \quad d_0=C^2\Omega/2,\quad
 p_Y=\ip{V_*}{Y},\quad V_s=V_*-p_YY.
\]
The identities
\begin{equation}\label{four:eq:testidentities}
 \ip{\psi}{Z}=J,\quad F\perp Y,\quad\eta\perp Y,\quad
 (L+\nu)\eta=F,\quad
 \ip{F}{Z}=\ip{V_s}{Z}=\ip{\eta}{Z}=0
\end{equation}
follow by integration by parts. For the rational part of $V_*$,
$\ip{2C(-1+3r^2)/(1+r^2)^3}{Z}=-C^2\Omega/2$; this explains
the exact gauge-feedback coefficient $d_0/J$.

Set $F_t=e^{tL_s}F$, $V_t=e^{tL_s}V_s$, where $L_s$ is the radial
restriction to $Y^\perp$, and define
\begin{equation}\label{four:eq:K}
 K(r,s)=\frac12\int_0^\infty[V_t(r)F_t(s)+F_t(r)V_t(s)]\dd t,
 \quad
 B(f,g)=\Omega^2\int\!\int K(r,s)\bar f(r)\bar g(s)r^3s^3\dd r\dd s.
\end{equation}
Here $\bar f$ is the spherical average, so the fields need
not be radial. Theorem~\ref{foura:thm:threshold} proves absolute convergence,
also after the indicated first derivatives, and gives
\begin{equation}\label{four:eq:Kbounds}
 |K|+|rK_r|+|sK_s|
 \leq{C(1+|\log(1+r)-\log(1+s)|)^2
 \over(1+r)^2(1+s)^2(2+r+s)^2},
\end{equation}
\[
 |K_s(r,s)|\leq Cs(1+r)^{-4}(1+\log(1+r))^2\quad(0\leq s\leq1),
\]
and its transpose. The hypotheses of that theorem apply to precisely
$V_s$ and $F$ above. Its algebraic-source derivative and its derivative
at the origin are separate estimates, both needed for the
differentiated form.

For $r=e^x,s=e^y\geq1$, the kernel on $L^2(\dd x)$ after writing
$\bar f(r)=r^{-1}a(x)$ is $r^3s^3K(r,s)$ and is bounded by
$Ce^{-|x-y|}(1+|x-y|)^2$. On the two small-radius and mixed regions its
bounds are $Ce^{3x+3y}$ and $Ce^{-x+3y}(1+x)^2$, or the transpose.
The row and column integrals are finite. Schur's inequality and Hardy give
\begin{equation}\label{four:eq:Schur}
 |B(f,g)|\leq C\|\bar f\|_{L^2(r\dd r)}
                      \|\bar g\|_{L^2(r\dd r)}
 \leq C\|f\|_{\D}\|g\|_{\D}.
\end{equation}
The same calculation applies to
\begin{equation}\label{four:eq:dilationkernel}
 K_{\rm dil}=-5K-rK_r-sK_s,
 \qquad B_{\rm dil}(f,f)=B(f,f)+2B(f,\Lambda f),
 \quad\Lambda f=f+z\cdot\nabla f.
\end{equation}
Indeed $1+2-2\cdot4=-5$ after integrating both dilation derivatives
against the four-dimensional measures. This accounts for every measure
term in the moving scale derivative.

The full correction is
\begin{equation}\label{four:eq:Gamma}
 \Gamma(f)=B(f_s,f_s)-p_Y\alpha(f)\ip{f_s}{\eta},\qquad
 f_s=\Pi_{\rm rad}f-\alpha(f)Y,\quad\alpha(f)=\ip{f}{Y}.
\end{equation}
All pairings use the full Euclidean measure. It is continuous on $\D$,
with $|\Gamma(f)|\leq C\|f\|_{\D}^2$.

To justify the homogeneous domain, approximate any $f\in\D$ by compact
smooth fields, correcting its finitely many prescribed moments with a
fixed compact dual family. Such a family exists because the tests are
linearly independent as distributions. Sobolev duality makes the
correction coefficients tend to zero. If $\Delta f\in L^2$, ordinary
cutoff and mollification also converge in the joint norm
$\|\nabla f\|_2+\|\Delta f\|_2$: the extra Laplacian cutoff terms cost
$CR^{-1}\|\nabla f\|_{2,\{R<|x|<2R\}}$ and
$CR^{-1}\|f\|_{4,\{R<|x|<2R\}}$. Thus \eqref{four:eq:Gamma} has a unique
extension, independent of approximants. No uniform $L^2$ norm of those
approximants is asserted.

The heat pairings with $Z$ are conserved and zero by
\eqref{four:eq:testidentities}. Integration by parts with radial cutoffs is
legitimate: $Z=O(r^{-2})$, and each source heat flow has its finite-time
inverse-fourth-power or faster tail. The boundary Wronskian vanishes.
Absolute \eqref{four:eq:Kbounds} then permits Fubini, giving $B(Z,f)=0$.
Likewise $B(Y,f)=0$. For compact smooth stable $f$, differentiate
$\ip{f}{V_t}\ip{f}{F_t}$ and integrate in $t$. Its upper endpoint is
zero, since the heat estimates give $L^{4/3}$ bounds
$C(1+\log t)t^{-1/2}$ and $Ct^{-1/2}/(1+\log t)$.
Its lower endpoint is the strong heat limit. Hence
\[
 2B(f,Lf)=-\ip{f}{V_s}\ip{f}{F}.
\]
Since $\alpha(Lf)=\nu\alpha(f)$ and $(L+\nu)\eta=F$, the mixed term
in \eqref{four:eq:Gamma} contributes $-p_Y\alpha(f)\ip{f_s}{F}$.
Consequently
\begin{equation}\label{four:eq:cancel}
 D\Gamma(f)[Lf]=-\ip{f}{V_*}\ip{f}{F},\qquad
 D\Gamma(f)[Z]=D\Gamma(f)[\partial_aQ]=0.
\end{equation}
The last equality for translations follows by radial parity. The one
for $Z$ uses the homogeneous extension and \eqref{four:eq:testidentities};
it does not insert a non-$L^2$ resonance into an $L^2$ spectral space.

The form also admits a stable-energy bound. Put
$\omega=2/(1+r^2)$ and $f=\omega v$ in stereographic coordinates.
Direct integration by parts gives
\[
 \int_{\R^4}|\nabla f|^2=\int_{S^4}(|\nabla v|^2+2v^2),\qquad
 \cE(f):=\int(|\nabla f|^2-3Q^2f^2)
       =\int_{S^4}(|\nabla v|^2-4v^2).
\]
The spherical eigenvalues $l(l+3)$ show that the negative index is
one, with the five tangents as homogeneous kernel; only $Z$ is radial.
The single negative direction is the positive $L^2$ eigenfunction $Y$.
On $Y^\perp$, nonnegativity follows first from the $L^2$ spectral
theorem and then by the moment-preserving homogeneous density above.
On the radial space with both $Y$ and $\psi$ moments zero it is
coercive in $\D$. Indeed a normalized countersequence with energy
tending to zero has, by compactness of multiplication by the decaying
potential, a strong homogeneous limit with zero energy and both
moments. Nonnegativity on $Y^\perp$ implies that this limit solves
$Lf=cY$; pairing against $Y$ gives $c=0$. Its radial kernel is
$\operatorname{span}\{Z\}$, and $\ip{Z}{\psi}=J\ne0$ removes it,
contradicting normalization. For an arbitrary stable radial field
subtract $\ip{f}{\psi}Z/J$. Both $B$ and $\cE$ are unchanged.
Consequently
\[
 |B(f,g)|\leq C\cE(f)^{1/2}\cE(g)^{1/2}
 \quad(f,g\text{ radial and stable}).
\]
This proves the proposition and the stable-energy bound for the
kernel part of \eqref{four:eq:Gamma}.
\end{proof}

For the time-dependent argument, boundedness of $\Gamma$ on $\D$ is
not enough: its derivative must pair with an $L^2$ forcing. The next
lemma establishes that additional property and estimates the
coefficients produced by moving scales and centers.

\begin{lemma}[The scalar force and motion coefficients]\label{four:lem:tests}
If $\|f\|_{\D}\leq k$ and $\ip{f}{\psi}=0$, let $p=\ip{f}{V_*}$ and
$H^{\rm sc}_f=D\Gamma(f)+p\psi/J$. Then
\begin{equation}\label{four:eq:Htest}
 |H^{\rm sc}_f(r)|\leq Ck(1+r)^{-3},
 \qquad\|D\Gamma(f)\|_2\leq Ck.
\end{equation}
For $f=\epsilon_i$, set
\[
 M_i^\lambda=\Gamma(f)+D\Gamma(f)[\Lambda f]
                      +(p/J)\ip{\Lambda f}{\psi},\quad
 M_i^\xi=D\Gamma(f)[\nabla f]+(p/J)\ip{\nabla f}{\psi}.
\]
With $G=\|\Delta e\|_2+\|3S^2e\|_2$, these satisfy
\begin{equation}\label{four:eq:Mtests}
 |M_i^\lambda|+|M_i^\xi|\leq C_N\min(k^2,WG).
\end{equation}
\end{lemma}
\begin{proof}
The $B$ derivative is $H_f(r)=2\Omega\int K(r,s)\bar f(s)s^3\dd s$.
For $R=1+r\geq2$, splitting at $s=r$ in \eqref{four:eq:Kbounds} gives
\[
 \left(\int|K(r,s)|^{4/3}s^3\dd s\right)^{3/4}\leq CR^{-3}.
\]
On $1<s<r$ the integral before the $3/4$ power is bounded by
$CR^{-16/3}\int_1^r s^{1/3}(1+\log(R/s))^{8/3}\dd s$;
on $s>r$ it is bounded by
$CR^{-8/3}\int_r^\infty s^{-7/3}(1+\log(s/R))^{8/3}\dd s$.
The remaining region is bounded. H\"older and Sobolev prove
\eqref{four:eq:Htest}; the extra terms are fixed compact or exponentially
decaying tests with coefficients $O(k)$. In particular $D\Gamma$ is a
continuous linear map from $\D$ into $L^2$.

For the centre derivative let $A_a$ be the degree-one spherical
coefficient of $f$. Then
$D(B(f,f))[\partial_af]=-\Omega\int A_aH_f'r^3\dd r$.
The maps $f\mapsto r^4H_f'$ and $f\mapsto r^3H_f'$ are bounded
from $L^2(r\dd r)$ into $L^2(\dd r/r)$ by Schur.
Their kernels in logarithmic coordinates are $r^4K_rs^3$ and
$r^3K_rs^3$. At large radii the first has the same bound as above and
the second gains $r^{-1}$. At $r\leq1$ the separate derivative bound
in \eqref{four:eq:Kbounds} gives factors $r^5$ and $r^4$, respectively.
Thus there is no singularity at the origin. The identities
\[
 \int|a''+2a'-3a|^2\dd x
 =\int(|a''|^2+10|a'|^2+9|a|^2)\dd x,
 \quad a(x)=A_a(e^x),
\]
and Hardy imply
\[
 |D(B(f,f))[\partial_af]|
 \leq Ck\min(k,\|\Delta f\|_2).
\]
The dilation coefficient obeys the bound in \eqref{four:eq:Schur} with
$K_{\rm dil}$.

For the improved radial norm, positivity and the baseline imply
$\|\bar\epsilon_i\|_{L^{1,\infty}(\R^2)}\leq CW/\lambda_i$.
The positive $g$ part has $r\,dr$ mass at most $CW/\lambda_i$.
Each bubble is a Newton potential of positive source mass
$C\lambda_j$, whose spherical average about any centre is at most
$C\lambda_j/r^2$. Subtraction therefore has the claimed weak norm.
The dimension-drop identity
\[
 \int|f''+3f'/r|^2r^3\dd r
 =\int|f''|^2r^3\dd r+3\int|f'|^2r\dd r
\]
and weak Nash in two dimensions give
\begin{equation}\label{four:eq:Nash}
 \|\bar\epsilon_i\|_{L^2(r\dd r)}^2\leq CWG.
\end{equation}
For completeness, weak Nash follows from
$\|f\|_2\leq C\|f\|_{1,\infty}^{1/3}\|f\|_4^{2/3}$ and
$\|f\|_4\leq C\|f\|_2^{1/2}\|\nabla f\|_2^{1/2}$.
Apply these first to amplitude truncations followed by a spatial
cutoff. For fixed truncation height $M$, the cutoff-gradient error
has square $O(R^{-2}M\|f\|_{1,\infty})$; let $R$, then $M$, tend to
infinity. This proves the inequality without presuming $f\in L^2$.

Every fixed compact or exponentially decaying test $T$ satisfies
\[
 |\ip{f}{T}|\leq C_T\min(k,\|\Delta f\|_2)
 \quad\hbox{when }\ip{f}{\psi}=0.
\]
Indeed replace $T$ by $T-(\int T/\int\psi)\psi$. Its Newton
potential lies in $L^2$, since its leading inverse-square tail
vanishes, and use joint graph density and Newton duality.
After integrating derivatives onto their tests, every finite-rank
or feedback product has a critical factor $O(k)$ and a graph factor
$O(\lambda_iG)$. The algebraic $V_*$ is only used for the critical
factor; no compact-tail assertion about it is needed.
Thus these products are $O(k^2)$ and $O(k\lambda_iG)$.
Combine this with \eqref{four:eq:Nash}, the centre estimate above,
$W\geq c\lambda_i$, and $k\leq1$ to obtain \eqref{four:eq:Mtests}.
\end{proof}

Because \eqref{four:eq:Htest} is continuous from $\D$ into $L^2$,
joint graph approximation extends the first identity in
\eqref{four:eq:cancel} to $f\in\D$, $\Delta f\in L^2$.
Here $D\Gamma(f)$ also denotes its $L^2$ representative furnished by
Lemma~\ref{four:lem:tests}; the kernel proof of this representation
applies to every $f\in\D$. When $Lf\in L^2$ but $Lf$ is not known
to lie in $\D$, the expression $D\Gamma(f)[Lf]$ means
\[
 \int_{\mathbb R^4}D\Gamma(f)(z)\,Lf(z)\,\dd z.
\]
This interpretation is canonical. Choose compact smooth,
moment-preserving $f_j\to f$ in
$\|\nabla\cdot\|_2+\|\Delta\cdot\|_2$. Sobolev duality and
$3Q^2\in L^4$ give
\[
 \|Lf_j-Lf\|_2\leq\|\Delta(f_j-f)\|_2+
       \|3Q^2\|_4\|f_j-f\|_4\longrightarrow0,
 \qquad \|D\Gamma(f_j)-D\Gamma(f)\|_2\longrightarrow0.
\]
Thus the left side of \eqref{four:eq:cancel} converges as an $L^2$
pairing, while its right side converges by continuity of the fixed
test functionals on $\D$. This proves the extended identity and its
independence of the approximating sequence.

For the captured fields used below, the moving paths are $C^1$ in
$\D$ on every compact preterminal interval: the cutoff field is
smooth with fixed compact support, and the remaining terms are finite
sums of smooth positive-scale bubbles with their explicit
inverse-square tails. The ordinary Fr\'echet chain rule therefore
applies to $\Gamma(\epsilon_i(t))$. Substitution of the moving
equation uses the preceding $L^2$ interpretation for $L\epsilon_i$.
Pairings with moving scale tangents or cross-core scale velocities
are instead taken in their homogeneous sense; they also converge
absolutely, since their tails are $O(|z|^{-2})$ and the representative
of $D\Gamma(\epsilon_i)$ has tail $O(|z|^{-3})$. Hence no global
$L^2$ norm of a scale tangent is asserted or required.

\subsection{Differentiation along the moving configuration}

The compact physical constraints are those of Theorem~\ref{foura:thm:chart}.
In particular $\ip{\epsilon_i}{\psi}=0$, with all four compact
odd translation constraints also retained. The physical Jacobian is
not replaced by its block diagonal. To recall why its inverse is
uniform, multiply row $(i,a)$ by $\lambda_i$ and put
$s=\lambda_j/\lambda_i$, $b=(\xi_j-\xi_i)/\lambda_i$. Its tangent entry is
$s^{-2}\int Z_b((z-b)/s)\psi_a(z)\dd z$. The entries are bounded;
they vanish for a larger-scale column and for comparable separated
scales. In every contrary sequence, order the extracted scale classes
by increasing scale. The limiting matrix is bounded lower triangular
with the fixed invertible compact Gram blocks on its diagonal.
It cannot have an unbounded inverse. The differentiated error-test
matrix is $O(k)$ and is absorbed. This proves
\begin{equation}\label{four:eq:speeds}
 |\lambda_i'|+|\xi_i'|\leq C_Nv.
\end{equation}
For relative chart uniqueness the corresponding relative matrix has
the extra factor $s$; every off-diagonal entry then tends to zero.
These are different matrices with different purposes.

Set $R_S=S^3-\sum_jQ_j^3$ and $C_S=3Se^2+e^3$ and define exactly
\[
 \mathcal E_i=R_S+3(S^2-Q_i^2)e+C_S+A-\sum_{j\ne i}\partial_tQ_j,
 \quad E_i(z)=\lambda_i^3\mathcal E_i(\xi_i+\lambda_i z).
\]
The velocity of each other core is
\begin{equation}\label{four:eq:crossvel}
 \partial_tQ_j=-\lambda_j^{-2}
  [\lambda_j'Z((x-\xi_j)/\lambda_j)
     +\xi_j'\cdot\nabla Q((x-\xi_j)/\lambda_j)].
\end{equation}
The exact moving equation and differentiated scale constraint are
\begin{align}\label{four:eq:moving}
 \lambda_i^2\partial_t\epsilon_i={}&L\epsilon_i+E_i
 +\lambda_i\lambda_i'(Z+\Lambda\epsilon_i)
 +\lambda_i\xi_i'\cdot(\nabla Q+\nabla\epsilon_i),\\
 0={}&J\ip{\epsilon_i}{F}+\ip{E_i}{\psi}
 +\lambda_i\lambda_i'[J+\ip{\Lambda\epsilon_i}{\psi}]
 +\lambda_i\xi_i'\cdot\ip{\nabla\epsilon_i}{\psi}.
 \nonumber
\end{align}
Use \eqref{four:eq:cancel}, then the second line of \eqref{four:eq:moving}.
With $p_i=\ip{\epsilon_i}{V_*}$ and
\[
 q_i(x)=\lambda_i^{-2}H^{\rm sc}_{\epsilon_i}
                  ((x-\xi_i)/\lambda_i),\qquad
 |q_i|\leq Ck\lambda_i d_i^{-3},
\]
the exact identity is
\begin{equation}\label{four:eq:scalarid}
 (\lambda_i\Gamma(\epsilon_i))'
 =\lambda_i'p_i+\int\mathcal E_iq_i
       +\lambda_i'M_i^\lambda+\xi_i'\cdot M_i^\xi.
\end{equation}
Thus the compact scale constraint converts the quadratic cancellation
into the term $+\lambda_i'p_i$, which will cancel the scale work in
the baseline derivative. The remaining forcing and motion coefficients
are displayed separately in \eqref{four:eq:scalarid}.

\subsection{Estimates for the correction terms}

Proposition~\ref{foura:prop:budget} gives, in these very constraints,
\begin{equation}\label{four:eq:graph}
 w_i=\min(\lambda_i,d^{3/2}d_i^{-1/2}),\quad
 X_i=\|\sqrt{w_i}\Delta e\|_2,\quad
 \sum_iX_i^2\leq C_N(\Lambda_0V^2+\zeta_*P),\quad
 G\leq C_N(V+P).
\end{equation}
For $t_i=\lambda_i^{-2}\one_{|x-\xi_i|<R_0\lambda_i}$ its core and
fast-test conclusions are
\begin{equation}\label{four:eq:corefast}
 0\leq C_S\leq3Se^2+|e|^3,\quad
 \int t_iC_S\leq C_{N,R_0}(1+k)X_i^2,\qquad
 \left|\int e\nabla Y_i\right|\leq C_N\sqrt{\lambda_i}X_i.
\end{equation}
The nonnegativity uses $e\geq-S$. The first core term is bounded by
$\|\sqrt{St_i}e\|_2^2$; the cubic term by
$\|e\|_4\|\sqrt{t_i}e\|_{8/3}^2$. These estimates use the exact convex
remainder, including where $e/S$ is not small.

\begin{lemma}[Two-centre coefficients and individual static force]
\label{four:lem:pairs}
Uniformly in all scales and centres,
\begin{align}\label{four:eq:pairs}
 \lambda_i\lambda_j\int d_i^{-4}d_j^{-2}
 &\leq Cab(1+|\log a|)\leq C(a+b),
\nonumber\\[-2pt]&\hspace{8mm}a=\lambda_i/R_{ij},\quad b=\lambda_j/R_{ij},\\
 \lambda_i\int d_i^{-3}d_j^{-2}&\leq C\lambda_i/R_{ij},\nonumber\\
 \|(S^2-Q_i^2)L_i\|_{4/3}+\|R_S\|_{2,1}
       +\int R_SL_i&\leq C_NP.\nonumber
\end{align}
Every coefficient in the first line, and each of
$\int Q_j\partial_{\lambda_i}K_i$, $\int Q_j\nabla Y_i$, and
$\lambda_i\int Q_j\nabla^2L_i$, is bounded and has square at most
$C_NWP_{ij}$. Moreover
\begin{equation}\label{four:eq:statictrans}
 \left|\int R_S\nabla Q_i\right|\leq C_N\zeta_*^{1/4}P,
 \qquad -\sum_i\int R_SK_i\geq c_NP
\end{equation}
for late separated configurations.
\end{lemma}
\begin{proof}
The positive Feynman parameter formula reduces the first integral,
before multiplying by $\lambda_i\lambda_j$, to
$C\int_0^1t/A(t)\dd t$, with
$A=t\lambda_i^2+(1-t)\lambda_j^2+t(1-t)|\xi_i-\xi_j|^2$.
Use $A\geq t[\lambda_i^2+(1-t)(\lambda_j^2+|\xi_i-\xi_j|^2)]$.
For the second integral its parameter integrand is
$Ct^{1/2}A^{-1/2}$; $A\geq t(1-t)R_{ij}^2$ proves the bound.
The three stated coefficient kernels are bounded by
$C\lambda_id_i^{-4}$ in their indicated pairings.
Finally $(a+b)^2=(\lambda_i+\lambda_j)P_{ij}\leq CWP_{ij}$.

For the cross-linear norm, split each pair into
$d_i<cR_{ij}$, $d_j<cR_{ij}$, and their complement.
The only critical norms needed are
$\|d_i^{-4}\|_{4/3}=C\lambda_i^{-1}$ and
$\|d_i^{-2}\one_{d_i<CR_{ij}}\|_{4/3}\leq CR_{ij}$.
They give the displayed $CP_{ij}$ bound for both
$Q_iQ_jL_i$ and $Q_j^2L_i$.
For the Lorentz bound use $R_S\leq C_N\sum_{j\ne l}Q_j^2Q_l$.
On $d_l\geq cR_{jl}$, freeze $Q_l$ and use $\|Q_j^2\|_{2,1}\leq C$.
On the complement freeze $Q_j^2$ and use
$\|Q_l\one_{d_l<CR_{jl}}\|_{2,1}
 \leq C\lambda_l[1+\log(R_{jl}/\lambda_l)]$.
The coefficient $b^2(1+|\log b|)$ is bounded.
Lorentz duality with $L_i\in L^{2,\infty}$ gives $\int R_SL_i\leq CP$.

Here is a full individual translation argument. For positive integers
$m_a$ with $\sum_{a\in A}m_a=4$, $|A|\geq2$, let
$I_m=\int\prod_aQ_a^{m_a}$. Its Feynman formula gives
\[
 \partial_{\xi_i}I_m=-4\sum_{j\ne i}w_{ij}(\xi_i-\xi_j),\quad
 w_{ij}=C_m\prod_a\lambda_a^{m_a}
 \int_{\sum t_a=1}\frac{t_it_j\prod_a t_a^{m_a-1}}
 {[\sum t_a\lambda_a^2+\sum_{a<b}t_at_b|\xi_a-\xi_b|^2]^3}\dd t.
\]
Fix $0<\varepsilon<1/4$, $p=m_i+m_j$. Bound the other scale factors by
$\lambda_a^{m_a}\leq\mathcal A^{m_a/2}t_a^{-m_a/2}$ and set
$q=t_i+t_j$, $s=t_i/q$. For $p<4$ this gives
\[
 w_{ij}\leq C\lambda_i^{m_i}\lambda_j^{m_j}
 \int_0^1\!\int_0^1
 {q^{p/2}(1-q)^{(4-p)/2-1}s^{m_i}(1-s)^{m_j}
 \over(A_0+qB)^{(p+2)/2}}\dd s\dd q,
\]
where $A_0=s\lambda_i^2+(1-s)\lambda_j^2$ and
$B=s(1-s)|\xi_i-\xi_j|^2$. For $p=4$ set $q=1$ and omit its integral.
Put $\gamma=p/2-1+2\varepsilon$. Use
\[
 \lambda_i^{m_i}\lambda_j^{m_j}
 \leq(\lambda_i\lambda_j)^{1-2\varepsilon}A_0^\gamma
 s^{-(m_i-1+2\varepsilon)/2}(1-s)^{-(m_j-1+2\varepsilon)/2},
\]
\[
 (A_0+qB)^{(p+2)/2}\geq A_0^\gamma[q(A_0+B)]^{2-2\varepsilon},
 \qquad A_0+B\geq s(1-s)R_{ij}^2.
\]
The remaining beta exponents are $p/2-2+2\varepsilon$ in $q$ and
$m_i/2-3/2+\varepsilon$, $m_j/2-3/2+\varepsilon$ in $s,1-s$.
Their smallest values are $-1+2\varepsilon$ and $-1+\varepsilon$.
Consequently
$w_{ij}\leq C_\varepsilon\zeta_{ij}^{1-2\varepsilon}/R_{ij}^2$
and
$w_{ij}|\xi_i-\xi_j|\leq
C_\varepsilon\zeta_{ij}^{1/2-2\varepsilon}P_{ij}$.
Take $\varepsilon=1/8$ and differentiate the finite bubble energy
$\mathcal J(S)=\int(|\nabla S|^2/2-S^4/4)$.
Its centre derivative equals $\int R_S\nabla Q_i$ and its mixed terms
are a finite linear combination of the $I_m$. This proves the first
part of \eqref{four:eq:statictrans}, individually for every $i$.

For its sign part, the same finite bubble energy is
$N\mathcal J(Q)$ minus a positive linear combination of the mixed
quartic integrals. In particular the unordered $31$ coefficient is
$-1$ after the equal cross-gradient integrals combine, the $22$
coefficient is $-3/2$, the $211$ coefficients are $-3$, and the $1111$
coefficient is $-6$. Under
$t_a=(u_a/\lambda_a)/(\sum_bu_b/\lambda_b)$, the projective Feynman
integrand is a positive constant times
\[
 {\prod_a u_a^{m_a-1}\over
 [\sum_a u_a^2+\sum_{a<b}\zeta_{ab}^{-1}u_au_b]^2}\dd u.
\]
The scale factors cancel between numerator, Jacobian, and denominator.
Along $\sum_i\partial_{\lambda_i}$,
\[
 (\zeta_{ij}^{-1})'
 =-(\zeta_{ij}^{-1}-2)(\lambda_i^{-1}+\lambda_j^{-1})<0.
\]
Thus every mixed contribution has favorable derivative.
For a $31$ pair the integral is
$H(D)=c\int_0^1u^2[u^2+(1-u)^2+Du(1-u)]^{-2}\dd u$,
$D=\zeta_{ij}^{-1}$. Differentiation and the substitution
$s=D(1-u)$ on $u>1/2$ give $-H'(D)\sim c'D^{-2}$,
$c'>0$, with limiting integrand a positive multiple of
$s/(1+s)^3$. The lower half is $o(D^{-2})$, by splitting at $u=1/D$.
Hence its scale derivative is bounded below by $cP_{ij}$ at large $D$.
Since $\partial_{\lambda_i}\mathcal J(S)=\int R_SK_i$, finite summation
proves the sign statement. Only the explicit bubble sum has been
assigned finite energy.
\end{proof}

The arbitrary-radius estimate controls the time-integrated momentum
work, while the signed angular mass gives a different estimate needed
at the endpoints. Neither follows from a global $L^2$ bound on the
remainder.

\begin{lemma}[Momentum and relative endpoint bounds]\label{four:lem:momentum}
There is a uniformly vanishing Gaussian moment $M$ such that
\begin{equation}\label{four:eq:momentum}
 |b_i|^2\leq C_NWV+C_N,\qquad
 v\sum_i|b_i|^2\leq\varepsilon P+C_{\varepsilon,N}W(V^2+M^2).
\end{equation}
Furthermore
\begin{equation}\label{four:eq:ab}
 \beta_*:=\sup_I\max_i\lambda_i|b_i|^2/W\to0,\qquad
 \alpha_*:=\sup_I\max_i\lambda_i|b_i|/W\to0.
\end{equation}
\end{lemma}
\begin{proof}
Let $r$ be the simultaneous signed static response and $f=e-r$.
Theorems~\ref{foura:thm:border} and~\ref{foura:thm:adjoint} give, simultaneously,
\[
 \|r\|_{4,1}\leq C_NZ_*,\quad
 r=(-\Delta)^{-1}\mathcal M,\quad \|\mathcal M\|_1\leq C_N\Lambda_0,
 \qquad
 \left|\int f\nabla L_i\right|^2\leq C_N(WV+Z_*^2).
\]
These use the signed Newton source and every-radius annular duality;
they do not presume a strong $L^2$ static background.
Write exactly
\[
 \Psi_i=\chi\nabla L_i+B_i,\quad
 B_i=C(1-\chi)\nabla G_i-C\chi\nabla H_i
                    +(\theta-\chi)(\nabla L_i-C\nabla N_i).
\]
The difference is smooth at the core and has buffered Gaussian decay.
For a fixed larger allowed variance,
$|B_i|^2/G_i\leq C\HH_{h_+}$, with fixed polynomial factors allowed.
Positivity gives $|\int uB_i|^2\leq CWM$.
Static bare momenta are $O(Z_*)$ by Lorentz duality, and
\[
 \int Q_i\nabla L_i=0,\qquad
 \left|\int Q_j\nabla L_i\right|\leq C\lambda_j/R_{ij}\quad(j\ne i).
\]
Together these prove the first bound of \eqref{four:eq:momentum}.
For the second, use $Z_*\leq C_NWP$, boundedness of $Z_*$, and
$(\lambda_j/R_{ij})^4\leq CWP_{ij}$.
Young's inequality bounds $vZ_*^2$ and each squared cross coefficient
by $\varepsilon P+CWv^2$. The dynamic part costs $CWvV$ and the
smooth part $CWMv\leq CW(V^2+M^2)$.

For \eqref{four:eq:ab}, positivity and the signed Newton representation of
the bubbles give
\[\int_0^\infty r|\Pi_1\epsilon_i(r)|\dd r\leq CW/\lambda_i.\]
Indeed a source point at radius $\rho$ has degree-$l$ radial kernel
proportional to $\min(r,\rho)^l/\max(r,\rho)^{l+2}$, whose
$r\,dr$ integral is $1/(l+2)+1/l$ for $l\geq1$.
Weighted Cauchy and then $L^4$ H\"older give
\[
 |\ip{\epsilon_i}{\nabla Q}|^2
 \leq C\left(\int r|\Pi_1\epsilon_i|\dd r\right)
          \left(\int r^5|\Pi_1\epsilon_i||Q'|^2\dd r\right)
 \leq CkW/\lambda_i.
\]
The test $r^2|Q'|^2$ is in $L^{4/3}(r^3\dd r)$ at both endpoints.
The bounded cross terms and smooth part then give
\[
 \frac{\lambda_i|b_i|^2}{W}
 \leq Ck+\frac{C_N\lambda_i}{W}+C\lambda_iM\longrightarrow0
\]
by \eqref{four:eq:baseline}. Finally,
\[
 \frac{\lambda_i|b_i|}{W}
 =\left(\frac{\lambda_i|b_i|^2}{W}\right)^{1/2}
  \left(\frac{\lambda_i}{W}\right)^{1/2}\longrightarrow0.
\]
\end{proof}

\begin{lemma}[The normal matrix and motion errors]\label{four:lem:normal}
Let $\mathsf A_i=-\lambda_i\int u\nabla_{\xi_i}^2\mathcal P_i$.
Then
\[
 \mathsf A_i=G_0I+\mathsf E_i+\sum_{j\ne i}\mathsf C_{ij}+\mathsf D_i,
\]
\begin{equation}\label{four:eq:normal}
 |\mathsf E_i|^2\leq C\min(k^2,WG),\quad
 |\mathsf C_{ij}|\leq C_N,\quad
 |\mathsf C_{ij}|^2\leq C_NWP_{ij},\quad
 |\mathsf D_i|\leq C\lambda_iM_2,\quad \sup_IM_2\to0.
\end{equation}
For every $\varepsilon>0$ one also has
\begin{equation}\label{four:eq:payments}
 v\min(k^2,WG)\leq\varepsilon P+C_{\varepsilon,N}WV^2,
\end{equation}
and $v|c|$, respectively $v|c|^2$, is at most
$\varepsilon P_{ij}+C_\varepsilon Wv^2$ if
$|c|^2\leq CWP_{ij}$, respectively if also $|c|\leq C$.
\end{lemma}
\begin{proof}
The safe kernel identity is
\[
 \nabla_{\xi_i}^2\mathcal P_i-\chi\nabla^2L_i
 =C(1-\chi)\nabla^2G_i-C\chi\nabla^2H_i
       +(\theta-\chi)\nabla^2(L_i-CN_i).
\]
It is smooth at the core and controlled by the buffered Gaussian and
annular moments; it gives $\mathsf D_i$. The own bubble gives
$G_0I=\int\nabla Q\otimes\nabla Q$ by integration by parts. Cross
bubbles give $\mathsf C_{ij}$ by Lemma \ref{four:lem:pairs}.
The remaining matrix is $\mathsf E_i=-\int\epsilon_i\nabla^2Q$.
Its critical bound is $Ck$. Its trace has square at most $CWG$ by
\eqref{four:eq:Nash}, since $\Delta Q=-Q^3$ is in
$L^2(r^5\dd r)$. For a traceless component let $A_2$ denote its
degree-two coefficient and $T_2$ its Hessian test. As in the previous
lemma, the genuine signed angular mass obeys
$\int r|A_2|\dd r\leq CW/\lambda_i$.
Writing $a(x)=A_2(e^x)$ gives
\[
 \int|a''+2a'-8a|^2\dd x
 =\int(|a''|^2+20|a'|^2+64|a|^2)\dd x,
 \quad\|A_2\|_{L^2(\dd r/r)}\leq C\lambda_iG.
\]
Therefore
\[
 \left|\int A_2T_2r^3\dd r\right|^2
 \leq{CW\over\lambda_i}\int r^5|A_2|T_2^2\dd r
 \leq CWG\left(\int r^{12}T_2^4{\dd r\over r}\right)^{1/2}
 \leq CWG.
\]
Here $T_2=O(r^2)$ at zero and $O(r^{-4})$ at infinity. This controls
every matrix entry, not only the trace.

To prove \eqref{four:eq:payments}, on $P\geq C_\varepsilon k^2v$ use
$vk^2$; on its complement use
$G\leq C(V+P)\leq C_{\varepsilon,N}V$ and $v\leq V$.
When $P=0$ only the latter branch is needed unless the expression
is already zero. There is no division by $P$.
The last two assertions are ordinary Young inequalities using
$|c|^2\leq CWP_{ij}$ and $|c|^4\leq CWP_{ij}$, respectively.
\end{proof}

\subsection{Control of the scalar errors}

Three positive quantities will absorb the nonlinear and heat-source
errors: the convex remainder away from the cores, the exterior cubic
source, and the heat-kernel contribution from differentiating $h$.
The static interaction supplies a fourth favorable term, $P$.
We keep fixed fractions of all four terms for the translation estimate.

Let $\mathcal T_i=K_i+CH_i$ on $\{\theta>0\}$ and retain
\[
 B_{\rm cvx}=\int\theta C_S\sum_i(-\mathcal T_i)_+,\quad
 B_{\rm ext}=C\sum_i\int(1-\theta)u^3G_i,\quad
 B_{\rm heat}=Cc_4(1-\kappa)\sum_i\int u\HH_h(x-\xi_i),
\]
where $-\Delta N_i=c_4\delta_{\xi_i}$, $c_4=2\Omega$.
Choose $b$ small first and then $R_0$ large. The explicit kernels give
\begin{equation}\label{four:eq:favorable}
 -\mathcal T_i\geq cd_i^{-2}
 \quad(R_0\lambda_i\leq|x-\xi_i|,\ \theta>0),
 \qquad(\mathcal T_i)_+\leq Ct_i.
\end{equation}
Indeed $H_i$ is bounded by $C/h_0$ and $-K_i\geq cd_i^{-2}$ there.

\begin{proposition}[Differential inequality after scalar correction]\label{four:prop:scalar}
For $W_{\rm sc}=W+\sum_i\lambda_i\Gamma(\epsilon_i)$,
\begin{equation}\label{four:eq:scalarpaid}
 W_{\rm sc}'\geq cP+cB_{\rm cvx}+cB_{\rm ext}+cB_{\rm heat}
       -\sum_i\xi_i'\cdot b_i-Wr_{\rm sc},\qquad r_{\rm sc}\geq0,\quad
 \int_Ir_{\rm sc}\to0.
\end{equation}
The constants leave positive fractions of the favorable terms available
for the translation correction.
\end{proposition}
\begin{proof}
At fixed parameters,
$(\partial_t+\Delta)G_i=-c_4\delta_{\xi_i}
+c_4(1-\kappa)\HH_h$. Its delta cancels exactly the one in
$\Delta R_i=-3Q_i^2K_i-Cc_4\delta_{\xi_i}$.
Thus the full nonmotion part is
\[
 \mathcal B_0=-\sum_i\int\theta(u^3-3Q_i^2u)K_i
 -C\sum_i\int\theta u^3H_i+B_{\rm ext}+B_{\rm heat}
 -\sum_i\int uJ_\theta(R_i),
\]
where $J_\theta(F)=2\nabla\theta\cdot\nabla F+(\Delta\theta)F$.
The complete baseline differential is
\begin{equation}\label{four:eq:Wdiff}
 W'=\mathcal B_0+
 \sum_i\lambda_i'\left(c_a-\int u\theta\partial_{\lambda_i}K_i\right)
 -\sum_i\xi_i'\cdot b_i
 +\sum_i\xi_i'\cdot\int u\theta\nabla Y_i.
\end{equation}
These are combined smooth distributions at the core; no isolated
singular Newton test has been paired with a supposed global $L^2$
time derivative of $u$.

On $\operatorname{supp}\theta$, $u=S+e$. The full-space identities
\[
 \int Q_j^3K_i=3\int Q_i^2Q_jK_i,\qquad
 \int Q_i^3K_i=0
\]
follow from the stationary and tangent equations. They remove all
stationary linear terms; the compact-to-full tail error is
$O_N(\Lambda_0\lambda_*^2)$. The collective static part is at least
$cP$ by \eqref{four:eq:statictrans}; the cross-linear part costs $C_NkP$.
The convex part is exactly $-\int\theta C_S\sum_i\mathcal T_i$.
Keep its favorable tail and bound its positive core contributions by
$C(1+k)\sum_iX_i^2$. The smooth $S^3$ and $S^2e$ heat terms cost
$C_N\Lambda_0(1+k)$, since $\int S^3+\|S^2\|_{4/3}\leq C_N\Lambda_0$.
Their divided integrals vanish by \eqref{four:eq:baseline}.
The commutator uses $R_i=O(\lambda_i^2)$ on its fixed annulus;
its divided integral also vanishes. In particular its common Newton
tails must be combined before the annular estimate.

The scale and centre decompositions in \eqref{four:eq:Wdiff} are exactly
\begin{align}\label{four:eq:decomp}
 c_a-\int u\theta\partial_{\lambda_i}K_i
 &=-p_i-\sum_{j\ne i}\int Q_j\partial_{\lambda_i}K_i
             +\int(1-\theta)g\partial_{\lambda_i}K_i,\\
 \int u\theta\nabla Y_i
 &=\int e\nabla Y_i+\sum_{j\ne i}\int Q_j\nabla Y_i
             -\int(1-\theta)g\nabla Y_i.\nonumber
\end{align}
Here $\int Q_i\partial_{\lambda_i}K_i=c_a$,
$\int Q_i\nabla Y_i=0$, and the exact compact gauge removes the
feedback part of $p_i$.
The term $-\lambda_i'p_i$ cancels \eqref{four:eq:scalarid} with coefficient
one. The cross coefficients are controlled by Lemmas \ref{four:lem:pairs} and
\ref{four:lem:normal}. The annular errors gain $\lambda_i$ or
$\lambda_i^2$. The normal centre error in \eqref{four:eq:decomp} costs
$C_Nv\sum_i\sqrt{\lambda_i}X_i$, at most
$C_N\Lambda_0V^2+C_N\zeta_*P$ by \eqref{four:eq:graph} and Young.

It remains to estimate $\int\mathcal E_iq_i$ in
\eqref{four:eq:scalarid}. We follow the five terms in the definition of
$\mathcal E_i$. Since $|q_i|\leq CkL_i$, its static and
cross-linear terms cost $C_NkP$ and $C_Nk^2P$.
The convex core contributes at most $Ck(1+k)X_i^2$.
On the remaining $\theta$ region,
$|q_i|/(-\mathcal T_i)\leq Ck\lambda_i/d_i$, and a reserved small
fraction of $B_{\rm cvx}$ absorbs it.
The global support of $q_i$ is important. Outside $\theta$ use the
exact identity and inequality
\[
 C_S=g^3-3S^2g+2S^3\leq g^3+2S^3.
\]
On the fixed support of $g$ there, $|q_i|\leq C_bk\lambda_i$;
outside that support $g=0$ and
$S\leq C_b\Lambda_0(1+|x|)^{-2}$. Hence
\begin{equation}\label{four:eq:outerC}
 \int(1-\theta)|q_i|C_S
 \leq C_bk\lambda_i[J_{\rm ann}(t)+\Lambda_0^3],
 \qquad\int_IJ_{\rm ann}\to0.
\end{equation}
Its sum divided by $W$ has vanishing integral. It has not been
charged to a $\theta$-supported favorable term.
The annular $A$ term is bounded by $C_Nk\Lambda_0\mu$, where the
corresponding annular norm $\mu\to0$ uniformly.
For every other core, \eqref{four:eq:speeds} and \eqref{four:eq:crossvel} give
\[
 |\partial_tQ_j|\leq C_Nv d_j^{-2},\qquad
 \left|\int q_i\partial_tQ_j\right|
 \leq C_Nkv\lambda_i/R_{ij}
 \leq C_Nkv\sqrt{WP_{ij}}.
\]
Young's inequality bounds the finite sum by
$\varepsilon P+C_{\varepsilon,N}Wk^2v^2$.
This includes the larger-core scale velocity that need not be a small
entry of the physical chart matrix. Finally the two genuine scalar
motion coefficients are bounded by $Cv\min(k^2,WG)$ and controlled by
\eqref{four:eq:payments}.

Fix all small loss fractions first, then $R_0$, and then take the
chart late. Formula \eqref{four:eq:graph} bounds every occurrence of
$C_{R_0}\sum_iX_i^2$ by $CWV^2+o(P)$. All other divided remainders
have vanishing integrals by \eqref{four:eq:baseline}, the annular and
buffered Gaussian premises, and $\int_I V^2\to0$.
This proves \eqref{four:eq:scalarpaid}, with the indicated positive
fractions retained for the translation estimate.
\end{proof}

\subsection{Translation compensation and force estimates}

Direct differentiation of the combined physical momentum yields
\begin{equation}\label{four:eq:bprime}
 b_i'=\mathsf A_i\xi_i'/\lambda_i+\mathcal F_i,
 \quad
 \mathcal F_i=\int u(\Delta\Psi_i-\kappa\partial_h\Psi_i)
 +\int u^3\Psi_i+\lambda_i'\int u\theta\partial_{\lambda_i}\nabla L_i.
\end{equation}
Expanding cutoffs at infinity justifies Gaussian integration by parts;
$u_t\in L^2(\R^4)$ is never presumed. The constant-Gram correction has
the exact differential
\begin{align}\label{four:eq:vectorid}
 \left(\sum_i{\lambda_i|b_i|^2\over2G_0}\right)'
 ={}&\sum_i\xi_i'\cdot b_i
 +\sum_i\xi_i'\cdot(\mathsf A_i/G_0-I)b_i\\
 &+\sum_i{\lambda_i'|b_i|^2\over2G_0}
 +G_0^{-1}\sum_i\lambda_i b_i\cdot\mathcal F_i.\nonumber
\end{align}
The first term cancels the retained centre work of
\eqref{four:eq:scalarpaid} exactly. No derivative of a Gram error or of a
static response has entered this identity.

Using the nested cutoff $\sigma$, decompose the force as
\[
 \mathcal F_i^{\rm ext}=C\int(1-\sigma)u^3\nabla G_i,\qquad
 \mathcal F_i^{\rm heat}=Cc_4(1-\kappa)\int u\nabla\HH_h,
 \qquad
 \mathcal F_i^{\rm reg}=\mathcal F_i-\mathcal F_i^{\rm ext}
                                      -\mathcal F_i^{\rm heat}.
\]
The full regular part is
\begin{align}\label{four:eq:fullforce}
 \lambda_i\mathcal F_i^{\rm reg}={}&
 \int\theta(u^3-3Q_i^2u)\nabla Q_i
 -C\lambda_i\int\theta u^3\nabla H_i
 +C\lambda_i\int(\sigma-\theta)u^3\nabla G_i\\
 &+\lambda_i\int uJ_\theta(\nabla L_i-C\nabla N_i)
 -\lambda_i'\int u\theta\nabla Y_i.\nonumber
\end{align}
Indeed $\Delta\nabla L_i=-3Q_i^2\nabla Q_i/\lambda_i$,
the two delta derivatives cancel in the combined kernel,
$\partial_hH_i=\Delta H_i=-c_4\HH_h$, and
$\partial_{\lambda_i}\nabla L_i=-\nabla Y_i/\lambda_i$.
Thus no smooth inner cubic or cutoff commutator has been omitted.

\begin{proposition}[Control of the translation correction]\label{four:prop:vector}
For every fixed $\varepsilon>0$, sufficiently late charts satisfy
\begin{align}\label{four:eq:vectorpaid}
 &\left|\sum_i\xi_i'\cdot(\mathsf A_i/G_0-I)b_i\right|
 +\left|\sum_i{\lambda_i'|b_i|^2\over2G_0}\right|
 +G_0^{-1}\left|\sum_i\lambda_i b_i\cdot\mathcal F_i\right|\\
 &\hspace{8mm}\leq\varepsilon(P+B_{\rm cvx}+B_{\rm ext}+B_{\rm heat})
       +Wr_{\rm vec},\qquad\int_Ir_{\rm vec}\to0.\nonumber
\end{align}
\end{proposition}
\begin{proof}
The scale-square term is controlled by \eqref{four:eq:momentum} and
\eqref{four:eq:speeds}. For the matrix work use
$2|Eb|\leq|E|^2+|b|^2$, \eqref{four:eq:normal}, and the same momentum
estimate. The $\mathsf E_i$ part uses \eqref{four:eq:payments}, every
$\mathsf C_{ij}$ uses its bounded-square estimate, and the smooth
part contributes $Cv\lambda_i^2M_2^2$ in addition to the momentum term.
After division by $W$ this is at most $C\lambda_*vM_2^2$.

Consider the first term of \eqref{four:eq:fullforce}. Replacing the
$\theta$ integral by the full captured field costs exactly
$-\int(1-\theta)(g^3-3Q_i^2g)\nabla Q_i$, bounded by
$C\lambda_i$ times a fixed-annular moment of $u+u^3$.
Its work with $b_i$ has vanishing divided integral by $\alpha_*\to0$.
The full identity is
\begin{equation}\label{four:eq:bare}
 \int(\Delta g+g^3)\nabla Q_i
 =\int[R_S+3(S^2-Q_i^2)e+C_S]\nabla Q_i.
\end{equation}
It follows from the stationary tangent equation and integration by
parts. In particular all self and cross stationary linear terms
cancel individually, not merely after summing the forces.

Choose fixed $B_0>1$ with $B_0^2>2C_N$ in the first momentum bound.
On $|b_i|>B_0$, that bound yields
$|b_i|^2\leq C_NWV$, and thus $|b_i|\leq C_NWV$.
Use $\Delta g+g^3=g_t-A$ in \eqref{four:eq:bare}.
The $g_t$ work costs $C|b_i|v\leq CWV^2$; the annular $A$ work
costs $C\lambda_i|b_i|\mu$ and is $Wr$ by $\alpha_*\to0$.
On $|b_i|\leq B_0$ use the right side of \eqref{four:eq:bare}.
Its static and cross-linear parts cost
$C_NB_0\zeta_*^{1/4}P$ and $C_NB_0kP$ by Lemma \ref{four:lem:pairs}.
The convex core costs $C_{B_0,R_0}(1+k)X_i^2$.
Outside the core choose $R_0$ so large that
$B_0|\nabla Q_i|\leq\varepsilon(-\mathcal T_i)$ on the
$\theta$ region. This absorbs its convex work into $B_{\rm cvx}$.
For the extra global region in \eqref{four:eq:bare}, the exact inequality
used in \eqref{four:eq:outerC} gives
\[
 |b_i|\int(1-\theta)C_S|\nabla Q_i|
 \leq C_{b,B_0}\lambda_i[J_{\rm ann}(t)+\Lambda_0^3].
\]
Its divided integral vanishes. The far bubble tail is integrable
because $|\nabla Q_i|$ has the faster inverse-cubic tail.
The large/small momentum split is only an inequality; no selector is
ever differentiated or placed in the primitive.

For the last, exact scale-test term in \eqref{four:eq:fullforce}, decompose
$\int u\theta\nabla Y_i$ as in \eqref{four:eq:decomp}.
The own full integral is zero. The error gives
\[
 Cv|b_i|\sqrt{\lambda_i}X_i
 \leq CX_i^2+C\lambda_i|b_i|^2v^2
 \leq CX_i^2+C\beta_*Wv^2.
\]
Each cross coefficient $c_{ij}$ is bounded with
$|c_{ij}|^2\leq CWP_{ij}$. Use
$2|b_ic_{ij}|\leq|b_i|^2+|c_{ij}|^2$, then the momentum
estimate and the bounded-square pair estimate. The annular tails have
extra scale powers and are $Wr$. In particular this step uses the
relative endpoint momentum bound; it does not demand a $V^4$
integral from $|b_i|^2\leq CWV+C$.

For the smooth inner cubic term write
$u^3=S^3+3S^2e+C_S$ on $\operatorname{supp}\theta$.
The first two terms cost
$C\lambda_i|b_i|\Lambda_0(1+k)$, which is $Wr$ by $\alpha_*\to0$.
On the convex core its work is
$C\lambda_i^3|b_i|(1+k)X_i^2=o(1)X_i^2$.
Outside the core, $\lambda_i|b_i||\nabla H_i|$
is eventually at most a reserved small multiple of
$-\mathcal T_i$, since $\lambda_i|b_i|\to0$ uniformly.
Thus $B_{\rm cvx}$ absorbs the remaining smooth inner convex work.

The commutator gains two powers of the scale:
$\nabla L_i-C\nabla N_i=O(\lambda_i^2)$ with all needed derivatives
on the fixed transition annulus. Its work is $Wr$ using
$\alpha_*\to0$. On the support of $\sigma-\theta$,
$|\nabla G_i|\leq C_bG_i$. Since $\sigma-\theta\leq1-\theta$
and $\lambda_i|b_i|\to0$, this part is absorbed by
$\varepsilon B_{\rm ext}$.

For the exterior and heat terms, fix an
allowed variance $h_+>h$ with a strict gap. Then
\[
 \delta|\nabla G_h|\leq\eta G_h+C_\eta\delta^2\HH_{h_+}
       \quad(r\geq2b),\qquad
 \delta|\nabla\HH_h|\leq\eta\HH_h+C_\eta\delta^2\HH_{h_+}.
\]
Here is a direct proof: $G_h=r^{-2}e^{-r^2/(4h)}$, so
$|\nabla G_h|^2/G_h\leq C_b\HH_{h_+}$ for $r\geq2b$;
likewise $|\nabla\HH_h|^2/\HH_h\leq C\HH_{h_+}$.
Apply $ab\leq\eta a^2+C_\eta b^2$.
The first inequality is not used at the singular origin.
Put $\delta=C\lambda_i|b_i|$. The first terms are reserved
fractions of $B_{\rm ext}$ and $B_{\rm heat}$. After division by
$W$ the remainders have coefficient
\[
 \lambda_i^2|b_i|^2/W\leq\lambda_*\beta_*\to0
\]
times a buffered Gaussian moment of $u$ or spacetime
Gaussian moment of $u^3$. Lemma~\ref{term:gaussian} controls the
finite list of variances and polynomial factors using one heat history.

Every occurrence of $\sum X_i^2$ is bounded by
\eqref{four:eq:graph}. Choose the finitely many loss fractions to sum
below the prescribed $\varepsilon$, then take the chart late.
This proves \eqref{four:eq:vectorpaid}. No integral of $P$ or $P^2$
was required anywhere.
\end{proof}

\subsection{Logarithmic law, overlap, and the physical endpoint}

\begin{proof}[Proof of Theorem~\ref{four:thm:main}]
Add \eqref{four:eq:vectorid} to \eqref{four:eq:scalarpaid} and use
Proposition \ref{four:prop:vector}. The opposite centre works cancel
exactly. Choosing its loss fractions below the reserved positive
fractions yields
\[
 \widetilde W_4'\geq-W(r_{\rm sc}+r_{\rm vec}).
\]
Also
\[
 \left|\sum_i\lambda_i\Gamma(\epsilon_i)\right|
 \leq C_Nk^2\Lambda_0=o(W),\qquad
 \sum_i\lambda_i|b_i|^2\leq N\beta_*W=o(W).
\]
Thus $\widetilde W_4/W\to1$ uniformly and is positive on late
charts; division gives the asserted logarithmic inequality.
For explicit measurability, let $\eta_*\to0$ majorize all uniformly
vanishing coefficients used above, including $k,\lambda_*,\mu$,
$\Lambda_0/W,\alpha_*,\beta_*,M,M_2$ and the finite annular and
Gaussian moments of $u$. Let $J_+$ be the finite sum of the
corresponding positive spacetime Gaussian and annular moments of
$u^3$, with the already fixed larger variances and polynomial factors.
Then $\int_IJ_+\to0$. After the losses are fixed, the errors may be
bounded by
\begin{equation}\label{four:eq:envelope}
 C[V^2+\eta_*(1+v)+\eta_*J_+(t)].
\end{equation}
This is a nonnegative integrable envelope with vanishing integral;
the harmless uniformly bounded ratio $W/\widetilde W_4$ supplies
the desired $r$. No unproved pair-integrability assertion is hidden
in its definition.

At an overlap use the relative bubble matching of capture and the
same fixed compact tests. On their small supports both outer
cutoffs equal one, so the two matched parameter sets solve the same
compact constraint equations for the same physical field $u$.
They lie in the common relative uniqueness neighbourhood by the
capture matching. The relative chart inverse and local uniqueness
therefore make them equal up to permutation. This conclusion uses
the compact chart equations themselves, rather than a diagonal
approximation to the physical velocity matrix.
Consequently the common $G_h$ term in \eqref{four:eq:W} agrees exactly
at the same physical time and the same $h=\kappa(T-t)$.
Changing the fixed outer cutoff changes only an annular integral of
$R_i=O(\lambda_i^2r_i^{-4})$. Its size is at most
$C\sum_i\lambda_i^2$ times the annular norm, hence is
$o(W)$ by $W\geq c\Lambda_0$ and $\lambda_*\to0$.
Each of the two corrections in \eqref{four:eq:final} is already $o(W)$
in its own chart. They add only relative $o(1)$ to the endpoint
transfer. No asymptotic equality of two small correction kernels is
being assumed, and no history is reset on the overlap.

To return to physical variables, write
\begin{gather*}
 x=b+\rho y,\qquad t=T+\rho^2s,\qquad
 u(x,t)=\rho^{-1}U_\rho(y,s),\\
 \ell_i=\rho\lambda_i,\quad x_i=b+\rho\xi_i,
 \qquad h_{\rm phys}=\rho^2h.
\end{gather*}
Here $\lambda_i,\xi_i$ denote the normalized parameters and
$\ell_i,x_i$ the physical parameters, as in the introduction.
The rescaled errors $\epsilon_i$ and the momenta $b_i$ are invariant;
$R_i$ and $\Psi_i$ have degrees $-2$ and $-3$. Thus each integral
in $W$, the scalar term $\ell_i\Gamma(\epsilon_i)$, and the vector
term $\ell_i|b_i|^2/(2G_0)$ equal $\rho$ times their normalized
counterparts. In particular,
\begin{equation}\label{four:eq:physical-degree}
 \widetilde W_4^{\rm phys}(t)
       =\rho\widetilde W_{4,\rho}(s).
\end{equation}
This proves the degree and transfer assertions.

When $N=1$, every genuine pair sum in this proof is identically
zero; \eqref{four:eq:payments} uses its explicit zero-pair branch.
The static force and cross-velocity sums vanish, and every remaining
source, matrix, and endpoint estimate still applies.
\end{proof}

\begin{corollary}[Exclusion of a four-dimensional terminal family]
\label{four:cor:endpoint}
There is no all-radius zero-background captured family in dimension
four with fixed $1\leq N<\infty$ satisfying the preceding hypotheses
and the physical overlap matching of capture.
\end{corollary}
\begin{proof}
Let $\rho_m=2^{-m}\rho_0$ and $t_m=T-\rho_m^2$.
The physical interval $[t_{m-1},t_m]$ is normalized by $\rho_m$
to $[-4,-1]$. Integrating Theorem~\ref{four:thm:main} on that
interval gives a loss $o(1)$ in the logarithm of the physical
observable. At $t_m$, transfer to the next chart contributes a further
$o(1)$, counted once. Thus, choosing the value at each boundary from
its right-hand chart and denoting its logarithm by $X_m$, there are
$\delta_m\geq0$ with $\delta_m\to0$ such that
\[
 X_{m+1}-X_m\geq-\delta_m.
\]
Summing from a fixed initial index gives
$\liminf_{m\to\infty}X_m/m\geq0$ by Ces\`aro convergence.
On the other hand, \eqref{four:eq:baseline}, the relative smallness
of both corrections, and \eqref{four:eq:physical-degree} imply the
upper bound
\[
 \widetilde W_{4,m}^{\rm phys}(t_m)\leq C\rho_m,
 \qquad X_m\leq-m\log2+O(1).
\]
The harmless index shift associated with the choice of boundary chart
only changes $C$. The two slopes are incompatible. Neither summability
of $(\delta_m)$ nor an integral bound for $P$ is needed. The proof also
applies when $N=1$.
\end{proof}

\section{Weighted estimates and background exclusion in dimension five}\label{sec:five-background}

The five-dimensional argument uses a weighted Newton estimate whose
weight remains integrable at every smaller core. We first establish
the inverse and a collective interaction sign for arbitrary separated
configurations. The same estimates then exclude a positive homogeneous
background. The zero-background argument in Section~\ref{sec:five}
will use a capped version of the inverse to control moving centers.

Here \(a=3/2,\ p=7/3,\ q=10/3,\ C=15^{3/4}\). For a captured
configuration from Section~\ref{sec:positive-capture}, set
\[
 d_i=(\lambda_i^2+|x-\xi_i|^2)^{1/2},\quad d=\min_i d_i,\quad
 S_{ij}=\lambda_i^2+\lambda_j^2+|\xi_i-\xi_j|^2,
\]
\[
 \zeta_{ij}=\lambda_i\lambda_j/S_{ij},\quad
 P_{ij}=(\lambda_i^{3/2}+\lambda_j^{3/2})/S_{ij}^{3/2},
 \quad P=\sum_{i<j}P_{ij}.
\]
All empty pair expressions are zero. We write
\(v=\|g_t\|_2\) for the time-derivative norm of the localized solution.

\subsection{Finite-center Newton estimates and their domains}

\begin{lemma}[Weighted Newton bounds]\label{five:weighted-newton}
For \(X(f)^2=\int d^{1/2}|\Delta f|^2\), the canonical Newton
representative satisfies
\[
 \|d^{-7/4}f\|_2+\|d^{-3/4}\nabla f\|_2
 +\|d^{1/4}f\|_{10}+\|d^{-3/2}f\|_{20/9}\leq CX(f).           \tag{F1}
\]
The constant depends only on the fixed finite \(N\).
\end{lemma}
\begin{proof}
For \(0<\alpha<t<5\), splitting the near pole, near center,
and dyadic exterior regions gives
\[
 I_\alpha(d^{-t})(x)\leq C d(x)^{\alpha-t}.                   \tag{F2}
\]
Indeed \(d^{-t}\leq\sum_jd_j^{-t}\); the one-center bound
follows by scaling, and its sum is bounded by the displayed
right side. Apply Schur's test with comparison function
\(d^{-2}\) to the Newton kernel
\(d(x)^{-7/4}|x-y|^{-3}d(y)^{-1/4}\).
The two applications of (F2) have \((\alpha,t)=(2,9/4)\)
and \((2,15/4)\). For the gradient kernel the exponents
are \((1,9/4)\) and \((1,11/4)\). This proves the first
two terms of (F1). Smooth the minimum to
\(\mathfrak d=(\sum d_j^{-4})^{-1/4}\).
It is comparable to \(d\), with first derivative bounded
and second derivative bounded by \(C/\mathfrak d\).
Apply ordinary \(\dot H^2\to L^{10}\) to
\(\mathfrak d^{1/4}f\), using its product-rule Laplacian.
Interpolation with weights \(7/8,1/8\) gives the last term.
Initially this proof is for compact smooth sources; it
passes to their weighted completion.
\end{proof}

\begin{lemma}[Weighted inverse in the compact gauges]
\label{five:weighted-inverse}
For sufficiently separated configurations, in the canonical Newton
domain and subject to the compact gauges of
Section~\ref{sec:positive-capture},
\[
 X(f)\leq C\|d^{1/4}(\Delta+pS^{4/3})f\|_2.                  \tag{F3}
\]
\end{lemma}
\begin{proof}
To prove this uniformly, normalize a contrary sequence by
\(X(f)=1\) and rescale at each core as
\(F_j(z)=\lambda_j^{3/4}f(\xi_j+\lambda_jz)\).
Writing \(\omega_j=d(\xi_j+\lambda_jz)/\lambda_j\), the
Rellich bound gives
\(\int\langle z\rangle^{-7/2}|F_j|^2\leq C\).
On every fixed ball, the weighted Cauchy--Schwarz inequality
bounds both \(\Delta F_j\) and the full potential product
in \(L^r\) for \(r<20/11\), because the only possible
weight singularities are finitely many powers
\(|z-c|^{-1/4}\). Choose \(r=7/4\); local Poisson estimates
give strong local \(H^1\) and \(L^2\) convergence.
Other-core potentials vanish away from finitely many possible
collapsed centers. Their full products are bounded in
\(L^{7/4}\), so they leave no point-supported distribution.
The limit solves \((\Delta+pQ^{4/3})F=0\).

This limit is in the correct kernel domain, rather than
merely a weighted local space. Its Kelvin transform
\(\varphi(y)=|y|^{-3}F(y/|y|^2)\) has
\(\int_{|y|<1}|y|^{-1/2}|\varphi|^2<\infty\).
It solves the Talenti linearized equation off zero.
Its possible defect at zero belongs to \(H^{-2}\), since
\(\varphi\in L^2\) locally. No nonzero distribution supported
at a point in dimension five belongs to \(H^{-2}\):
the Fourier transform of a derivative of a delta has
divergent weighted \(L^2\) norm. The point is removable.
Elliptic regularity gives \(F=O(r^{-3})\) and
\(\nabla F=O(r^{-4})\), hence \(F\in\dot H^1\).
The compact gauges eliminate its scaling and translation
kernel. Finally, the own potential tail relative to the
bounded Rellich norm is bounded by
\(\sup_{|z|>R}\omega_j^4Q^{8/3}\leq C(1+R^2)^{-2}\).
Local convergence and this tail bound force the whole
potential norm to zero, contradicting the normalization.
This proves (F3).

The remainder of the captured solution belongs to this domain:
\(e=g-S\) is
smooth, has finite weighted Laplacian norm, and equals
\(-S\) off a compact set. It agrees with its weighted
Newton representative, since their difference is harmonic
and in \(L^2(d^{-7/2}dx)\). The mean-value estimate on a
ball of radius \(R\) bounds such a harmonic value by
\(CR^{-5/2}R^{7/4}\|d^{-7/4}f\|_2\to0\).
\end{proof}

\subsection{Two-bubble moments and the collective interaction sign}

The sign needed for exclusion is collective: the individual
scale projections need not have the same sign. We differentiate
the interaction energy along a weighted sum of scale directions.
The projective integral below makes this differentiation uniform
even when scales are nested.

The critical two-bubble moments have the exact positive
projective formula
\[
 \int Q_i^bQ_j^{q-b}
 =c_b\int_0^1
 \frac{u^{ab-1}(1-u)^{a(q-b)-1}}
 {[u^2+(1-u)^2+D_{ij}u(1-u)]^{5/2}}\,du,\quad
 D_{ij}=\zeta_{ij}^{-1}.                                    \tag{F4}
\]
It follows from Feynman denominators and the substitution
\(t=(u/\lambda_i)/(u/\lambda_i+(1-u)/\lambda_j)\);
the projective factors cancel because \(aq=5\).
For \(0<b<q/2\) its value is at most \(C_b\zeta_{ij}^{ab}\).
In particular
\[
 I(D)=\int Q_i^pQ_j\sim c_ID^{-a},\qquad
 -I'(D)\sim ac_ID^{-a-1},\quad c_I>0.                        \tag{F5}
\]
For the derivative, differentiate (F4) first, then set
\(v=Du\) at the relevant endpoint. The dominating function
is \(v^a(1+v)^{-7/2}\in L^1\), and its beta integral gives
the stated coefficient. No differentiation of an
unspecified asymptotic error is involved.

For
\(\mathcal R_q(A)=(\sum A_i)^q-\sum A_i^q
                    -q\sum_{i\ne j}A_i^{q-1}A_j\), one has
\[
 \int|Q_i\partial_i\mathcal R_q(Q)|
       \leq C\zeta_*^{1/4}\sum_{j\ne i}\zeta_{ij}^{3/2}.
                                                               \tag{F6}
\]
Here is a proof that retains every incident pair.
Partition space according to its largest \(Q_k\).
If \(i=k\), Taylor's formula bounds the differentiated
remainder by \(C\sum_{l\ne i}Q_i^{q-2}Q_l^2\).
If \(i\ne k\), cancel \(Q_k^p\) explicitly and bound it by
\[
 C\left(Q_i^2Q_k^{q-2}
       +Q_iQ_k^{q-2}\sum_{l\ne i,k}Q_l\right).
 \]
The two-factor integrals are \(O(\zeta_{ik}^2)\).
Let $\Omega_k$ denote the region where $Q_k$ is largest, with ties
resolved by a fixed index rule. For distinct $i,k,l$, $Q_l\leq Q_k$
on $\Omega_k$, so
\[
 Q_iQ_k^{4/3}Q_l
 \leq (Q_i^{4/3}Q_k^2)^{3/4}
       (Q_k^{4/3}Q_l^2)^{1/4}.
\]
H\"older with conjugate exponents $4/3$ and $4$, followed by (F4), gives
\[
 \begin{split}
 \int_{\Omega_k}Q_iQ_k^{4/3}Q_l
 &\leq
 \left(\int Q_i^{4/3}Q_k^2\right)^{3/4}
 \left(\int Q_k^{4/3}Q_l^2\right)^{1/4}\\
 &\leq C\zeta_{ik}^{3/2}\zeta_{kl}^{1/2}
 \leq C\zeta_*^{1/2}\zeta_{ik}^{3/2}.
 \end{split}
\]
Repeated indices are exactly the two-factor terms already estimated.
Those terms also satisfy
$\zeta_{ik}^2\leq\zeta_*^{1/2}\zeta_{ik}^{3/2}$.
Finite summation proves a stronger bound with $\zeta_*^{1/2}$,
which implies (F6) for $\zeta_*\leq1$. If $N=1$, the remainder and
both sides of (F6) are zero. The proof uses only pair moments and
therefore includes nested scales without a restriction on the centers.

Let \(K_i=-\lambda_i^{-1/2}\partial_{\lambda_i}Q_i\).
The energy is
\[
 E(S)=NE(Q)-\sum_{i<j}I(D_{ij})-q^{-1}\int\mathcal R_q(Q).
\]
Along \(\mathcal V=\sum_i\lambda_i^{-1/2}\partial_{\lambda_i}\),
\[
 \mathcal VD_{ij}=-D_{ij}B_{ij},\quad
 B_{ij}=\lambda_i^{-3/2}+\lambda_j^{-3/2}
       -2(\sqrt{\lambda_i}+\sqrt{\lambda_j})/S_{ij}
 \geq(1-4\zeta_{ij})(\lambda_i^{-3/2}+\lambda_j^{-3/2}).
 \]
Use \(|\lambda_i\partial_{\lambda_i}Q_i|\leq aQ_i\)
in (F6). Together with (F5) this proves
\[
 \int R_S\sum_iK_i\leq-cP,\qquad
 R_S=S^p-\sum_iQ_i^p.                         \tag{F7}\label{five:static-sign}
\]
The absolute derivative bound (F6), rather than a sign assumption
on the noninteger remainder, justifies the last estimate.

\subsection{Exclusion of a positive homogeneous background}
\begin{proposition}\label{five:background-exclusion}
In dimension five, a full fixed-center terminal family satisfying
\eqref{eq:pE-tangent} with a finite \(N\geq1\) cannot have
\(\delta=1\).
\end{proposition}
\begin{proof}
Suppose such a family exists and apply
Proposition~\ref{cap:positivebackground} on a fixed buffered slab.
For the positive background \(g=\chi(U-h)\), the additional
nonlinearity is bounded by \(C(|g|+|g|^{4/3})\) and tends
to zero in \(L^2\) on its fixed support, by interpolation
of \(L^2\) with the captured \(L^{10/3}\) bound.
Taylor's remainder satisfies
\[
 \|d^{1/4}(f(S+e)-f(S)-pS^{4/3}e)\|_2
 \leq C(k+k^{4/3})X.
\]
For the first term use
\(\|S^{1/3}\|_{10}\|e\|_{10/3}\|d^{1/4}e\|_{10}\);
for the second use
\(\|e\|_{10/3}^{4/3}\|d^{1/4}e\|_{10}\).
Also
\[
 \int(S^{1/3}e^2+|e|^{7/3})\sum|K_i|
                       \leq C(1+k^{1/3})X^2.               \tag{F8}
\]
The first part is weighted Rellich; the second follows
from the last target in (F1) and Hölder.
Two-center integration gives
\[
 \|d^{1/4}Q_i^{4/3}Q_j\|_2^2\leq C\zeta_{ij}^{3/2}P_{ij}.
                                                               \tag{F9}
\]
To check uniformity, normalize \(S_{ij}=1\).
The squared integral is bounded by
\[\lambda_i^4\lambda_j^3\int
 \min(d_i^{1/2},d_j^{1/2})d_i^{-8}d_j^{-6}.\]
The two disjoint small sublevels contribute respectively
\(C\lambda_i^{-5/2}\) and \(C\lambda_j^{-1/2}\);
the complement is uniformly integrable.
The product is bounded by
\(C(\lambda_i^{3/2}\lambda_j^3+
          \lambda_i^3\lambda_j^{3/2})\), exactly (F9).
Consequently (F3) and absorption give
\[
 X^2\leq C(v^2+\mu^2+\zeta_*^{3/2}P),\qquad
 \sup_J\mu\longrightarrow0.                                \tag{F10}
\]

The own background coefficient is
\[
 p\int Q_i^{4/3}K_i=-a\int Q^p=-b_0,\qquad b_0>0.
\]
Since \((K_i)_+\) is supported on \(B_{\lambda_i}(\xi_i)\),
the elementary bound
\(\int_{B_{\lambda_i}(\xi_i)}d_j^{-2b}
 \leq C_b\lambda_i^5/S_{ij}^{b}\), \(b<5/2\),
shows that the positive cross background terms are
\(O(\zeta_{ij}^{3/2}+\zeta_{ij}^2)\).
The negative exterior helps. For a cutoff \(\theta_R\)
the exact projected equation therefore gives
\[
 \left\langle g_t,\theta_R\sum_iK_i\right\rangle
 \leq-b_0Nh-cP+C_JR^2+a_R(t),\qquad \|a_R\|_{L^1}\to0.
                                                               \tag{F11}
\]
For completeness, the equation before these estimates has
the terms
\[
 \begin{aligned}&\int eJ_{\theta_R}\sum K_i+
 \int\theta_R\left\{R_S\sum K_i
 +pe\sum_i(S^{4/3}-Q_i^{4/3})K_i
 \right\}\\&+\int\theta_R(phS^{4/3}+C_S-h^p)\sum K_i,\end{aligned}
\]
where \(C_S=U^p-S^p-pS^{4/3}(e+h)\geq0\) and
\(J_\theta f=2\nabla\theta\cdot\nabla f+\Delta\theta f\).
The linear term is \(CkP\) by (F4); (F8),(F10)
control its normal convex terms. To estimate the remaining convex
terms, use
\[
 0\leq C_S\leq C\bigl(S^{1/3}e^2+|e|^{7/3}
                       +h^2S^{1/3}+h^{7/3}\bigr).
\]
Only the positive part of $K_i$ contributes unfavorably. The same
core integral used above gives
\[
 \int S^{1/3}(K_i)_+
 \leq C\sum_j\frac{\lambda_i^2\lambda_j^{1/2}}{S_{ij}^{1/2}}
 \leq C_N\lambda_i^{3/2},\qquad
 \int(K_i)_+\leq C\lambda_i^2.
\]
The diagonal term has this order directly. Since $h$ is bounded on
the fixed interval $J$, these contributions tend to zero. Finally,
$|K_i|\leq C|x-\xi_i|^{-3}$ bounds the term
$-h^p\int\theta_R\sum_iK_i$ above by $C_JR^2$.
Thus the pure background terms contribute $o(1)+C_JR^2$.
Annular terms and cutoff replacements
vanish. This proves (F11) with every source included.

The time row in (F11) is small after integration, although
its test need not have a uniformly bounded \(L^2\) norm.
Let \(M(t)=\sum_i\int g\theta_RK_i\).
The tests are uniformly in \(L^{3/2}\) on their support
and \(\|g\|_3\to0\), so \(\sup|M|\to0\). Its exact derivative gives
\[
 \int_s^t\left\langle g_t,\theta_R\sum K_i\right\rangle
 =[M]_s^t-\sum_i\int_s^t
 \{\lambda_i'\langle g,\theta_R\partial_{\lambda_i}K_i\rangle
       +\xi_i'\cdot\langle g,\theta_R\partial_{\xi_i}K_i\rangle\}.
                                                               \tag{F12}
\]
The own scale coefficient is
\[
 \int Q_i\partial_{\lambda_i}K_i=c_*\lambda_i^{-1/2},
 \quad c_*=\|Z\|_2^2-\tfrac12\|Q\|_2^2,
 \]
so its integral is exactly \(2c_*[\sqrt{\lambda_i}]_s^t=o(1)\);
the own center coefficient is zero by oddness.
The cross coefficients are bounded by
\[
 C\lambda_i\lambda_j^{3/2}S_{ij}^{-3/2}
                       [1+\log(S_{ij}/\lambda_i^2)],
 \qquad C\lambda_j^{3/2}/S_{ij},
\]
respectively. Scaling to \(S_{ij}=1\) proves these by the
two sublevel decomposition; only the first has a borderline
logarithm. Each is at most \(C_R\sqrt{P_{ij}}\).
The normal coefficients are at most
\(C\lambda_i^{1/4}X\) and \(C_RX\), respectively,
by the first bound of (F1).
Using \(|\lambda_i'|+|\xi_i'|\leq Cv\), (F10), and Young,
all of (F12) is bounded in absolute value by
\(\varepsilon\int P+o(1)\).
Choose \(\varepsilon<c/2\), then \(R\) small, and then the
terminal scale small. This contradicts (F11).
The argument also applies to \(N=1\), since the strictly negative
background contribution remains when the pair term vanishes.
\end{proof}

\section{Force estimates and the terminal inequality in dimension five}\label{sec:five}
\label{r5:section}

We now exclude the zero-background family supplied by full-slab
capture. Fix any finite $N\geq1$; constants can depend on $N$ and
fixed cutoffs, uniformly over the critically separated configurations.

The common positive observable has physical degree $1/2$.
Its scalar derivative has a favorable interaction term, but also a
translation term that is not separately integrable at the required
relative scale. We construct a quadratic correction in the translation
moments to cancel that term. The capped inverse below controls the
remaining force terms without imposing a uniform bound on $\int P$.

\begin{proposition}[Five-dimensional terminal inequality]
\label{five:terminal}
For a zero-background terminal family with the conclusions of
Theorem~\ref{cap:theorem}, the observable
$\widetilde W_5$ defined in \eqref{r5:Wtilde} satisfies, on each
fixed buffered interval $I$,
\[
 \widetilde W_5=W(1+o(1))>0,\qquad
 (\log\widetilde W_5)'\geq-r,\qquad r\geq0,\qquad
 \int_I r\longrightarrow0 .
\]
It has relative $o(1)$ change on overlapping physical charts.
Consequently no such full terminal family exists for $N\geq1$.
\end{proposition}

The proof is completed in the last subsection. The intervening
estimates establish the domain of the inverse, the translation
identities, and bounds for every term in the differentiated correction.

Put $a=3/2$, $p=7/3$, $q=10/3$, $C_Q=15^{3/4}$ and, on a fixed buffered
negative-time slab $I$, write
\begin{gather}
 u_t=\Delta u+u^p,\qquad g=\chi u=S+e,\qquad S=\sum_{j=1}^NQ_j,
 \quad Q_j=C_Q\lambda_j^{3/2}d_j^{-3},\label{r5:setup}\\
 d_j=(\lambda_j^2+|x-\xi_j|^2)^{1/2},\quad d=\min_jd_j,\nonumber\\
 S_{jk}=\lambda_j^2+\lambda_k^2+|\xi_j-\xi_k|^2,\quad
 \zeta_{jk}=\lambda_j\lambda_k/S_{jk},\quad
 P=\sum_{j<k}P_{jk},\quad
 P_{jk}=(\lambda_j^{3/2}+\lambda_k^{3/2})/S_{jk}^{3/2}.
 \nonumber
\end{gather}
As the terminal chart radius tends to zero, uniformly on the slab,
$\|e\|_{\dot H^1}\leq k\to0$, $\max_j(\lambda_j+|\xi_j|)\to0$ and
$\zeta_*:=\max_{j\ne k}\zeta_{jk}\to0$. The exact physical velocities
satisfy $|\lambda_j'|+|\xi_j'|\leq C v$, where $v=\|g_t\|_2$ and
$\int_Iv^2\to0$. Empty pair sums, and $\zeta_*$, are zero for $N=1$.
The compact gauges used throughout are
\begin{equation}\label{r5:gauges}
 \int \lambda_j^{3/2}f(\xi_j+\lambda_j z)
       [-\Delta(\kappa_K Z_\ell M_j)](z)\,dz=0,
 \quad \ell=0,\ldots,5,
\end{equation}
where $Z_0=aQ+z\cdot\nabla Q$, $Z_\ell=\partial_\ell Q$, and
$M_j=\prod_{k\ne j}[1-\beta(\lambda_k/\lambda_j)
b_\eta(z-(\xi_k-\xi_j)/\lambda_j)]$. The choices $K$ large and
$\eta,\tau$ small are fixed exactly as in capture. Their kernel Gram
matrices are uniformly invertible. Thus the preimages, including their
punctures at smaller poles, are kept throughout this argument.

Choose a fixed $b>0$ and smooth radial cutoffs with
\begin{gather*}
 \theta=1\text{ on }B_{3b},\quad\operatorname{supp}\theta\subset B_{4b},
 \\ \sigma=1\text{ on }B_{5b},\quad\operatorname{supp}\sigma\subset B_{6b},
 \\ \chi=1\text{ on }B_{8b},\quad\operatorname{supp}\chi\subset B_{10b}.
\end{gather*}
All cutoffs take values in $[0,1]$. This is an allowed choice of the
compact cutoff in capture. Eventually $|\xi_j|<b$. Hence every point of
$\operatorname{supp}(1-\sigma)$ has distance at least $4b$ from every
moving center; the $\theta$ and $\chi$ transition annuli have distances
at least $2b$ and $7b$, respectively. In particular $\sigma=1$ on
$\operatorname{supp}\theta$, and $\operatorname{supp}\sigma\subset\{\chi=1\}$.

The exact cutoff equation is
\begin{equation}\label{r5:A}
 g_t=\Delta g+g^p+A,\qquad
 A=(\chi-\chi^p)u^p-2\nabla\chi\cdot\nabla u-(\Delta\chi)u.
\end{equation}
Write $\mu=\|A\|_2$ and $V=v+\mu$. Annular convergence gives
$\sup_I\mu\to0$. Buffered positive Duhamel bounds give, for each of the
finitely many polynomial Gaussian majorants used below,
\begin{equation}\label{r5:gaussdata}
 M(t)=\int u(t,x)\mathcal G(t,x)\,dx,\quad\sup_IM\to0,\qquad
 P_G(t)=\int u(t,x)^p\mathcal G(t,x)\,dx,\quad\int_IP_G\to0.
\end{equation}
Here $\mathcal G$ can be enlarged finitely often. Its variance is strictly
below the remaining time to terminal zero. To justify this input directly,
integrate the Duhamel formula at a later buffered time on one fixed
annulus where $u\to0$. The positive heat kernel, with its strictly larger
variance, dominates each desired polynomial Gaussian. The initial term
controls $M$, and the positive source term controls the spacetime $P_G$.
This uses neither a global energy bound nor an unweighted Newton mass.

\subsection{The inverse domain and source decomposition}

For each target $i$ set
\begin{equation}\label{r5:weight}
 w_i^0=d^{7/2}d_i^{-3},\qquad
 w_i=\min(\sqrt{\lambda_i},w_i^0),\qquad
 X_i(f)=\|\sqrt{w_i}\Delta f\|_2.
\end{equation}
The domain of the inverse is
\[
 \mathcal D_i=\{f\in\dot H^1(\mathbb R^5):\Delta f\in L^2(w_i\,dx)
       \text{ distributionally}\}.
\]
It is understood as the canonical Newton representative, not as arbitrary
locally smooth functions of finite displayed graph seminorm. For any fixed
nondegenerate finite configuration $w_i$ is bounded above and bounded below
by positive configuration-dependent constants: it is positive on compact
sets and is the constant cap near infinity. Thus $\Delta f\in L^2$.
The Newton representative $(-\Delta)^{-1}(-\Delta f)$ is in $L^{10}$.
Its difference from $f\in L^{10/3}$ is an entire harmonic distribution
in $L^{10}+L^{10/3}$, and is zero by expanding-ball mean values. This
proves the asserted normalization, rather than adding it as an extra
condition on the actual solution. Equivalently one can use the completion
of compact smooth sources under $\|\sqrt{w_i}F\|_2$, with the Newton map.
The inverse stated below is applied on its intersection with $\dot H^1$.

The remainder $e=\chi u-S$ is smooth at every preterminal time,
$e\in\dot H^1\cap\dot H^2$, and equals $-S$ outside $B_{10b}$.
In particular its second derivatives have the required square-integrable
tail $O(|x|^{-5})$. Since $w_i\leq\sqrt{\lambda_i}$, $X_i(e)<\infty$.
Thus it belongs to the stated domain. Finite graph norm alone is never
used to rule out growing harmonic or growing homogeneous solutions.

\begin{termLemma}[Uniform capped Newton bounds]\label{r5:newton}
For canonical Newton potentials of sources in $L^2(w_i\,dx)$,
\begin{equation}\label{r5:emb}
 \|\sqrt{w_i}d^{-2}f\|_2+
 \|\sqrt{w_i}d^{-1}\nabla f\|_2+
 \|\sqrt{w_i}f\|_{10}\leq C_N X_i(f).
\end{equation}
The constants are independent of the scale ratios and all pole locations.
\end{termLemma}
\begin{proof}
Write $I_\alpha F(x)=\int|x-y|^{\alpha-5}F(y)\,dy$, ignoring a harmless
positive normalization constant. For $0<\alpha<t<5$,
\begin{equation}\label{r5:conv1}
 I_\alpha(d^{-t})\leq C d^{\alpha-t},\qquad
 \int_{B_R(c)}d^{-t}\leq C R^{5-t}.
\end{equation}
Indeed $d^{-t}\leq\sum_j|x-\xi_j|^{-t}$ for the ball bound; the
convolution estimate follows by scaling a single regularized pole and
splitting the regions near the two kernel poles and the dyadic exterior.
The integrable exponents are exactly $\alpha>0$, $t<5$, $t>\alpha$.
For $D=d_i$, $\alpha=1,2$, and $s=\alpha+1/2$, we also have
\begin{equation}\label{r5:conv2}
 I_\alpha(d^{-s}D^{-2})\leq C d^{-1/2}D^{-2}.
\end{equation}
On $|y-x|<D(x)/2$ freeze $D$ and use \eqref{r5:conv1}. On the
complement use annuli of radius $R\geq D(x)/2$. H\"older with exponents
$h,h'$ chosen so that $sh<5$ and $2h'<5$ gives
$\int_{B_R(x)}d^{-s}D^{-2}\leq CR^{3-s}$; such a choice exists since
$s+2<5$. The annular sum is bounded by $CD(x)^{-5/2}$, at most the
right side of \eqref{r5:conv2} since $d\leq D$.

First use the raw weight $w^0=d^{7/2}D^{-3}$. Schur's comparison is
$h=\sqrt{w^0}d^{-4}D$. For the kernel
$\sqrt{w^0(x)}d(x)^{-2}|x-y|^{-3}/\sqrt{w^0(y)}$, the row bound uses
\[
 I_2(d^{-4}D)\leq D I_2(d^{-4})+I_3(d^{-4})\leq CDd^{-2},
\]
and the column bound is \eqref{r5:conv2} with $(\alpha,s)=(2,5/2)$:
$I_2(d^{-5/2}D^{-2})\leq Cd^{-1/2}D^{-2}$.
These are exactly $Ch$ after restoring the multipliers. For the
gradient kernel, replace $I_2$ by $I_1$ and $d^{-2}$ by $d^{-1}$.
The row uses $I_1(d^{-4}D)\leq CDd^{-3}$ and the column uses
$I_1(d^{-3/2}D^{-2})\leq Cd^{-1/2}D^{-2}$. This proves the two
raw $L^2$ targets, uniformly at every smaller pole.

Smooth $d$ by $\mathfrak d=(\sum_jd_j^{-4})^{-1/4}$ and put
$\varrho=\mathfrak d^{7/4}D^{-3/2}$. Then
$\varrho\asymp\sqrt{w^0}$, $|\nabla\varrho|\leq C\varrho/d$,
and $|\nabla^2\varrho|\leq C\varrho/d^2$. The two proved bounds
and the product rule imply $\|\Delta(\varrho f)\|_2\leq CX^0(f)$.
The ordinary five-dimensional $\dot H^2\to L^{10}$ inequality gives
the raw weighted $L^{10}$ target. Start with compact smooth sources;
their Newton tails justify the homogeneous Sobolev application, and
completion gives the assertion for all raw weighted sources.

Now split the actual source $F=-\Delta f$ on
$E=\{w^0\leq\sqrt{\lambda_i}\}$ and $E^c$, and write
$f=I_2(F1_E)+I_2(F1_{E^c})$ with the normalized Newton kernel.
For the first part use the raw estimates and $w_i\leq w_i^0$.
For the second use $w_i\leq\sqrt{\lambda_i}$ and the constant-weight
Rellich, Hardy-gradient and Sobolev inequalities. For example
$d^{-2}\leq\sum_j|x-\xi_j|^{-2}$ gives the first target by finitely
many ordinary Rellich inequalities; the gradient target is identical
with the first-order Hardy inequality. The input norm on each branch
is exactly bounded by $\|\sqrt{w_i}F\|_2$. Summation proves
\eqref{r5:emb}; the two branches have not been interchanged.
\end{proof}

\begin{termLemma}[Linear inverse in the compact gauges]\label{r5:inverse}
For all sufficiently separated configurations and every $f\in\mathcal D_i$
satisfying \eqref{r5:gauges},
\begin{equation}\label{r5:lin}
 X_i(f)\leq C_N\|\sqrt{w_i}(\Delta+pS^{4/3})f\|_2.
\end{equation}
\end{termLemma}
\begin{proof}
Suppose otherwise along configurations with $\zeta_*\to0$, and normalize
$X_i(f)=1$ with residual tending to zero. For each frame $j$ define
\[
 R_{ij}=S_{ij}^{1/2}\ (j\ne i),\quad R_{ii}=\lambda_i,\quad
 c_j=\min(\sqrt{\lambda_i},\lambda_j^{7/2}R_{ij}^{-3}),\quad
 F_j(z)=\sqrt{c_j\lambda_j}\,f(\xi_j+\lambda_jz).
\]
For $j=i$ this normalization is $F_i=\lambda_i^{3/4}f$.
Write $\delta=d(\xi_j+\lambda_jz)/\lambda_j$ and
$W_j=w_i(\xi_j+\lambda_jz)/c_j$. The weighted Laplacian and
Rellich bounds are invariant:
\[
 \int W_j|\Delta F_j|^2\leq1,\qquad
 \int W_j\delta^{-4}|F_j|^2\leq C.
\]
The triangle inequality for $d_i$, $\delta\leq\langle z\rangle$,
and the definition of $c_j$ give
\begin{equation}\label{r5:localweights}
 W_j\delta^{-4}\geq C\langle z\rangle^{-4},\qquad
 W_j^{-1}\leq C_R(1+\delta^{-7/2}),\quad
 W_j\leq C_R\quad(|z|<R).
\end{equation}
For the first inequality, on the constant branch $W_j\geq1$ and use
$\delta^{-4}\geq\langle z\rangle^{-4}$; on the raw branch use
$W_j\geq C\delta^{7/2}\langle z\rangle^{-3}$, hence
$W_j\delta^{-4}\geq C\langle z\rangle^{-7/2}$.
For the second, $c_j\leq\sqrt{\lambda_i}$ and
$c_j\leq\lambda_j^{7/2}R_{ij}^{-3}$ bound the two reciprocal branches.
The same argument includes $j=i$, up to harmless fixed constants.
For the upper bound, if $c_j$ is the cap then $W_j\leq1$.
Otherwise, at a point with $d_i\geq\lambda_j$, the triangle inequality
gives $R_{ij}/d_i\leq R+2$, so the raw ratio is bounded on $B_R$.
At a point with $d_i<\lambda_j$, we have $\lambda_i<\lambda_j$
and $R_{ij}\leq(R+2)\lambda_j$; the cap ratio is then at most
$(R+2)^3$. This also proves the uniform local upper bound.

By \eqref{r5:conv1}, $\int_{B_R}W_j^{-t}$ is uniformly bounded for
$t<10/7$. Weighted Cauchy--Schwarz therefore puts $\Delta F_j$,
the normalized residual, and the full potential product in local
$L^r$ for $r<20/17$. The Rellich target and \eqref{r5:localweights}
bound $F_j$ in local $L^2$. Interior elliptic estimates yield local
$W^{2,r}$ bounds. Choose $10/9<r<20/17$, so compact embedding gives
strong local $L^2$ convergence. Other-frame potentials vanish off
finitely many collapsing smaller poles. Their locally bounded
$L^r$, $r>1$, products cannot leave a point mass. The limit consequently
solves $(\Delta+pQ^{4/3})F_{j,*}=0$ on all of $\mathbb R^5$.

Fatou and \eqref{r5:localweights} give
$\int\langle z\rangle^{-4}|F_{j,*}|^2<\infty$.
Its Kelvin transform $\phi(y)=|y|^{-3}F_{j,*}(y/|y|^2)$ is in
$L^2$ near zero and solves the invariant Talenti linearized equation
off zero. The distributional defect at zero belongs to $H^{-2}$:
$\phi\in L^2$ and the transformed potential is smooth there. No
nonzero point-supported distribution in dimension five is in $H^{-2}$,
as its polynomial Fourier transform has divergent
$\int(1+|\xi|^2)^{-2}|\widehat T|^2\,d\xi$. The point is removable.
Elliptic regularity gives smoothness, so the original limit is
$O(|z|^{-3})$, with gradient $O(|z|^{-4})$, and lies in $\dot H^1$.
Stereographic conformal change gives the form
$\int_{S^5}(|\nabla\varphi|^2-5\varphi^2)$; its nullspace is the
degree-one spherical harmonics. Thus the kernel is precisely
$\operatorname{span}(Z_0,\ldots,Z_5)$. The fixed compact masks
converge after subsequences, and their uniform kernel Gram inverse
forces $F_{j,*}=0$.

Finally the own potential norm is invariant in this normalization:
\[
 \|\sqrt{w_i}Q_j^{4/3}f\|_2^2
   =\int W_j Q^{8/3}|F_j|^2.
\]
It tends to zero on fixed balls. Outside $B_R$ its ratio to the
bounded Rellich integral is at most
$\sup_{|z|>R}\delta^4Q^{8/3}\leq C\langle R\rangle^{-4}$.
Every own potential norm therefore tends to zero. Since $N$ is fixed
and $S^{4/3}\leq C_N\sum_jQ_j^{4/3}$, the full norm tends to zero.
Together with the residual this contradicts $X_i(f)=1$.
\end{proof}

\subsection{Normal estimates and odd moments}

Define $R_S=S^p-\sum_jQ_j^p\geq0$ and
$C_S=g^p-S^p-pS^{4/3}e\geq0$. Taylor's theorem for nonnegative $g=S+e$
gives $C_S\leq C(S^{1/3}e^2+|e|^{7/3})$.
By \eqref{r5:emb}, H\"older with exponents $10/3,10,10$ and
$\|S^{1/3}\|_{10}\leq C_N$ yields
\[
 \|\sqrt{w_i}C_S\|_2\leq C(k+k^{4/3})X_i(e).
\]
The exact elliptic equation is
\begin{equation}\label{r5:normalexact}
 (\Delta+pS^{4/3})e=g_t-A-R_S-C_S.
\end{equation}
The time-dependent identity has
$g_t=e_t+\sum_j(\lambda_j'\partial_{\lambda_j}Q_j+
\xi_j'\cdot\partial_{\xi_j}Q_j)$; thus all scale and center tangents
are included, and no individual tangent has been discarded.

For every ordered pair $j\ne k$,
\begin{equation}\label{r5:ordered}
 \|\sqrt{w_i}Q_j^{4/3}Q_k\|_2^2
 \leq C\zeta_{jk}^{3/2}P_{jk}.
\end{equation}
Here $w_i\leq w_i^0\leq d^{1/2}$. Normalize $S_{jk}=1$ and set
$A_j=d_j^2$, $A_k=d_k^2$. The integral is at most
\[
 C\lambda_j^4\lambda_k^3
 \int\min(A_j^{1/4},A_k^{1/4})A_j^{-4}A_k^{-3}.
\]
On a small $A_j$ sublevel the other denominator is bounded below,
and the integral is $O(\lambda_j^{-5/2})$. On a small $A_k$ sublevel
it is $O(\lambda_k^{-1/2})$. The complement is uniformly integrable,
including infinity. The resulting two quantities are
$\lambda_j^{3/2}\lambda_k^3$ and $\lambda_j^4\lambda_k^{5/2}$;
the latter is bounded by $\lambda_j^3\lambda_k^{3/2}$ since
$\lambda_j\lambda_k\leq1$. These are the two terms of the stated
right side. Rescaling restores \eqref{r5:ordered}.
Since $R_S\leq C_N\sum_{j\ne k}Q_j^{4/3}Q_k$, the inverse and
absorption in \eqref{r5:normalexact} prove
\begin{equation}\label{r5:budget}
 X_i^2\leq C\{\sqrt{\lambda_i}V^2+\zeta_*^{3/2}P\},
 \qquad X_i=X_i(e).
\end{equation}

We will use the fast tests
\begin{gather*}
 L_i=C_Qd_i^{-3},\quad K_i=aC_Q(\lambda_i^2-r_i^2)d_i^{-5},\quad
 N_i=r_i^{-3},\\ R_i=K_i+aC_QN_i,\quad
 Y_i=K_i+aL_i=3C_Q\lambda_i^2d_i^{-5},\quad r_i=|x-\xi_i|.
\end{gather*}
They satisfy $|\partial_{\lambda_i}R_i|+|\nabla Y_i|
\leq C\lambda_i d_i^{-5}$ and
\begin{equation}\label{r5:fast}
 |\langle e,\theta\partial_{\lambda_i}R_i\rangle|
 +|\langle e,\theta\nabla Y_i\rangle|\leq C\lambda_i^{1/4}X_i.
\end{equation}
Indeed the dual $L^{10/9}$ norm of $w_i^{-1/2}\lambda_id_i^{-5}$
has a constant branch $\lambda_i^{3/4}d_i^{-5}$ of norm
$C\lambda_i^{1/4}$. The raw branch, after its $10/9$ power, has
the finite-center exponent $35/18<5$ and total tail exponent
$35/6>5$. Scale by $\lambda_i$, use the ball bound in
\eqref{r5:conv1} on successive shells, and obtain the same norm.
This calculation is uniform at each smaller pole, not merely away
from its center.

\begin{termLemma}[Odd-test endpoint]\label{r5:odd}
For $T_i=\nabla L_i$,
\begin{equation}\label{r5:oddresult}
 |\langle e,T_i\rangle|^2\leq C k\lambda_i^{-1/4}X_i.
\end{equation}
\end{termLemma}
\begin{proof}
Split this odd vector test by a centered radial cutoff at $R\geq\lambda_i$.
Its exterior has $\dot H^{-1}$ norm $CR^{-1/2}$, for example by
the $L^{10/7}$ Sobolev dual bound on $r_i^{-4}1_{r_i>R}$.
For the interior Newton preimage $V_R$,
\[
 |V_R|\leq Cd_i^{-2}\quad(r_i\leq2R),\qquad
 |V_R|\leq CR^2r_i^{-4}\quad(r_i>2R).
\]
The first bound follows by convolution splitting at $r_i$ and $\lambda_i$.
The second uses oddness (zero mass) and the first moment
$\int_{r_i<2R}r_i|T_i|\leq CR^2$. Therefore
\begin{equation}\label{r5:odddual}
 \int w_i^{-1}|V_R|^2\leq C\lambda_i^{-1/2}R.
\end{equation}
For the constant branch, $\int|V_R|^2\leq CR$.
For the raw reciprocal branch the inner integrand is bounded by
$d^{-7/2}d_i^{-1}$. Its inner ball of radius $\lambda_i$ costs
$C\lambda_i^{1/2}$, and its successive shells cost $C\rho^{1/2}$
by $\int_{B_\rho}d^{-7/2}\leq C\rho^{3/2}$. Their sum is
$CR^{1/2}$. On exterior shells the integrand is
$CR^4d^{-7/2}d_i^{-5}$; their sum is again $CR^{1/2}$.
This is at most $C\lambda_i^{-1/2}R$ since $R\geq\lambda_i$.
It explicitly controls all smaller-pole singularities.

Pairing the preimage against $-\Delta e$ gives
$|\langle e,T_i\rangle|\leq
C(\lambda_i^{-1/4}\sqrt R X_i+k/\sqrt R)$.
Choose $R=k\lambda_i^{1/4}/X_i$ if this is at least $\lambda_i$.
Otherwise the full test has $\dot H^{-1}$ norm $C\lambda_i^{-1/2}$,
so $|\langle e,T_i\rangle|^2\leq Ck^2/\lambda_i
\leq Ck\lambda_i^{-1/4}X_i$. The zero cases follow by limits.
\end{proof}

\subsection{A buffered Gaussian estimate}

Let $H_s(x)=(4\pi s)^{-5/2}e^{-|x|^2/(4s)}$,
$\mathcal H_i=e^{h\Delta}N_i$, $G_i=N_i-\mathcal H_i$ and
$c_5=3|S^4|$. Here $h'= -\kappa$, $0<\kappa<1$, and $h$ ranges
in a fixed compact positive interval on the buffered slab. Choose
$h_+>h$ in a compact buffered range, with a fixed positive gap.
\begin{termLemma}\label{r5:gaussianlemma}
For fixed $b_0>0$, $\eta>0$, and $m\geq1$, for sufficiently small
$\varepsilon>0$ depending on these fixed quantities,
\begin{align}
 \varepsilon|\nabla G_h(x)|&\leq\eta G_h(x)
       +C_{\eta,m,b_0}\varepsilon^m H_{h_+}(x),&& |x|\geq b_0,
       \label{r5:Gabs}\\
 \varepsilon|\nabla H_h(x)|&\leq\eta H_h(x)
       +C_{\eta,m}\varepsilon^m H_{h_+}(x),&& x\in\mathbb R^5.
       \label{r5:Habs}
\end{align}
The first statement is not valid at the Newton singularity.
\end{termLemma}
\begin{proof}
The exact positive formula is $G_h=c_5\int_0^hH_s\,ds$.
For $r\geq b_0$ its logarithmic gradient is bounded by $C_{b_0}(1+r)$,
uniformly over buffered $h$, and it and its gradient are bounded by
a fixed polynomial times $e^{-r^2/(4h)}$. These assertions follow
also by substituting $t=r^2/(4s)$ in that integral. On
$b_0\leq r\leq c\eta/\varepsilon$ the logarithmic gradient is
absorbed into $\eta G_h$ by taking the constant $c$ and then
$\varepsilon$ sufficiently small. On the complement the strict
variance gap gives
$\varepsilon\operatorname{poly}(r)e^{-c_0r^2}
\leq C_{\eta,m}\varepsilon^m$ after division by $H_{h_+}$.
The smooth heat kernel has exact logarithmic gradient $r/(2h)$,
so the same proof works everywhere for \eqref{r5:Habs}.
At zero, $G_h\sim r^{-3}$ and $|\nabla G_h|\sim3r^{-4}$;
no unrestricted version of \eqref{r5:Gabs} can hold.
\end{proof}
All Newton applications below are on $\operatorname{supp}(1-\sigma)$,
at distance at least $4b$ from every current target. Core convex terms
use \eqref{r5:emb}, and smooth heat terms use \eqref{r5:Habs}; neither
uses an extension of \eqref{r5:Gabs} through zero.

\subsection{The total force and cutoff commutators}

Define
\begin{gather}
 \mathcal P_i=\theta(L_i-C_QN_i)+C_QG_i,\qquad
 \Psi_i=-\partial_{\xi_i}\mathcal P_i
     =\theta T_i+C_Q(1-\theta)\nabla N_i-C_Q\nabla\mathcal H_i,\\
 b_i=\sqrt{\lambda_i}\int u\Psi_i,\qquad
 \mathsf A_i=-\lambda_i^{3/2}\int u\nabla_{\xi_i}^2\mathcal P_i.
\end{gather}
All integrals here and below are physical-space integrals. Direct
differentiation of the PDE gives the exact identity
\begin{align}
 F_i^{\rm tot}&=\sqrt{\lambda_i}\left[
 \int u(\Delta\Psi_i-\kappa\partial_h\Psi_i)
 +\int u^p\Psi_i+\lambda_i'\int u\partial_{\lambda_i}\Psi_i\right],
 \label{r5:Ftot}\\
 b_i'&=\frac{\lambda_i'}{2\lambda_i}b_i
       +\mathsf A_i\frac{\xi_i'}{\lambda_i}+F_i^{\rm tot}.
 \label{r5:bprime}
\end{align}
The prefactor $\sqrt{\lambda_i}$ multiplies every force term, including
the scale-test term. Gaussian decay justifies the integrations by parts.
There is no exterior $L^2$ hypothesis on $u_t$.

For a scalar cutoff $\alpha$ and a vector test $T$ define
$J_\alpha T=2\nabla\alpha\cdot\nabla T+(\Delta\alpha)T$.
Set
\[
 D_i=T_i-C_Q\nabla N_i,\quad
 B_i=\Psi_i-\chi T_i,\quad
 U_i=\sigma\Psi_i-\theta T_i
    =C_Q\sigma[(1-\theta)\nabla N_i-\nabla\mathcal H_i].
\]
$B_i$ and $U_i$ are smooth at every moving center; their noncompact
parts are Gaussian. The distributional delta derivatives cancel
because all cutoffs equal one in a neighborhood of each center.
Using $\Delta T_i=-pQ_i^{4/3}T_i$ and
$\partial_{\lambda_i}\Psi_i=-\theta\nabla Y_i/\lambda_i$, define
\begin{align}
 F_i^{\rm ext}&=C_Q\sqrt{\lambda_i}
              \int(1-\sigma)u^p\nabla G_i,\label{r5:Fe}\\
 F_i^{\rm heat}&=C_Qc_5(1-\kappa)\sqrt{\lambda_i}
              \int u\nabla H_h(x-\xi_i),\label{r5:Fh}\\
 F_i^{\rm reg}&=F_i^{\rm tot}-F_i^{\rm ext}-F_i^{\rm heat}.
 \label{r5:Frdefinition}
\end{align}
The following two equal formulas specify this last source completely:
\begin{align}
 \frac{F_i^{\rm reg}}{\sqrt{\lambda_i}}
 ={}&\int [R_S+p(S^{4/3}-Q_i^{4/3})e+C_S]T_i+\int A T_i
 \nonumber\\
 &+\int u[(\theta-\chi)\Delta T_i+J_\theta D_i-J_\chi T_i]
 +\int u^p[\sigma\Psi_i-\chi T_i]
 -\frac{\lambda_i'}{\lambda_i}\int g\theta\nabla Y_i;
 \label{r5:Frraw}\\
 \frac{F_i^{\rm reg}}{\sqrt{\lambda_i}}
 ={}&\int\theta[R_S+p(S^{4/3}-Q_i^{4/3})e+C_S]T_i
 +\int eJ_\theta T_i-C_Q\int gJ_\theta\nabla N_i
 \nonumber\\
 &+\int g^pU_i-\frac{\lambda_i'}{\lambda_i}\int g\theta\nabla Y_i.
 \label{r5:Frcore}
\end{align}
In particular the nested commutators $J_\chi T_i$ and $J_\theta D_i$
have not been hidden inside a prose remainder. To check the first
formula, write $\int u_t\Psi_i=\int g_tT_i+\int u_tB_i$,
insert \eqref{r5:A}, and integrate the second term by parts.
Then
\[
 (\Delta-\kappa\partial_h)B_i
 =(\theta-\chi)\Delta T_i+J_\theta D_i-J_\chi T_i
       +C_Qc_5(1-\kappa)\nabla H_h.
\]
The exact cancellation $\int AT_i=\int(\chi-\chi^p)u^pT_i+
\int uJ_\chi T_i$ explains both $\chi$ commutators and their
signs. Next transfer $\Delta$ from $S$ to $\theta T_i$; its own
and all cross-bubble linear terms give $-\int SJ_\theta T_i$.
Combining it with $\int gJ_\theta D_i$ gives exactly the two
commutator terms in \eqref{r5:Frcore}. No source outside $\{\chi=1\}$
is replaced by a bubble expansion.
If that first bare PDE row is instead written in remainder coordinates,
its exact tangent contribution is
\[
 \int g_tT_i=\int e_tT_i+
 \sum_j\left[\lambda_j'\int\partial_{\lambda_j}Q_jT_i
       +\sum_{\ell=1}^5\xi_{j,\ell}'
                  \int\partial_{\xi_{j,\ell}}Q_jT_i\right].
\]
All its $j=i$ and $j\ne i$ terms are included in the total $g_t$;
\eqref{r5:Frraw} evaluates that total by the actual PDE. No extra
estimate on $e_t$ or deletion of a cross tangent is involved. The
identical expansion applies to the $g_t$ term in
\eqref{r5:A0prime} below.

\subsection{Translation errors and matrix differentiation}

The positive baseline from the common section, now with $\beta_0=1/2$, is
\begin{equation}\label{r5:W}
 W=2c_a\sum_i\sqrt{\lambda_i}-\int u\sum_i\theta R_i
                   +aC_Q\sum_i\int uG_i,
 \qquad W\asymp\sum_i\sqrt{\lambda_i}+\sum_i\int uG_i>0.
\end{equation}
It tends uniformly to zero. These are the common baseline lemma's exact
constants, including its positive five-dimensional own coefficient
$C_Q^2|S^4|(63\pi/128-3/2)>0$.

The translation momentum decomposes as
\begin{equation}\label{r5:momentumsplit}
 b_i=\sqrt{\lambda_i}\langle e,T_i\rangle
       +\sum_{j\ne i}\sqrt{\lambda_i}\langle Q_j,T_i\rangle
       +\sqrt{\lambda_i}\int uB_i.
\end{equation}
The own term $\langle Q_i,T_i\rangle$ is zero by oddness. The first
square is at most $Ck\lambda_i^{3/4}X_i$. Independently its absolute
value is at most $Ck$, by the full $\dot H^{-1}$ norm
$\|T_i\|_{\dot H^{-1}}\leq C\lambda_i^{-1/2}$ and its prefactor
$\sqrt{\lambda_i}$; this gives uniform pointwise smallness without
assuming a uniform pointwise bound on $v$. For the cross terms,
convolution of $d_i^{-3}$ and $d_j^{-3}$, or Feynman parameters followed
by differentiation, gives
\[
 |b_{ij}|\leq C\sqrt{\lambda_i}\lambda_j^{3/2}/S_{ij},\qquad
 |b_{ij}|^2/\sqrt{\lambda_i}\leq C\sqrt{WP_{ij}}.
\]
For completeness the convolution itself is a constant times
$\int_0^1[t(1-t)]^{1/2}
[t\lambda_i^2+(1-t)\lambda_j^2+t(1-t)|\xi_i-\xi_j|^2]^{-1/2}dt$.
Its translation derivative is bounded by $C/S_{ij}$: normalize
$S_{ij}=1$ and split the two endpoints; their beta exponents are
integrable. The second inequality follows from $W\geq c\sqrt{\lambda_j}$,
$\lambda_i\leq\sqrt{S_{ij}}$, and $\lambda_j\leq\sqrt{S_{ij}}$.
Separation makes $b_{ij}\to0$ even for towers.

The kernel $B_i$ satisfies $|B_i|^2/G_i\leq C\mathcal G$ uniformly
on the buffered slab. In the core this is a smooth heat-kernel estimate;
on the two fixed annuli it follows from positivity of $G_i$; outside
$\operatorname{supp}\chi$ it is the Gaussian tail of $\nabla G_i$.
Thus Cauchy--Schwarz gives $|b_i^{\rm far}|^2\leq C\lambda_iWM$.
Combining \eqref{r5:budget} with Young's inequality yields, for every
fixed $\varepsilon>0$,
\begin{equation}\label{r5:momentumpay}
 \sum_i\frac{v|b_i|^2}{\sqrt{\lambda_i}}
       \leq\varepsilon P+Wr_0,
 \quad\int_Ir_0\to0,\qquad\max_i|b_i|\to0.
\end{equation}
For example the normal row is bounded by
$Ckv\lambda_i^{1/4}X_i\leq\varepsilon P+
CW(k+k^2)(v^2+\mu^2)$; the cross row costs
$\varepsilon P+C_\varepsilon Wv^2$, and the far row costs
$CWv\sqrt{\lambda_i}M$. These explicit integrable quantities prove
the asserted $r_0$ statement without an assumed $\int P$ bound.

Every vector force row in \eqref{r5:Frcore} is estimated next.
The compensated work has multiplier $\lambda_i b_i^T\mathsf A_i^{-1}$
against the bracket in that formula. For convexity use the exact
pointwise comparisons
\begin{equation}\label{r5:cvcompare}
 \lambda_i S^{1/3}d_i^{-4}\leq Cw_id^{-4},\qquad
 \lambda_id_i^{-4}\leq Cw_id^{-7/2}.
\end{equation}
For the raw branch these follow from $S^{1/3}\leq C_Nd^{-1/2}$
and $\lambda_i\leq d_i$; for the cap branch use $d\leq d_i$ and
$d_i\geq\lambda_i$. Interpolation of the first and third targets of
\eqref{r5:emb} gives
$\|\sqrt{w_i}d^{-7/4}e\|_{20/9}\leq CX_i$.
Consequently the convex vector work is at most
$C|b_i|(1+k^{1/3})X_i^2$. The same bound applies to its smooth-core
counterpart since $|U_i|\leq Cd_i^{-4}$ on its fixed compact support.

The cross-linear vector row is at most $C_N k|b_i|P$.
Here the required dual estimate is
\[
 \lambda_i\|(S^{4/3}-Q_i^{4/3})T_i\|_{10/7}\leq C_NP.
\]
To check it, expand by
$S^{4/3}-Q_i^{4/3}\leq C_N\sum_{j\ne i}
(Q_j^{4/3}+Q_i^{1/3}Q_j)$ and normalize $S_{ij}=1$.
The two sublevel integrals give respectively
$C(\lambda_i^{1/2}\lambda_j^2+\lambda_i\lambda_j^{3/2})$
and $C\lambda_j^{3/2}$, each bounded by $CP_{ij}$ in this normalization.
The complementary integrals have strictly integrable tails.

There is a simpler full static vector estimate that does not require
differentiating the noninteger energy remainder:
\begin{equation}\label{r5:staticvector}
 \sup_x I_2(Q_j^{4/3}Q_k)(x)\leq CP_{jk},\qquad
 \sum_i\lambda_i\int R_S|T_i|\leq C_NP.
\end{equation}
For the first statement normalize $S_{jk}=1$. On the small $d_j$
sublevel the source is bounded by
$C\lambda_j^2\lambda_k^{3/2}d_j^{-4}$, whose Newton potential has
supremum at most $C\lambda_k^{3/2}$. On the small $d_k$ sublevel,
use $I_2(d_k^{-3})\leq Cd_k^{-1}$ and get
$C\lambda_j^2\lambda_k^{1/2}\leq C\lambda_j^{3/2}$.
The complement has a bounded Newton potential after its scale factors
are removed (bounded on compact sets and $O(r^{-7})$ at infinity).
This proves the first assertion. The second follows from
$R_S\leq C_N\sum_{j\ne k}Q_j^{4/3}Q_k$ and
$\lambda_i|T_i|\leq C|x-\xi_i|^{-3}$.
It includes pairs disjoint from $i$, and gives static work $o(P)$.

The fixed-annular commutator kernels in \eqref{r5:Frcore} are uniformly
bounded. Pairing $g$ against them costs $CW$ by positivity and the lower
bound of $G_i$ on their fixed compact supports. For the $e$ row write
$e=g-S$; on the annulus $S\leq C\sum_j\lambda_j^{3/2}$, and
$\sum_j\lambda_j^{3/2}\leq CW\max_j\lambda_j$. Thus each actual
commutator costs $CW$. Its work is $CW\lambda_i|b_i|=Wr_{
\rm ann}$, with $\sup_Ir_{\rm ann}\to0$.
The raw $J_\chi$ terms and $A$ in \eqref{r5:Frraw} have been
cancelled by an exact identity, not estimated away; their uncompensated
pairings are separately legitimate on a fixed annulus. In particular
$\int AT_i$ has $L^2$ bound $C\mu$, with no unweighted exterior action.

For the smooth $g^pU_i$ term, decompose
$g^p=S^p+pS^{4/3}e+C_S$ on its support, where $g=u$.
The static and linear integrals are bounded by
$C_N(1+k)\sum_j\lambda_j^{3/2}$: use
$\int Q_j^p=C\lambda_j^{3/2}$ and
$\|Q_j^{4/3}\|_{10/7}=C\lambda_j^{3/2}$.
Their work divided by $W$ is uniformly $o(1)$.
The convex part was controlled by \eqref{r5:cvcompare}.

For the scale test, the normal part of
$\lambda_i'b_i\langle g,\theta\nabla Y_i\rangle$ costs
$Cv|b_i|\lambda_i^{1/4}X_i\leq\varepsilon P+Wr_{
\rm fast}$ by \eqref{r5:budget}; $\int_Ir_{\rm fast}\to0$.
The own full-space pairing is zero, its cutoff tail is
$O(\lambda_i^{7/2})$, and every cross pairing is bounded by
$C\sqrt{WP_{ij}}$. The latter follows by normalizing $S_{ij}=1$
and integrating $\lambda_i^2\lambda_j^{3/2}d_i^{-6}d_j^{-3}$
on its two sublevels; the result is $C\lambda_i\lambda_j^{3/2}$.
Thus these rows cost $\varepsilon P+CWv^2+Wo(1)$, using bounded
$b_i$ and Young. This explicitly includes every scale-test factor.

For the exterior force apply \eqref{r5:Gabs} only at $r_i\geq4b$,
with $\varepsilon=C\lambda_i|b_i|$ and $m=2$. A fixed small fraction
of the positive source $\int(1-\theta)u^pG_i$ absorbs the first term.
The remainder is
$C\lambda_i^2|b_i|^2P_G$, whose quotient by $W$ is bounded by
$C\lambda_i^{3/2}|b_i|^2P_G$ and has vanishing integral.
For the heat force use \eqref{r5:Habs} everywhere. A fixed small
fraction of $\int uH_h$ absorbs its first term, and the remainder
$C\lambda_i^2|b_i|^2M$ divided by $W$ again has vanishing integral.
These estimates concern exactly \eqref{r5:Fe}--\eqref{r5:Fh}.

For matrix differentiation define
\[
 A_{0i}=-\lambda_i^{3/2}\int g\nabla_{\xi_i}^2L_i,\qquad
 E_i=\mathsf A_i-A_{0i},\qquad
 \mathcal B_i=\mathcal P_i-\chi L_i.
\]
The exact derivatives, with $D_i^{(2)}=\nabla_{\xi_i}^2L_i$ and
$J_i^{(2)}=\nabla_{\xi_i}^2\mathcal B_i$, are
\begin{align}
 A_{0i}'={}&-\tfrac32\sqrt{\lambda_i}\lambda_i'\int gD_i^{(2)}
 -\lambda_i^{3/2}\int g_tD_i^{(2)}
 -\lambda_i^{3/2}\lambda_i'\int g\partial_{\lambda_i}D_i^{(2)}
 -\lambda_i^{3/2}\xi_i'\cdot\int g\partial_{\xi_i}D_i^{(2)},
 \label{r5:A0prime}\\
 E_i'={}&-\tfrac32\sqrt{\lambda_i}\lambda_i'\int uJ_i^{(2)}
 -\lambda_i^{3/2}\left[
 \int u(\Delta J_i^{(2)}-\kappa\partial_hJ_i^{(2)})
 +\int u^pJ_i^{(2)}\right.
 \nonumber\\[-2pt]
 &\hspace{42mm}\left.
 +\lambda_i'\int u\partial_{\lambda_i}J_i^{(2)}
 +\xi_i'\cdot\int u\partial_{\xi_i}J_i^{(2)}\right].
 \label{r5:Eprime}
\end{align}
The localized field $g$ has bounded critical norm. Scaling the explicit tests
in \eqref{r5:A0prime} gives $|A_{0i}'|\leq Cv/\lambda_i$.
Critical separation and $\|e\|_{\dot H^1}\to0$ give
$A_{0i}=\mathsf G+o(1)$, where $\mathsf G=\int\nabla Q\otimes\nabla Q$.
In the smooth part
\[
 \mathcal B_i=C_Q(1-\chi)N_i-C_Q\mathcal H_i
                      +(\theta-\chi)(L_i-C_QN_i).
\]
This is smooth at every center, has Gaussian exterior, and has
$\partial_{\lambda_i}$ derivative $O(\lambda_i)$ on its annular
part. Every derivative displayed in \eqref{r5:Eprime} is bounded
by a fixed polynomial Gaussian. Therefore
\begin{equation}\label{r5:Ematrixbound}
 |E_i'|\leq C\{\sqrt{\lambda_i}vM+
       \lambda_i^{3/2}[P_G+(1+v)M]\},\qquad |E_i|\leq C\lambda_i^{3/2}M.
\end{equation}
These formulas retain all matrix and kernel derivatives. The only
time-derivative norm used is the localized $\|g_t\|_2$.
They imply uniform positive invertibility of $\mathsf A_i$.

\subsection{The corrected scalar and physical endpoint}
\begin{proof}[Proof of Proposition~\ref{five:terminal}]
\emph{The scalar identity.}

Here is the exact baseline derivative before estimates. With
$J_\theta^{(0)}f=2\nabla\theta\cdot\nabla f+(\Delta\theta)f$,
\begin{align}
 W'={}&\sum_i\lambda_i'[c_a\lambda_i^{-1/2}
                   -\langle g,\theta\partial_{\lambda_i}R_i\rangle]
 +\sum_i\xi_i'\cdot\langle g,\theta\nabla Y_i\rangle
 -a\sum_i\xi_i'\cdot b_i/\sqrt{\lambda_i}
 \nonumber\\
 &-\sum_i\int\theta[R_S+p(S^{4/3}-Q_i^{4/3})e]K_i
 -\sum_i\int\theta C_S(K_i+aC_Q\mathcal H_i)
 \nonumber\\
 &-aC_Q\sum_i\int\theta(S^p+pS^{4/3}e)\mathcal H_i
 -\sum_i\int eJ_\theta^{(0)}K_i
 -aC_Q\sum_i\int gJ_\theta^{(0)}N_i
 +B_{\rm ext}+B_{\rm heat},\label{r5:Wexact}\\
 B_{\rm ext}={}&aC_Q\sum_i\int(1-\theta)u^pG_i,\qquad
 B_{\rm heat}=aC_Qc_5(1-\kappa)\sum_i\int uH_h(x-\xi_i).
 \label{r5:Bpos}
\end{align}
It follows by differentiating \eqref{r5:W}, using
$\Delta K_i=-pQ_i^{4/3}K_i$, $\Delta N_i=-c_5\delta_{\xi_i}$,
and $\partial_hG_i=c_5H_h$; the delta terms cancel. Transferring
$\Delta S$ to $\theta K_i$ gives the two displayed annular terms.
Thus \eqref{r5:Wexact} also verifies the signs of every baseline source.

We recall and specify the static scalar input, proved in Section~\ref{sec:five-background}:
\begin{equation}\label{r5:scalarsign}
 -\sum_i\int R_SK_i\geq cP.
\end{equation}
This is exactly \eqref{five:static-sign}: the tests here satisfy
$K_i=-\lambda_i^{-1/2}\partial_{\lambda_i}Q_i$ and the separation
parameter is the same $D_{ij}=\zeta_{ij}^{-1}$.
The proof in Section~\ref{sec:five-background} differentiates the
pair integral before taking its asymptotics and controls the
noninteger remainder by (F6). It applies to nested scales and is
independent of both the capped inverse and the vector force estimate.

The remaining rows of \eqref{r5:Wexact} are estimated as follows.
The own scale integral equals
$c_a\lambda_i^{-1/2}$ in full space; its cutoff tail is
$O(\lambda_i^{5/2})$. Both cross scale and cross center integrals
are at most $C\sqrt{WP_{ij}}$. For the scale test, after
$S_{ij}=1$ the bound is
$C\lambda_i\lambda_j^{3/2}(1+|\log\lambda_i|)$, obtained by
integrating $\lambda_id_i^{-5}Q_j$ on the two sublevels.
This is bounded by $C\sqrt{WP_{ij}}$ and the homogeneous
rescaling preserves the assertion. Normal scale and center rows
are controlled by \eqref{r5:fast} and \eqref{r5:budget}:
$Cv\lambda_i^{1/4}X_i\leq\varepsilon P+CW(v^2+\mu^2)$.
All own cutoff tails are $Wo(1)(1+v)$.

The scalar cross-linear row has dual bound
$\|(S^{4/3}-Q_i^{4/3})K_i\|_{10/7}\leq C_NP$.
The same two-sublevel calculation as above uses
$d_i^{-3}$ in place of $\lambda_id_i^{-4}$ and gives
$C(\lambda_i^{1/2}\lambda_j^2+\lambda_j^{3/2})$ after normalization.
Its cost is $CkP$. The static cutoff tail is $Wo(1)$ since
$R_S\leq S^p$ and all bubbles have tails $O(\lambda_j^{3/2})$ there.
For the two scalar annular rows one must keep their exact cancellation:
\[
 -\int eJ_\theta^{(0)}K_i-aC_Q\int gJ_\theta^{(0)}N_i
 =-\int gJ_\theta^{(0)}R_i+\int SJ_\theta^{(0)}K_i.
\]
The first term is $CW\lambda_i^2$ because
$J_\theta^{(0)}R_i=O(\lambda_i^2)$ on that fixed annulus; the second
is $C\sum_j\lambda_j^{3/2}=Wo(1)$. The two original terms need
not be $o(W)$ separately. The smooth static and linear row
is at most $C(1+k)\sum_j\lambda_j^{3/2}=Wo(1)$, by the explicit
$L^1$ and $L^{10/7}$ norms already used.

For the scalar convex row observe the exact formula
$K_i+aC_Q\mathcal H_i=R_i-aC_QG_i$.
On the fixed compact support of $\theta$ there is a fixed $R_0$
such that this is negative whenever $r_i>R_0\lambda_i$, for all
late charts: $R_i\leq C\lambda_i^2r_i^{-5}$ whereas
$G_i\geq c r_i^{-3}$ on that compact range. Only the core
$r_i\leq R_0\lambda_i$ has an unfavorable sign. There
\[
 S^{1/3}|K_i+aC_Q\mathcal H_i|\leq C_{R_0}w_id^{-4},\quad
 |K_i+aC_Q\mathcal H_i|\leq C_{R_0}w_id^{-7/2}.
\]
For each reciprocal weight branch use $d_i\asymp\lambda_i$ and
$d\leq d_i$. Thus its entire negative part costs
$C(1+k^{1/3})X_i^2\leq CWV^2+o(P)$ by
\eqref{r5:budget}. No Newton Gaussian inequality is used in this core.
After allocating finitely many small Young fractions, these estimates give
\begin{equation}\label{r5:Wineq}
 W'\geq cP+B_{\rm ext}+B_{\rm heat}
             -a\sum_i\xi_i'\cdot b_i/\sqrt{\lambda_i}-Wr_1,
 \qquad\int_Ir_1\to0,
\end{equation}
where the positive constant $c$ may be reduced.

\emph{Cancellation of the translation term.}
Let $S_i=b_i^T\mathsf A_i^{-1}b_i$ and define
\begin{equation}\label{r5:Wtilde}
 \widetilde W_5=W+\frac a2\sum_i\sqrt{\lambda_i}S_i.
\end{equation}
The exact derivative of its correction, using \eqref{r5:bprime}, is
\begin{align}
 \left(\frac a2\sqrt{\lambda_i}S_i\right)'
 ={}&a\,\xi_i'\cdot b_i/\sqrt{\lambda_i}
 +\frac{3a}{4}\frac{\lambda_i'}{\sqrt{\lambda_i}}S_i
 +a\sqrt{\lambda_i}b_i^T\mathsf A_i^{-1}F_i^{\rm tot}
 \nonumber\\
 &-\frac a2\sqrt{\lambda_i}
 b_i^T\mathsf A_i^{-1}\mathsf A_i'\mathsf A_i^{-1}b_i.
 \label{r5:compensation}
\end{align}
Here $3a/4=9/8=a(a-3/4)$ for this dimension. The scale and
$A_{0i}'$ rows are controlled by \eqref{r5:momentumpay}.
The $E_i'$ row, divided by $W$, is bounded by
\[
 C|b_i|^2[\sqrt{\lambda_i}vM+
            \lambda_i^{3/2}(P_G+(1+v)M)],
\]
which has vanishing integral by \eqref{r5:gaussdata} and bounded
$b_i$. The force estimates above absorb the exterior and heat terms
into fixed small fractions of \eqref{r5:Bpos}.
Consequently
\begin{equation}\label{r5:law}
 \widetilde W_5=W(1+o(1))>0,\qquad
 (\log\widetilde W_5)'\geq-r,\qquad\int_Ir\to0.
\end{equation}
The relative size follows from
$\sqrt{\lambda_i}S_i/W\leq C|b_i|^2\to0$.

\emph{Transfer to physical time.}
In physical variables $\widetilde W_5$ has degree $1/2$; $b_i$ and
$\mathsf A_i$ have degree zero. On adjacent physical charts the compact
gauges give exactly the same unordered parameters, by the capture
matching and implicit uniqueness proof. The heat age is the same
physical $h=\kappa(T-t)$. The only difference of the baselines is an
annular pairing against $(\theta_1-\theta_2)R_i$. On that annulus
$R_i=O(\lambda_i^2)$ in either chart, and positivity gives
$|\langle u,(\theta_1-\theta_2)R_i\rangle|
\leq CW\lambda_i^2$. Thus the baselines agree up to relative $o(1)$.
Each vector correction is already $o(W)$ independently, so no derivative
of a chart matching error or a permutation is required. This proves
relative $o(1)$ transfer for the corrected scalar.

Choose dyadic physical times $t_m=T-\rho_m^2$ with
$\rho_m=\rho_02^{-m}$, and use one buffered chart on each full interval.
Equation \eqref{r5:law} and the one endpoint transfer give logarithmic
increments bounded below by $-o(1)$. Their Ces\`aro lower rate is zero.
The degree $1/2$ and bounded normalized chart scalar give upper rate
$-(1/2)\log2$, a contradiction. The argument includes $N=1$, where
$P$ and every cross term vanish. This proves the proposition.
\end{proof}

\section{The logarithmic terminal inequality in dimension six}\label{sec:six}

In dimension six the homogeneity $2-a$ of the lower-dimensional
observable is zero. We instead project onto the scaling modes and
control a corrected logarithm of the product of the scales.
A quadratic translation correction retains the sign of the collective
interaction. The remaining normal correction has logarithmic growth,
which must be included in the physical endpoint estimate.

\begin{theorem}[Six-dimensional terminal exclusion]
\label{six:terminal}
A fixed-center full terminal family satisfying
\eqref{eq:pE-tangent} with a finite $N\geq1$ does not exist in
dimension six, for either $\delta=0$ or $\delta=1$.
\end{theorem}

We use Theorem~\ref{cap:theorem} for $\delta=0$ and
Proposition~\ref{cap:positivebackground} for $\delta=1$.
The first three subsections derive the increment inequality;
the last subsection proves the theorem by returning to physical time.
Here
\[
 Q(x)=24(1+|x|^2)^{-2},\quad Z=2Q+x\cdot\nabla Q,\quad
 Y=Z+2Q=96(1+|x|^2)^{-3}.
\]
The argument is valid with either zero background or the positive
background \(h(t)=(-t)^{-1}\). On a fixed buffered slab put
\[
 g=\chi(U-\delta h)=S+e,\quad S=\sum_iQ_i,\quad
 k=\|\nabla e\|_2,\quad v=\|g_t\|_2,\quad r_i=\lambda_i^2,
\]
\[
 S_{ij}=r_i+r_j+|\xi_i-\xi_j|^2,\quad
 \zeta_{ij}=\frac{\lambda_i\lambda_j}{S_{ij}},\quad
 P_{ij}=\frac{r_i+r_j}{S_{ij}^2},\quad P=\sum_{i<j}P_{ij}.
\]
The capture conclusions are \(k\to0,\ \zeta_*=\max\zeta_{ij}\to0\)
uniformly, \(\lambda_i,|\xi_i|\to0\), and \(\int v^2\to0\).
Every estimate is uniform over these configurations; when \(N=1\),
\(\zeta_*=P=0\).

\subsection{The normal estimate}

The compact gauge conditions give the uniform estimate
\[
 \|\Delta f\|_2\leq C\|(\Delta+2S)f\|_2                       \tag{S1}
\]
on the canonical \(\dot H^2(\mathbb R^6)\subset L^6\) representative.
Here is the domain and compactness argument. If (S1) fails, normalize
\(\|\Delta f\|_2=1\) and make the right side tend to zero.
At core \(j\) rescale \(F_j(z)=\lambda_j f(\xi_j+\lambda_jz)\).
The \(L^6\) and local \(H^2\) bounds give strong local \(L^2\)
subsequential convergence. Other-core potential products converge
to zero in local \(L^{6/5}\), and are uniformly bounded in \(L^2\)
by Hölder; the distributional limit has no point-supported
remainder. Each nonzero core limit solves
\((\Delta+2Q)F=0\).
Since \(QF\in L^{3/2}\), its Newton potential belongs to
\(\dot H^1\cap L^3\). The harmonic difference belongs to
\(L^6+L^3\), and is zero by the mean-value estimate on expanding
balls. Hence \(F\in\dot H^1\); the known one-bubble kernel
consists only of the scaling and translation modes.
The compact gauges kill all those modes. Finally multiplication
by \(Q\) is compact from \(\dot H^2\) to \(L^2\): use local
Rellich compactness and the small \(L^3\) norm of the tail of
\(Q\). Applying this at all finitely many cores gives
\(\|Sf\|_2\to0\), contradicting \(\|\Delta f\|_2=1\).
The actual \(e=g-S\) belongs to this domain, since \(g\) is smooth
and compactly supported and the Talenti tails have square-integrable
Laplacian.

Direct two-denominator integration gives
\[
\begin{split}
 \int Q_iQ_j&\leq C r_ir_j/S_{ij},\\
 \|Q_iQ_j\|_2^2&\leq
 C r_ir_j(r_i+r_j)/S_{ij}^4=C\zeta_{ij}^2P_{ij},\\
 \|Q_iQ_j\|_{6/5}&\leq C r_ir_j/S_{ij}^{3/2}.                 
\end{split}\tag{S2}
\]
For example insert
\[
 A^{-\alpha}B^{-\beta}
 =\frac{\Gamma(\alpha+\beta)}{\Gamma(\alpha)\Gamma(\beta)}
 \int_0^1\frac{s^{\alpha-1}(1-s)^{\beta-1}\,ds}
                   {[sA+(1-s)B]^{\alpha+\beta}}
\]
and integrate the completed square in \(x\); splitting the
parameter integral at its two endpoints proves all three
inequalities, also when the cores are nested.
The exact equation is
\[
 g_t=\Delta g+g^2+2\delta hg+A,\qquad
 R_S=S^2-\sum_iQ_i^2=2\sum_{i<j}Q_iQ_j .
\]
Sobolev interpolation gives \(\|e^2\|_2\leq Ck\|\Delta e\|_2\).
Applying (S1), absorbing this term, and treating \(2hg\)
as a small \(L^2\) source yields
\[
 D:=\|\Delta e\|_2\leq C(v+\mu+\zeta_*\sqrt P),\qquad
 \int\mu^2\longrightarrow0,                                \tag{S3}
\]
where one can take
\(\mu=\|A\|_2+2\delta\sup_Jh\,\|g\|_2\).
There is no hypothesis that \(\int P\) is small or bounded
uniformly in the sequence.

\subsection{The collective static sign}

Let \(D_{ij}=\zeta_{ij}^{-1}\). The pair energy integral is
\[
 I(D)=\int Q_i^2Q_j
 =C_I\int_0^1
 \frac{s^3(1-s)}
 {[s^2+(1-s)^2+Ds(1-s)]^3}\,ds,\qquad C_I=4608\pi^3 .
                                                               \tag{S4}
\]
It is decreasing. For \(D\geq4\), differentiate (S4), and
restrict \(D(1-s)\) to \([1/2,1]\). On that interval
\(s\geq3/4\) and the denominator is at most \(3\). This gives
\[
 -I'(D)\geq\frac{7C_I}{2048}D^{-3}.                          \tag{S5}
\]
For a critical triple integral \(T_{ijk}=\int Q_iQ_jQ_k\),
the same Feynman formula followed by projective substitution
has a positive integrand whose denominator is
\(\sum u_i^2+\sum_{i<j}D_{ij}u_iu_j\).
It is decreasing in every \(D_{ij}\).
The exact energy expansion is
\[
 E(S)=NE(Q)-\sum_{i<j}I(D_{ij})-2\sum_{i<j<k}T_{ijk}.
\]
Along \(\mathcal V=\sum_i\lambda_i^{-1}\partial_{\lambda_i}\),
\[
 \mathcal V D_{ij}
 =-D_{ij}\left(r_i^{-1}+r_j^{-1}-4/S_{ij}\right),\qquad
 r_i^{-1}+r_j^{-1}-4/S_{ij}
 \geq(1-2\zeta_{ij})(r_i^{-1}+r_j^{-1}).
\]
Set
\[
 \begin{gathered}V_i=\lambda_i^{-3}Z((x-\xi_i)/\lambda_i)=-\partial_{\lambda_i}Q_i,
 \\ W_i=\lambda_i^{-3}\nabla Q((x-\xi_i)/\lambda_i)
                                      =-\nabla_{\xi_i}Q_i,
 \\ K_i=V_i/\lambda_i,\quad L_i=W_i/\lambda_i .\end{gathered}
\]
Since \(E'(S)=-R_S\), (S5) proves, once \(\zeta_*\) is small,
\[
 \sum_i\int R_SK_i=\mathcal V E(S)\leq-c_0P,\qquad
 c_0=\frac{7C_I}{4096}=\frac{63\pi^3}{8}.                    \tag{S6}
\]
For the positive background,
\[
 2h\sum_i\int SK_i\leq-2Nh\|Q\|_2^2.                        \tag{S7}
\]
Indeed \(\int Q_iK_i=-\|Q\|_2^2\), and the combined cross
term is \(-\mathcal V\int Q_iQ_j\leq0\).
Monotonicity of this last overlap in each \(r_i\) follows
directly from its positive Feynman integral. Thus no sign of
an individual cross force or any ordering of the scales is
being assumed.

\subsection{Exact scalar and vector identities}

Choose a fixed cutoff \(\theta=1\) around all cores with support
strictly inside the cutoff defining \(g\). In core coordinates let
\(\epsilon_i(z)=\lambda_i^2e(\xi_i+\lambda_i z)\) and
\(\phi_i(z)=\theta(\xi_i+\lambda_i z)\). Define
\[
\begin{gathered}
 J_i=\int\epsilon_i\phi_iZ=\int e\theta K_i,\quad
 B_i=\int\epsilon_i\phi_i(-4Z-z\cdot\nabla Z),\\
 C_i=-\int\epsilon_i\phi_i\nabla Z,\quad
 N_i=\int\phi_iZ^2,\quad V_i^0=\int\phi_i\nabla Q\,Z .
\end{gathered}
\]
Differentiating and using the localized equation gives
\[
\begin{split}
 J_i'={}&\frac{\lambda_i'}{\lambda_i}(N_i+B_i)
       +\frac{\xi_i'}{\lambda_i}\cdot(V_i^0+C_i)\\
 &+\sum_{j\ne i}
       \{\lambda_j'\langle V_j,\theta K_i\rangle
                  +\xi_j'\cdot\langle W_j,\theta K_i\rangle\}\\
 &+\int\theta K_i
       \{R_S+2\sum_{j\ne i}Q_je+e^2+A+2\delta h(S+e)\}\\
 &+\int e(2\nabla\theta\cdot\nabla K_i+\Delta\theta K_i).
\end{split}                                                   \tag{S8}
\]
In particular all other-core velocities occur in this identity.
The explicit tails and (S1) give
\[
\begin{gathered}
 N_i=N_Z+O_R(\lambda_i^2),\quad V_i^0=O_R(\lambda_i^3),
 \quad |B_i|\leq C\lambda_iD,\quad |J_i|\leq C_RD,\\
 |J_i|\leq C k(1+|\log\lambda_i|)^{2/3},\qquad
 N_Z=\int Z^2=\frac{768\pi^3}{5}.                            \tag{S9}
\end{gathered}
\]
The second estimate for \(J_i\) is precisely the
\(L^3\)--\(L^{3/2}\) pairing of \(\epsilon_i\) with the truncated
\(r^{-4}\) tail of \(Z\). Its logarithm must not be discarded.

For the translation correction use uncut convergent integrals
\[
 T_i=\int\epsilon_i\nabla Q,\quad H_i=\int\epsilon_i\nabla Y,\quad
 M_i=-\int\epsilon_i\nabla^2Q,\quad A_i=G_0+M_i,\quad
 \sigma_i=T_i^TA_i^{-1}T_i ,
\]
where \(G_0=\int\nabla Q\otimes\nabla Q\) is positive definite.
Hölder, interpolation of \(L^3\) with \(L^6\), and the fast
tail of \(Y\) imply
\[
 |T_i|\leq Ck,\quad |T_i|^2\leq Ck\lambda_iD,\quad
 |H_i|\leq C\lambda_iD,\quad |M_i|\leq Ck,\quad
 |A_i'|\leq Cv/\lambda_i,\quad 0\leq\sigma_i\leq Ck^2.         \tag{S10}
\]
For the derivative bound, all physical Talenti tangents have
bounded \(L^2\) norm, so
\(\|e_t\|_2\leq\|g_t\|_2+C\sum(|\lambda_j'|+|\xi_j'|)\leq Cv\).
Differentiation of the convergent test then costs \(1/\lambda_i\).
The identity \(Z=Y-2Q\) gives
\[
 C_i=2T_i-H_i+O_R(k\lambda_i).
\]
The exact vector equation is
\[
 T_i'=\frac{\lambda_i'}{\lambda_i}(T_i-H_i)
           +A_i\frac{\xi_i'}{\lambda_i}+F_i+2\delta hT_i,     \tag{S11}
\]
where
\[
\begin{split}
 F_i={}&\int L_i\{R_S+2\sum_{j\ne i}Q_je+e^2+A
                                      +2\delta h\sum_{j\ne i}Q_j\}\\
 &+\sum_{j\ne i}
       \{\lambda_j'\langle V_j,L_i\rangle
                        +\xi_j'\cdot\langle W_j,L_i\rangle\}.
\end{split}
\]
The following work bound includes disjoint triples:
\[
 |F_i|\leq C(P+D\sqrt P+D^2+v\sqrt P)+a_R+C_R\delta,\qquad
 \int |a_R|\to0.                                           \tag{S12}
\]
For its static term use \(|L_i|\leq C Q_i/r_i\) and
\(Q_iQ_jQ_k\leq Q_i(Q_j^2+Q_k^2)/2\), followed by
\(I(D_{ij})/r_i\leq CP_{ij}\).
For its linear term combine \(e\in L^6\) with the last
inequality of (S2). For the quadratic term use the six-dimensional
Rellich inequality
\(\int e^2/|x-\xi_i|^4\leq C D^2\).
Tangent overlaps are bounded by \(C\sqrt{P_{ij}}\), either by
the same completed-square integral or by convolving their
\(r^{-4}\) tails. The annular source tends to zero; all
background cross overlaps are bounded and hence contribute
the displayed \(C_R\delta\). In the work below they are
multiplied by \(T_i=o(1)\).

For completeness the Rellich inequality just used follows from two
weighted Hardy inequalities. In $\mathbb R^n$, integration of
$\operatorname{div}(x|x|^{-\gamma-2})$ gives
$(n-\gamma-2)^2\int|x|^{-\gamma-2}f^2
\leq4\int|x|^{-\gamma}|\nabla f|^2$.
Take $\gamma=2$, then integrate by parts in
$\int|x|^{-2}|\nabla f|^2$ and use Cauchy--Schwarz with
$\int|x|^{-4}f^2$ to bound it by
$C\|\Delta f\|_2(\int|x|^{-4}f^2)^{1/2}$.
For $n=6$ the extra term involving $\Delta|x|^{-2}$ has favorable
nonpositive sign in that upper bound. Density gives the assertion.

Differentiate \(\sigma_i\), use (S11), and retain its sign:
\[
\begin{split}
 2\frac{\xi_i'}{\lambda_i}\cdot T_i
 ={}&\sigma_i'
 +T_i^TA_i^{-1}A_i'A_i^{-1}T_i
 -2\frac{\lambda_i'}{\lambda_i}\sigma_i\\
 &+2\frac{\lambda_i'}{\lambda_i}T_i^TA_i^{-1}H_i
 -2T_i^TA_i^{-1}F_i-4\delta h\sigma_i .                     
\end{split}\tag{S13}
\]
This is the needed signed compensation; replacing its left
side by an absolute value would lose the logarithmic conclusion.
The first two nondifferential terms in the first line are
bounded by \(CkvD\), using (S10). The \(H_i\) term is
bounded by \(CvD\). Equation (S12) bounds the remaining work
by a small multiple of \(P\) plus a vanishing \(L^1\) error.
More explicitly every \(D\sqrt P\) or \(v\sqrt P\) term is
estimated using (S3) and
\[
 (v+\mu)\sqrt P\leq\varepsilon P+C_\varepsilon(v+\mu)^2;
\]
every \(D^2\) term is bounded by
\(C(v+\mu)^2+C\zeta_*^2P\). Terms with an additional \(k\)
are easier. These estimates do not divide by \(P\), and so
include \(P=0\).

Sum (S8), insert (S6),(S7),(S13), and estimate the other scalar
terms by exactly the same bounds. The cutoff errors vanish
by annular convergence; the changes \(N_i-N_Z,V_i^0\) are
bounded by \(C_Rv\lambda_i\). The scalar \(2he\) term is
bounded by \(C_R D\), using (S9), and then by (S3) and Young's
inequality. Thus for
\[
 \mathcal L=\sum_i\log\lambda_i-N_Z^{-1}\sum_iJ_i
                              +N_Z^{-1}\sum_i\sigma_i
\]
one has, uniformly for endpoints \(s<t\) in the slab,
\[
 N_Z[\mathcal L(t)-\mathcal L(s)]
 \geq \frac{c_0}{2}\int_s^tP
       +2\delta N\|Q\|_2^2\int_s^t h-o(1),\qquad
 \|Q\|_2^2=96\pi^3.                                        \tag{S14}
\]
The \(o(1)\) is uniform over all captured configurations of
the shrinking family. In particular, no integrability of
the pair force was assumed before deriving (S14).

\subsection{Physical endpoint contradiction}
\begin{proof}[Proof of Theorem~\ref{six:terminal}]

Let \(\rho_m=2^{-m}\rho_0\) and \(t_m=T-\rho_m^2\).
Use a fixed buffered normalized slab that contains the
physical interval \([t_m,t_{m+1}]\). By exact overlap of the
compact gauges, the unordered physical bubble parameters
\((\ell_i(t),x_i(t))\) agree between adjacent slabs.
The quantities \(J_i,\sigma_i\) have homogeneity zero.
For \(J_i\), changing the physical cutoff between the two
adjacent scales makes an \(o(1)\) difference: on their
common physical annulus its kernel
\(\ell_i^{-4}Z((x-x_i)/\ell_i)\) is a bounded multiple of
\(|x-x_i|^{-4}\), and the normalized remainder tends to
zero in \(L^2\). The vector integrals defining \(\sigma_i\)
are convergent; their cutoff changes are also \(o(1)\).

At the physical endpoints define
\[
 X_m=\sum_i\log\ell_i(t_m)
      -N_Z^{-1}\sum_iJ_i(t_m)+N_Z^{-1}\sum_i\sigma_i(t_m).
\]
Equation (S14) and this overlap show
\[
 X_{m+1}-X_m\geq-o(1).                                     \tag{S15}
\]
With positive background the stronger lower bound is
\((5N/4)\log4-o(1)\), since
\(2\|Q\|_2^2/N_Z=5/4\) and
\(\int_{-1}^{-1/4}(-t)^{-1}dt=\log4\).

An upper bound must still account for the logarithmic
correction in (S9). Write
\(\ell_i(t_m)=\rho_m\lambda_{i,m}\) and
\(x_{i,m}=-\log\lambda_{i,m}\geq0\) for large \(m\).
Then
\[
 X_m\leq N\log\rho_m+
 \sum_i[-x_{i,m}+Ck_m(1+x_{i,m})^{2/3}]+Ck_m^2
 \leq N\log\rho_m+O(k_m).
\]
The final inequality follows, for \(Ck_m<3/2\), by
differentiating the scalar function
\(-x+Ck_m(1+x)^{2/3}\), which is decreasing on \(x\geq0\).
Therefore
\[
 \limsup_{m\to\infty}X_m/m\leq-N\log2<0.
\]
On the other hand (S15) and Cesaro summation imply
\(\liminf X_m/m\geq0\), a contradiction. This excludes
both backgrounds for every finite \(N\geq1\), including
the single-bubble case. The contradiction concerns the
physical endpoint, after the correction has been estimated in the
same coordinates as the bubble scales.
\end{proof}

\section{Completion of the Type I argument}\label{sec:completion}
\subsection{Reduction to a fixed concentration point}
\label{sec:fixed-reduction}
\begin{pEtheorem}[Fixed-point reduction for bounded data]
\label{thm:pE-reduction}
Fix $n\in\{3,4,5,6\}$. If a nonnegative bounded-data solution with
finite first maximal time $T$ fails the Type~I bound, there exist
$t_1\in(0,T)$, a nonnegative solution $v$ with bounded initial datum
at $t_1$ and first singular time $T$, and one pair
$\delta\in\{0,1\}$, $1\leq N<\infty$, such that the full family
of terminal rescalings of $v$ at the fixed spatial point $0$
satisfies \eqref{eq:pE-tangent} with this pair.
\end{pEtheorem}
\begin{proof}
Choose $C_n<B<B_n$.  By the contrapositive of
Lemma~\ref{lem:pE-subbubble}, there exist $s_j\downarrow0$ and $b_j$
with $\Theta_{s_j}^u(b_j,T)>B$.  The translation hull and monotonicity
give one actual $v$ with $\Theta^v(0,T)\geq B>C_n$.
If $T_v>T$, bounded continuation across $T$ makes every term in
\eqref{eq:pE-entropy} tend to zero, so its terminal density is zero,
a contradiction.  Hence $T_v=T$ is its first maximal time.

The fixed-anchor theorem \ref{thm:pE-package} applies
to this one solution at its fixed anchor $0$.  The density lower bound
excludes $N=0$ for either background. Thus
\[
 N=\frac{\Theta^v(0,T)-\delta C_n}{B_n}
      \in\mathbb Z_{\geq1},\qquad N<\infty.
\]
Proposition~\ref{prop:pE-locking} yields the same pair $(\delta,N)$
for every terminal radius. The bounded datum for $v$ is taken at
the time $t_1$ in Lemma~\ref{lem:pE-hull}. Translating this initial
time to zero would replace the maximal time by $T-t_1$; throughout
the argument we retain the physical clock and terminal time $T$.
\end{proof}

\subsection{A common terminal contradiction}
The arguments in the four dimensions have the same final structure. A lower
bound for consecutive increments conflicts with an upper bound imposed
by physical scaling. We record the elementary summation step to make
clear that no summability of the interval errors is required.

\begin{lemma}[Incompatible terminal slopes]\label{lem:terminal-slopes}
Let $(X_m)$ be a real sequence. Suppose that, for all sufficiently large
$m$,
\[
 X_{m+1}-X_m\geq-\alpha-\varepsilon_m,
 \qquad \varepsilon_m\geq0,\qquad \varepsilon_m\longrightarrow0,
 \qquad \limsup_{m\to\infty}\frac{X_m}{m}\leq-\beta.
\]
Then $\beta\leq\alpha$.
\end{lemma}
\begin{proof}
Summing from a fixed index $m_0$ to $m-1$ gives
\[
 \frac{X_m}{m}\geq\frac{X_{m_0}}m
      -\frac{m-m_0}{m}\alpha
      -\frac1m\sum_{j=m_0}^{m-1}\varepsilon_j.
\]
The last term tends to zero by Ces\`aro convergence. Thus
$\liminf X_m/m\geq-\alpha$, which proves the assertion.
\end{proof}

For $\rho_m=2^{-m}\rho_0$ and $t_m=T-\rho_m^2$, the observables
constructed above give the following bounds. The superscript
$\mathrm{phys}$ means that the observable has been returned to physical
coordinates before it is evaluated at $t_m$.
\begin{center}
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{c|c|c|c}
Dimension & $X_m$ & Lower slope $-\alpha$ & Upper slope $-\beta$\\
\hline
$3$ & $\log F_m$ & $-\alpha_3$ & $-\frac32\log2$\\
$4$ & $\log\widetilde W_4^{\mathrm{phys}}(t_m)$
    & $0$ & $-\log2$\\
$5$ & $\log\widetilde W_5^{\mathrm{phys}}(t_m)$
    & $0$ & $-\frac12\log2$\\
$6$ & corrected $\sum_i\log\ell_i(t_m)$
    & $0$ & $-N\log2$
\end{tabular}
\end{center}
Here
\[
 \alpha_3=
 \frac{2(3/4-\gamma)}{1-\eps}\log2
       +\log\frac{1+\eps}{1-\eps}
       <\frac32\log2
\]
by \eqref{three:E2}. The six-dimensional correction is the one in
Section~\ref{sec:six}; its upper bound includes the logarithmic remainder
estimate there. In every row, the interval and overlap errors tend to
zero and the upper slope is strictly smaller than the lower slope.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose the bound fails. Theorem~\ref{thm:pE-reduction} gives a
bounded-data solution $v$, one fixed anchor, and a full terminal family
with a fixed $\delta\in\{0,1\}$ and a fixed finite $N\geq1$.
Theorem~\ref{cap:theorem} and Proposition~\ref{cap:positivebackground}
provide capture on every prescribed finite buffered slab, with
matching unordered physical parameters on overlaps.

For $n=3,4$, Theorem~\ref{bg:theorem} excludes $\delta=1$;
Proposition~\ref{five:background-exclusion} does so for $n=5$.
In these three dimensions the positive observable of
Lemma~\ref{term:positive} applies to
the remaining zero-background family. Its heat-buffer estimates
come from Lemma~\ref{term:gaussian}. For $n=6$, the proof of
Theorem~\ref{six:terminal} treats both backgrounds directly and uses
its own logarithmic observable.

Theorem~\ref{three:thm:closure}, Corollary~\ref{four:cor:endpoint},
Proposition~\ref{five:terminal}, and Theorem~\ref{six:terminal}
give, respectively, the four
rows of the table. The three-dimensional observable retains its positive
finite lag and incurs one relative boundary error per interval. The
four- and five-dimensional observables have relative $o(1)$ transfer.
The six-dimensional observable includes the correction to the logarithm
of the physical product of scales. In each case
Lemma~\ref{lem:terminal-slopes} contradicts $\beta>\alpha$.
These contradictions include $N=1$.

The bound therefore holds near $T$. The bounded mild construction and
continuation control the initial segment and every earlier compact
positive-time interval, proving the full supremum in \eqref{eq:main-typeI}.
\end{proof}

\appendix
\section{The radial operator and absolute contour inversion}\label{app:contour}
This appendix fixes the operator domains and the compact sources used
in the four-dimensional scalar correction. Its analytic output is a
resolvent subtraction whose inverse contour remains absolutely
convergent after one time derivative. This is the high-frequency
justification for the heat estimates in Appendix~\ref{app:source};
the low-frequency spatial estimates are supplied independently by
Appendix~\ref{app:outgoing}. The radial spectral decomposition here
acts on test functions and imposes no symmetry on the nonlinear solution.

\subsection{The radial stable operator and the compact scale test}

Put $C=\sqrt8$, $Q(x)=C(1+|x|^2)^{-1}$,
\[
 L=\Delta+U,\qquad U=3Q^2=\frac{24}{(1+|x|^2)^2},\qquad
 Z=Q+x\cdot\nabla Q=C\frac{1-|x|^2}{(1+|x|^2)^2}.
\]
The self-adjoint realization of $L$ on $L^2$ has domain $H^2$.
Let $Y$ be its positive radial unstable eigenfunction,
$LY=\nu Y$, $\nu>0$, normalized by $\|Y\|_2=1$ and $Y>0$.
The radial stable space is $\{Y\}^{\perp}\subset L^2_{\rm rad}$;
$\Ls$ denotes the restriction of $L$ to that reducing subspace.
Its spectrum is contained in $(-\infty,0]$.
These elementary spectral assertions can also be obtained from the
conformal identity for $f=2(1+|x|^2)^{-1}v$,
\[
 \int_{\R^4}(|\nabla f|^2-3Q^2 f^2)
 =\int_{S^4}(|\nabla_{S^4}v|^2-4v^2).
\]
The constant spherical harmonic supplies the single negative direction;
the first spherical harmonics are precisely scaling and translations.
The radial zero solution $Z$ is not in $L^2$, so zero has no radial
$L^2$ eigenvector. This last statement also follows by solving the radial
ODE: its regular zero solution is a multiple of $Z$.

Use the compact radial function
$\chi_*=\chi_{\rm test}$ of \eqref{cap:n4tests}, also used in
Section~\ref{sec:four}:
\[
 \chi_*\in C_c^\infty(\R^4)_{\rm rad},\quad
 \ip{\chi_*}{Y}=0,\quad
 J=\nu\ip{\chi_*}{Z}\ne0,\quad
 m=\ip{\chi_*}{U+\nu}\ne0,
\]
\[
 \psi=(L+\nu)\chi_*,\qquad
 F=\frac{L\psi}{J},\qquad \eta=\frac{L\chi_*}{J}.
\]
Then $\psi,F,\eta$ are smooth compact radial functions,
\[
 \ip{\psi}{Y}=\ip{F}{Y}=\ip{\eta}{Y}=0,\quad
 \ip{\psi}{Z}=J,\quad \int\psi=m,
 \qquad (L+\nu)\eta=F.                         \tag{A.1.1}
\]
Integration by parts proves these identities. In particular the compact
sources already lie in the stable subspace: $\psi_s=\psi$ and $F_s=F$.

Let $\Omega=|S^3|$, $d_0=C^2\Omega/2$, and define
\[
 V_* = \frac{2C(-1+3|x|^2)}{(1+|x|^2)^3}+\frac{d_0}{J}\psi,
 \qquad p_Y=\ip{V_*}{Y},\qquad V_s=V_*-p_YY.
                                                        \tag{A.1.2}
\]
The radial beta integral gives $\ip{V_*}{Z}=0$, while
$\ip{F}{Z}=0$. The constants and all pairings in this appendix use full
four-dimensional Lebesgue measure, including $\Omega$.

For a general, possibly nonradial $f\in\Hs$, define
\[
 \PiR f(r)=\frac1\Omega\int_{S^3}f(r\omega)\dd\omega,
 \quad \alpha(f)=\ip{f}{Y},\quad
 f_s=\PiR f-\alpha(f)Y.                         \tag{A.1.3}
\]
Thus $f_s$ is the \emph{radial} stable component, not the entire
nonradial remainder. All these maps are bounded in $\Hs$:
$\Hs\hookrightarrow L^4$, $Y\in L^{4/3}\cap\Hs$, and averaging
decreases the homogeneous gradient norm. All pairings with
$V_*,F,\eta,\psi$ are continuous on $\Hs$ because these tests belong
to $L^{4/3}$. This makes (A.1.3) meaningful without an $L^2$ assumption.

\subsection{Resolvent subtraction and differentiated contour inversion}

The usual $O(q^{-1})$ resolvent estimate alone does not give an
absolutely convergent contour after multiplication by $z$. The
identity $F=L_s\psi/J$ allows three finite resolvent subtractions.
All their coefficients are compact smooth stable sources, so the same
calculation is valid in arbitrarily high fixed graph norms.

Fix $\pi/2<\theta<\pi$ and the two rays $z=q\ee^{\pm i\theta}$,
$q>0$. Write $R_z=(z-\Ls)^{-1}$. Graph norms below are
$\|h\|_{(j)}=\sum_{a=0}^j\|\Ls^a h\|_2$ on the stable radial subspace.
The spectral theorem gives, for all such $z$,
\[
 \|R_z h\|_{(j)}\leq C_\theta q^{-1}\|h\|_{(j)},\qquad
 \|zR_z h\|_{(j)}\leq C_\theta\|h\|_{(j)}.       \tag{A.2.1}
\]
Here one only uses
$\inf_{a\geq0}|q\ee^{i\theta}+a|\geq c_\theta q$.

\begin{theorem}[Exact subtraction and absolute differentiated contour]
\label{repair:thm:contour}
Let $F=\Ls\psi/J$ as defined above. Set
\[
 A_2(z)=\frac{F}{1+z}-\frac{F+\psi/J}{(1+z)^2},\qquad
 H_2=\frac{(\Ls+1)^2\psi}{J},
\]
\[
 A_3(z)=A_2(z)+\frac{zH_2}{(1+z)^3},\qquad
 H_3=\frac{(\Ls+1)^3\psi}{J}.                     \tag{A.2.2}
\]
Then the exact identities are
\[
 R_zF-A_2(z)=\frac{z}{(1+z)^2}R_zH_2,\qquad
 R_zF-A_3(z)=\frac{z}{(1+z)^3}R_zH_3.              \tag{A.2.3}
\]
For every integer $j\geq0$,
\[
 \|R_zF-A_3(z)\|_{(j)}\leq C_j\min(1,q^{-3}),
 \quad
 \|z(R_zF-A_3(z))\|_{(j)}\leq C_j\min(q,q^{-2}).    \tag{A.2.4}
\]
The inverse of $A_3$ is the explicit compact smooth function
\[
 a_3(t)=\ee^{-t}F-t\ee^{-t}(F+\psi/J)
          +(t-t^2/2)\ee^{-t}H_2.                  \tag{A.2.5}
\]
With the lower ray oriented toward zero and the upper ray away from zero,
\[
 \ee^{t\Ls}F=a_3(t)+\frac1{2\pi i}
       \int_{\Gamma_\theta}\ee^{tz}(R_zF-A_3(z))\dd z,
                                                        \tag{A.2.6}
\]
for $t\geq0$. The integral and its first time derivative converge
absolutely in every graph norm, uniformly on $t\geq0$.
Consequently (A.2.6) also holds after any fixed number of local spatial
derivatives and after one time derivative.
\end{theorem}

\begin{proof}
The resolvent identity $R_z\Ls\psi=zR_z\psi-\psi$ and finite algebra
give
\[
 R_z(\Ls+1)^k\psi=(z+1)^kR_z\psi
      -\sum_{a=0}^{k-1}(z+1)^{k-1-a}(\Ls+1)^a\psi.
\]
For $k=2,3$ this proves (A.2.3). The denominator satisfies
$|1+z|\geq c_\theta(1+q)$; applying (A.2.1) to (A.2.3) proves (A.2.4).
All powers of $L$ applied to $\psi$ are compact smooth, so there is no
unavailable graph domain in this argument.

The inverse of $(1+z)^{-a}$ is $t^{a-1}\ee^{-t}/(a-1)!$.
Also $z(1+z)^{-3}=(1+z)^{-2}-(1+z)^{-3}$. This proves (A.2.5).
To verify (A.2.6), first insert a finite spectral cutoff for $\Ls$.
For each real spectral value $\ell\leq0$, scalar residue calculus
on the truncated rays gives the inverse transform of
$(z-\ell)^{-1}$ and of the displayed rational terms. The coincident
case $\ell=-1$ is the continuous limit of the same rational identity.
Small-circle errors vanish, by the $O(1)$ bound in (A.2.4);
large-circle errors vanish, by its $O(q^{-3})$ bound. For $t>0$ the
left-sector exponential gives additional decay. Let the spectral
cutoff tend to infinity using (A.2.4). Differentiating under the integral
is justified by the second estimate of (A.2.4), since
$\Re z=-c_\theta q$. Dominated convergence also proves the formula
at $t=0$ and the one-sided derivative there.

Finally $L=\Delta+U$, where $U$ has bounded derivatives of every
order. Induction using $\Delta h=Lh-Uh$ shows that its graph norm
of order $j$ is equivalent to the $H^{2j}$ norm on $L^2$.
Sobolev embedding with $2j>2+d$ justifies $d$ spatial derivatives,
locally and also as bounded continuous functions.
\end{proof}

Theorem~\ref{repair:thm:contour} justifies the contour operations used
for $F_t$ and its core time derivative. It does not supply spatial
threshold decay: Appendix~\ref{app:source} obtains that decay from the
normalized solutions and Wronskian of Appendix~\ref{app:outgoing}.

\section{Outgoing solutions and the threshold Wronskian}\label{app:outgoing}
The low-frequency source estimates require the outgoing and regular
solutions with the same exterior exponential rate. An independent
coarse estimate on each factor would lose the convolution bound for
an inverse-fourth-power source. We construct the outgoing solution by
a Volterra equation, compare it to the perturbed zero resonance, and
match the regular solution at $r=q^{-1/2}$. The Lagrange identity then
determines the logarithmic Wronskian, including its sign and coefficient.

Throughout,
$\W(u,v)=r^3(uv'-u'v)$ and the radial ODE measure is $r^3\dd r$.
The factor $|S^3|$ is inserted only when converting to full Euclidean
radial measure.
\subsection{Normalization and uniform sector estimates}
Fix $\pi/2<\theta<\pi$. Write
\[
 U(r)=\frac{24}{(1+r^2)^2},\qquad
 L=\partial_r^2+\frac3r\partial_r+U(r),\qquad
 z=q\e^{\pm i\theta},\qquad
 \alpha=\sqrt q,\quad \sigma=\sqrt z=\alpha\e^{\pm i\theta/2}.
\]
The principal square root and logarithm are used. Set
\[
 \begin{gathered}
 a=\Re\sigma=\gamma\alpha,\quad \gamma=\cos(\theta/2)>0,
 \qquad R=\alpha^{-1},\quad A_q=1+\log R,\\
 \ell_r=1+\log(R/r)\quad(r\leq R).
 \end{gathered}
\]
All constants below can depend on $\theta$ and on the fixed $R_0$, but never
on $q$, $r$, or the choice of ray.

\begin{theorem}[The normalized threshold solutions]\label{outgoing:thm:main}
There exist fixed $R_0\geq2$ and $0<q_0\leq\min(1,R_0^{-2})$ such that,
for every $z$ on either ray with $0<q\leq q_0$, the following hold.

There is a unique outgoing solution of $(L-z)h_z=0$ on $(0,\infty)$ with
\begin{equation}\label{outgoing:eq:normalization}
 \frac{h_z(r)}{\sigma K_1(\sigma r)/r}\longrightarrow1
 \qquad(r\longrightarrow\infty).
\end{equation}
For every $r\geq R_0$ it obeys
\begin{equation}\label{outgoing:eq:globalh}
 |h_z(r)|+\frac{r}{1+\alpha r}|h_z'(r)|
 \leq C r^{-2}(1+\alpha r)^{1/2}\e^{-ar}.
\end{equation}
The following consequence is valid with
$c=\gamma$:
\[
 |h_z|+r|h_z'|\leq C r^{-2}(1+\sqrt q r)^{3/2}
                         \e^{-c\sqrt q r}.
\]
The zero comparison function is exactly
\begin{equation}\label{outgoing:eq:hzero}
 h_0(r)=\frac{r^2-1}{(1+r^2)^2},\qquad Lh_0=0,
 \qquad h_0(r)=r^{-2}-3r^{-4}+O(r^{-6}).
\end{equation}
For all $R_0\leq r\leq R$,
\begin{equation}\label{outgoing:eq:herror}
 |h_z-h_0|+r|h_z'-h_0'|
 \leq Cq\{\ell_r+r^{-2}\ell_r^2\}.
\end{equation}

Let $\phi_z$ be the regular solution of $(L-z)\phi_z=0$ with
$\phi_z(0)=1$, $\phi_z'(0)=0$. Its exact zero value is
$\phi_0=-h_0$. On $R_0\leq r\leq R$,
\begin{equation}\label{outgoing:eq:phiinner}
 |\phi_z-\phi_0|+r|\phi_z'-\phi_0'|
 \leq Cq(1+\log r).
\end{equation}
On $0\leq r\leq R_0$ the same difference, including one derivative,
is bounded by $Cq$. On $r\geq R$ one has
\begin{align}
 |h_z|+\alpha^{-1}|h_z'|
   &\leq C\alpha^{1/2}r^{-3/2}\e^{-ar},\label{outgoing:eq:hexterior}\\
 |\phi_z|+\alpha^{-1}|\phi_z'|
   &\leq C\alpha^{1/2}A_q r^{-3/2}\e^{ar}.
                                                    \label{outgoing:eq:phiexterior}
\end{align}
Both exterior estimates use precisely the same $a=\Re\sqrt z$.

The constant Wronskian has leading coefficient and sign exactly $+1$:
\begin{equation}\label{outgoing:eq:Wmain}
 W(z):=\W(\phi_z,h_z)
    =z\left\{\log\frac1\sigma+E(z)\right\},
 \qquad
 |E(z)|\leq C\{1+q(1+\log R)^3\}\leq C'.
\end{equation}
In particular, after reducing $q_0$ if necessary,
\begin{equation}\label{outgoing:eq:Wlower}
 c q(1+|\log q|)\leq |W(z)|\leq C q(1+|\log q|).
\end{equation}
These estimates are uniform on both rays, without taking boundary values
from the positive real axis.
\end{theorem}

\subsection{Free solutions in the complex sector}
Define
\[
 f_z(r)=\frac{\sigma K_1(\sigma r)}r,
 \qquad p_z(r)=\frac{2I_1(\sigma r)}{\sigma r},
 \qquad f_0(r)=r^{-2},\quad p_0(r)=1.
\]
Both solve $(\partial_r^2+3r^{-1}\partial_r-z)u=0$. Put
\[
 F(r)=r^{-2}(1+\alpha r)^{1/2}\e^{-ar},\qquad
 P(r)=(1+\alpha r)^{-3/2}\e^{ar},\qquad
 b(r)=\frac r{1+\alpha r}.
\]
The free functions satisfy
\begin{equation}\label{outgoing:eq:freebounds}
 |f_z|+b|f_z'|\leq C F,
 \qquad |p_z|+b|p_z'|\leq C P,
 \qquad \W(p_z,f_z)=-2.
\end{equation}
Here and below inequalities containing $F,P$ at $q=0$ mean
$F=r^{-2}$, $P=1$, $b=r$.

For completeness, all the free bounds can be obtained directly inside
the complex sector, rather than transferred from a real-axis estimate.
The integral formulas
\begin{equation}\label{outgoing:eq:besselint}
 \frac{2I_1(w)}w=\frac2\pi\int_{-1}^1
               \e^{wt}(1-t^2)^{1/2}\dd t,
 \qquad K_1(w)=\int_0^\infty\e^{-w\cosh t}\cosh t\dd t
\end{equation}
are valid for $\Re w>0$. On our sector $\Re w\geq\gamma|w|$.
For $|w|\geq1$, the first integral, and its first $w$ derivative,
are bounded by $C(\Re w)^{-3/2}\e^{\Re w}$.
In the second integral substitute $u=\cosh t-1$. It becomes
\[
 K_1(w)=\e^{-w}\int_0^\infty\e^{-wu}
                   \frac{1+u}{\sqrt{u(u+2)}}\dd u.
\]
The density is $2^{-1/2}u^{-1/2}+O(u^{1/2})$ on $(0,1)$ and bounded
for $u\geq1$. Absolute integration with $\Re w\geq\gamma|w|$
therefore proves both the bound $C|w|^{-1/2}\e^{-\Re w}$ and
\begin{equation}\label{outgoing:eq:Kasympt}
 K_1(w)=\sqrt{\frac\pi{2w}}\e^{-w}
                     \{1+O_\theta(|w|^{-1})\}.
\end{equation}
Differentiation of the integral gives the same large-argument bound
for $K_1'$. Thus the exponential in \eqref{outgoing:eq:freebounds} is exact.
For $|w|\leq1$ use the absolutely convergent power/log series
\begin{align*}
 \frac{2I_1(w)}w&=1+\frac{w^2}8+O(|w|^4),\\
 K_1(w)&=\frac1w+\frac w2
       \left(\log\frac w2+\gamma_E-\frac12\right)
          +O\bigl(|w|^3(1+|\log|w||)\bigr).
\end{align*}
They and their differentiated remainders are uniform in
$|\arg w|\leq\theta/2<\pi/2$. In particular, for $r\leq R$,
\begin{align}
 f_z(r)-r^{-2}
   &=\frac z2\left(\log\frac{\sigma r}2+\gamma_E-\frac12\right)
           +O\bigl(q^2r^2\ell_r\bigr),\label{outgoing:eq:fseries}\\
 |f_z-r^{-2}|+r|(f_z-r^{-2})'|&\leq Cq\ell_r,
                                                        \label{outgoing:eq:fsmall}\\
 |p_z-1|+r|p_z'|&\leq Cqr^2.                           \label{outgoing:eq:psmall}
\end{align}
The power/log series can be differentiated termwise on the sector;
the displayed differentiated remainders follow from the same uniformly
absolutely convergent series, not from differentiating a bare big-$O$.
The free Wronskian is constant, and its limit as $r\downarrow0$,
using the same series, is $-2$. This proves its exact normalization.

The standard definitions, power/log series, and integral representations
used in this paragraph are recorded respectively in NIST DLMF~\cite{DLMF},
\href{https://dlmf.nist.gov/10.25}{10.25},
\href{https://dlmf.nist.gov/10.31}{10.31}, and
\href{https://dlmf.nist.gov/10.32}{10.32}; the Wronskian also agrees with
\href{https://dlmf.nist.gov/10.28}{10.28}.
The estimates needed here have just been derived from these formulas.

\subsection{The outgoing Volterra equation}
For $s\geq r$ define the backwards free kernel
\begin{equation}\label{outgoing:eq:backkernel}
 B_z(r,s)=\frac{s^3}2
             \{f_z(r)p_z(s)-p_z(r)f_z(s)\}.
\end{equation}
It satisfies $B_z(r,r)=0$, $\partial_rB_z(r,r)=-1$, and hence
\[
 (\partial_r^2+3r^{-1}\partial_r-z)
      \int_r^\infty B_z(r,s)v(s)\dd s=v(r).
\]
Consider
\begin{equation}\label{outgoing:eq:Volterra}
 h_z=f_z-T_zh_z,\qquad
 T_zv(r)=\int_r^\infty B_z(r,s)U(s)v(s)\dd s.
\end{equation}
The two terms in the kernel have integrable, uniformly controlled
operator weights. Indeed
\[
 s^3P(s)F(s)=\frac{s}{1+\alpha s},
\]
and for $s\geq r$,
\begin{equation}\label{outgoing:eq:ratio}
 \frac{s^3P(r)F(s)^2}{F(r)}
 =s\left(\frac rs\right)^2
   \frac{1+\alpha s}{(1+\alpha r)^2}\e^{-2a(s-r)}
 \leq s.
\end{equation}
The last inequality follows from
$1+\alpha s\leq (s/r)(1+\alpha r)$.
Thus, with the norm
\[
 \|v\|_X=\sup_{r\geq R_0}
               \frac{|v(r)|+b(r)|v'(r)|}{F(r)},
\]
\eqref{outgoing:eq:freebounds} and the diagonal identity $B_z(r,r)=0$ give
\begin{equation}\label{outgoing:eq:Tcontract}
 \|T_zv\|_X\leq C\left(\int_{R_0}^\infty sU(s)\dd s\right)\|v\|_X,
 \qquad \int_{R_0}^\infty sU(s)\dd s=\frac{12}{1+R_0^2}.
\end{equation}
Choose $R_0$ sufficiently large to make this bound at most $1/4$.
The Banach fixed point theorem gives a unique $h_z\in X$ and
\eqref{outgoing:eq:globalh}. Termwise differentiation is justified by the same
integrable majorants. The differentiated integral equation, followed by
one further local differentiation, verifies $(L-z)h_z=0$.
It extends uniquely to $(0,\infty)$ by ordinary ODE continuation.

The same calculation on $[r,\infty)$ bounds
\[
 |h_z(r)-f_z(r)|\leq C F(r)\int_r^\infty sU(s)\dd s
                   \leq C F(r)r^{-2}.
\]
For each fixed $z\ne0$, \eqref{outgoing:eq:Kasympt} implies
$|f_z(r)|\asymp_\theta F(r)$ for all sufficiently large $r$.
This proves exactly \eqref{outgoing:eq:normalization}. It also shows that $h_z$
has no zeros for all sufficiently large $r$. There a second solution is
\[
 h_z(r)\int_{r_*}^r t^{-3}h_z(t)^{-2}\dd t.
\]
The integrand has a nonzero constant multiple of $\e^{2\sigma t}$
as leading term, with relative $O_z(t^{-1})$ error. Integration gives
a nonzero growing solution asymptotic to a constant times
$r^{-3/2}\e^{\sigma r}$. No nonzero multiple of it satisfies
\eqref{outgoing:eq:normalization}. The remaining multiple of $h_z$ is uniquely
fixed by the ratio $1$. This proves outgoing uniqueness.

At $z=0$ the identical construction works with $f_0=r^{-2}$ and $p_0=1$.
Direct differentiation verifies \eqref{outgoing:eq:hzero}; its normalization
$h_0/f_0\to1$ and outgoing uniqueness at zero in the weighted class
identify it as that fixed point. Equivalently,
\begin{equation}\label{outgoing:eq:hzeroint}
 h_0=f_0-\int_r^\infty B_0(r,s)U(s)h_0(s)\dd s,
 \qquad B_0(r,s)=\tfrac12(s^3/r^2-s).
\end{equation}
The second zero solution tends to a nonzero constant and is excluded
by the $r^{-2}$ weighted class. This retains the perturbed resonance,
rather than replacing it by the free zero solution.

\subsection{The outgoing comparison, including the logarithmic iteration}
Assume $q\leq R_0^{-2}$ and $R_0\leq r\leq R$.
From \eqref{outgoing:eq:fsmall}--\eqref{outgoing:eq:psmall}, for $r\leq s\leq R$,
\begin{align}
 |B_z(r,s)|+r|\partial_r B_z(r,s)|&\leq C s^3/r^2,
                                                        \label{outgoing:eq:Bsmall}\\
 |B_z-B_0|+r|\partial_r(B_z-B_0)|
       &\leq Cq s^3\{\ell_r+s^2/r^2\}.             \label{outgoing:eq:Bdiff}
\end{align}
For example, expand the difference of the brackets in
\eqref{outgoing:eq:backkernel} as
\[
 (f_z(r)-f_0(r))p_z(s)+f_0(r)(p_z(s)-1)
 -(p_z(r)-1)f_z(s)-(f_z(s)-f_0(s)).
\]
Each term, including its scaled $r$ derivative, is bounded by the
right side of \eqref{outgoing:eq:Bdiff}; use $\ell_s\leq\ell_r$ and $r\leq s$.
Since $|h_0(s)|\leq Cs^{-2}$ and $U(s)\leq24s^{-4}$,
\begin{equation}\label{outgoing:eq:Bdiffsource}
 \left|\int_r^R(B_z-B_0)Uh_0\dd s\right|
 +r\left|\partial_r\int_r^R(B_z-B_0)Uh_0\dd s\right|
 \leq Cq r^{-2}\ell_r.
\end{equation}
The derivative has no endpoint term, because both kernels vanish
on their diagonals. The elementary integrals used here are
$\int_r^R s^{-3}\dd s\leq(2r^2)^{-1}$ and
$\int_r^R s^{-1}\dd s=\log(R/r)$.

To compare the two Volterra equations, first control their tails beyond
$R$. Let
\[
 H_z^{\mathrm{tail}}(r)=\int_R^\infty B_z(r,s)U(s)h_z(s)\dd s.
\]
For $r\leq R$, the factors at $r$ are bounded, with their scaled
first derivatives, by $Cr^{-2}$ and $C$, respectively. For $s\geq R$
\eqref{outgoing:eq:freebounds} and \eqref{outgoing:eq:globalh} give
\begin{align*}
 \int_R^\infty s^3|p_z(s)|U(s)|h_z(s)|\dd s
    &\leq C\alpha^{-1}\int_R^\infty U(s)\dd s\leq Cq,\\
 \int_R^\infty s^3|f_z(s)|U(s)|h_z(s)|\dd s
    &\leq C\alpha\int_R^\infty U(s)\dd s\leq Cq^2.
\end{align*}
The exponential factors in the first line cancel exactly. Consequently
\begin{equation}\label{outgoing:eq:tail}
 |H_z^{\mathrm{tail}}|+r|(H_z^{\mathrm{tail}})'|
 \leq C(qr^{-2}+q^2)\leq Cqr^{-2}.
\end{equation}
The zero tail in \eqref{outgoing:eq:hzeroint} obeys the same bound, by its explicit
kernel; its two integrals are bounded by $Cr^{-2}R^{-2}$ and $CR^{-4}$.
This treats $r=R$ as well as the whole inner interval.

Subtract \eqref{outgoing:eq:hzeroint} from \eqref{outgoing:eq:Volterra} and split at $R$.
For $d=h_z-h_0$ this gives the exact equation
\begin{equation}\label{outgoing:eq:dequation}
 d(r)=g(r)-\int_r^R B_z(r,s)U(s)d(s)\dd s,
 \qquad |g(r)|+r|g'(r)|\leq Cq\ell_r,
\end{equation}
by \eqref{outgoing:eq:fsmall}, \eqref{outgoing:eq:Bdiffsource}, and \eqref{outgoing:eq:tail}.
The first logarithmic forcing is mapped into a second logarithmic
term. To obtain a contraction, give that second term a fixed large
weight before increasing the exterior radius.
Choose a fixed large number $M$ and set
\[
 E_M(r)=q\{\ell_r+M r^{-2}\ell_r^2\},\qquad
 \|v\|_{X_M}=\sup_{R_0\leq r\leq R}
                  \frac{|v(r)|+r|v'(r)|}{E_M(r)}.
\]
By \eqref{outgoing:eq:Bsmall}, the integral operator $S_z$ in
\eqref{outgoing:eq:dequation} satisfies
\begin{align*}
 |S_zv|+r|(S_zv)'|
 &\leq Cq r^{-2}\|v\|_{X_M}
   \left\{\int_r^R\frac{\ell_s}s\dd s
         +M\int_r^R\frac{\ell_s^2}{s^3}\dd s\right\}\\
 &\leq Cq r^{-2}\|v\|_{X_M}
             \left\{\ell_r^2+M r^{-2}\ell_r^2\right\}.
\end{align*}
Here the first integral equals $(\ell_r^2-1)/2$ and the second is at
most $\ell_r^2/(2r^2)$. Therefore
\begin{equation}\label{outgoing:eq:Scontract}
 \|S_z\|_{X_M\to X_M}\leq C\{M^{-1}+R_0^{-2}\}.
\end{equation}
First choose $M$ large, and then increase $R_0$, so the bound is at most
$1/4$ while \eqref{outgoing:eq:Tcontract} remains valid. This is a fixed choice
independent of $q$. Equation \eqref{outgoing:eq:dequation} gives
$\|d\|_{X_M}\leq C$. Since $M$ is fixed, this proves
\eqref{outgoing:eq:herror}, including its derivative, on the full requested range.

\subsection{Regular solution and matching to the exterior}
The regular solution exists uniquely by the radial Volterra equation
\[
 \phi_z(r)=1+\int_0^r t^{-3}\int_0^t
       s^3\{z-U(s)\}\phi_z(s)\dd s\dd t.
\]
On every fixed compact interval its Picard series and its differentiated
series converge uniformly. Subtracting the $z=0$ equation and applying
Volterra Gronwall gives
\begin{equation}\label{outgoing:eq:core}
 \sup_{0\leq r\leq R_0}
   \{|\phi_z-\phi_0|+|\phi_z'-\phi_0'|\}\leq Cq
 \quad(0<q\leq1).
\end{equation}
Direct substitution and the initial value at zero show
$\phi_0=(1-r^2)/(1+r^2)^2=-h_0$.

On $r\geq R_0$ use the genuine zero basis
\[
 u(r)=h_0(r),\qquad
 v(r)=u(r)\int_{R_0}^r\frac{\dd t}{t^3u(t)^2}.
\]
There is no zero of $u$ on this interval. Its Wronskian satisfies
$\W(u,v)=1$. The explicit rational function $u$ gives
\[
 u=r^{-2}+O(r^{-4}),\quad r|u'|=O(r^{-2}),\quad
 v=\tfrac12+O(r^{-2}(1+\log r)),\quad
 r|v'|=O(r^{-2}(1+\log r)).
\]
For example, the integrand defining $v$ is
$t+6/t+O(t^{-3})$, which proves these estimates, also after
one derivative. The forward zero kernel
\[
 D_0(r,s)=s^3\{v(r)u(s)-u(r)v(s)\},\qquad r\geq s\geq R_0,
\]
has $D_0(s,s)=0$, $\partial_rD_0(s,s)=1$, and
\begin{equation}\label{outgoing:eq:zeroforward}
 |D_0(r,s)|+r|\partial_rD_0(r,s)|\leq Cs.
\end{equation}
Indeed the $v(r)u(s)$ term is $O(s)$; the other is
$O(s^3r^{-2})\leq O(s)$, and the same inequalities hold after
$r\partial_r$. The constants are fixed once $R_0$ is fixed.

Put $\delta=\phi_z-\phi_0$. Propagate its $O(q)$ Cauchy data
\eqref{outgoing:eq:core} at $R_0$ with this zero kernel. Since $L\delta=z(\phi_0+\delta)$,
\[
 \delta(r)=c_1u(r)+c_2v(r)
       +z\int_{R_0}^rD_0(r,s)\{\phi_0(s)+\delta(s)\}\dd s,
 \qquad |c_1|+|c_2|\leq Cq.
\]
By \eqref{outgoing:eq:zeroforward},
\[
 |\delta(r)|\leq Cq(1+\log r)
                    +Cq\int_{R_0}^r s|\delta(s)|\dd s.
\]
The inhomogeneous factor is nondecreasing. Scalar Gronwall therefore gives
\[
 |\delta(r)|\leq Cq(1+\log r)\exp(Cqr^2).
\]
Differentiating the exact integral equation and using
\eqref{outgoing:eq:zeroforward} gives the same bound for $r|\delta'(r)|$.
For $r\leq R$ the exponential is bounded, proving \eqref{outgoing:eq:phiinner}.
In particular at the transition,
\begin{equation}\label{outgoing:eq:transition}
 |\phi_z(R)|+\alpha^{-1}|\phi_z'(R)|\leq Cq A_q.
\end{equation}
This is the matching datum; no unproved real-energy connection formula
is used.

For $r\geq R$, set $y=r^{3/2}\phi_z$. Its equation is
\[
 y''-\sigma^2y=V(r)y,\qquad V(r)=\frac3{4r^2}-U(r).
\]
The constant-coefficient evolution and its first derivative obey
$C\e^{a(r-s)}$ in the vector norm $|y|+\alpha^{-1}|y'|$.
Duhamel's formula thus implies, with $N(r)=|y|+\alpha^{-1}|y'|$,
\[
 N(r)\leq C\e^{a(r-R)}N(R)
       +C\alpha^{-1}\int_R^r\e^{a(r-s)}|V(s)|N(s)\dd s.
\]
But
\[
 \alpha^{-1}\int_R^\infty |V(s)|\dd s
   \leq C\alpha^{-1}(R^{-1}+R^{-3})\leq C,
\]
so Gronwall after multiplication by $\e^{-a(r-R)}$ proves
$N(r)\leq C\e^{a(r-R)}N(R)$ with the same exact $a$.
Equation \eqref{outgoing:eq:transition} gives
$N(R)\leq CR^{3/2}q A_q=C\alpha^{1/2}A_q$.
Converting back to $\phi_z$ uses $\alpha r\geq1$ and proves
\eqref{outgoing:eq:phiexterior}. Equation \eqref{outgoing:eq:hexterior} follows directly
from \eqref{outgoing:eq:globalh}. Both exterior bounds therefore retain
the same $a=\Re\sqrt z$.

\subsection{Wronskian: leading sign, constant, and quantified error}
The Wronskian of $\phi_z,h_z$ is constant. First compare $h_z$ to the
zero regular solution. The exact Lagrange identity is
\begin{equation}\label{outgoing:eq:Lagrange}
 \frac{\dd}{\dd r}\W(\phi_0,h_z)=z r^3\phi_0(r)h_z(r).
\end{equation}
At infinity this mixed Wronskian tends to zero, by
\eqref{outgoing:eq:hexterior} and $|\phi_0|+r|\phi_0'|=O(r^{-2})$.
Consequently
\begin{equation}\label{outgoing:eq:Wmixed}
 \W(\phi_0,h_z)(R_0)
       =-z\int_{R_0}^\infty s^3\phi_0(s)h_z(s)\dd s.
\end{equation}
This formula fixes the leading sign.

To bound the integral, split at $R$. Since $\phi_0=-h_0$,
\[
 \int_{R_0}^R s^3\phi_0 h_0\dd s
      =-\int_{R_0}^R s^3 h_0^2\dd s
      =-\log R+C_{R_0}+O(R^{-2}).
\]
An explicit primitive is
\[
 \int s^3h_0(s)^2\dd s
 =\frac12\log(1+s^2)+\frac5{2(1+s^2)}
    -\frac2{(1+s^2)^2}+\frac2{3(1+s^2)^3}.
\]
In particular $s^3h_0^2=s^{-1}+O(s^{-3})$. The outgoing comparison gives
\begin{align*}
 \left|\int_{R_0}^R s^3\phi_0(h_z-h_0)\dd s\right|
 &\leq Cq\int_{R_0}^R
                    \{s\ell_s+s^{-1}\ell_s^2\}\dd s\\
 &\leq C\{1+q(1+\log R)^3\}.
\end{align*}
Indeed $q\int_{R_0}^R s\ell_s\dd s\leq3/4$ by $s=Rx$,
and $q\int_{R_0}^R s^{-1}\ell_s^2\dd s
=q(\ell_{R_0}^3-1)/3$.
The exterior part satisfies
\[
 \left|\int_R^\infty s^3\phi_0(s)h_z(s)\dd s\right|
 \leq C\alpha^{1/2}\int_R^\infty s^{-1/2}\e^{-as}\dd s
 =C\int_1^\infty t^{-1/2}\e^{-\gamma t}\dd t\leq C_\theta.
\]
Therefore
\begin{equation}\label{outgoing:eq:integralmain}
 \int_{R_0}^\infty s^3\phi_0h_z\dd s
       =-\log R+O\{1+q(1+\log R)^3\}.
\end{equation}
At $R_0$, \eqref{outgoing:eq:core} and the uniform $h_z,h_z'$ bounds give
\[
 |\W(\phi_z,h_z)-\W(\phi_0,h_z)|\leq Cq.
\]
Divide this bound and \eqref{outgoing:eq:Wmixed} by $z$, whose modulus is $q$.
Since
$\log(1/\sigma)=\log R\mp i\theta/2$,
\eqref{outgoing:eq:integralmain} proves exactly \eqref{outgoing:eq:Wmain}.
The coefficient $+1$ corresponds to the Wronskian and radial measure
fixed at the beginning of the appendix. The function
$q(1+\log(1/\sqrt q))^3$ is bounded and tends
to zero. First reduce $q_0$ to make it at most $1$; then reduce it
again so $\log R$ is more than twice the resulting bound for $|E|$
plus $1$. This proves \eqref{outgoing:eq:Wlower} on both rays and completes
Theorem~\ref{outgoing:thm:main}.

\subsection{The exterior Green kernel}
\begin{corollary}[The signed Green kernel and its exterior bound]\label{outgoing:cor:green}
For the ODE inverse of $z-L$ with regular boundary condition at zero
and outgoing boundary condition at infinity, the signed Green kernel,
relative to the measure $s^3\dd s$, is
\[
 G_z(r,s)=-\frac{\phi_z(\min(r,s))h_z(\max(r,s))}{W(z)}.
\]
For $r,s\geq R$ it satisfies
\begin{equation}\label{outgoing:eq:exactgreen}
 |G_z(r,s)|+\alpha^{-1}|\partial_rG_z(r,s)|
          +\alpha^{-1}|\partial_sG_z(r,s)|
 \leq C\alpha^{-1}(rs)^{-3/2}\e^{-a|r-s|},
\end{equation}
with one-sided first derivatives on the diagonal. The kernel relative
to the full radial measure $|S^3|s^3\dd s$ is $G_z/|S^3|$.
\end{corollary}
\begin{proof}
The derivative jump of $\phi_z(r_<)h_z(r_>)/W$ is $s^{-3}$.
The operator $z-L$ has a negative second-derivative coefficient, so
the displayed minus sign gives the required negative derivative jump.
The two factors in the numerator of \eqref{outgoing:eq:exactgreen} are bounded
by $C\alpha A_q(rs)^{-3/2}\e^{-a|r-s|}$, including each scaled
first derivative, by \eqref{outgoing:eq:hexterior}--\eqref{outgoing:eq:phiexterior}.
Divide by $|W|\asymp q A_q=\alpha^2 A_q$.
\end{proof}

This is the exact exponent needed for an exterior algebraic source:
as a scalar kernel consequence, uniformly for $r\geq R$,
\begin{equation}\label{outgoing:eq:algebraicbranch}
 \int_R^\infty |G_z(r,s)|s^{-4}s^3\dd s
      \leq C q^{-1}r^{-4}.
\end{equation}
To check it, put $t=\alpha r\geq1$, $u=\alpha s\geq1$ in
\eqref{outgoing:eq:exactgreen}. The integral is bounded by
\[
 C\alpha^2 t^{-3/2}\int_1^\infty
                   u^{-5/2}\e^{-\gamma|t-u|}\dd u
 \leq C\alpha^2t^{-4}=Cq^{-1}r^{-4}.
\]
The convolution bound follows by splitting $t/2\leq u\leq2t$
from its complement; on the latter set the exponential absorbs the
polynomial. The interior boundary contribution and the source derivative are
handled in Appendix~\ref{app:source}. The common exponential rate is
used here through $e^{-a|r-s|}$; this is the input that preserves the
algebraic branch under exterior convolution.

\section{Source Green estimates and the absolute heat product}\label{app:source}
This appendix converts the normalized homogeneous solutions of
Appendix~\ref{app:outgoing} into bounds for the two scalar sources
$F$ and $V_s$. Their roles differ: $F$ is compact and has a compact
preimage under $L$, whereas $V_s$ has an inverse-fourth-power tail.
The forced derivative must preserve that algebraic tail. Contour
inversion, justified by Appendix~\ref{app:contour}, then gives the
heat bounds and the absolute product needed to define $\Gamma$ in
Section~\ref{four:sec:form}.

\subsection{The homogeneous input and the two sources}

Let $C=\sqrt8$, $\Omega=|S^3|$, $Q=C/(1+r^2)$,
\[
 L=\partial_r^2+3r^{-1}\partial_r+U(r),\quad
 U(r)=24/(1+r^2)^2,\quad
 \phi_0=(1-r^2)/(1+r^2)^2.
\]
Fix $\theta\in(\pi/2,\pi)$, $z=q\ee^{\pm i\theta}$,
$\sigma=\sqrt z$ with $\Re\sigma>0$, and $a_z=\Re\sigma$.
Let $\phi_z$ be the regular solution $(L-z)\phi_z=0$,
$\phi_z(0)=1$, $\phi_z'(0)=0$. Let $h_z$ be the outgoing solution
normalized by
\[
 h_z(r)\big/(\sigma K_1(\sigma r)/r)\longrightarrow1
                                           \quad(r\to\infty).
\]
Write $h_0=-\phi_0$, $R=q^{-1/2}$,
$\mathcal L=1+\log R$. Theorem~\ref{outgoing:thm:main} supplies
the following estimates for
$0<q\leq q_0$, with $R_0\geq2$ fixed and $q_0$ small:
\begin{align}
 |\phi_z-\phi_0|+r|\phi_z'-\phi_0'|
   &\leq Cq(1+\log r),&&R_0\leq r\leq R;             \tag{C.O1}\\
 |h_z-h_0|+r|h_z'-h_0'|
   &\leq Cq\{b_r+r^{-2}b_r^2\},&&R_0\leq r\leq R,
 \quad b_r=1+\log(R/r);                              \tag{C.O2}\\
 |h_z|+q^{-1/2}|h_z'|
   &\leq Cq^{1/4}r^{-3/2}\ee^{-a_zr},&&r\geq R,     \tag{C.O3a}\\
 |\phi_z|+q^{-1/2}|\phi_z'|
   &\leq Cq^{1/4}\mathcal Lr^{-3/2}\ee^{a_zr},&&r\geq R,\tag{C.O3b}\\
 c q\mathcal L\leq|W_z|&\leq Cq\mathcal L,
 \quad W_z=r^3(\phi_z h_z'-\phi_z'h_z).              \tag{C.O4}
\end{align}
The envelope \eqref{outgoing:eq:globalh} also gives
$|h_z|+r|h_z'|\leq Cr^{-2}$ for $R_0\leq r\leq R$,
and (C.O1) has the corresponding $O(q)$ local $C^1$ estimate on every
fixed ball. The envelope for $h_z$ is used separately from its
logarithmic comparison (C.O2).
All constants may depend on the fixed ray angle.

For the source bounds below, the Wronskian input is its two-sided
modulus estimate (C.O4). We retain the sign convention of
Appendix~\ref{app:outgoing} in every Green identity.

Use the compact radial source $\psi=(L+\nu)\chi_*$ of
Appendix~\ref{app:contour}, with
$\ip{\chi_*}{Y}=0$, $J=\nu\ip{\chi_*}{Z}\ne0$, $\int\psi\ne0$,
where $LY=\nu Y$, $\|Y\|_2=1$, $Z=C\phi_0$.
Let
\[
 F=L\psi/J,\quad\eta=L\chi_*/J,\quad
 V_*=2C(-1+3r^2)/(1+r^2)^3+(C^2\Omega/(2J))\psi,
\]
\[
 p_Y=\ip{V_*}{Y},\quad V_s=V_*-p_YY.
\]
Then $F\perp Y$, $\ip{F}{Z}=\ip{V_s}{Z}=0$,
$|V_s(r)|\leq C(1+r)^{-4}$ and
$|V_s'(r)|\leq C(1+r)^{-5}$. Increase $R_0$ once to contain
the compact supports of $\psi$ and $F$ and to ensure
$\phi_0(R_0)\ne0$. Full and stable resolvents on these stable sources
agree on the two nonreal rays.

\subsection{Resonance cancellation and the exterior algebraic branch}

Orthogonality to $Z$ cancels the leading zero-frequency numerator in
the Green formula. We use that cancellation before taking absolute
values. The remaining logarithms are then estimated separately in the
inner region and in the exterior region.

\begin{lemma}[Inner source estimates]\label{threshold:lem:inner}
Under (C.O1)--(C.O4), for $R_0\leq r\leq q^{-1/2}$,
\[
 |R_zV_s(r)|+r|(R_zV_s)'(r)|\leq C\mathcal Lr^{-2}.       \tag{C.2.1}
\]
On fixed balls the bound is $C\mathcal L$ in local $C^1$.
For the compact source,
\[
 R_zF=-\psi/J+zR_z\psi/J,                              \tag{C.2.2}
\]
and the second term has local $C^1$ size $C/\mathcal L$.
For $r\geq R_0$,
\[
 R_zF(r)=-\frac{z h_z(r)}{J W_z}
                     \int_0^\infty\phi_z(s)\psi(s)s^3\dd s.   \tag{C.2.3}
\]
\end{lemma}

\begin{proof}
For $V=V_s$ define
\[
 I(r)=\int_0^r\phi_z(s)V(s)s^3\dd s,\quad
 J_1(r)=\int_r^\infty h_z(s)V(s)s^3\dd s.
\]
The Green formula is
\[
 R_zV(r)=-\{h_z(r)I(r)+\phi_z(r)J_1(r)\}/W_z.          \tag{C.2.4}
\]
Its sign follows by integrating $(z-L)$ across the diagonal.
Put $I_0(r)=\int_0^r\phi_0Vs^3\dd s$ and
$J_0(r)=\int_r^\infty h_0Vs^3\dd s$. Orthogonality and
$h_0=-\phi_0$ give the exact cancellation
\[
 I_0(r)=J_0(r)=-\int_r^\infty\phi_0(s)V(s)s^3\dd s,
 \quad |I_0(r)|\leq Cr^{-2},\quad
                  h_0 I_0+\phi_0J_0=0.                    \tag{C.2.5}
\]
Let $A_r=1+\log r$, $B_r=1+\log(R/r)$. Direct integration of
(C.O1) gives
$|I-I_0|\leq Cq A_r^2$.
For $J_1-J_0$, integrate (C.O2) on $[r,R]$ using
$|V(s)|s^3\leq Cs^{-1}$, and use (C.O3a) on $[R,\infty)$:
\[
 |J_1-J_0|\leq Cq\int_r^R(B_s+s^{-2}B_s^2)\frac{\dd s}{s}
     +C\int_R^\infty s^{-3}
            [1+(\sqrt q s)^{1/2}\ee^{-a_zs}]\dd s
 \leq Cq B_r^2.                                         \tag{C.2.6}
\]
There is no cancellation of absolute values in this estimate.
After cancelling (C.2.5), the numerator in (C.2.4) is exactly
\[
 h_z(I-I_0)+(h_z-h_0)I_0+(\phi_z-\phi_0)J_0
                              +\phi_z(J_1-J_0).
\]
Its four absolute bounds are
\[
 Cqr^{-2}A_r^2,\quad
 Cqr^{-2}(B_r+r^{-2}B_r^2),\quad
 Cqr^{-2}A_r,\quad
 Cq(r^{-2}+qA_r)B_r^2.
\]
The apparently extra term satisfies
$qr^2 A_r B_r^2\leq C\mathcal L$, because, with
$y=\log(R/r)\geq0$,
$qr^2B_r^2=\ee^{-2y}(1+y)^2\leq C$.
Thus the numerator is bounded by
$Cq\mathcal L^2r^{-2}$. Divide by (C.O4).

When differentiating (C.2.4), the two source boundary terms cancel
\emph{exactly}:
\[
 (h_zI+\phi_zJ_1)'=h_z'I+\phi_z'J_1.
\]
Use the derivative parts of (C.O1)--(C.O3) in the same four estimates.
This proves the logarithmic spatial derivative bound.

For the core, the regular radial Dirichlet problem on $[0,R_0]$
at $z=0$ is invertible, since its regular homogeneous solution has
nonzero value $\phi_0(R_0)$. Continuous ODE dependence gives a uniform
inverse for small complex $z$. The source is smooth and bounded and
the boundary value has size $C\mathcal L$, proving the local result.

Equation (C.2.2) is an exact resolvent identity. Compact support gives
(C.2.3), and (C.O4) makes its boundary value at $R_0$ of size
$C/\mathcal L$. The regular core equation for
$R_zF+\psi/J$ has source $z\psi/J$ and that boundary value, proving
the stated core estimate, also after one spatial derivative.
\end{proof}

\begin{lemma}[Exterior forcing and its derivative]\label{threshold:lem:outer}
Under the same input, for $r\geq q^{-1/2}$,
\[
 |R_zV_s(r)|+r|(R_zV_s)'(r)|
 \leq Cq^{-1}r^{-4}
     +C\mathcal Lr^{-2}(1+\sqrt q r)^{3/2}\ee^{-c\sqrt q r}.  \tag{C.2.7}
\]
The compact source satisfies the same exponentially decaying term
with $\mathcal L$ replaced by $\mathcal L^{-1}$.
\end{lemma}

\begin{proof}
Split (C.2.4) at $R=q^{-1/2}$. The inner coefficient satisfies
$|I(R)|\leq Cq\mathcal L^2$, by (C.2.5) and the estimate for $I-I_0$.
The inner-source contribution is therefore at most
$C\mathcal L|h_z(r)|$.
For $r,s\geq R$, the exact matching exponential in (C.O3) and (C.O4)
gives
\[
 \left|\frac{\phi_z(r_<)h_z(r_>)}{W_z}\right|
 \leq Cq^{-1/2}(rs)^{-3/2}\ee^{-a_z|r-s|}.             \tag{C.2.8}
\]
The exterior source is bounded by
\[
 Cq^{-1/2}r^{-3/2}
               \int_R^\infty s^{-5/2}\ee^{-a_z|r-s|}\dd s.
\]
On $r/2<s<2r$ the integral is at most
$Cq^{-1/2}r^{-5/2}$. On $s<r/2$ use
$\int_R^{r/2}s^{-5/2}\dd s\leq CR^{-3/2}$ and the exponential;
on $s>2r$ use its exponential tail. The two distant pieces are
also bounded by $Cq^{-1}r^{-4}$, since powers of $\sqrt q r$
are absorbed by $\ee^{-c\sqrt q r}$. This proves the value bound.

Differentiating (C.2.8) in absolute value would unnecessarily lose a
factor $\sqrt q r$ in the algebraic branch. Instead put
$v=R_zV_s$ and $w=v'$. Differentiating the radial equation gives
\[
 [z-\partial_r^2-3r^{-1}\partial_r+3r^{-2}-U]w
                                      =V_s'+U'v.             \tag{C.2.9}
\]
The value bound just proved implies $|v|\leq C$ on $r\geq R$
because $q\mathcal L$ is bounded. Hence the right side of (C.2.9)
is $O(r^{-5})$. At $r=R$, Lemma~\ref{threshold:lem:inner} gives
$|w(R)|\leq C\mathcal L R^{-3}$.

The free exterior Dirichlet operator in (C.2.9), with $U=0$, has the
modified Bessel basis $I_2(\sigma r)/r,K_2(\sigma r)/r$.
On the fixed rescaled boundary $\sqrt q R=1$, the decaying denominator
is nonzero: a zero would supply a nonreal eigenvalue of a self-adjoint
exterior Dirichlet operator. Its Green kernel obeys (C.2.8), with a
constant depending only on the fixed angle. This follows directly
from the Wronskian and the fixed-sector Bessel bounds; the reflected
term has the factor $\ee^{-a_z(r+s-2R)}$.
Multiplication by $U=O(r^{-4})$ is a contraction for its Green operator
in the polynomial weighted supremum norm when $q_0$ is small:
on $r\geq R$, $q^{-1}U(r)\leq Cq$. The same estimate holds on
the outgoing boundary envelope. Its Neumann series therefore proves
\[
 |w(r)|\leq Cq^{-1}r^{-5}
   +C\mathcal L R^{-3}(r/R)^{-3/2}\ee^{-c\sqrt q(r-R)}.
\]
Multiply by $r$ and absorb the resulting polynomial in the exponential.
This is (C.2.7). Finally use (C.2.3) and the derivative of the outgoing
solution for $F$; there is no exterior algebraic source in that case.
\end{proof}

\begin{lemma}[Low-frequency $L^2$ bounds]\label{threshold:lem:L2contour}
For $0<q\leq q_0$ on the two fixed rays, with
$\mathcal L=1+\log(q^{-1/2})$,
\[
 \|R_zV_s\|_2+\|r\partial_rR_zV_s\|_2
                         \leq C\mathcal L^{3/2}.
\]
Consequently the low-frequency inverse contour for $V_s$, also after
one time derivative, converges absolutely in $L^2$.
\end{lemma}
\begin{proof}
The fixed core contributes at most $C\mathcal L^2$ to each squared
norm. On $R_0\leq r\leq R=q^{-1/2}$, (C.2.1) contributes
\[
 C\mathcal L^2\int_{R_0}^R\frac{\dd r}{r}
                                      \leq C\mathcal L^3.
\]
On $r\geq R$, (C.2.7) contributes at most
\[
 Cq^{-2}\int_R^\infty r^{-5}\dd r+
 C\mathcal L^2\int_1^\infty x^{-1}(1+x)^3\ee^{-2cx}\dd x
                                      \leq C(1+\mathcal L^2),
\]
where $x=\sqrt q\,r$; the fixed factor $\Omega$ is absorbed in $C$.
Finally $\int_0^{q_0}(1+q)\mathcal L^{3/2}\dd q<\infty$.

To identify this absolute contour with the stable heat flow, apply
scalar spectral inversion first with the spectral parameter restricted
to $[-M,-\delta]$. Then let $M\to\infty$ and $\delta\downarrow0$.
At zero the stable radial operator has no $L^2$ eigenvector, so the
omitted spectral projection tends strongly to zero. The small
connecting arc is controlled separately by the spectral theorem:
uniformly for $|\arg z|\leq\theta$,
$\|zR_zv\|_2\to0$ as $|z|\to0$ for every stable $v\in L^2$.
The bounds above give absolute convergence of the ray integrals;
no spatial estimate on the connecting arc is required.
\end{proof}

\subsection{Contour inversion and heat bounds}

The exact rational subtraction
\[
 A_3=\frac{F}{1+z}-\frac{F+\psi/J}{(1+z)^2}
           +\frac{z(L+1)^2\psi}{J(1+z)^3}
\]
obeys
\[
 R_zF-A_3=\frac{z}{(1+z)^3}R_z\frac{(L+1)^3\psi}{J}.       \tag{C.3.1}
\]
Thus the remainder and its $z$ multiple are absolutely integrable
on both rays in every graph norm. Its inverse rational part is
\[
 \ee^{-t}F-t\ee^{-t}(F+\psi/J)
       +(t-t^2/2)\ee^{-t}(L+1)^2\psi/J.                    \tag{C.3.2}
\]
Theorem~\ref{repair:thm:contour} proves (C.3.1) and justifies the
absolutely convergent contour and its time derivative. We still need
spatial estimates at high and intermediate frequencies: graph-norm
convergence alone would not retain the exterior source tails.

For $q\geq Q_0$ large, the free complex resolvent is convolution with
a constant multiple of $\sigma K_1(\sigma|x|)/|x|$. Its absolute
kernel has $L^1$ norm $C/q$, also after multiplication by any fixed
polynomial weight, and after multiplication by $\ee^{c|x|}$ when
$\sqrt q\gg c$. This follows by the change of variable
$y=\sqrt q x$ and the small-argument and sectorial large-argument
Bessel bounds. Weighted convolution and
$R_z=R_z^{\rm free}(1-U R_z^{\rm free})^{-1}$ give a convergent
Neumann series in
\[
 X_4=\{f:\sup_x(1+|x|)^4|f(x)|
              +\sup_x(1+|x|)^5|\nabla f(x)|<\infty\}
\]
and in the corresponding fixed exponential weighted $C^1$ space.
To handle derivatives, transfer a derivative to the source and to
$U$; both are bounded multipliers in these norms. Consequently
\[
 R_zV_s-\frac{V_s}{1+z}=O_{X_4}(q^{-2}),\quad
                  R_zF-A_3=O_{X_{\exp}}(q^{-3}).             \tag{C.3.3}
\]
For $q_0\leq q\leq Q_0$, nonreal spectral separation, ODE continuous
dependence and the exterior free Neumann construction outside a large
fixed ball give the same spatial tails, with a finite constant and
no asserted small-$q$ rate. Thus their inverse contours for $t\geq1$
are exponentially small in time. The $V_s$ rational part retains its
$r^{-4}$ tail; that tail is included in the estimates below.

\begin{proposition}[Heat bounds and the extra core derivative]\label{threshold:prop:heat}
Let $R_r=1+r$ and $w(x)=1+\log(1+x)$. Under (C.O1)--(C.O4), for $t\geq1$,
\begin{align}
 |\ee^{tL_s}F(r)|+|r\partial_r\ee^{tL_s}F(r)|
 &\leq\frac{CR_r^{-2}}{(R_r^2+t)w(R_r^2+t)}
                      +C\ee^{-c(t+r)},                    \tag{C.3.4}\\
 |\ee^{tL_s}V_s(r)|+|r\partial_r\ee^{tL_s}V_s(r)|
 &\leq\frac{CR_r^{-2}w(R_r^2+t)}{R_r^2+t}
         +CR_r^{-4}\log(1+R_r^2/t)+C\ee^{-c(t+r)}.         \tag{C.3.5}
\end{align}
On $0\leq t\leq1$, the corresponding bounds are
$C\ee^{-cr}$ and $CR_r^{-4}$. On $0\leq r\leq1$, the additional
time derivatives, for $t\geq1$, are bounded respectively by
$C[t^2w(t)]^{-1}+C\ee^{-ct}$ and $Cw(t)t^{-2}+C\ee^{-ct}$.
Moreover for $r\leq1$ each first radial derivative is at most $Cr$
times the corresponding undifferentiated core time bound.
\end{proposition}

\begin{proof}
Use (C.3.1) in the inverse contour for $F$. Lemmas~\ref{threshold:lem:inner}--\ref{threshold:lem:outer} bound
the low-frequency remainder by
\[
 C\mathcal L^{-1}R_r^{-2}
                (1+\sqrt q r)^{3/2}\ee^{-c\sqrt q r}.
\]
Its extra polynomial is absorbed by reducing $c$. Put
$A=t+R_r^2$. Changing variables $q=x/A$, and splitting at
$x=A^{1/2}$, proves
\[
 \int_0^{q_0}\frac{\ee^{-c(tq+R_r\sqrt q)}}{1+|\log q|}\dd q
                         \leq\frac{C}{Aw(A)}.              \tag{C.3.6}
\]
Indeed for $x\leq A^{1/2}$ the logarithmic denominator is at least
$c w(A)$; for $x>A^{1/2}$, $tq+R_r\sqrt q\geq c\sqrt x$
and the tail is smaller than any inverse power of $A$.

For $V_s$ the inner branch $q\leq r^{-2}$ integrates to
$CR_r^{-2}w(A)/A$. The exponentially decaying exterior branch has
the same bound, since in the change of variables its numerator is
bounded by $C(w(A)+|\log x|)$ and
$\int_0^\infty\ee^{-c\sqrt x}(1+|\log x|)\dd x<\infty$.
Its algebraic branch gives exactly
\[
 CR_r^{-4}\int_{r^{-2}}^{q_0}\ee^{-ctq}\frac{\dd q}{q}
               \leq CR_r^{-4}\log(1+R_r^2/t).              \tag{C.3.7}
\]
Empty integration intervals are omitted. The spatial derivative
bounds follow from the derivative versions of the two source lemmas.
The finite and high frequencies use the high-frequency estimates above; their algebraic
$\ee^{-ct}R_r^{-4}$ term is absorbed by (C.3.5).

On the fixed core multiply the low-frequency contour by $z$.
The same integrals have an extra $q$, proving the two stated
time-derivative bounds. The high-frequency passage is legitimate
by (C.3.1). For short times, Gaussian Duhamel with bounded $U$ gives
the stated initial-source tails; differentiating Duhamel only adds
the bounded, decaying multiplier $\nabla U$. Smooth initial sources
also give uniformly bounded time derivatives on the core.
Finally every radial heat solution $H(t,r)$ here satisfies
\[
 r^3H_r(t,r)=\int_0^r s^3[H_t(t,s)-U(s)H(t,s)]\dd s.
\]
This proves the separate $O(r)$ core derivative bound with the same
core time envelope. It does not divide a logarithmic derivative
bound by $r$ at the origin.
\end{proof}

\subsection{The absolute product kernel and its core derivative}

The logarithmic gain for the compact source compensates the
logarithmic loss for the algebraic source. We integrate their products
in absolute value on three time ranges. This gives a kernel bound
strong enough for both the homogeneous quadratic form and its moving
scale and center derivatives.

\begin{theorem}[Product estimate from the heat bounds]\label{threshold:thm:product}
Under (C.O1)--(C.O4), the absolutely convergent product
\[
 K(r,s)=\frac12\int_0^\infty
  [\ee^{tL_s}V_s(r)\ee^{tL_s}F(s)
        +\ee^{tL_s}F(r)\ee^{tL_s}V_s(s)]\dd t
\]
satisfies
\[
 |K|+|rK_r|+|sK_s|
 \leq\frac{C(1+|\log(1+r)-\log(1+s)|)^2}
 {(1+r)^2(1+s)^2(2+r+s)^2}.                              \tag{C.4.1}
\]
For $0\leq s\leq1$ it additionally satisfies
\[
 |K_s(r,s)|\leq Cs(1+r)^{-4}(1+\log(1+r))^2.             \tag{C.4.2}
\]
The symmetric assertion holds at small $r$.
The same majorants bound the time integrals of the absolute values of
the two individual products and of each first spatial derivative
indicated above, with a change in $C$.
\end{theorem}

\begin{proof}
Put $R=1+r\geq S=1+s\geq1$. Exponentially decaying terms and
$0\leq t\leq1$ cost $CR^{-4}S^{-2}$. For the remaining terms,
write $w_R=w(R^2)$, $w_S=w(S^2)$. On $1\leq t\leq S^2$,
the two nonalgebraic products integrate to
\[
 CR^{-4}S^{-2}(w_R/w_S+w_S/w_R).
\]
On $S^2\leq t\leq R^2$, use
$F_R\leq CR^{-4}/w_R$, $V_R\leq CR^{-4}w_R$,
$F_S\leq CS^{-2}/(tw(t))$ and
$V_S\leq CS^{-2}w(t)/t$.
Their integrals are bounded by
\[
 CR^{-4}S^{-2}
    \{w_R\log(w_R/w_S)+\log(R/S)\}.                       \tag{C.4.3}
\]
On $t\geq R^2$ the logarithms cancel between $F$ and $V$, so
the integral is $CR^{-4}S^{-2}$. To check the extra algebraic
term of $V$, use
\[
 R^{-4}\log(1+R^2/t)\leq CR^{-4}w_R\quad(t\leq R^2),
 \qquad
 R^{-4}\log(1+R^2/t)\leq CR^{-2}/t\quad(t\geq R^2).
\]
In each of the three intervals these are no larger than the
envelopes already used. Thus (C.4.3) controls every product.

Let $D=\log(R/S)\geq0$. Since $w_R\leq w_S+2D$ and $w_S\geq1$,
\[
 (w_S+2D)\log(1+2D/w_S)\leq C(D+D^2).
\]
Also $w_R/w_S+w_S/w_R\leq C(1+D)$. This proves
$CR^{-4}S^{-2}(1+D)^2$, equivalent to (C.4.1).
The identical calculation applies to the first logarithmic spatial
derivatives. When $s\leq1$, use the separate core derivative bound
from Proposition~\ref{threshold:prop:heat} with its extra factor $s$ and repeat the same
calculation with $S=1$. This proves (C.4.2) and absolute convergence
of all differentiated integrals.
\end{proof}

With the Euclidean radial measure $\Omega r^3\,dr$, this is exactly
the kernel in \eqref{four:eq:K}. The absolute derivative bounds
justify its dilation and center derivatives in
Lemma~\ref{four:lem:tests}; the additional factor at the origin is
used before any logarithmic derivative is replaced by an ordinary
radial derivative.

\section{Bounded mild solutions and continuation}\label{app:mild}
We record the local theory used to start and restart the solution.
The distinction between weak convergence at $t=0$ and strong
$L^\infty$ continuity at positive times is relevant for arbitrary
bounded measurable data.

\begin{proposition}\label{prop:bounded-mild}
For $0\leq u_0\in L^\infty(\mathbb R^n)$ there is a unique maximal
nonnegative mild solution, bounded on compact time intervals before
its maximal time $T>0$. It is classical for $t>0$ and belongs to
$C((0,T);L^\infty)$. As $t\downarrow0$, it converges to $u_0$
weakly star in $L^\infty$ and strongly in $L^r_{\mathrm{loc}}$
for $1\leq r<\infty$. If $T<\infty$, then
$\limsup_{t\uparrow T}\|u(t)\|_\infty=\infty$.
\end{proposition}
\begin{proof}
For $0\leq u_0\in L^\infty(\mathbb R^n)$ the local construction is in
$L^\infty(\mathbb R^n\times(0,t_0))$, with the mild representative
\[
 u(t)=e^{t\Delta}u_0+\int_0^t e^{(t-s)\Delta}u(s)^p\,ds.
\]
In this formula the integral may be defined pointwise by the heat kernel;
no strong measurability of an arbitrary $L^\infty$-valued representative
is needed. If $M=\|u_0\|_\infty>0$, choose
$t_0(2M)^p\leq M$ and $t_0p(2M)^{p-1}<1$. The displayed map preserves
the closed cone $0\leq u\leq2M$ and contracts in the essential supremum
norm. Its iterates are jointly measurable, and its fixed point has the
displayed representative for every $t>0$. For $M=0$ use the zero
solution. Uniqueness in the class of locally bounded nonnegative mild
solutions follows on a sufficiently short interval from the same
Lipschitz estimate, and then by successive intervals. In particular
\[
 \|u(t)-e^{t\Delta}u_0\|_\infty\leq t(2M)^p\longrightarrow0.
\]
Consequently $u(t)\rightharpoonup^*u_0$ in $L^\infty$ and
$u(t)\to u_0$ in $L^r_{\rm loc}$ for every $1\leq r<\infty$ as
$t\downarrow0$. For the first assertion pair the heat term with an
$L^1$ test and use strong continuity of heat flow on $L^1$; for the
second, localize the datum, use the approximate-identity theorem on a
larger ball, and bound the omitted bounded tail by the Gaussian tail.
There is no assertion of strong $L^\infty$ continuity at zero.

The fixed point is nonnegative by construction. If $u_0$ is not zero
as an $L^\infty$ equivalence class, then $e^{t\Delta}u_0>0$ everywhere,
so $u(t)>0$ for every positive time. On a bounded local interval the
heat-kernel gradient bound $\|\nabla e^{s\Delta}\|_{\infty\to\infty}
\leq Cs^{-1/2}$ gives a uniform spatial Lipschitz bound for $u(t)$
when $t$ is bounded away from zero. For such $t$ the semigroup property
and the mild identity imply
\[
 \|u(t+h)-u(t)\|_\infty
 \leq\|e^{h\Delta}u(t)-u(t)\|_\infty+C|h|\longrightarrow0
 \quad(h\downarrow0).
\]
Uniform spatial Lipschitz bounds on compact positive-time intervals
give left continuity by applying the same estimate at $t-h$.
Thus $u\in C((0,t_0];L^\infty)$ and parabolic bootstrapping makes
$u$ classical at positive times. For a nonintegral $p$, either use
the locally Lipschitz extension $(s_+)^p$ during this argument or use
positivity on compact positive-time cylinders; the equation is the
same for the nonnegative fixed point.

Fubini and the heat semigroup law give, at every $t_*>0$,
\[
 u(t)=e^{(t-t_*)\Delta}u(t_*)+
       \int_{t_*}^t e^{(t-s)\Delta}u(s)^p\,ds.
\]
This is a genuine positive-time restart. Its lifespan has a positive
lower bound depending only on an upper bound for $\|u(t_*)\|_\infty$.
Gluing by uniqueness defines the first maximal bounded-solution time
$T$; if $T<\infty$, then $\limsup_{t\uparrow T}\|u(t)\|_\infty=\infty$.
Indeed a uniform bound would allow restarts from times tending to $T$
with one common lifespan, extending the same solution past $T$.
This supplies the continuation and positive-time smoothing used throughout
the paper
for every bounded nonnegative measurable datum, without a global
energy, decay, or uniform-continuity assumption.
\end{proof}

\end{document}